\documentclass[11pt]{article}

\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor,booktabs,enumitem,needspace,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hyphens]{url}
\usepackage{hyperref,bookmark}
\definecolor{inklink}{RGB}{27,72,108}
\definecolor{deepteal}{RGB}{0,101,96}
\definecolor{rust}{RGB}{157,68,31}
\hypersetup{colorlinks=true,allcolors=inklink,bookmarksnumbered=true,bookmarksdepth=2,
  pdftitle={Approximate counting of k-paths below base two},
  pdfsubject={Approximate counting of simple paths and bounded-width embeddings},
  pdfkeywords={simple paths, parameterized counting, approximation algorithms,
  exterior algebra, quantum algorithms, matrix multiplication, pathwidth, treewidth, set packing}}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\setlist{itemsep=2.5pt,topsep=5pt,parsep=0pt}
\newtheoremstyle{result}{8pt plus 2pt minus 1pt}{5pt plus 1pt}
 {\normalfont}{}{\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{example}[theorem]{Example}
\AddToHook{env/example/before}{\Needspace{5\baselineskip}}
\AddToHook{env/definition/before}{\Needspace{5\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{5\baselineskip}}
\AddToHook{env/theorem/before}{\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{5\baselineskip}}
\AddToHook{env/corollary/before}{\Needspace{5\baselineskip}}
\AddToHook{env/proof/before}{\Needspace{2\baselineskip}}
\AddToHook{cmd/bibitem/before}{\setlength{\rightskip}{0pt plus 1.5em}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\Var}{Var}
\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\F}{\mathcal F}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\Res}{\mathcal R}

\newcommand{\cA}{\mathcal A}

\newcommand{\cL}{\mathcal L}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}

\newcommand{\half}{\tfrac12}
\newcommand{\smin}{s_{\min}}

\newcommand{\Ffield}{\mathbb F}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\epsilon}
\newcommand{\emb}{\operatorname{emb}}

\newcommand{\cost}{\mathcal O^*}
\newcommand{\HH}{H_2}
\newcommand{\sets}{\mathcal L}

\title{Approximate counting of $k$-paths below base two}
\author{Contributed by Radu Curticapean, with no claim of authorship}
\date{}
\begin{document}
\begin{center}
{\LARGE Approximate counting of $k$-paths below base two\par}
\medskip
\csname @author\endcsname\par
\smallskip
{\small Version 2\par}
\end{center}

\begin{abstract}
We estimate the number of simple paths on $k$ vertices in an $n$-vertex
directed or undirected graph. For relative error $\epsilon$ and failure
probability $\delta$, our randomized classical algorithm takes
$(2-2^{-72})^k\poly(n,1/\epsilon,\log(2/\delta))$ bit operations.
Our quantum algorithm uses
$1.7838^k\poly(n,1/\epsilon,\log(2/\delta))$ gates and extends to
patterns of every fixed treewidth. Both algorithms restrict vertex
colors along a path to reduce the dimension of an exterior algebra
calculation. Classically, biased colorings control the second moment
except on families whose paths nearly agree on sets of vertices.
We learn regions from partial paths and count compatible triples of
descriptions by matrix multiplication. The classical saving is
asymptotic and very small.

For classical approximation at every fixed pathwidth, a base below
two is possible if and only if connected caterpillars can be detected
in bipartite graphs with a base below two. We prove equivalent
statements for counting at every fixed treewidth and for deciding
or approximately counting packings of equal-size sets. The packing
bound must be uniform in the set size and is measured in the total
number of packed elements. These questions remain open. We obtain
unconditional savings for structured hosts and for patterns with
distinguished leaves under restrictions on their images. We also give
a tensor-train method for counting distinct projections of embeddings.
\end{abstract}

\section{Introduction}\label{sec:intro}

A $k$-path in a simple directed graph $G$ is an ordered sequence
$(v_1,\ldots,v_k)$ of distinct vertices with $v_i\to v_{i+1}$
for $1\le i<k$. Let $N$ be the number of such paths and $n=|V(G)|$.
For $0<\epsilon,\delta<1$ we seek an estimate in $[(1-\epsilon)N,(1+\epsilon)N]$
with probability at least $1-\delta$. We obtain the following two bounds.

\begin{theorem}[Classical algorithm]\label{thm:classical}
There is an absolute constant $c>0$ for which a randomized
classical algorithm solves this problem in time
\[
  (2-c)^k\poly(n,1/\epsilon,\log(2/\delta)).
\]
\end{theorem}

\begin{theorem}[Quantum algorithm]\label{thm:quantum}
A uniform quantum algorithm solves the problem using
\[
  1.7838^k\poly(n,1/\epsilon,\log(2/\delta))
\]
elementary gates. It uses no quantum random-access memory.
\end{theorem}

Both algorithms return zero with certainty when $N=0$, so positivity
at $\epsilon=1/2$ gives one-sided detection at the same bases.
We allow exponential storage and count bit operations on a classical
random-access machine or gates in the ideal quantum circuit model.
The polynomial degree is very large. Theorem~\ref{thm:sharper}
gives $c=2^{-72}$ for the classical algorithm. We first give the
construction with $c=2^{-4900}$ in Sections~\ref{sec:separation}--\ref{sec:assembly}
and Appendix~\ref{sec:saving}. Its separate proof makes clear how
the region sizes after prediction and the number of intervals for
contraction constrain the saving.

Use opposite arcs for undirected edges and divide by two for $k\ge2$
if reversal is identified. For length in edges add one to $k$.
Appendix~\ref{sec:extensions} covers endpoints, nonnegative weights,
path generation and cycle counting. Appendix~\ref{sec:patterns}
extends the quantum base to patterns of treewidth $w$ with
$n^{O(w+1)}$ host dependence and gives classical savings for
several pattern classes.

\paragraph{What changes in version 2.}
This revision retains the results of
\href{https://hexagonmath.org/2612.08514v1}{Hexagon 2612.08514v1},
including the quantum bound and the extensions in the appendices.
Sections~\ref{sec:rate}--\ref{sec:rate-check} improve the classical
constant for unweighted paths. We keep the original guarantees for
the extensions. The sharper proof uses biases on the whole path,
predicts short excursions together, and exploits a tradeoff between
the size of a region and how often the path crosses its boundary.

Sections~\ref{sec:width-intro}--\ref{sec:width-discussion} ask how
far the classical saving extends beyond paths. A caterpillar still
has pathwidth one, yet detecting a connected caterpillar in a
bipartite host with a fixed saving would suffice for approximate
counting at every fixed treewidth. Theorem~\ref{th:main} also gives
equivalent decision and counting problems for set packing. A saving
may depend on the fixed width, but the packing algorithms must be
uniform in the set size. The general question is open.

There are unconditional results on both sides of the embedding.
Theorem~\ref{th:host} handles every fixed treewidth on blow-ups of
bounded-degeneracy hosts. Theorem~\ref{th:leaf} saves a factor
$2^{m/2}$ for $m$ distinguished leaves on a core of fixed pathwidth
when the parent domain is separate. Theorem~\ref{th:visible} counts each
distinct visible word once, regardless of how many embeddings
produce it. The difference between counting all extensions and
counting a projection is essential even for a path with one leaf
per vertex.

\subsection{Relation to previous work}

The distinction between estimating the count and testing whether it
is positive is important here. Even on undirected graphs, exact
counting is $\#\mathrm{W}[1]$-hard under parameterized Turing reductions
\cite{flum-grohe,curticapean-marx}. Color-coding
\cite{ayz} gave a way to count approximately by testing the colors of a
candidate embedding \cite{arvind-raman,alon-gutner}. The randomized
base for paths reached $4$ by extensor-coding
\cite{extensor-coding} and $2.619$ by representative weight
functions \cite{lsz}. For polynomial-space algorithms see
\cite{lbsz}. Koutis and Williams \cite{kw} conjectured that base
two should be possible, a question also posed in \cite{lsz}.
Koana \cite[Theorem~1]{koana} and
Panolan, Saurabh, Zehavi and Xue \cite[Theorem~1.1]{pszx}
obtained this base for relative approximation on directed graphs.
Their estimates combine determinants that vanish on repetitions with
low-dimensional random projections. We give the version we need in
Section~\ref{sec:sketch}.

For decision, the narrow sieve of Bj\"orklund, Husfeldt, Kaski and
Koivisto \cite{narrow} gives a base of $1.66$ in undirected graphs.
E~S, Lokshtanov, Saurabh and Xue \cite{aftereth} give subexponential
parameter dependence for undirected path search using a Boolean
contraction bound. Their use of small regions in a sparsified graph
was one motivation for our classical algorithm. Preserving a witness
in a collection of subgraphs does not give the contribution of every
path to a count. For directed paths, Williams \cite{williams} gives randomized
decision at base two and Nederlof \cite{nederlof} gives a
deterministic $2^{k+o(k)}\poly(n)$ bound even for minimizing weight
in the word model. Bj\"orklund, Kaski, Koana and Nederlof
\cite[Theorem~1.6]{bkkn} give a decision bound in terms of a
tensor rank exponent. Koana and Kumabe
\cite[Theorem~1.1]{koana-kumabe} relate \emph{subexponential}
deterministic decision to $\mathrm{FPT}=\mathrm{W}[1]$.
Our improvement leaves an exponential dependence on $k$.

For spanning cycles, Fan and Kang \cite{fan-kang} count directed
Hamiltonian cycles exactly in $2^{n-\Omega(n)}$ time up to polynomial
factors. For a general $k$-path one also has to find or sum over its
vertex set. We use the grid contraction of \cite{claude} in the
commutative-ring form of Gaspers \cite[Theorem~1]{gaspers} on
tables \emph{inside} small regions. Appendix~\ref{sec:grid}
derives the special case used here. On the quantum side,
Cornelissen, Gilani and Patro \cite{cgp} study the query complexity
of path and cycle containment. Theorem~\ref{thm:quantum} concerns
relative counting and charges for a reversible evaluation of each
sample.

\subsection{Idea of the algorithms}

At a cut after $i$ positions, an unrestricted exterior calculation
uses $\binom{k}{i}$ coordinates. It is most expensive near the
middle. Give vertices colors and require prescribed numbers of
visits to the colors. With two colors of capacity $k/2$, the width is
now the product of two binomial coefficients. We can make one color
run ahead of the other to keep the two middle layers apart. This
saves on each calculation, at the price of retaining a particular path
with probability $u$ that may be exponentially small.

The quantum algorithm pays essentially $u^{-1/2}$ sample evaluations
by amplitude estimation \cite{bhmt,montanaro,hamoudi}. We give a
piecewise constant schedule for the rates of the two colors along the
path. The small amount of the second color allowed near the start, and
the gradual change of the rates toward the middle, both contribute to
the bound.

For the classical algorithm a cost of $u^{-1}$ can use up the entire
saving. We instead consider \emph{pairs} of paths. If their sets
on the two sides of the cut are far apart, the conditional probability
that the second path passes given that the first passes is small.
Different cuts can be useful for different paths. We combine them by
estimating, for a sampled path, the size of its neighborhood at each
cut. A packing argument leaves the following task. Divide the
positions into a large constant number of intervals. Wherever an
appreciable share of the paths nearly agree on the sets in all these
intervals, cover almost all of them by families we can count cheaply.
The algorithm need never be given a path in such a family.

\paragraph{Counting through a known region.}
Suppose for the moment that a set of $O(k)$ vertices containing
$\theta k$ vertices of a typical path is given. If the path rarely
crosses its boundary, we can deal separately with the parts inside
and outside. The outside sketch costs about $2^{(1-\theta)k}$. We
want the inside calculation to cost as little as $2^{zk}$ for any
fixed $z>0$. We predict internal arcs using a small random sample
of arc replacements. A similar prediction for whole excursions
through the outside lets us enlarge a region until there are few
crossings. Both predictions use the low rank of a test for a single
cycle. An information bound transfers their guarantees from a sample
cut out of the sought paths to a sample we can draw without them.

\paragraph{Finding the regions.}
A list of $2^{uk}$ candidate regions of overlap $\theta k$ would
therefore suffice if $u<\theta$. To generate such lists we sample
a short segment in a random induced graph. We also try to detect
vertices of the complementary path from the effect of admitting them
on the number of competing segments. This procedure can approach
\emph{one bit of list cost per recovered vertex}. The strict
inequality needed for the previous argument may fail.

\paragraph{Saving at the join.}
We assemble the short descriptions in three groups. Each group
keeps a private part of linear size. Two matching descriptions
determine all four possible shared pieces. Counting the matching
pairs bounds the number of contexts in which we need to process
three independent private lists. A signed count keeps only a single
cycle through an auxiliary root. After the common part is fixed,
all remaining dependencies are unary or pairwise. The product of
the three list sizes then admits an exponential saving by ordinary
matrix multiplication \cite{strassen}.

\clearpage
\paragraph{Reading guide.}
Both path algorithms start with Section~\ref{sec:sketch}. For the classical
algorithm, Section~\ref{ssec:algorithm} gives the order of execution.
The proof begins with the last estimate, which specifies what the
lists must cover. We fix all lists before estimating the three
contributions to the final count. The equivalence in
Section~\ref{sec:packing} can be read independently of the sharper
path proof. For the unconditional pattern algorithms start with
Sections~\ref{sec:width-intro} and~\ref{sec:estimates}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\newcommand{\guide}[2]{\ref{sec:#1} & #2 & \pageref{sec:#1}\\}
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}lr@{}}
\toprule
Section & Role in the proof & Page\\
\midrule
\guide{sketch}{Count simple words by random signs and determinants}
\guide{quantum}{Schedule two colors and estimate an integer mean coherently}
\midrule
\guide{separation}{Estimate the contribution outside the covered families}
\guide{signs}{Test for one cycle and sample using a low-rank factorization}
\guide{prediction}{Predict missing arcs and excursions without a target path}
\guide{regions}{Combine inside forests with outside paths}
\guide{early}{Grow regions and sample from a union of tests}
\guide{seeds}{Find regions by sampling short segments}
\guide{lists}{Split the remaining choices into three private lists}
\guide{triangle}{Count compatible triples and correct for multiplicity}
\guide{assembly}{Combine the three estimates and choose the constants}
\midrule
\guide{rate}{Use two biased halves and two scales of cuts}
\guide{rate-prediction}{Predict excursions together and count through an early set}
\guide{rate-growth}{Grow a region in stages and bound its crossings}
\guide{rate-join}{Balance the lists and join on all shared fields}
\guide{rate-check}{Verify the improved classical exponent}
\midrule
\guide{width-intro}{State the five equivalent savings and the unconditional results}
\guide{packing}{Reduce detection to packing and packing to relative counting}
\guide{estimates}{Compute exterior products on short pieces}
\guide{hosts}{Exploit exchanges on structured hosts}
\guide{leaf}{Count all choices of distinguished leaves}
\guide{support}{Count distinct projections by tensor-train queries}
\guide{width-discussion}{Identify open questions for bounded width}
\midrule
\guide{schedule}{Verify the numerical quantum bound with rational arithmetic}
\guide{grid}{Contract the local tables required in Section~\ref{sec:signs}}
\guide{extensions}{Prescribe endpoints, use weights, sample paths and count cycles}
\guide{saving}{Verify the original classical saving}
\guide{patterns}{Extend the quantum bound to fixed treewidth and study classical cases}
\bottomrule
\end{tabular*}
\end{center}

\paragraph{Contribution and disclosure.}
Radu Curticapean initiated the investigation and asked for
algorithms with a fixed improvement over base two. He directed
the extension toward classical counting at bounded pathwidth and
suggested studying tensor sketches for this purpose. AI systems
developed the arguments, drafted the paper and carried out
computational checks and proof review. No claim of authorship
or priority is made.

\section{Sums of squares over simple words}\label{sec:sketch}

We give the common counting procedure in some detail. We need to
change the order of the positions, to attach vector coefficients and
to run the procedure coherently. These uses explain the choice of
integer signs for both sources of randomness. We follow Koana's
sign projections and one-step moment calculation \cite{koana}.
Panolan, Saurabh, Zehavi and Xue \cite{pszx} obtain the same counting
base using Gaussian matrix signatures.

\subsection{Conventions and elementary bounds}\label{ssec:entropy}

Here and below we use bits to measure sizes and information.
Write $\log=\log_2$ and let $H(x)=-x\log x-(1-x)\log(1-x)$, with
$0\log 0=0$. We use
\begin{equation}\label{eq:binom}
 \frac{2^{mH(j/m)}}{m+1}\le\binom mj\le 2^{mH(j/m)},\qquad
 \sum_{j\le xm}\binom mj\le 2^{mH(x)}\quad (0\le x\le\half).
\end{equation}
For $m>0$ the term at $j$ in the binomial law of parameter $j/m$
is a mode by the ratio of successive terms. This gives both bounds
on $\binom mj$. In the second inequality each term of the binomial
sum for parameter $x$ has factor $x^j(1-x)^{m-j}\ge2^{-mH(x)}$.
Concavity gives $|H(x)-H(y)|\le H(|x-y|)$ by moving an interval of
fixed length to the edge of $[0,1]$.
In particular, changing a count by $O(1)$ in an entropy estimate
costs only a polynomial factor in the size.

For finite laws $P,Q$ write
$\KL(P\Vert Q)=\sum_x P(x)\log(P(x)/Q(x))$, infinite when $Q$
misses part of the support. Jensen's inequality for $-\log$ gives
nonnegativity. Factoring both laws into successive conditionals shows
that the divergence is the sum of the divergences at the successive
steps, averaged over histories under $P$. Thus forgetting information
can only decrease divergence, by taking the retained observation
first. When $Q$ is a product law the joint divergence dominates the
sum of the marginal divergences. The difference is the divergence of
$P$ from the product of its marginals. For Bernoulli laws,
\begin{equation}\label{eq:pinsker}
 \KL(x\Vert y)\ge 2(x-y)^2/\ln 2,\qquad
 \KL(x\Vert y)\ge x\log(1/y)-1.
\end{equation}
For the first inequality differentiate twice in $x$ and use
$1/(x(1-x))\ge4$. For the second drop the nonnegative term
$(1-x)\log(1/(1-y))$ and use $H(x)\le1$.

We recall two useful deviation bounds. For a sum of independent
variables in intervals of lengths $b_i$, the upper and lower tails
at distance $t>0$ from its mean are each at most
$\exp(-2t^2/\sum_i b_i^2)$. In fact the log moment generating
function (natural logs) of a centered term has second derivative
equal to its variance under exponential tilting, at most $b_i^2/4$
by comparison with the midpoint. Integrate twice, multiply the
bounds and apply Markov's inequality with parameter
$4t/\sum_i b_i^2$. The same proof works for a sum of successive
conditionally centered terms with the stated conditional range lengths.
For independent indicators of total mean $m$, each tail at distance
$\alpha m$, $0<\alpha\le1$, is at most $\exp(-\alpha^2m/3)$.
Indeed the moment generating function is at most
$\exp(m(e^z-1))$. Substitute $z=\ln(1\pm\alpha)$ and use
$(1\pm\alpha)\ln(1\pm\alpha)\mp\alpha\ge\alpha^2/3$, by differentiation
or integration. For the lower tail at $\alpha=1$ take a limit.

We count paths on $k\ge1$ vertices. Return $0$ for $k>n$. For
$k=1$ return the number of allowed singletons, namely $n$ in the
unrestricted problem. Precision and confidence can be specified by integer
budgets $\ceil{\log(1/\epsilon)}$ and $\ceil{\log(1/\delta)}$. Rounding
the tolerances down to powers of two changes the bounds by at most
constant factors in the arguments of the polynomials.

\subsection{A layered computation}\label{ssec:sketch}

For an application one first writes a sum over walks with only
local constraints. Exterior multiplication removes repeated vertices.
Random projections let us square the coefficient of each surviving
walk without listing all the walks.

Consider words $w=(w_1,\ldots,w_s)$, $s\ge1$, where each letter
specifies a vertex and may carry additional data. The alphabet may
depend on the position. A word is simple if all its vertices are
distinct. Give it a coefficient $b_w$ in a real Euclidean space,
zero for rejected words. We use layered linear computations of the
coefficients. In particular there can be auxiliary states summed out
to obtain $b_w$. If the aim is to count words, we arrange a unique
computation per accepted word, or check the resulting coefficient
directly.

Partition the vertices into $q_0$ pools, with prescribed visit counts
$d_1,\ldots,d_{q_0}$ summing to $s$. Reject wrong counts. Assign to
each vertex in pool $h$ an independent vector of $d_h$ independent
uniform signs. Reuse its vector on every visit. We describe the
exterior algebra calculation explicitly. A state of pool $h$ is a
subset $A\subseteq[d_h]$, initially empty. For a visit with vector
$v$, send the old coefficient for $A$ to $A\cup\{i\}$ for each
$i\notin A$, multiplying it by
\[
 v_i(-1)^{|\{j\in A:j>i\}|}.
\]
Thus at full degree the factor for this pool is the determinant of
the matrix with the successive vectors as columns. Indeed the sign
counts the inversions of the chosen row indices. Different pools
are multiplied without any signs between them. The product $c_w$
of the determinants vanishes on nonsimple words. Empty determinants
are one.

Independently, let $D=2s$. For each pair $(i,w_i)$ of a position
and a possible letter choose an independent uniform sign matrix
$R_{i,w_i}$ with $D$ rows, one column for $i=1$ and $D$ columns
otherwise. The output and its normalization are
\begin{align}
  Y&=\sum_w c_w\, b_w\otimes R_{s,w_s}\cdots R_{1,w_1},
       &Z&=\|Y\|^2,\label{eq:sketch}\\
  C&=D^s\prod_{h=1}^{q_0} d_h!,
       &X&=\sum_{w\ {\rm simple}}\|b_w\|^2 .\nonumber
\end{align}
In the expression for $Y$ the tensor product pairs each coefficient
with the column obtained by the matrix product. Each position of the
layered computation needs just a matrix multiplication on the
projection index and one exterior update. At degrees $j_h$ the number
of exterior coordinates is
\begin{equation}\label{eq:width}
                       \prod_h\binom{d_h}{j_h}.
\end{equation}
We can retain only degrees used by admissible prefixes. In particular
the cost for ordinary walks on a graph with a polynomial number of
auxiliary states and degree patterns is the largest such width times
a polynomial. An implicit Euclidean space is also possible when the
linear calculation can be carried out in a smaller space with an
explicit Gram matrix for the final squared norm.

\begin{lemma}[Second moment]\label{lem:sketch}
With $B_j=(j+1)(j+2)/2$ the sample in \eqref{eq:sketch} satisfies
\[
 \E Z=C X,\qquad \E Z^2\le 3 C^2 X^2\prod_h B_{d_h}.
\]
If $X=0$, then $Z=0$ on every outcome.
\end{lemma}

\begin{proof}
A square matrix of independent signs of order $j$ has expected
squared determinant $j!$ by expansion over pairs of permutations.
Its fourth determinant moment is at most $(j!)^2B_j$. To see this,
replace the entries one by one by independent standard normal variables.
The determinant is affine in the replaced entry. The first three
moments agree and the fourth moment of the entry increases, so the
fourth moment of the determinant cannot decrease. For the resulting
Gaussian matrix orthogonalize the columns in order. Conditional on the
earlier columns, the squared length of the orthogonal component is a
sum of $i$ independent squared standard normals, $i$ the dimension
remaining, by rotation invariance of the normal density. Its second
moment is $i(i+2)$, using the normal fourth moment $3$ obtained by
integration by parts. The square of the determinant is the product
of the squared lengths. This gives
$\prod_{i=1}^j i(i+2)=(j!)^2 B_j$.

Fix the vectors. Regard $(c_w b_w)_w$ as an array, indexed by
letters and coefficient coordinates. At each step join the previous
projection index and the next letter into the row index of a matrix
$M$ with all other indices as columns. The next sign matrices
concatenate to an independent sign matrix $R$ with $D$ rows. Thus
\[
 \E\|RM\|_F^2=D\|M\|_F^2,\qquad
 \E\|RM\|_F^4\le D^2(1+2/D)\|M\|_F^4 .
\]
Indeed a single row $\sum_i\sigma_i u_i$ for rows $u_i$ of $M$
has fourth norm moment
$(\sum_i\|u_i\|^2)^2+4\sum_{i<j}\langle u_i,u_j\rangle^2
\le3\|M\|_F^4$. Distinct rows are independent.
Condition on the preceding steps and iterate these two formulas.
The relative fourth moment factor from projections is at most
$(1+2/D)^s\le e<3$.

Finally, average over the vertex vectors. For a simple word, the
determinants of the different pools are independent. In the expansion
of $(\sum_w c_w^2\|b_w\|^2)^2$ use
$\E c_w^2 c_{w'}^2\le\sqrt{\E c_w^4\,\E c_{w'}^4}$.
This proves both estimates without an independence requirement
between words. The zero assertion follows term by term.
\end{proof}

\subsection{Approximate counts and samples}\label{ssec:sampling}

In the classical algorithm, every use of a path sampler will reduce
to the same computation with more positions or arcs fixed. We spell
out the accuracy convention, including its use in adaptive procedures.

Suppose $q_0$ is fixed. Averaging $O(\alpha^{-2}\prod_h B_{d_h})$
independent copies of $Z/C$ gives relative error at most $\alpha$
with failure probability at most $1/4$, by the second moment bound
and Chebyshev's inequality. The median of $O(\log(2/\zeta))$ such
averages reduces failure to $\zeta$ by the indicator tail bound.
This includes the unrestricted counter in time
$2^k\poly(n,1/\alpha,\log(2/\zeta))$.

For a uniform path from a nonempty family, following \cite{jvv}, count the completions
for each possible next vertex and draw proportionally to their
estimates. Prefix or other fixed-position constraints are imposed
as letter restrictions. A ratio between the estimated and exact
transition probabilities lies between $(1-\alpha)/(1+\alpha)$ and
its reciprocal on accurate counts. Along at most $s+1$ choices,
accuracy $\alpha=\theta/(20(s+1))$ thus gives each path probability
within a factor $1\pm\theta$ of uniform, for $0<\theta<1$.
This guarantee is pointwise. It remains applicable to very small
subfamilies. One can choose positions in any order for which the
restricted counts can be computed.

For analysis replace each inaccurate call as it occurs by its exact
answer. The actual and repaired processes agree up to the first
replacement. With fresh bits, at most $J$ calls and conditional
failure at most $\zeta/J$ per call, disagreement has probability
at most $\zeta$, without conditioning on future success. Include
rational draws in this budget. To draw an integer below $b$, use
$\ceil{\log b}$ bits and reject values at least $b$. Each attempt
succeeds with probability at least $1/2$, so cap the number of
attempts accordingly. On cap failure or a zero estimate for a
denominator or sampling total known to be positive, abort the
current repetition. Return zero for a count or a failure symbol
for a standalone sample. Such a zero is already charged to a
failed call.

For a standalone sample from at most $U_0$ paths, use distortion
$\theta/2$ and disagreement probability below $\theta/(4U_0)$.
Each target mass is at least $1/U_0$, giving relative error at
most $\theta$ including aborts. Take $U_0=n^k$ for unweighted
full paths. Within an estimate we can charge disagreement to
its overall failure budget.

\section{Quantum counting by scheduling two colors}\label{sec:quantum}

There are two costs to balance. If a fraction $u$ of colorings
retain a fixed path and a sample costs $T$, our quantum calculation
costs, up to polynomial factors, $T/\sqrt u$. We first design the
sample and then derive this dependence from elementary gates.

\subsection{Which color words to keep}\label{ssec:schedule}

Take $K=k$ for even $k$. For odd $k$ append a single compulsory new
symbol with its own vertex label, so $K=k+1$. The last step in this
case is allowed from every original vertex. Give each vertex, including
any new symbol, an independent fair red or blue color. Each pool
has capacity $d=K/2$.

Let $p\colon[0,1]\to[0,1]$ be a fixed piecewise constant function,
at least $1/2$ on the first half, with $p(1-t)=1-p(t)$ except
possibly at breakpoints. Think of it as the desired rate of red
positions. Define
\begin{align}
 A(t)&=2\int_0^t p(v)\,dv, & B(t)&=2t-A(t),\label{eq:profile}\\
 W&=\max_{t\in[0,1]}\frac{H(A(t))+H(B(t))}{2},
 & I&=1-\int_0^1 H(p(t))\,dt .\label{eq:wi}
\end{align}
The quantities $A,B$ are the fractions of each capacity used.
They go from zero to one with $A\ge B$. We take rational rates and
breakpoints, and split at $1/2$.

Replace each first-half breakpoint $t$ by $\floor{tK+1/2}$.
On a resulting interval of length $m$ with rate $p$, prescribe
$q=\floor{mp+1/2}$ red positions. Reflect the lengths and prescribe
the complementary counts $m-q$ on the second half. Thus each color
occurs $d$ times. In \emph{each} interval, also in the second half,
require that every prefix of length $j$ have at least $jq/m$ red
positions, using the quota of that interval. Ignore empty intervals.
A path passes if its color word obeys all these rules.

\begin{lemma}\label{lem:schedule}
Every simple path passes with the same probability $u>0$.
This number is computable exactly in polynomial time and
$u^{-1}\le 2^{IK}\poly(K)$. For any coloring, the exterior
calculation on passing words has width at most $2^{WK}\poly(K)$.
\end{lemma}

\begin{proof}
A simple path sees independent colors. In any nonempty interval at
least $\binom mq/m$ words with the correct quota meet the prefix
condition. Rotate a word to start just after a minimum of the running
excess of reds over the linear quota. The full excess is zero,
so the rotated word passes. There are at most $m$ rotations of
any word. The exact count is obtained by advancing one position
at a time, keeping the counts of words for each allowable number
of reds so far. Multiply the interval counts and divide by $2^K$
to obtain $u$. By \eqref{eq:binom}, the loss in the logarithm of
the word count relative to $\sum mH(q/m)$ is $O(\log K)$ since
the number of intervals is fixed. Rounding changes this sum from
$K(1-I)$ by $O(\log K)$ by the entropy continuity bound.

For the width, linearly interpolate the prescribed integer counts
at the boundaries and divide by $d$. Red usage is at least blue
usage throughout this interpolation, by the first-half bias and
reflection. The prefix rule moves red usage up and blue usage down
by equal amounts. This cannot increase the sum of their entropies,
by concavity. We can discard prefixes that exceed the final or
local quotas. The interpolants differ from $A(t),B(t)$ by $O(1/K)$
uniformly, since the total displacement of the finitely many
boundaries and counts is $O(1)$ in positions. Apply \eqref{eq:binom}
to the two factors in \eqref{eq:width}. Again the change in the
exponent is at most $O(\log K)$.
\end{proof}

\begin{example}[A three-interval schedule]\label{ex:toy}
One can already beat base two with $p=1$ on the first two fifths,
$p=1/2$ on the middle fifth and $p=0$ on the final two fifths.
Here $I=4/5$. On either outer interval only one color contributes
entropy and its contribution reaches $1/2$. In the middle
$A-B=4/5$, so the entropy sum on this line is maximized at
$(9/10,1/10)$ by symmetry and concavity. We have $H(1/10)<1/2$
since $10^{10}<2^5 9^9$. Thus $W=1/2$ and $W+I/2=9/10$.
\end{example}

To improve the bound we allow a few blue positions already at the
start and change the rates gradually toward the middle. This
keeps the width exponent nearly constant throughout the expensive
part of the computation, as shown in Figure~\ref{fig:profile}.
The schedule in Appendix~\ref{sec:schedule} certifies
\begin{equation}\label{eq:qcert}
       W<0.515617,\qquad I<0.638665,\qquad
       W+I/2<0.834950<\log(1.7838).
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=6.15cm,y=3cm,font=\scriptsize,line cap=round,line join=round]
\begin{scope}
 \draw[black!14,line width=.35pt] (0,.5)--(1,.5) (.5,0)--(.5,1) (0,1)--(1,1);
 \draw[black!55,line width=.45pt] (0,1)--(0,0)--(1,0);
 \foreach \u/\lab in {0/0,.5/0.5,1/1}
    \node[below=1.5pt,inner sep=.8pt] at (\u,0) {\lab};
 \foreach \u/\lab in {.5/0.5,1/1}
    \node[left=1.5pt,inner sep=.8pt] at (0,\u) {\lab};
 \node[right=1.3pt,inner sep=.6pt] at (1,0) {$t$};
\draw[rust,line width=1.1pt] plot coordinates {
  (0.00000,0.00000) (0.25734,0.51142) (0.25992,0.51654) (0.26291,0.52244)
  (0.26613,0.52877) (0.26953,0.53540) (0.27306,0.54227) (0.27670,0.54933)
  (0.28045,0.55654) (0.28428,0.56388) (0.28820,0.57133) (0.29219,0.57888)
  (0.29624,0.58649) (0.30036,0.59418) (0.30454,0.60191) (0.30877,0.60969)
  (0.31306,0.61751) (0.31739,0.62534) (0.32177,0.63320) (0.32619,0.64107)
  (0.33065,0.64893) (0.33516,0.65680) (0.33970,0.66465) (0.34429,0.67249)
  (0.34890,0.68031) (0.35356,0.68811) (0.35824,0.69587) (0.36296,0.70360)
  (0.36771,0.71128) (0.37249,0.71892) (0.37730,0.72651) (0.38214,0.73405)
  (0.38701,0.74153) (0.39190,0.74894) (0.39682,0.75629) (0.40177,0.76358)
  (0.40674,0.77079) (0.41174,0.77792) (0.41676,0.78497) (0.42180,0.79194)
  (0.42687,0.79883) (0.43196,0.80563) (0.43707,0.81233) (0.44220,0.81895)
  (0.44736,0.82546) (0.45254,0.83188) (0.45773,0.83819) (0.46295,0.84440)
  (0.46819,0.85050) (0.47344,0.85649) (0.47872,0.86237) (0.48401,0.86814)
  (0.48932,0.87379) (0.49465,0.87933) (0.50000,0.88474) (0.50535,0.89002)
  (0.51068,0.89515) (0.51599,0.90012) (0.52128,0.90494) (0.52656,0.90961)
  (0.53181,0.91413) (0.53705,0.91850) (0.54227,0.92272) (0.54746,0.92680)
  (0.55264,0.93074) (0.55780,0.93454) (0.56293,0.93819) (0.56804,0.94171)
  (0.57313,0.94509) (0.57820,0.94834) (0.58324,0.95146) (0.58826,0.95445)
  (0.59326,0.95731) (0.59823,0.96004) (0.60318,0.96265) (0.60810,0.96514)
  (0.61299,0.96751) (0.61786,0.96977) (0.62270,0.97191) (0.62751,0.97394)
  (0.63229,0.97586) (0.63704,0.97767) (0.64176,0.97939) (0.64644,0.98100)
  (0.65110,0.98251) (0.65571,0.98392) (0.66030,0.98525) (0.66484,0.98648)
  (0.66935,0.98763) (0.67381,0.98869) (0.67823,0.98967) (0.68261,0.99057)
  (0.68694,0.99140) (0.69123,0.99215) (0.69546,0.99283) (0.69964,0.99345)
  (0.70376,0.99401) (0.70781,0.99450) (0.71180,0.99493) (0.71572,0.99531)
  (0.71955,0.99564) (0.72330,0.99592) (0.72694,0.99616) (0.73047,0.99635)
  (0.73387,0.99650) (0.73709,0.99661) (0.74008,0.99669) (0.74266,0.99674)
  (1.00000,1.00000)
};
\draw[inklink,dashed,line width=1.1pt] plot coordinates {
  (0.00000,0.00000) (0.25734,0.00326) (0.25992,0.00331) (0.26291,0.00339)
  (0.26613,0.00350) (0.26953,0.00365) (0.27306,0.00384) (0.27670,0.00408)
  (0.28045,0.00436) (0.28428,0.00469) (0.28820,0.00507) (0.29219,0.00550)
  (0.29624,0.00599) (0.30036,0.00655) (0.30454,0.00717) (0.30877,0.00785)
  (0.31306,0.00860) (0.31739,0.00943) (0.32177,0.01033) (0.32619,0.01131)
  (0.33065,0.01237) (0.33516,0.01352) (0.33970,0.01475) (0.34429,0.01608)
  (0.34890,0.01749) (0.35356,0.01900) (0.35824,0.02061) (0.36296,0.02233)
  (0.36771,0.02414) (0.37249,0.02606) (0.37730,0.02809) (0.38214,0.03023)
  (0.38701,0.03249) (0.39190,0.03486) (0.39682,0.03735) (0.40177,0.03996)
  (0.40674,0.04269) (0.41174,0.04555) (0.41676,0.04854) (0.42180,0.05166)
  (0.42687,0.05491) (0.43196,0.05829) (0.43707,0.06181) (0.44220,0.06546)
  (0.44736,0.06926) (0.45254,0.07320) (0.45773,0.07728) (0.46295,0.08150)
  (0.46819,0.08587) (0.47344,0.09039) (0.47872,0.09506) (0.48401,0.09988)
  (0.48932,0.10485) (0.49465,0.10998) (0.50000,0.11526) (0.50535,0.12067)
  (0.51068,0.12621) (0.51599,0.13186) (0.52128,0.13763) (0.52656,0.14351)
  (0.53181,0.14950) (0.53705,0.15560) (0.54227,0.16181) (0.54746,0.16812)
  (0.55264,0.17454) (0.55780,0.18105) (0.56293,0.18767) (0.56804,0.19437)
  (0.57313,0.20117) (0.57820,0.20806) (0.58324,0.21503) (0.58826,0.22208)
  (0.59326,0.22921) (0.59823,0.23642) (0.60318,0.24371) (0.60810,0.25106)
  (0.61299,0.25847) (0.61786,0.26595) (0.62270,0.27349) (0.62751,0.28108)
  (0.63229,0.28872) (0.63704,0.29640) (0.64176,0.30413) (0.64644,0.31189)
  (0.65110,0.31969) (0.65571,0.32751) (0.66030,0.33535) (0.66484,0.34320)
  (0.66935,0.35107) (0.67381,0.35893) (0.67823,0.36680) (0.68261,0.37466)
  (0.68694,0.38249) (0.69123,0.39031) (0.69546,0.39809) (0.69964,0.40582)
  (0.70376,0.41351) (0.70781,0.42112) (0.71180,0.42867) (0.71572,0.43612)
  (0.71955,0.44346) (0.72330,0.45067) (0.72694,0.45773) (0.73047,0.46460)
  (0.73387,0.47123) (0.73709,0.47756) (0.74008,0.48346) (0.74266,0.48858)
  (1.00000,1.00000)
};

 \node[rust] at (.23,.70) {$A(t)$};
 \node[inklink] at (.77,.29) {$B(t)$};
\end{scope}
\begin{scope}[xshift=7.95cm]
 \draw[black!14,line width=.35pt] (0,.5)--(1,.5) (.5,0)--(.5,1) (0,1)--(1,1);
 \draw[black!55,line width=.45pt] (0,1)--(0,0)--(1,0);
 \foreach \u/\lab in {0/0,.5/0.5,1/1}
    \node[below=1.5pt,inner sep=.8pt] at (\u,0) {\lab};
 \foreach \u/\lab in {.5/0.5,1/1}
    \node[left=1.5pt,inner sep=.8pt] at (0,\u) {\lab};
 \node[right=1.3pt,inner sep=.6pt] at (1,0) {$t$};
\draw[inklink,dashed,line width=.9pt] plot coordinates {
  (0.00000,0.00000) (0.01250,0.09694) (0.02500,0.16866) (0.03750,0.23071)
  (0.05000,0.28640) (0.06250,0.33729) (0.07500,0.38431) (0.08750,0.42807)
  (0.10000,0.46900) (0.11250,0.50741) (0.12500,0.54356) (0.13750,0.57765)
  (0.15000,0.60984) (0.16250,0.64026) (0.17500,0.66902) (0.18750,0.69621)
  (0.20000,0.72193) (0.21250,0.74623) (0.22500,0.76919) (0.23750,0.79086)
  (0.25000,0.81128) (0.26250,0.83050) (0.27500,0.84855) (0.28750,0.86547)
  (0.30000,0.88129) (0.31250,0.89604) (0.32500,0.90974) (0.33750,0.92241)
  (0.35000,0.93407) (0.36250,0.94474) (0.37500,0.95443) (0.38750,0.96317)
  (0.40000,0.97095) (0.41250,0.97779) (0.42500,0.98371) (0.43750,0.98870)
  (0.45000,0.99277) (0.46250,0.99594) (0.47500,0.99820) (0.48750,0.99955)
  (0.50000,1.00000) (0.51250,0.99955) (0.52500,0.99820) (0.53750,0.99594)
  (0.55000,0.99277) (0.56250,0.98870) (0.57500,0.98371) (0.58750,0.97779)
  (0.60000,0.97095) (0.61250,0.96317) (0.62500,0.95443) (0.63750,0.94474)
  (0.65000,0.93407) (0.66250,0.92241) (0.67500,0.90974) (0.68750,0.89604)
  (0.70000,0.88129) (0.71250,0.86547) (0.72500,0.84855) (0.73750,0.83050)
  (0.75000,0.81128) (0.76250,0.79086) (0.77500,0.76919) (0.78750,0.74623)
  (0.80000,0.72193) (0.81250,0.69621) (0.82500,0.66902) (0.83750,0.64026)
  (0.85000,0.60984) (0.86250,0.57765) (0.87500,0.54356) (0.88750,0.50741)
  (0.90000,0.46900) (0.91250,0.42807) (0.92500,0.38431) (0.93750,0.33729)
  (0.95000,0.28640) (0.96250,0.23071) (0.97500,0.16866) (0.98750,0.09694)
  (1.00000,0.00000)
};
\draw[deepteal,line width=1.1pt] plot coordinates {
  (0.00000,0.00000) (0.01250,0.08502) (0.02500,0.14459) (0.03750,0.19426)
  (0.05000,0.23731) (0.06250,0.27531) (0.07500,0.30918) (0.08750,0.33950)
  (0.10000,0.36670) (0.11250,0.39108) (0.12500,0.41288) (0.13750,0.43228)
  (0.15000,0.44943) (0.16250,0.46444) (0.17500,0.47740) (0.18750,0.48839)
  (0.20000,0.49746) (0.21250,0.50467) (0.22500,0.51005) (0.23750,0.51362)
  (0.25000,0.51540) (0.26250,0.51561) (0.27500,0.51562) (0.28750,0.51561)
  (0.30000,0.51560) (0.31250,0.51560) (0.32500,0.51561) (0.33750,0.51562)
  (0.35000,0.51561) (0.36250,0.51559) (0.37500,0.51562) (0.38750,0.51559)
  (0.40000,0.51561) (0.41250,0.51560) (0.42500,0.51561) (0.43750,0.51558)
  (0.45000,0.51562) (0.46250,0.51558) (0.47500,0.51561) (0.48750,0.51561)
  (0.50000,0.51557) (0.51250,0.51561) (0.52500,0.51561) (0.53750,0.51558)
  (0.55000,0.51562) (0.56250,0.51558) (0.57500,0.51561) (0.58750,0.51560)
  (0.60000,0.51561) (0.61250,0.51559) (0.62500,0.51562) (0.63750,0.51559)
  (0.65000,0.51561) (0.66250,0.51562) (0.67500,0.51561) (0.68750,0.51560)
  (0.70000,0.51560) (0.71250,0.51561) (0.72500,0.51562) (0.73750,0.51561)
  (0.75000,0.51540) (0.76250,0.51362) (0.77500,0.51005) (0.78750,0.50467)
  (0.80000,0.49746) (0.81250,0.48839) (0.82500,0.47740) (0.83750,0.46444)
  (0.85000,0.44943) (0.86250,0.43228) (0.87500,0.41288) (0.88750,0.39108)
  (0.90000,0.36670) (0.91250,0.33950) (0.92500,0.30918) (0.93750,0.27531)
  (0.95000,0.23731) (0.96250,0.19426) (0.97500,0.14459) (0.98750,0.08502)
  (1.00000,0.00000)
};

 \node[inklink] at (.5,.83) {$H(t)$};
 \node[deepteal,fill=white,inner sep=1pt] at (.5,.34)
       {$\tfrac12\bigl(H(A(t))+H(B(t))\bigr)$};
\end{scope}
\end{tikzpicture}
\caption{The schedule of Appendix~\ref{sec:schedule}. On the left,
the two colors reach half capacity at different times. On the right,
the solid curve is the exponent of the scheduled exterior width
along the ideal profile. The dashed curve gives the unrestricted
exponent.}
\label{fig:profile}
\end{figure}

\subsection{The sample circuit}\label{ssec:sample-circuit}

The calculation of one integer sample will be used in superposition
over the random bits. We specify both the second moment and the cost
of a reversible evaluation.

Use \eqref{eq:sketch} on the padded walks, taking $b_w=1$ for
passing walks and zero otherwise. The letter at position $i$ is its
vertex. For a coloring let $X$ count its passing simple paths.
With $C=(2K)^K(d!)^2$ and $B_{\rm col}=3 B_d^2$, Lemma~\ref{lem:sketch}
gives
\[
  \E[Z\mid\text{colors}]=CX,\qquad
  \E[Z^2\mid\text{colors}]\le B_{\rm col} C^2 X^2.
\]
Using $0\le X\le N$ and $\E X=uN$ gives
\begin{equation}\label{eq:qmean}
   \nu=\E Z=CuN,\qquad \E Z^2\le (B_{\rm col}/u)\nu^2 .
\end{equation}
All random inputs are independent fair bits. Preassign signs for both
colors if necessary.

Advance the layered computation by summing over incoming arcs,
applying the position matrix and making the exterior update. Sum
over final vertices before squaring the norm. There are only
polynomially many choices of position, vertex, projection index and
degrees. The bounds of Lemma~\ref{lem:schedule} hold for the union
of the states allowed by the prefix rules over \emph{all} colorings.
Every integer has polynomial bit length. For example, expanding the
walks and both products bounds $Z$ by
\[
              D(n+1)^{2K}D^{2K}(K!)^2,\qquad D=2K.
\]
The same expansion with partial products bounds intermediate entries.

We can wire all additions in advance, with Boolean controls for arc
presence, color and sign. For given degrees the subsets and all
their neighbors under a single insertion can be indexed in polynomial
time per subset by counting completions of successive bits with
binomial coefficients. This gives a uniform Boolean circuit of size
$2^{WK}\poly(n)$, with no lookup indexed by a quantum superposition
in a memory of exponential size. Compute its intermediate bits into
fresh wires with reversible Boolean gates, copy the answer and undo
the computation. This gives a clean reversible evaluation with the
same asymptotic size, also bounding the qubit cost.

\subsection{Estimating a mean by bit predicates}\label{ssec:phase}

We include the quantum step to establish the required precision and
the cost for very small probabilities. We use phase measurement
\cite{kitaev} for amplitude estimation \cite{bhmt}, in the setting of
bounded relative second moment studied in \cite{montanaro,hamoudi}.

\begin{lemma}\label{lem:phase}
Let $Z$ be a nonnegative $L$-bit integer computed on uniform random
bits by a clean reversible circuit. Suppose $\E Z^2\le B(\E Z)^2$
for a known rational $B\ge1$. There is a quantum estimate of $\E Z$
of relative accuracy $\epsilon$ and failure probability at most $\delta$
using
\[
 O\left(LM\log\frac{2L(1+\log M)}{\delta}\right)
\]
evaluations or inverse evaluations, where $M$ is the smallest power
of two at least $4L\sqrt B/\epsilon$. The other costs per evaluation are
polynomial in the number of input bits, the description lengths of
the numerical parameters, $L$, $\log M$ and $\log(2/\delta)$. An
identically zero sample gives zero with certainty.
\end{lemma}

\begin{proof}
First consider one bit predicate of probability $p$. On the random
input register let $\ket{s}$ be the uniform superposition, let $O$
change the sign exactly on the inputs satisfying the predicate, and
put
\[
                   Q=(2\ket{s}\bra{s}-I)O.
\]
In the basis of normalized uniform vectors on failing and satisfying
inputs the starting vector has coordinates
$(\sqrt{1-p},\sqrt p)$. The product of reflections is a rotation
by $2\theta$, where $\sin\theta=\sqrt p$ and
$0\le\theta\le\pi/2$. Thus on the support of the initial state the
eigenvalues are of the form $e^{2\pi i\phi}$ with
$\sin^2(\pi\phi)=p$. For $p=0,1$ the initial vector is itself an
eigenvector with eigenvalue $1,-1$, respectively.

\paragraph{Recovering an eigenphase.}
Write $M=2^m$. For $i=0,\ldots,m$ apply controlled $Q^{2^i}$ with
a fresh control in $(\ket0+\ket1)/\sqrt2$. On an eigenvector this
produces control amplitudes proportional to $(1,e^{2\pi i2^i\phi})$.
A Hadamard followed by measurement with outputs $1,-1$ estimates
the cosine. Multiplying the second amplitude by $-i$ before the
Hadamard estimates the sine. Reuse the same input register throughout
the tests for this predicate. Their joint law is a mixture of the
laws for a fixed eigenphase. Indeed, for any transcript the operations
on this register are diagonal in the same eigenbasis, and the squared
norm is the sum of the squared norms of the orthogonal components.
Conditional on a component the trials are independent.

With $O(\log(2L(m+1)/\delta))$ trials for each coordinate, all
coordinates for the predicate are within $1/16$ of their true
values except with probability at most $\delta/L$, by the bounded
variable estimate. For each $i$ take the nearest of the sixteen
equally spaced unit roots, using their coordinates rounded to within
$1/256$ for this comparison. Return the corresponding exact multiple
of $1/16$ in turns, denoted by $r_i$. On the good event the chord
error is at most
\[
          2\sqrt2(1/16+1/256)+\pi/16<1/2 .
\]
This follows by comparing with the nearest true root. The circular
error is less than $1/8$ since a chord at distance $x\le1/2$
in turns has length $2\sin(\pi x)\ge4x$. If all the cosine trials
at every scale give $+1$, take every $r_i=0$. On the good event
the cosine is then at least $15/16$ at every scale, so this rule
obeys the same error bound. It gives exact zero phase for $p=0$
on every outcome.

Start with $y_m=r_m$. Descending from $i=m-1$ to zero choose, of
the two preimages of $y_{i+1}$ under doubling modulo one, the one
closer to $r_i$ and call it $y_i$. One preimage is within $1/16$
of $2^i\phi$ modulo one. Its distance to $r_i$ is below $3/16$,
and the other is half a turn away from it. Thus the error halves
at each step and $y_0$ is within $1/(8M)$ of $\phi$.

\paragraph{Small probabilities.}
Compute $b=\sin^2(\pi y_0)$ to absolute error at most $M^{-2}$,
taking zero exactly at zero. This uses polynomially many bit
operations in $\log M$, for example by Taylor series on a bounded
interval with $O(1+\log M)$ guard bits and terms up to a sufficiently
large constant multiple of $1+\log M$. For $\pi$ one may use
$\pi/4=4\arctan(1/5)-\arctan(1/239)$, verified by the addition
formula, and the alternating series. The sine is 1-Lipschitz in
radians, so
\[
             |b-p|\le \sqrt p/M+2/M^2 .
\]
Set $b$ to zero when $b\le4/M^2$. If $p\le1/M^2$, this always
discards the value on the good event. For $p>1/M^2$ a retained
value has error at most $3\sqrt p/M$. A discarded value satisfies
$x^2\le x+6$ for $x=M\sqrt p$, hence $x\le3$ and the same error
bound holds.

\paragraph{Reassembling the mean.}
Let $p_j$ be the probability for bit $j$, counted from zero, and
let $b_j$ be its thresholded estimate. Since
$2^j\sqrt{p_j}\le\sqrt{\E Z^2}\le\sqrt B\,\E Z$, on simultaneous
success
\[
 \left|\sum_{j=0}^{L-1}2^j b_j-\E Z\right|
 \le \frac3M\sum_{j=0}^{L-1}2^j\sqrt{p_j}
 \le \frac{3L\sqrt B}{M}\E Z .
\]
A union bound proves the accuracy assertion.

All operations just described use reversible Boolean gates,
Hadamards, the phase $i$ and measurements. To control $O$, compute
$Z$, apply a controlled sign to the chosen bit and uncompute.
Conjugating a controlled reflection about the zero string by
unconditional Hadamards implements the controlled reflection about
$\ket{s}$. The sign on all nonzero strings can be applied using a
reversible zero test. A power of $Q$ uses repeated applications,
and $\sum_{i=0}^m 2^i<2M$. The control processing and classical
arithmetic have the stated polynomial costs.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quantum}]
Apply Lemma~\ref{lem:phase} to \eqref{eq:qmean} with $B=B_{\rm col}/u$
and divide the estimate by $Cu$. The gate count is at most
\[
      2^{(W+I/2)K}\poly(n,1/\epsilon,\log(2/\delta)).
\]
The input bit length of $u$ is polynomial and $K\le k+1$.
Inequality \eqref{eq:qcert} gives the claimed base. When $N=0$ the
sample is identically zero by Lemma~\ref{lem:sketch}.
\end{proof}

\paragraph{Why the classical proof needs more information.}
Charging $u^{-1}$ samples by the second moment in \eqref{eq:qmean}
gives exponent $W+I$. At the middle $B(1/2)=1-A(1/2)$, so
$W\ge H(A(1/2))$. By concavity on the two halves,
$1-I\le H(A(1/2))$. Thus this analysis always gives $W+I\ge1$.
We next exploit the distribution of the paths of the input graph.

\section{Classical counting outside concentrated families}\label{sec:separation}

From now on all algorithms are classical. We reduce the problem to
covering paths close to a common description. We will need this
coverage only for descriptions that occur frequently. The reduction
estimates the count of all uncovered paths to a small additive error
on the scale of $N$.

\subsection{Intervals and the coverage requirement}\label{ssec:balls}

The descriptions record sets of vertices, forgetting the order inside
short intervals. This choice will also permit very different orders
in the procedures that learn the intervals.

A list has \emph{rate} $u$ if its size is at most $2^{uk}\poly(n)$.
A time exponent $u$ allows this same bound with the polynomial
accuracy and confidence factors of Theorem~\ref{thm:classical}.
Constants such as the number of intervals are independent of
$n,k,\epsilon,\delta$. We round sizes to integers and allow arbitrarily
small fixed slack where rates are compared strictly. All claims
about sufficiently large $k$ use a fixed threshold. Bounded $k$
can use Section~\ref{sec:sketch} directly. Assume $N>0$ in success
probability arguments. No step requires its value.

We may assume $\log n<c_0 k$ for any sufficiently small fixed $c_0>0$.
Above this cutoff the unrestricted $2^k$ algorithm takes polynomial
time in $n$. We use the cutoff only to absorb polynomial factors
in the \emph{number of objects}, for instance to bound the number
of descriptions of rate at most two by $2^{4k}$ when defining
weights. Discovery list sizes are independent of $\epsilon,\delta$.
Choose $c_0$ last, after all such polynomial degrees are fixed.
Polynomial factors in time bounds need no absorption.

Divide the ordered positions into a fixed even number $t$ of consecutive
intervals of equal length by appending distinct compulsory symbols at
the end, up to length $K<k+t$. Their positions and immediate transitions
are fixed, allowing any original final vertex. Write $S_i(P)$ for
the set on interval $i$ of path $P$. Use the pseudometric
\begin{equation}\label{eq:dist}
               d_*(P,Q)=\sum_{i=1}^t|S_i(P)\setminus S_i(Q)|.
\end{equation}
This is half a symmetric difference on pairs of interval indices and
vertices. We call the ball of radius $\rho K$ about a path an
\emph{ordered ball}. If $T$ is the unpadded vertex set of the
center, a path in the ball has at most $\rho K$ vertices outside $T$.
At most $\rho K$ of its vertices lie outside their respective center
intervals, counting new vertices as misplaced. In region and arc
calculations we omit the padding. A \emph{crossing} of a region
$S$ is an arc with exactly one endpoint in $S$. We specify when the
path is closed through an extra root and the two new arcs are counted.

Here is the task left by this section. For suitable fixed
$t,\rho,\mu,\nu$ with $\rho,\mu,\nu>0$, construct a random union
$\U\cup\V$ of path families such that with high constant probability
\begin{equation}\label{eq:cover}
 |B\setminus(\U\cup\V)|\le 2^{-\nu K}N
 \quad\text{for every ordered ball }B\text{ with }|B|\ge2^{-\mu K}N.
\end{equation}
Call such balls heavy. We will separately estimate $|\V|$ and
$|\U\setminus\V|$. A membership test for the union with time
exponent strictly below one must also be available. In this section
fix any union satisfying \eqref{eq:cover} and write $\Res$ for its
complement among the paths.

\subsection{Coloring a cut}\label{ssec:cut}

To save on an individual sample we use two small pools of private
colors, each confined to one side of a cut. We arrange a central
interval free of either private color so that the exterior width of
the remaining pool bounds the cost everywhere.

A balanced cut $C$ puts $t/2$ intervals on each side. Evaluate the
first side before the second, preserving the internal order of every
interval. Guess the two endpoint symbols of every interval and check
the arcs between intervals in the original order. This takes at most
$n^{O(t)}\poly(k)$ branches. Each path fixes its branch uniquely.
We can add their estimates with simultaneous relative accuracy or
sum the layered computations before applying the sketch. In the
latter case a word in the new order specifies the original path.
All fixed-position and arc restrictions can be imposed as before.
Let $d_C$ denote \eqref{eq:dist} with the two sets of the cut in
place of the $t$ sets.

Fix $0<r<1/2$, $\gamma=r/32$ and a positive dyadic
$p\le\gamma/(64\log(4/\gamma))$. Put
\[
 h=\floor{(1-\gamma)K/2},\qquad q=\floor{pK/2},\qquad b=2q.
\]
Independently color each vertex, including padding, left, right or
shared with probabilities $p/2,p/2,1-p$. A path passes if there are
exactly $q$ left vertices, all in the first $h$ positions in the
evaluation order, and exactly $q$ right vertices, all in the last
$h$. All others must be shared. Also impose a prefix condition.
After the first $j$ positions for $0\le j\le h$, at most
$4p(K/2-j)$ left occurrences may remain. Impose the same condition
on the right occurrences reading from the end. Write $M$ for the
number of $q$-subsets of $[h]$ satisfying the one-sided condition,
computed by a counter for position and cardinality.

\begin{lemma}\label{lem:cut}
For large enough $k$ each path passes with probability
\begin{equation}\label{eq:survival}
 u=M^2(p/2)^b(1-p)^{K-b},\qquad
 u^{-1}\le\poly(K)\,2^b\exp(4p\gamma K).
\end{equation}
For a fixed coloring, the count $X$ of passing paths can be
approximated and a passing path sampled at time exponent $1-p$.
Moreover
\begin{equation}\label{eq:farpair}
 d_C(P,Q)>rK\quad\Longrightarrow\quad
 \Pr[Q\text{ passes}\mid P\text{ passes}]\le\exp(-3prK/8).
\end{equation}
\end{lemma}

\begin{proof}
The formula for $u$ follows by choosing the private positions.
We have $M\ge\binom hq/2$ for large $K$. Indeed choose each
of $h$ positions independently with probability $q/h\le2p$ and
condition on the total $q$, a modal event of probability at least
$1/(h+1)$. Before conditioning, the expected number after $j$
is at most $2p(K/2-j)$. Violating the prefix bound requires an
upward deviation of at least $p\gamma K$. The bounded differences
estimate of Section~\ref{ssec:entropy} gives probability
$\exp(-\Omega_{p,\gamma}(K))$ even after a union bound and the
conditioning.

Before the prefix condition, the number $b$ is within two of the binomial mean for private
positions, hence occurs with inverse polynomial probability by
the mode and successive term ratios. Conditional on $b$ private
positions, the probability of avoiding the middle is
$\binom{2h}b/\binom Kb\ge\exp(-4\gamma b)$ by the falling product.
Indeed $(K-2h)/(K-b+1)\le2\gamma$ for large $K$, and
$1-2\gamma\ge e^{-4\gamma}$. The equal split is modal among the
possible splits between the outer intervals by symmetry and the
binomial ratios. The correct private sides then cost $2^{-b}$,
and the two prefix conditions cost at most a factor of four.

Use the three dimensions $q,q,K-b$. In the middle one private pool
is full and the other empty. For $j\le h$ put
$x=1/2-j/K\ge\gamma/2$. Here $p<x$ and
$j/(K-b)\le1/2-x/2$. Thus the number of shared coordinates
at any degree at most $j$ has logarithm at most
\[
  (K-b) H(1/2-x/2)\le K-b-x^2 K/2
\]
by \eqref{eq:pinsker}. At that prefix the right pool is empty.
For the left pool count missing coordinates. Their subsets have
log count at most $4pxK\log(4/\gamma)$ up to $O(\log K)$,
by summing $\binom qi$ for $i\le4pxK$ and using $q\le pK/2$.
Indeed if $4pxK<q/2$, the binomial bound uses the ratio
$\exp(1)q/(4pxK)\le \exp(1)/(8x)$, and otherwise $q\le8pxK$
bits suffice. The assumed upper bound on $p$ makes this cost
at most $x^2K/8+O(\log K)$. At the end count the complementary
coordinates in reverse order. Track the conditions by the degree
counters, using the prescribed totals to check the reverse test.
Apply Section~\ref{ssec:sampling} with these restrictions.

First condition just on the private quotas and locations in
the two outer intervals of $P$. The private sets are independent
uniform $q$-subsets there. Let $x$ count vertices new
in $Q$ and $y_L,y_R$ count vertices of the two outer intervals of
$P$ present in $Q$ but outside their respective outer intervals of
$Q$. These vertices must avoid their corresponding private sets.
Each new vertex must avoid at least one of the private colors.
Independence gives the bound
\[
 (1-p/2)^x\prod_{i=L,R}\binom{h-y_i}q\bigg/\binom hq^2
             \ \le\ \exp\bigl(-p(x+y_L+y_R)/2\bigr)
\]
on the conditional probability, using $q/h\ge p/2$ for large $k$.
Each vertex counted by $d_C(P,Q)$ is absent, belongs to one of
the two displaced sets, or lies in the middle of $P$. At most
$K-2h\le rK/8$ lie there for large $K$. Conditioning also on
the two prefix tests for $P$ costs a factor of at most four.
For $d_C(P,Q)>rK$, we get
$4\exp(-7prK/16)\le\exp(-3prK/8)$ for large $K$, as claimed.
\end{proof}

\subsection{Measuring neighborhoods}\label{ssec:local}

The next computation uses the sampled path as a set of distinguished
coordinates. It will be run only for sampled paths, and its counts
range over all paths in the input graph.

\begin{lemma}\label{lem:local}
For given $P,C$, the number
$q_C(P)=|\{Q:d_C(P,Q)\le rK\}|$ has a relative approximation at
time exponent $(1+H(r))/2$.
\end{lemma}
\begin{proof}
Use one pool with a basis of size $K$ indexed by the vertices of
$P$, ordered by sides. Assign each of these vertices its own basis
vector, and the other vertices independent full sign vectors.
Track both the number $j$ of visits outside $P$ and the number of
discrepancies, a visit being discrepant if it is outside $P$ or
on the wrong side. Restrict the latter count to at most $rK$.
For any simple word this count is its $d_C$-distance from $P$.
For a fixed $j$, the determinant of a simple word is, up to sign,
an independent-entry sign determinant of order $j$ after expanding
the basis columns. Apply Lemma~\ref{lem:sketch} with $j!$ in place
of $K!$ and fourth-moment factor $B_j$. Sum the estimates for
all $j$.

A nonvanishing full-degree monomial using $i$ second-side coordinates
in the first half must use $i$ first-side coordinates in the second.
All $2i$ uses are discrepancies, even on a walk. Therefore discard
states with more than $rK/2$ second-side coordinates used during the
first half, and states with more than $rK/2$ first-side coordinates
missing during the second. This deletes no full-degree contribution
of an admissible walk, so cancellations on repeated vertices are
preserved. The width is at most
$2^{K/2}\sum_{i\le rK/2}\binom{K/2}i$. Use \eqref{eq:binom}.
\end{proof}

\subsection{Combining cuts}\label{ssec:residual}

A path may have many neighbors for some cuts and few for others.
We average over the cuts with weights that favor small neighborhoods.
The analysis alone groups paths by nearby centers.

Take $m=\ceil{32\ln(8t)}$ balanced cuts separating every pair of
distinct intervals in at least a quarter of the cuts. Independent
uniform balanced cuts separate a given pair with probability at
least $1/2$, and the probability of fewer than $m/4$ separations
is at most $\exp(-m/8)$. A union bound proves existence. Find a
fixed list by exhaustive search depending only on $t$. Every
displaced vertex is counted in at least a quarter of the $d_C$'s,
and absent vertices are counted in all of them. Consequently
$d_*\le4\max_C d_C$. Choose
\[
 r=\rho/16,\qquad \eta=\min(\mu,\nu)/2,\qquad \xi=\eta/(2m).
\]

\begin{lemma}\label{lem:packing}
Under \eqref{eq:cover},
\[
 \sum_{P\in\Res}\min_C q_C(P)
 \le (2^{-\xi K}+2^{-\eta K/2})N^2 .
\]
\end{lemma}
\begin{proof}
For each cut greedily pack centers with $q_C(P)\ge2^{-\xi K}N$
at pairwise distances greater than $2rK$ in $d_C$. There are at
most $2^{\xi K}$ by disjointness of radius-$rK$ neighborhoods.
Every path meeting the threshold at this cut is within $2rK$ of
a chosen center. Paths meeting the threshold for every cut can thus
be assigned to at most $2^{m\xi K}$ tuples of centers. A group
assigned to one tuple has diameter at most $4rK$ at each cut,
so its $d_*$-diameter is at most $\rho K$. Place an ordered ball
at any member. The group has at most $2^{-\eta K}N$ residual
members by the size of that ball or by \eqref{eq:cover}.
Use $q_C\le N$ in all such groups and the below-threshold bound
for the other paths.
\end{proof}

\begin{proposition}[Residual estimate]\label{prop:residual}
Suppose membership in $\U\cup\V$ has time exponent at most $1-p$,
where $p$ satisfies
\[
 0<p<\min\{\gamma/(64\log(4/\gamma)),\ \xi/(16\gamma),\ (1-H(r))/4\}.
\]
Given \eqref{eq:cover}, one can estimate $|\Res|$ to additive error
$\epsilon N/5$ with arbitrarily small fixed failure probability at time
exponent at most $1-pr/16$.
\end{proposition}
\begin{proof}
Choose a cut uniformly and color as in Lemma~\ref{lem:cut}.
If $X=0$, output zero for this trial. Otherwise draw a passing path
$P$ uniformly and return
\begin{equation}\label{eq:residual}
       \ind_{\{P\in\Res\}}\frac{mX}u\,w_C(P),\qquad
       w_C(P)=\frac{1/q_C(P)}{\sum_D1/q_D(P)} .
\end{equation}
For now use exact counts. They satisfy $q_C(P)\ge1$.
Averaging cancels $X$, and the weights for each path sum to one.
The mean is $|\Res|$. To bound the second moment expand the other
factor $X$ as a sum over a second path $Q$. Dividing the second
moment by $N^2$ gives
\[
 \frac{m}{uN^2}\sum_{P\in\Res}\sum_C w_C(P)^2
            \sum_Q\Pr[Q\text{ passes}\mid P\text{ passes},C].
\]
For near pairs use
$\sum_C w_C(P)^2q_C(P)=1/\sum_C 1/q_C(P)\le\min_C q_C(P)$.
For far pairs use \eqref{eq:farpair} and $\sum_C w_C(P)^2\le1$.
By Lemma~\ref{lem:packing} the resulting bound is
\begin{equation}\label{eq:resmoment}
             \frac m u\left(2^{-\xi K}+2^{-\eta K/2}
                                +\exp(-3prK/8)\right).
\end{equation}

Take a sufficiently large constant times $\epsilon^{-2}$ times
\eqref{eq:resmoment} trials, rounding up. This gives the error
claim by Chebyshev's inequality, reserving part of the error for
approximation. In each trial use relative counts for $X$ and
all $q_D(P)$ and a pointwise sampler, each to accuracy $\epsilon/10^4$.
The ratio defining $w_C$ changes by factors between
$(1-\epsilon/10^4)/(1+\epsilon/10^4)$ and its reciprocal. Nonnegativity and
Section~\ref{ssec:sampling} now give bias at most $\epsilon N/100$ and
at most a constant factor increase in the second moment.

A trial costs $2^{K-b}$ times polynomial factors by
Lemmas~\ref{lem:cut} and \ref{lem:local} and the assumed membership
bound. Multiplying by \eqref{eq:resmoment} and using
\eqref{eq:survival} cancels the factor $2^{-b}$. The remaining
extra exponent per position is at most $4p\gamma/\ln 2$. The
savings after paying it are at least
\[
 \xi-4p\gamma/\ln 2>\xi/2>pr/4,\qquad
 (3pr/8-4p\gamma)/\ln 2=pr/(4\ln 2)>pr/4,
\]
respectively. Rounding up to one trial costs exponent $1-p$.
Since $K=k+O(1)$ there is slack for the claimed exponent.
\end{proof}

\section{Signed counting in a region}\label{sec:signs}

For the construction of $\U$ and $\V$ we will use a different way
of enforcing simplicity inside a known set of $O(k)$ vertices.
A local degree test gives a collection of cycles. A signed sum
removes all cycles except the one through an auxiliary root.
We show how to do this cheaply when nearly all internal arcs used
by the path are covered by small sets of bounded total size. We then
derive a test for joining two parts of a cycle and a way to sample
one part without the other.

\subsection{Canceling extra cycles}\label{ssec:cancel}

Close a path from $s$ to $t'$ by the arcs $t'\to *\to s$ through
a new root $*$. A single directed cycle through $*$ determines the
ordered path including its starting point. The following sign rule
implements the determinant--permanent formula of Goulden and Jackson
\cite[Theorem~4.1]{goulden} locally on the used vertices.
See also \cite[equation~(4)]{fan-kang} and, for a different
determinant test of connectivity, \cite[Section~4]{rank}.

Select arcs with one incoming and one outgoing incidence at each used
vertex and neither at unused vertices. Use the root. Give each arc
one of two marks, ordinary or marked, and require the incident marks
at each used vertex to agree. Require the root ordinary. Multiply
the arc weights regardless of the marks. A marked arc $u\to v$
contributes the ordered pair of symbols $x_u y_v$ for the outgoing
and incoming incidences. Ordinary arcs contribute no symbols.
The sign is the sign of the permutation sorting the symbols to a
fixed vertex order, incoming before outgoing at each vertex.
We call the symbols odd, since interchanging two of them costs a
minus sign. The order of whole arcs is immaterial as they contribute
even numbers of symbols.

An extra cycle has two uniform markings. With all arcs marked on
a cycle of length $j$, start in cycle order and move the first
outgoing symbol past the other $2j-1$ symbols. This leaves ordered
vertex pairs, which can be permuted freely. The resulting sign
$-1$ cancels the ordinary choice. Thus summing over marks leaves
exactly one copy of each single cycle through $*$. This remains
true with local vertex requirements, arc restrictions and counters
independent of these two choices on extra cycles. We will also use
several copies of the marking rule, called \emph{sheets}, on the
\emph{same} selected arcs. Each has its own mark bits, signs and
terminal rules. Multiply their signs.

\subsection{Tables of small sets}\label{ssec:tables}

Fix $S$ of size at most $Bk$ for constant $B\ge1$. We will supply
a graph $H_0$ of internal arcs of $S$ by giving a collection of
sets $T_i\subseteq S$. Include in $H_0$ all available arcs induced
by at least one such set. The size conditions are
\begin{equation}\label{eq:sets}
       |T_i|\le 2k/t,\qquad \sum_i |T_i|\le Dk .
\end{equation}
The number of sets can be any constant depending on $t$, and $D$
is independent of $t$. Selected internal arcs outside $H_0$ are
called exceptions.

\begin{lemma}[Internal sum]\label{lem:internal}
For any $z>0$ first take $\eta_0>0$ small enough in terms of $B,z$,
then fix $D$ and take $t$ large enough. The signed sum over internal
arc selections with at most $\eta_0 k$ exceptions, local degree
and marking tests and at most three sheets can be computed in
$2^{zk}\poly(n)$ time. We may prescribe boundary incidences, fixed
arcs at a root and a constant number of additive counters with
polynomial range. We may require particular vertices to be used and
delete or force arcs, keeping the original classification of exceptions.
\end{lemma}

The boundary in this statement specifies fixed local data. It may
contribute prescribed symbols or specify which residual symbols
are to be returned at unfinished vertices. We allow $O(k)$ such
incidences, with a constant number of symbols per incidence.
The construction of $H_0$ will be charged separately.

\begin{proof}
Assign each arc of $H_0$ to the first set containing its ends.
Make a table for each set specifying the subset of incoming and of
outgoing incidences used there, and their mark bits. For the $j$
selected exceptions enumerate the two subsets of ends of size $j$
in $S$ and their bits. In either kind of table, a specified pattern
requires the sum over all bijections of its selected tails to its
selected heads along arcs of that table, matching all the bits.
The entries include the weights and counters and are signed for
sorting to the chosen local symbol order. Use the same order of
incidences on all sheets, omitting unmarked ones on each sheet.

This table entry has a subset recurrence. Process tails in increasing
order, storing the subset of heads used. On assigning a head on a
marked sheet, pay a minus sign for each previously used larger
marked head on that sheet. The markings of the used heads are part
of the pattern. This gives the permutation sign on each sheet's
marked subsequences. Multiply finally by the sign on that sheet for
sorting the pairs of the order-preserving assignment between those
marked tails and heads. This reference assignment is used only
to set the sign. Any other assignment permutes just the marked
head symbols by the permutation whose inversions we counted.
In particular for one sheet the answer is the product of a
determinant and a permanent times that reference sign.

Each set table costs $2^{O(|T_i|)}\poly(n)$ to prepare. The
exception choices with their coefficients cost at most
\begin{equation}\label{eq:exceptions}
 \poly(n)\sum_{j\le\eta_0 k}\binom{\ceil{Bk}}j^2\,2^{O(j)}
     \le 2^{O(\eta_0\log(2B/\eta_0))k}\poly(n).
\end{equation}
The implied constant in the exponent is absolute. For each fixed
exception pattern its contribution is now a scalar times a fixed
word of incidence records in the prescribed order.

\paragraph{Paying all signs with commutative scalars.}
Treat each set table as a source bin. There is a constant-size
record for every possible incidence in a source, indicating absence
or presence and its marking bits. Include fixed words from the
exception table and the boundary as sources, cutting these words
in order into bins of at most $\ceil{k/t}$ records. Keep the bins
in their prescribed order. In all there are $O((D+B+1)k)$ records
with an absolute constant for the applications here.

At the destinations order the same records by vertex and direction,
breaking ties by source order. Cut this order into bins of at most
$\ceil{k/t}$ records. If a vertex straddles a cut, transmit the
constant-size partial degree and marking state to the next bin.
Terminal symbols in a prescribed final order can occupy consecutive
destination bins. The numbers of source and destination bins are
bounded independently of $k$ once the parameters are fixed.

On each sheet guess the parity $p_{ij}$ of the number of odd
symbols in each cell consisting of source bin $i$ and destination
bin $j$. Check the guesses at the sources. Within each source bin
stably sort odd symbols by destination bin and pay that sign.
The change from source-major to destination-major order of cells
then has the known sign
\begin{equation}\label{eq:transpose}
                 (-1)^{\sum_{i<i',\,j>j'}p_{ij}p_{i'j'}} .
\end{equation}
Finally sort within each destination bin into the specified order,
again paying the local sign. This is the entire sorting permutation.
Completed marked vertex pairs can be deleted without further signs.
Any remaining single symbols are in the prescribed residual order.

Share each record between its source and destination. The source
rejects invalid codes and parity guesses and returns the coefficient
times the local signs. The destination checks the vertex requirements
and returns its local signs. For propagated states require the unique
correct update. This gives an ordinary network over a commutative
ring with $O((D+B+1)k)$ Boolean wires and $O(k/t+1)$ per table.
All constants here are independent of $t$ at sufficiently large $k$.

\paragraph{Coding sparse incidences.}
For a quantitative improvement, suppose at most $k+1$ vertices
can be used, a restriction imposed by a counter in our applications.
Each used vertex has at most one incoming and one outgoing incidence.
Thus among $M\le2Dk$ variable records at most $2(k+1)$ are present.
For every source and destination cell guess also the number $a$
present among its $v$ variable records. This costs a polynomial
factor because the number of cells is fixed. Reject profiles
exceeding $3k$ in total. In this cell send only a subset rank
in $\ceil{\log\binom va}$ bits and at most $3a$ mark bits, in
the order of the present records. Use increasing lexicographic
order for the subsets, with ranks computed by binomial counts.
Require the correct count and code at the source. Decode before
the destination operations. This determines all absences as well
and does not change any sign or multiplicity.

The product of the binomials is at most $\binom M{\sum a}$, since
a profile restricts the allowed subsets. For $M<6k$ charge $M$
bits, otherwise use $\binom M{3k}\le(\exp(1)M/(3k))^{3k}$.
Rounding costs only a constant at fixed parameters. Locally the
rank uses at most $v$ bits. Keeping fixed records in full, the
following generous bounds thus hold in our applications:
\begin{equation}\label{eq:sparse}
  2^{20}(1+\log(2+B+D))k\ \text{wires in total},\qquad
  2^{20}(k/t+1)\ \text{per table}.
\end{equation}
Indeed exceptions give at most $2k$ records, and boundary words
need fewer than $64(k+1)$ records even listing both symbols at
each of two stubs per vertex on each of three sheets. Each record
needs at most four bits. Set bins have at most $4k/t$ records,
all other bins at most $\ceil{k/t}$, and at most one vertex
straddles a destination cut. Its state needs only the two
presence bits and the three marks per direction.

\paragraph{Contraction and bit cost.}
Apply Lemma~\ref{lem:grid} of Appendix~\ref{sec:grid}, a special
case of \cite[Theorem~1]{gaspers}. Choose $\eta_0$ so
\eqref{eq:exceptions} costs exponent at most $z/3$. For fixed $D$
use the network lemma with exponent $z/3$ and the indicated total
wire bound. Its allowable maximum width as a fraction of $k$ is
independent of the number of tables. Take $t$ sufficiently large
to meet that bound and cover $2^{O(k/t)}\poly(n)$ table preparation
within the budget. This gives the asserted time even with a
separate contraction for each exception pattern.

Counters use a fixed number of truncated polynomial variables,
with a factor given by the increment at an arc or at the completion
of a vertex test. We need only polynomial degrees and nonnegative
increments. The ring may be taken modulo a power of two large enough
for signed reconstruction of the final coefficients. Expansion into
choices of arcs, markings and weights of polynomial bit length
bounds these coefficients by $2^{\poly(n)}$ in all our uses.
For example there are at most $2^{O(n^2)}$ marked arc subsets
for a constant number of sheets and the polynomial degrees add
only polynomial bits to products over those arcs. Thus all ring
operations have polynomial bit cost even if an intermediate
expression as an integer would be large.
\end{proof}

\subsection{Joining two permutations}\label{ssec:minors}

We use a small-dimensional representation of compatibility. It
serves both for predicting missing arcs and for sampling an internal
part of a path. In particular there will be no need to specify a
permutation by a list of $q!$ cases.

Let $U,V$ be permutation matrices between two ordered $q$-sets
in opposite directions, with the source indexing the rows. Fix
$i$ on the first side. For $q\ge1$ we have
\begin{align}
 \ind_{\{UV\text{ is one cycle}\}}
  &=\det((I_q-UV)[[q]\setminus\{i\},[q]\setminus\{i\}])\nonumber\\
  &=\sum_{\substack{I,J\subseteq[q]\\|I|=|J|}}
   \ind_{\{i\notin I\}}(-1)^{|I|}\det U[I,J]\det V[J,I].
                       \label{eq:minors}
\end{align}
A cycle missing $i$ gives a singular block. With a single cycle
deletion leaves a partial permutation whose arcs form a path, so
the first determinant is one by a triangular ordering. For the
second equality expand against the identity entries. In a principal
minor of $UV$, expand its rows as sums of rows of $V$ with
coefficients from $U$. Terms repeating a row vanish and grouping
the others by their row set $J$ gives the two minors displayed.
There are at most $4^q$ pairs of subsets.

\begin{example}
Suppose two internal strands join entrances to exits in the identical
order and the root is on the first. With $i=1$ the only contributions
in \eqref{eq:minors} are $1-V_{22}$. A return from each exit to
the corresponding entrance would give two cycles, and interchanging
the returns gives a single cycle. Later we sum over both types of
strands before taking this inner product.
\end{example}

\subsection{Sampling from a Gram matrix}\label{ssec:projection}

We want to draw an object $X$ that stands a good chance of being
compatible with a completion which has not been supplied. We use
the diagonal of an orthogonal projection, also called the statistical
leverage scores of a matrix \cite{leverage}.

\begin{lemma}\label{lem:projection}
Let $(x_X)_X$ be a finite family of vectors of dimension at most
$D$ and let $G=\sum_X x_Xx_X^\top$ have rank $d>0$. Retain a basis
of the columns of the matrix with rows $x_X^\top$, restricting the
vectors and $G$ to the corresponding coordinates. In these coordinates
\begin{equation}\label{eq:law}
                   \pi(X)=x_X^\top G^{-1}x_X/d
\end{equation}
is a probability law. For every nonzero vector $(f_X)_X$ in the
column space,
\[
                 \pi(X)\ge\frac{f_X^2}{D\sum_{X'} f_{X'}^2}.
\]
For a restriction on $X$ the probability is
$\tr(G^{-1}G')/d$ with $G'$ the restricted Gram sum on the same
coordinates.
\end{lemma}
\begin{proof}
For the retained matrix $M$, $G=M^\top M$.
Then $MG^{-1}M^\top$ is the orthogonal projection onto its column
space by symmetry and idempotence. The diagonal is nonnegative
and sums to $d$. Pair the projection of the coordinate vector at
$X$ with $f$ and use Cauchy--Schwarz. This gives
$f_X^2\le d\pi(X)\sum_{X'}f_{X'}^2$.
The trace formula follows by summing \eqref{eq:law}.
\end{proof}

In particular if compatibility with any given completion is an
indicator in this space, each of the $M'$ compatible objects has
probability at least $1/(DM')$. For conditional sampling compute
restricted sums for successive choices, always with the
\emph{original} inverse. Zero rank gives a distinguished failure
outcome. All feature vectors used below can be taken integral.
Independent columns can be found from the Gram matrix since
$M$ and $M^\top M$ have the same kernel. Exact rational elimination
takes polynomial time in the dimension and entry bit lengths.
Indeed an elimination entry after pivoting is a ratio of minors,
by expanding a bordered minor with its leading invertible block
eliminated. These minors have polynomial bit lengths in the stated
parameters by the permutation expansion. This accounts also for
exponential dimensions, where a polynomial in the dimension must
be charged to the time exponent.

\section{Learning from a sample of missing pieces}\label{sec:prediction}

A good internal graph for a path in an ordered ball would be
obtained by intersecting the center intervals with the region of
interest. Neither the center nor a path from the ball is given.
We will predict a graph by looking at a short sequence of arcs
drawn from a distribution we can compute. We analyze this distribution
by comparing it to the result of removing a few pieces from an
unknown target path. The same comparison will later predict whole
excursions outside the region.

\begin{lemma}[Internal prediction]\label{lem:internalprediction}
Fix $B\ge1$, $A\ge0$, $z>0$ and $S$ of size at most $Bk$.
Take $\eta_0>0$ sufficiently small for Lemma~\ref{lem:internal} at
exponent $z$. Give paths nonnegative weights $w(P)$ of total $N_w$.
Assume that replacing $r$ internal arcs of $S$, keeping the vertex
set, endpoints and all other arcs fixed, changes the weight by a
factor between $2^{-Ar}$ and $2^{Ar}$, including preservation
of zero.

For sufficiently large fixed $t$ and small enough $\rho$, a
randomized procedure of time and list rate at most $z$ produces
graphs $H_0$ satisfying \eqref{eq:sets} with a constant $D$
independent of $t$. In every ordered ball the weight of paths
having more than $\eta_0 k$ exceptional internal arcs for
\emph{every} graph on the list is at most $2^{-\nu k}N_w$
for a constant $\nu>0$. This holds with high constant probability
simultaneously for all balls and any prescribed collection of at
most $2^{\poly(n)}$ such weight functions. The procedure is given
neither weights nor centers. Each graph admits the signed calculation
of Lemma~\ref{lem:internal} at exponent $z$.
\end{lemma}

The point of the weights will be to divide the credit for a path
between many candidate regions. The probability assertion will hold
with failure as small as $2^{-p(n)}$ for any prescribed polynomial
$p$ by polynomial amplification. We always allow the collection to
be fixed by earlier random choices, with fresh randomness used here.

\subsection{Two kinds of pieces}\label{ssec:remove}

In a first experiment a sample is cut directly from the target
family. In the actual algorithm we will draw a sample of the same
size without access to the family. We use $r$ locally for the
number of removals.

Close the path through $*$ as before, allowing root arcs to and
from all original vertices. We use the following two versions of
an \emph{available piece}.
\begin{itemize}
\item In the arc version it is an original internal arc of $S$.
Set $L=0$.
\item In the excursion version put $S^+=S\cup\{*\}$. An excursion
is the part of the closed path from a visit to $S^+$ to the next
visit, with no interior vertex in $S^+$. It may be a direct arc.
Available excursions have at most $L$ interior vertices, for fixed
positive $L$. In this version $w=1$ and $A=0$.
\end{itemize}
Within a path the pieces have distinct tails and distinct heads,
each in $S$ or $S^+$ respectively. Heads can coincide with tails
of other pieces.

We allow a further filter fixed before an experiment. For arcs,
exclude arcs covered by an earlier graph. For excursions, exclude
those whose interiors lie entirely in an earlier enlargement.
Keep the original region $S$ and its decomposition into excursions
throughout a sequence of experiments. In particular a replacement
by an available piece must pass the same filter. These conditions
can be checked separately on each proposed piece.

Let $\F$ have common available count $m>fk$ and weight
$W=w(\F)>0$, for a target miss fraction $0<f<1$. Choose an integer
$\ell$ with
\begin{equation}\label{eq:exposure}
 r=\floor{2^{-\ell}k},\qquad 2^{-\ell}\le f/1024,\qquad
 L\le 2^{\ell-1}.
\end{equation}
Use an integer parameter satisfying
\begin{equation}\label{eq:divbudget}
 \Lambda\ge 2(\log(2B)+\ell+4)+A+12+
 4L+U(2\ell-\log L-\log U+4),
\end{equation}
where $\min(L,k/m)\le U\le L$ for excursions, and for internal
arcs we put $L=0$ and omit the term containing $U$.
The bound may use $U=L$. We will also use smaller bounds on the
average length of the available excursions.
We will use this only for large $k$ so $r\ge1$. In the \emph{true
experiment}, choose a path in $\F$ proportionally to weight and
remove $r$ of the pieces uniformly in random order $W_r$.
The record $R$ comprises all the uncut material, the missing tail
and head sets and the following data. For arcs keep the full
vertex set and endpoints. For excursions keep the visited vertices
of $S^+$, including those now isolated, and all long excursions.
The total missing interior length $d\le Lr$ is determined, but
the missing interior vertices are not recorded. Write $K_0(R)$
for the $m-r$ unremoved available pieces. A record does not
specify the pairing of missing tails to heads.

\subsection{A proposal independent of the record}\label{ssec:proposal}

We specify the law used by the algorithm and how to condition it
on a prefix. A large palette of colors lets us maintain disjointness
for excursions without keeping track of the entire exterior of $S$.

For excursions assign independent uniform colors from a palette
of $s=\ceil{2^\ell k/L}$ colors to all outside vertices. For arcs the coloring
is trivial. Make the following independent guesses, conditional only
on the sizes indicated.
\begin{enumerate}
\item Choose two uniform $r$-sets of tails and heads in the relevant
region, independently of one another.
\item For excursions choose $d$ uniformly from $0,\ldots,Lr$ and
a uniform $d$-subset of the palette.
\end{enumerate}
Use $\ell$ large enough that $Lr\le s/2$. Consider unordered fillings
of the guessed sets with available pieces forming a bijection.
For excursions require exactly $d$ interior visits, one to each
guessed color. This makes the interiors simple and disjoint.
For a filling use as its feature vector all minors of its bijection
matrix, including the empty minor. Their number is
$\sum_j\binom rj^2=\binom{2r}r\le4^r$. Draw by
Lemma~\ref{lem:projection}, then order the filling uniformly.
An impossible guess or zero rank gives a sequence of null pieces.
Call this proposal $Q$.

We will use, given the coloring and an ordered prefix of this
sample, the probabilities for the next arc, or for each vertex
to be in the interior of the next excursion. These probabilities
average over \emph{all} hidden guesses conditional on the prefix
and coloring. In particular at the empty prefix they allow the
proposal to fail. Give zero scores on impossible prefixes or after
a null piece.

\begin{lemma}\label{lem:proposal}
A proposal sample and all these probabilities can be computed in
$2^{O_{B,L}(\ell r)}\poly(n)$ bit time.
\end{lemma}
\begin{proof}
Enumerate the guesses. The logarithm of their number is
$O_{B,L}(\ell r)$ since
$\log\binom{s}{Lr}=O_L(\ell r)$ and
$\log\binom{|S|+1}r=O_B(\ell r)$ whenever the latter choice is
possible. These bounds follow from \eqref{eq:binom} and
$H(x)\le x\log(e/x)$.

For an entry of the Gram matrix of a guess, assign heads in increasing
tail order, keeping the used-column subset as in
Lemma~\ref{lem:internal}. For each of the two minors require its
row set to map to its column set and pay the corresponding inversion
signs. In the excursion version propagate walks from each tail to
the chosen head with outside interior length at most $L$, also
allowing a direct arc. Track the filter by one flag for a visit
outside the earlier enlargement. Maintain the subset of the $d$ guessed colors
used across \emph{all} rows, forbidding other colors or repeated
use. Require the full mask at the end. Use the same walk and mask
for both minors. This costs $2^{O(r+d)}\poly(n)$ per entry for fixed
$L$. No table of subsets of the full palette is needed.

This computation accepts restrictions on rows, lengths and interior
positions. It gives the Gram sums needed to sample by successive
restrictions using \eqref{eq:law}. For a fixed coloring let $\pi_g$
denote the filling law under guess $g$ of probability $\lambda_g$.
Let $E_u$ be inclusion of all pieces of $u$ in the filling. The
probability of an ordered prefix $u$ of $j>0$ distinct non-null
pieces is
\[
 D(u)=\frac{\sum_g\lambda_g\pi_g(E_u)}{r(r-1)\cdots(r-j+1)} ,
 \qquad D(\varnothing)=1 .
\]
Failed guesses contribute zero to the numerator. For the next
piece $x$ use $D(ux)/D(u)$ whenever $D(u)>0$. For the event that the
next excursion includes $v$, sum over the remaining rows, lengths
and positions of $v$, using the corresponding ordered probability.
There is no double counting because its color can be used only once.
For arcs use just the specified next row and head.

Gram entries have polynomial bit length before inversion by expansion.
The exact elimination bound after Lemma~\ref{lem:projection} gives
$2^{O(r+d)}\poly(n)$ bit lengths for the resulting fractions.
Even forming the product of all denominators over the guesses
keeps the lengths within $2^{O_{B,L}(\ell r)}\poly(n)$. Rational
draws are understood as in Section~\ref{ssec:sampling}.
\end{proof}

\subsection{Comparing the laws}\label{ssec:comparison}

The analysis must charge for the guessing and the conditioning on
the family. We keep the record when making this comparison. That
will let us transfer an event about the pieces that were left behind.

In the true experiment for excursions, given the path, condition
the independent coloring on \emph{all outside vertices of the full
path} having distinct colors. Conditional on the path this is
independent of which pieces were removed and their order. For
$h\le k$ outside vertices the cost of the conditioning is bounded by
\begin{equation}\label{eq:inj}
 p_{\rm inj}=\prod_{j=0}^{h-1}(1-j/s)\ge \exp(-k^2/s)\ge 2^{-4Lr},
\end{equation}
using $\ln(1-x)\ge-2x$ for $0\le x\le1/2$ and
$2^{-\ell}k\le2r$ for large $k$. For arcs use probability
one. The \emph{reference experiment} keeps the true marginal of $R$
and independently draws the coloring and ordered sample by the
proposal. Both laws now refer to triples consisting of the record,
the coloring and the ordered sample.

\begin{lemma}\label{lem:compare}
Under \eqref{eq:exposure}, for sufficiently large $k$,
\begin{equation}\label{eq:divergence}
           \KL(\text{true}\Vert\text{reference})\le \Lambda r+\log(N_w/W).
\end{equation}
\end{lemma}
\begin{proof}
For a record of positive true mass let $M_0$ count the compatible
unordered fillings without any color restriction. Compatibility
means that we get one closed path through the root using the
prescribed pieces, length and uncut material. The path need not
belong to $\F$. Let $F_0$ be the sum of weights of fillings
yielding paths in $\F$, and $w_{\max}$ the largest compatible
weight. Given the record, before coloring, any particular true
ordered filling has probability at most $w_{\max}/(r!F_0)$,
since $m$ is fixed in $\F$.

On a true color outcome, consider the guesses of the actual
missing sets, length and colors. Every proposed filling on these
guesses avoids the retained exterior because the guessed colors
do not occur there. Its interiors are disjoint by construction.
The uncut strands, including singletons, give a permutation from
the missing heads to the missing tails. Compatibility is exactly
the requirement that composition give one cycle. This also holds
in the arc case, where there are no new interiors.
By \eqref{eq:minors} the indicator of compatibility is in the
column space of the features of fillings. The number of compatible
fillings under the guesses is at most $M_0$ and at least one.
Thus Lemma~\ref{lem:projection} gives probability at least
$1/(4^r M_0 r!)$ for the particular ordered filling under these
guesses.

Accounting for the probability of the guesses and the coloring
conditioning, the true to reference likelihood ratio on the true
support is at most
\begin{equation}\label{eq:ratio}
 \binom{|S|+1}r^2(Lr+1)\binom{s}{d}4^r
                 \frac{M_0w_{\max}}{p_{\rm inj}F_0}.
\end{equation}
Here one can use the minimum in \eqref{eq:inj}, and take the
length and color factors to be one for arcs. For the only
record-dependent part, we have
\begin{equation}\label{eq:records}
 \sum_R F_0=W\binom mr,\qquad
 \sum_R M_0w_{\max}\le 2^{Ar}N_w\binom mr .
\end{equation}
For the equality, each path in $\F$ gives one record with its
filling per unordered removal choice. For the inequality, each
compatible filling has weight at least $2^{-Ar}w_{\max}$ by the
replacement condition, or weight one for excursions. It preserves
$m$ since all replacement pieces are available. Each resulting
path with a specified choice of removed pieces determines its
record, even when it lies outside $\F$.

True record probabilities are proportional to $F_0$. Thus the
expectation of $\log(M_0 w_{\max}/F_0)$ is at most
$Ar+\log(N_w/W)$ by Jensen's inequality and \eqref{eq:records}.
For large $k$, $k/r\le2^{\ell+1}$. The endpoint guesses in
\eqref{eq:ratio} cost at most $2r(\log(2B)+\ell+4)$ bits.
For excursions the mean of $d$ is at most $Ur$, since the
$m$ available pieces have disjoint interiors of total size at
most $k$ and we remove a uniform $r$-subset. Thus
\[
 \E\log\binom{s}{d}\le
 Ur\log\frac{\exp(1)s}{Ur}
 \le Ur(2\ell-\log L-\log U+4).
\]
Here $x\log(\exp(1)s/x)$ is increasing and concave on $[0,s]$
with value zero at zero, $s\le2^{\ell+1}k/L$, and
$k/r\le2^{\ell+1}$. The length costs $O(\log k)$ bits and the
conditioning in \eqref{eq:inj} at most $4Lr$. This proves
\eqref{eq:divergence} with the stated $\Lambda$.
\end{proof}

\subsection{Predicting the unremoved pieces}\label{ssec:transfer}

Take an independent uniform index $J$ in $\{0,\ldots,r-1\}$. A
history consists of $J$, the coloring and the ordered prefix of
length $J$. A predictor, computed from the history, specifies which
pieces it captures. We compare next-piece probabilities and then
transfer a different event, referring to the unremoved pieces.

\begin{lemma}\label{lem:predict}
Suppose $\log(N_w/W)\le\Lambda r$. For a fixed target in the
analysis, designate certain pieces as important. Given the target,
both importance and capture of the next piece must be determined
by the history and the piece alone. Suppose each path in $\F$ has
at most $fk/1024$ unimportant available pieces. Put
\begin{equation}\label{eq:omega}
                         \omega=2^{-256\Lambda}.
\end{equation}
Suppose at every history the proposal next piece has probability
at most $\omega$ of being important and missed. A null piece is
never important. For a history drawn from the proposal independently
of the family,
\begin{equation}\label{eq:predict}
 \E\frac{w(\{P\in\F:\text{at most }m/16
                         \text{ available pieces of }P\text{ missed}\})}{W}
                    \ge 2^{-2.8\Lambda r}.
\end{equation}
\end{lemma}
\begin{proof}
Project \eqref{eq:divergence} to the coloring and ordered sample.
Apply the chain rule of Section~\ref{ssec:entropy} and average
over $J$. The expected divergence of the next-piece law, true
relative to proposal, averaged over true histories, is at most
$2\Lambda$. Giving both laws the true distribution of histories
and using their respective next-piece conditionals, we obtain by
\eqref{eq:pinsker} a true probability of an important miss of at
most $(2\Lambda+1)/(256\Lambda)\le3/256$.

Given the path, coloring and true prefix, the next piece is uniform
over the $m-J$ remaining available pieces. Thus the expected number
of important misses among these pieces is at most $3m/256$.
This also bounds the expectation for the subset $K_0(R)$.
Including unimportant misses the mean is at most $13m/1024$.
Since $18\cdot13/1024<1/4$, with true probability at least $3/4$
the predictor misses at most $m/18$ pieces of $K_0(R)$.

This event is a function of the record and history. Apply
\eqref{eq:divergence} again, adjoining the independent index $J$ to
both laws. The event has reference probability at least
$2^{-(4/3)(2\Lambda r+1)}\ge 2^{-2.8\Lambda r}$ for large $k$
by \eqref{eq:pinsker}. In the reference
experiment we can generate $R$ by the true path and removals,
then draw the proposal history independently. Adding the removed
pieces back costs at most $r\le m/1024$ additional misses. This
proves \eqref{eq:predict}.
\end{proof}

\subsection{Repeating on the missed pieces}\label{ssec:repeat}

The reduction by a fixed factor in \eqref{eq:predict} is deliberate.
Asking for a very small miss fraction in one round would increase
$\log(1/\omega)$ in inverse proportion to that fraction. Instead
we pay for conditioning on progressively smaller subfamilies by
increasing the sample length.

Take $f=2^{-F}$ with $F$ a positive multiple of four. Use
\[
 a=1+F/4,\qquad \ell_i=\ell_{\min}+2(a-i),\qquad
 r_i=\floor{2^{-\ell_i}k}\quad(1\le i\le a)
\]
and one $\Lambda$ satisfying \eqref{eq:divbudget} for the internal
case or with $U_i=\min(L,16^i)$ for excursions in round $i$.
The latter choice is sufficient for the removals used in the analysis
below. Choose $\ell_{\min}$ to ensure \eqref{eq:exposure} in each
round. At each round use
fresh randomness, filtering out the pieces already captured by
the union of earlier predictions, and add the new predictions to
that union. In the excursion case use the union of the vertex
sets, which can only capture more excursions. If a tail or head
guess is impossible, take a null proposal.

\begin{lemma}\label{lem:iterate}
Let a target family of positive weight $W_*$ have at most
$fk/1024$ unimportant pieces per path and
$\log(N_w/W_*)\le \Lambda\,2^{-\ell_1-2}k$. Suppose the predictor of
Lemma~\ref{lem:predict} is available in every round. The expected
fraction of this weight on paths missing at most $fk$ pieces after
the $a$ rounds is at least $2^{-16\Lambda r_a}$.
\end{lemma}
\begin{proof}
At round $i$, retain in the analysis a largest weight group with
common remaining count $m$, losing a factor at most $k+2$. If
$m\le fk$, keep this group to the end and stop the analysis.
If $m\le(k+1)/16^i$, the progress sought at round $i$ has
already been made. Keep the whole group through this round.
The procedure still generates a prediction, which can only
decrease the remaining counts. Otherwise $k/m<16^i$, so
$U_i$ suffices for \eqref{eq:divbudget}. Apply
Lemma~\ref{lem:predict} to the group. With conditional
probability at least $2^{-2.9\Lambda r_i}$ a fraction at least
$2^{-2.9\Lambda r_i}$ of the group has at most $m/16$ misses.
Indeed a variable in $[0,1]$ of mean at least $2x$ reaches $x$
with probability at least $x$. Retain these paths, recomputing
the remaining count at the next round.

To check the mass hypothesis, the first group has log loss relative
to $N_w$ at most $\Lambda\,2^{-\ell_1-2}k+\log(k+2)\le\Lambda r_1$.
After a successful round the loss is at most $3.9\Lambda r_i$.
The next grouping still gives loss at most $\Lambda r_{i+1}$
since $r_{i+1}\ge4r_i$ and $k$ is sufficiently large. All retained
subfamilies are fixed before the next random draw. After $a$
rounds each retained path has at most $(k+1)/16^a\le fk$
misses unless we already stopped. Indeed the count starts at most
$k+1$ and each round achieves the next threshold or reduces the
count by a factor of at least $16$. Multiplying the probability
and retained fraction bounds gives at least
$(k+2)^{-a}2^{-6\Lambda\sum_i r_i}\ge2^{-16\Lambda r_a}$,
using $\sum_i r_i\le4r_a/3$.
\end{proof}

For any $b_0>0$ the expectation can be made at least $2^{-b_0k}$
while computing all samples and scores within exponent $b_0$.
Indeed for fixed $A,B,L,F$ we can take $\Lambda$ linear in
$\ell_{\min}$ and let $\ell_{\min}$ grow. We charge the conversion
of scores to predictors separately.

\subsection{A list of internal graphs}\label{ssec:arcpredict}

We now specialize the predictor to internal arcs. The intervals
of a center may have negligible probability individually. We
only need to leave little total uncovered probability in their
union.

\begin{proof}[Proof of Lemma~\ref{lem:internalprediction}]
Fix $f\le\eta_0$ as in Lemma~\ref{lem:iterate}. In an ordered
ball designate as important each internal arc with
both ends in the same interval of the center. For any path in that
ball at most $t+2\rho K\le fk/1024$ arcs are unimportant for
small enough $\rho$ and large $k$. Indeed an arc within an interval
of the path with both vertices in their correct intervals is important
if internal.

Use the conditional next-arc probabilities. While a set of at
most $K/t$ vertices of $S$ induces arcs of remaining probability
greater than $\omega/t$, take such a set and zero those probabilities.
Output the graph $H_0$ containing all available internal arcs within
the chosen sets. There are at most $t/\omega$ sets of total size
at most $K/\omega\le2k/\omega$. At termination each center interval
intersected with $S$ has uncovered mass at most $\omega/t$.
The proposal probability of an important miss is at most $\omega$,
as required by Lemma~\ref{lem:predict}. No knowledge of the center
enters the procedure.

Take $b_0<z/100$ and the parameters of
Lemma~\ref{lem:iterate} as just described. Output the union graph,
using all available arcs within the chosen sets even if a filter
had excluded some of them. The total size bound is now
$D=2a/\omega$. Searching all sets in one iteration costs exponent
$O(\log(2Bt)/t)$ by \eqref{eq:binom}, apart from arithmetic on
the scores. Take $t$ large enough for this exponent to be below
$b_0$ and for Lemma~\ref{lem:internal} with this $D$. The total
time for one graph is within exponent $3b_0$, increasing
$\ell_{\min}$ first if needed to cover rational arithmetic.

Take $0<\nu\le\Lambda\,2^{-\ell_1-2}$. For a ball with uncovered weight
still at least $2^{-\nu k}N_w$ and $N_w>0$, apply
Lemma~\ref{lem:iterate} to the uncovered family. Conditional on the
earlier trials, each fresh trial reduces this weight in expectation
by a fraction at least $2^{-b_0k}$. The expected uncovered
fraction of $N_w$, set to zero once it drops below the threshold,
contracts by the same factor. After $\ceil{2^{3b_0 k}}\poly(n)$
independent trials, the probability of still reaching the threshold
is at most
\[
 2^{\nu k}\exp\left(-2^{2b_0 k}\poly(n)\right)
\]
by Markov's inequality. We can make this small enough for a union
bound over centers and the specified weights. Zero total weight
needs no argument. This proves the claimed rates and coverage.
\end{proof}

\section{Counting and sampling through a region}\label{sec:regions}

When a region has few crossings we can join its internal part to
the exterior by the permutation test of Section~\ref{ssec:minors}.
We need two different outputs. For the count we run an exterior
algebra calculation on the outside positions. To obtain the
\emph{order inside} the region we can dispense with that calculation
altogether.

\subsection{The interface and the two forests}\label{ssec:forests}

Fix $S$, $|S|\le Bk$, and a graph $H_0$ as in Lemma~\ref{lem:internal},
with internal exception limit $\eta_0 k$ and internal time exponent
$z$. A region test imposes this limit, at most $dk$ original
crossings for $0<d<1/10$, and an interval for the number of visits
to $S$. We call the maximal contiguous portions in $S$ the inside
strands, retaining their individual orders but requiring no order
between strands.

\begin{lemma}[Region calculation]\label{lem:region}
The following operations are possible, with absolute implied
constants in the port costs.
\begin{enumerate}
\item If the test requires at least $\theta k$ visits to $S$, the
test family admits relative counting and pointwise sampling at time
exponent $1-\theta+z+O(d\log(2B/d))$.
\item For $v>0$ we can produce a list of inside strands, grouped
by the path they could come from, at time and list rate at most
$z+v+O(d\log(2B/d))$. With high probability it contains the inside
part of a path from any prescribed subfamily of the test of size
at least $2^{-vk}N$. The subfamily is not supplied. Polynomial
amplification permits simultaneous hits for any fixed collection
of at most $2^{\poly(n)}$ such subfamilies.
\end{enumerate}
\end{lemma}

Guess the ordered endpoints $s,t'$ and close the path with
compulsory arcs $t'\to *\to s$, placing $*$ in $S^+=S\cup\{*\}$.
Forbid other successors of $t'$ and predecessors of $s$. Exclude
the two added arcs from the original crossing and exception tests.
Guess the number $l$ of outside vertices and the two sets of
vertices in $S^+$ with entering and leaving crossings on the
closed cycle. There are $q$ vertices in each set with $2q\le dk+2$.
The sets may intersect. Order each by a fixed vertex order.
These two lists of incidences are the \emph{ports}. Check the
original crossing limit by subtracting the dummy crossings.
For example $*$ must be a leaving port exactly when $s\notin S$.
Impose each root arc in its corresponding component and reject
inconsistent guesses. Only inside ends of crossings are guessed, so the number
of branches is at most $2^{O(d\log(2B/d))k}\poly(n)$ by
\eqref{eq:binom}.

For $q=0$ require $l=0$ and use the exact rooted cycle sum of
Lemma~\ref{lem:internal}. Uniform sampling is possible by successive
arc restrictions. Otherwise require $l\ge q$. An inside choice
$X$ is a forest of $q$ disjoint directed strands, possibly
singletons, from the entering to the leaving ports using $k-l$
vertices and $*$. It obeys all internal restrictions. An outside
choice $Y$ has $q$ disjoint nonempty strands on $l$ outside vertices
from the leaving to the entering ports, including the actual crossing
arcs. Write $U_X,V_Y$ for the resulting permutations and $i_X$
for the index of the entering port whose strand contains $*$.
On pairs of equal-size subsets of $[q]$ put
\[
  A_X[I,J]=\ind_{\{i_X\notin I\}}\det U_X[I,J],\qquad
  B_Y[I,J]=(-1)^{|I|}\det V_Y[J,I].
\]
The inner product $A_X^\top B_Y$ is the zero-one indicator of
a single cycle by \eqref{eq:minors}, hence equals its square.
Every passing path has exactly one representation. The count in
this branch is therefore
\begin{equation}\label{eq:forest}
            \sum_Y B_Y^\top G B_Y,\qquad
                   G=\sum_X A_X A_X^\top.
\end{equation}

\subsection{Computing the inside Gram matrix}\label{ssec:insides}

The obstacle to tabulating $G$ is that local degree conditions
alone would also allow cycles in the inside forest. Two sheets
give the requested pair of minors. A third sheet removes exactly
these unwanted cycles.

For any entry of $G$, put the three sheets on the same inside
arc choice. On the first two prescribe the incoming and outgoing
port marks of the two minors, propagate marks along each strand,
and forbid marks at $*$. On the third forbid marks on ports and
allow either mark at every used vertex including $*$. On this
sheet each strand can only be ordinary, and an entirely internal
cycle, even one containing $*$, cancels by Section~\ref{ssec:cancel}.
This is why the ordinary-root rule for $q=0$ must be dropped on
the third sheet when $q>0$.

On either minor sheet let $r_i,c_j$ be distinct odd terminal
symbols. For a marked entering stub at $u$ use the pair $r_i y_u$,
and for a marked leaving stub at $v$ use $x_v c_j$. Written in
strand order a marked strand has word
\[
        r_i\,(y_u x_u)\,\cdots\,(y_v x_v)\,c_j ,
\]
where a singleton has just one vertex pair. Removing the even
ordered pairs gives $r_i c_j$ with positive sign. Put all terminal
symbols in increasing $r$ order followed by increasing $c$ order.
There are $\binom{|I|}{2}$ transpositions for separating the two
types in a sequence of pairs ordered by $i$, and the remaining
sign is the permutation of the chosen columns. Multiply by
$(-1)^{\binom{|I|}{2}}$ on that sheet to leave just the minor
sign. The marks propagate exactly when the selected rows map to
the selected columns and $i_X\notin I$. Thus Lemma~\ref{lem:internal}
computes the entry with this prescribed terminal order, also for
restricted inside arc choices. All entries together cost a further
factor $2^{O(q)}$.

To sample $X$, use Lemma~\ref{lem:projection} with features $A_X$.
Compute each restricted Gram sum by the same procedure with the
original inverse. One can fix inside arcs by deciding their presence
one at a time, using exact restricted sums, forcing the corresponding
incidences in the source tables. Rank, inversion and sampling cost
a factor $2^{O(q)}\poly(n)$ in addition to the signed calculation.
For fixed $Y$ with $M_Y>0$ compatible forests, the compatibility
indicator is in the column space by \eqref{eq:minors}. Each
compatible $X$ therefore has probability at least $1/(4^q M_Y)$.

For the second assertion of Lemma~\ref{lem:region}, some branch
and some $Y$ have a proportion at least $2^{-vk}$ of desired
forests among the compatible ones. Indeed the total passing count
is at most $N$, and the subfamily has size at least $2^{-vk}N$.
This argument includes $q=0$ with one empty outside choice. Thus
$\ceil{4^q2^{vk}}\poly(n)$ draws in every branch suffice, with a
polynomial factor large enough for the union bound. Remove $*$
from the sampled strands, splitting its strand if needed. No outside
choice is needed for these draws. In particular extra samples that
do not extend to paths do no harm.

\subsection{Counting the outside choices}\label{ssec:outsides}

For the first assertion we must evaluate \eqref{eq:forest}.
It is important that the letters projected by the random sign
matrices distinguish different strand decompositions of the same
vertex sequence.

Process outside strands in leaving-port order. Choose an allowed
outside successor of the known inside port. At each outside occurrence
either continue to an outside vertex or end at a previously unused
entering port along an allowed arc and start the next strand.
Keep the port mask, enforce all forced arcs and use all $l$
outside positions. For each requested minor of $V_Y$ check the
matching of its selected port sets and compute the permutation sign
by the inversion count on already chosen ends. This takes
$2^{O(q)}\poly(n)$ states.

Use \eqref{eq:sketch} on these $l$ positions. A letter consists of
the outside vertex and a continuation flag or chosen end port.
Its exterior vector depends only on the vertex. Thus repetitions
vanish and a simple augmented word specifies $Y$ uniquely.
Use vector coefficient $B_Y$ and the quadratic form $G$ on
the resulting vector for each projection index. Equivalently, for
the moment proof the coefficient has coordinates
$(A_X^\top B_Y)_X$, whose squared norm counts compatible forests.
The sketch therefore has the mean \eqref{eq:forest} after
normalization and polynomial relative second moment. The exterior
cost is $2^l$ with $l\le(1-\theta)k$.

Sum over branches with simultaneous accuracy. To sample by prefix
counts fix the root successor and the successors in the prescribed
prefix, keeping the original test fixed. Each restriction is an
arc restriction and leaves the same bounds. This proves
Lemma~\ref{lem:region}.

\subsection{Obtaining inside orders without a supplied graph}\label{ssec:orders}

We combine internal prediction and the second part of the region
calculation. This is how we will find an order suitable for
describing another set by its changes of membership.

\begin{corollary}\label{cor:orders}
For fixed $B,d,z$ and an ordered ball as above, consider any
prescribed subfamily in the ball of size at least $2^{-\nu' k}N$
whose paths have at most $dk$ crossings of $S$. If $\nu'>0$ is
small enough, without the center, the subfamily or an internal
graph we can hit its inside part with high probability in time and
list rate at most
\begin{equation}\label{eq:orders}
                     2z+O(d\log(2B/d)).
\end{equation}
The assertion holds simultaneously for any prescribed collection
as in Lemma~\ref{lem:region}.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:internalprediction} with unit weights at
budget $z/10$. For $\nu'$ smaller than its missed-mass exponent
and $z/10$, subtract the missed mass and divide by the number of
graphs. Some graph captures at least $2^{-zk/2}N$ of the subfamily
up to an inverse polynomial factor. Run the inside sampling on
every graph with $v=z/2$, increasing repetitions by that polynomial.
Conditional on the graphs the required subfamilies are fixed.
Fresh draws yield the stated simultaneous guarantee and rate.
\end{proof}

After suppressing the root there are at most $dk+2$ strands.
If another set has at most $d' k$ crossings on the same path,
its membership on these strands can be enumerated without knowing
the set. Choose an initial bit per strand and at most $d'k$
transition positions along strand arcs. This has rate at most
$d+H(d')$ for $d'<1/2$ by \eqref{eq:binom}.

\subsection{Two types of ports and simultaneous coverage}\label{ssec:soft}

We will enlarge a region by adding a set whose size bound can be much
larger than the original one. We need to choose the allowed number
of crossings at the new vertices only after learning that size
bound. We also need to bound the total loss when a path meets
many regions.

Partition a region into two parts of sizes at most $B_1k,B_2k$,
where $B_i\ge1$. Classify original crossings by the part containing
the \emph{inside endpoint}, with bounds $d_1 k,d_2 k$ respectively,
$d_i>0$ and $d_1+d_2<1/10$. Enumerate the two port subsets within
each part, allowing for the two root arcs. Keep the two forests
unchanged, including internal arcs between the two parts. By
\eqref{eq:binom} the port term in Lemma~\ref{lem:region} becomes
\begin{equation}\label{eq:port}
       O\bigl(d_1\log(2B_1/d_1)+d_2\log(2B_2/d_2)\bigr).
\end{equation}

\begin{lemma}\label{lem:soft}
Consider at most $2^{4k}$ indexed regions. Each has a preliminary
test consisting of a requirement on the vertex set of the path
and two crossing bounds $c_{ih}(P)\le d_{ih}k$, $h=1,2$.
Take positive limits from a fixed finite collection such that
the sum even after multiplying by $33/32$ is below $1/10$ at each region.
Call a path eligible if it passes any preliminary test. In the
actual tests multiply the crossing limits by $33/32$, keep the vertex
requirement and impose the internal exception bound for at least
one graph predicted at the region.

For any fixed positive prediction budget per region and compatible
choices of the parameters, with high probability at most
$2^{-\nu k}N$ eligible paths in any ordered ball fail all actual
tests, for some $\nu>0$ independent of the list length.
\end{lemma}
\begin{proof}
Define
\[
 z_i(P)=\ind_{\{\text{vertex requirement at }i\}}
             2^{-256\max_{h=1,2}\{c_{ih}(P)/d_{ih}\}},\qquad
 w_i(P)=\frac{z_i(P)}{\sum_j z_j(P)}
\]
with zero weights if the denominator vanishes. An eligible path
gives denominator at least $2^{-256k}$. An index failing a relaxed
crossing bound has numerator at most $2^{-264k}$, so all such
indices together have less than half the normalized mass.

Replacing $r$ internal arcs of region $i$ preserves its numerator.
Every other summand changes by a factor at most $2^{Ar}$ in either
direction with $A=\max_{j,h}256/d_{jh}$. Each crossing count
changes by at most $r$ and the maximum is Lipschitz in the
supremum norm. Vertex requirements are
unchanged. This is the weight condition of
Lemma~\ref{lem:internalprediction} for $w_i$. Apply it to each
region with fresh randomness. For any ball the sum of missed
weights over indices is at most $2^{-\nu_0 k}\sum_{P,i}w_i(P)
\le2^{-\nu_0 k}N$ for a common $\nu_0>0$. Each eligible path
missed by all actual tests contributes at least half. Decrease
the exponent slightly to obtain the assertion.
\end{proof}

We will use this lemma with vertex requirements given by visit
bounds, so the region counting procedure applies to the actual
tests. The weights serve only for analysis.

\section{Lists with rate below the guaranteed overlap}\label{sec:early}

Suppose a list has rate $u$ and at least one set on it contains
$\theta k$ vertices of a center, where $u<\theta$. We will cover
almost all the paths in this ball with tests to which
Lemma~\ref{lem:region} applies. The gap $\theta-u$ gives a time
saving. We call sending a list to this procedure \emph{early
handling}. It will be used at several points in the construction of
the final lists. All the actual tests from this procedure together
define $\U$.

\subsection{Capturing excursions}\label{ssec:excursions}

The first task is to get control of crossings, whose number the
overlap promise alone does not bound. We use
Lemma~\ref{lem:predict} with entire short excursions as the
available pieces. Recall that direct arcs between visits to
$S^+=S\cup\{*\}$ count as excursions. Say that a superset
$S'\supseteq S$ captures an excursion if its entire interior lies
in $S'$.

\begin{lemma}\label{lem:excursions}
Fix $|S|\le Bk$, a positive integer $L$, a target $f=2^{-F}$
as in Lemma~\ref{lem:iterate} and $b_0>0$. There are constants
$B',\nu_0>0$ and a procedure with time exponent at most $b_0$
outputting $S'\supseteq S$ of size at most $B'k$ with the
following property.

For any fixed $T$ of size at most $k$ and any nonempty family $\F$
of at least $2^{-\nu_0 k}N$ paths with at most $fk/1024$ vertices
off $T$ per path, let $M_L(P)$ count uncaptured excursions with
at most $L$ interior vertices. Then
\begin{equation}\label{eq:excursions}
 \E\frac{|\{P\in\F:M_L(P)\le fk\}|}{|\F|}\ge 2^{-b_0 k}.
\end{equation}
Neither $T$ nor $\F$ is supplied.
\end{lemma}
\begin{proof}
A short excursion is important if all its interior vertices are
in $T$. At most $fk/1024$ are unimportant. In each round compute
the probabilities $q_v$ that the next excursion includes $v$ in
its interior, conditional on the proposal history as in
Lemma~\ref{lem:proposal}. Their sum is at most $L$. Add every
$v$ with $q_v\ge\omega/k$ to the enlargement. An important
miss requires a vertex in $T$ of score less than $\omega/k$,
of probability at most $\omega$ by summation. Use
Lemma~\ref{lem:iterate} with budget $b_0$, unit weights and
$\nu_0\le\Lambda\,2^{-\ell_1-2}$. The final size bound is
$B'=B+aL/\omega$. The decomposition into excursions always uses
$S$, including when computing the scores at later rounds.
\end{proof}

We will also use this lemma to enlarge the overlap when many
crossings are guaranteed.

\begin{corollary}\label{cor:many}
Fix $B$, a crossing threshold $d>0$ and a budget $z>0$. Given
$|S|\le Bk$ we can generate supersets $S'$ of size at most $B'k$
in time and list rate at most $z$ with the following guarantee.
Suppose at least $2^{-\nu k}N$ paths have at most $e k$ vertices
off $T$, $|T|\le k$, and at least $dk$ crossings of $S$ each.
For sufficiently small fixed $\nu,e>0$, with high probability
some output satisfies
\[
                   |(S'\setminus S)\cap T|\ge dk/4 .
\]
This holds simultaneously for all such $T$.
\end{corollary}
\begin{proof}
Each path has at least $dk/2$ visits to $S$ and, after closure,
at least $dk/2$ nonempty excursions. Apply
Lemma~\ref{lem:excursions} with $L=\ceil{16/d}$, $f\le d/16$
and $b_0<z/10$. There are at most $dk/16$ longer excursions,
so the total miss limit is $dk/8$. For a path meeting this limit at least
$3dk/8$ nonempty excursions are captured, and all but at most $ek$
of them contain a new vertex of $T$. Their interiors are disjoint.
This suffices for small $e$. The chance of meeting the limit on
at least one such path is at least the expectation in
\eqref{eq:excursions}. Independent repetition
$\ceil{2^{2b_0 k}}\poly(n)$ times and a union bound give the result.
\end{proof}

\subsection{Growing a region and thinning the additions}\label{ssec:thin}

A crossing with an endpoint in a very large new region could be
expensive to describe. We arrange that every crossing on a
successfully thinned path has its inside endpoint in the old
region. The amount of thinning we can afford increases with the
overlap already achieved. Moreover, if there are many long
excursions, capturing them can pay for several levels of growth.

\begin{lemma}\label{lem:grow}
Fix $0\le u<\theta\le1$, $g=\theta-u$ and $|S|\le Bk$.
For sufficiently large fixed $t$ and small enough $\rho$, one can
construct actual tests such that the sum of their construction,
counting and sampling costs, one call per test, has exponent
at most $1-u-g/256$. With high probability the tests cover all
but $2^{-\nu k}N$ paths in every ordered ball whose center meets
$S$ in at least $\theta k$ vertices, for some $\nu>0$.
\end{lemma}
\begin{proof}
Use levels $i\ge0$ with
\[
             h_i=(13/5)^i g,\qquad u+h_i\le1 .
\]
Denote their number by $R$. At level $i$ we seek a region $S_0$
containing at least $(u+h_i)k$ vertices of the center support $T$.
The algorithm knows neither $T$ nor which regions have this property.
Start at level zero with $S_0=S$. A trial builds a tree, making
all the following choices of branch, with independent randomness
given the preceding nodes.

\paragraph{Predictions and descendants.}
At a node choose $d_i$ for the old region so that the port cost
\eqref{eq:port} at limit $33d_i/32$ is below $h_i/30$. Use an
integer $L_0\ge16h_i/d_i$. Always try $j=0$. Also try every
$j\ge1$ with level $i+j+1$ present. For each such $j$ including
zero make one prediction by Lemma~\ref{lem:excursions} with
\begin{equation}\label{eq:ladder}
             L_j=32^j L_0,\qquad
 a_0=\frac{15d_i}{32},\qquad a_j=\frac{d_i}{12\cdot 2^{j-1}}\quad(j\ge1).
\end{equation}
Here $a_j k$ will bound the number of excursions longer than $L_j$.
For this call take $f\le a_j/16$ and a common time budget
$0<b_0<g/(10^5 R)$. For $j>0$ send the entire predicted region
$S'$ to level $i+j+1$. For $j=0$ send it to level $i+1$ if present,
and also produce the tests below. Always use unthinned regions at
descendants. The tree has constant size. Size bounds and port
limits can be fixed in order of increasing level, taking the
maximum size over all incoming branches.

\paragraph{Tests at the current level.}
For the $j=0$ prediction, choose $d_i'>0$ after bounding the size
of $S'$, with port cost at $33d_i'/32$ below $h_i/120$. Use limits small
enough that $4(d_i+d_i')<1/10$. For each $y\in\{0,1/k,\ldots,1\}$
such that $u+0.99h_i+y\le1$, form
\[
                    \ceil{2^{(y+0.94h_i)k}}
\]
independent thinnings, always keeping $S_0$ and keeping each vertex
of $S'\setminus S_0$ independently with probability $1/3$. For
each, store a preliminary test on the result with parts $S_0$ and
the retained additions. Require at least $(u+0.99h_i+y)k$ visits
and impose crossing limits $d_i k,d_i' k$, respectively.

\paragraph{Following a target family.}
In the analysis fix a qualifying ball and any subfamily of mass
at least $2^{-\nu_* k}N>0$ in it. Choose $\nu_*$ smaller than
every $\nu_0$ above. Take $\rho K\le ek$ with $e$ below every
$f/1024$ and below $g/1000$. Each path misses at most $ek$
vertices of $T$ and has at most $ek$ vertices outside $T$.
Suppose the node has achieved the desired overlap. Classify each
path by the first $j$ for which at most $a_j k$ excursions have
interior length greater than $L_j$.

To check that the range suffices, note that for $j\ge1$
\begin{equation}\label{eq:jump}
 (a_{j-1}-17a_j/16)L_{j-1}
       \ge \bigl((13/5)^{j+1}-1+1/100\bigr)h_i .
\end{equation}
For $j=1$ the left is at least $(73/12)h_i$, and for $j=2$
it is at least $20h_i$. Thereafter it grows by a factor $16$.
At the first untried $j\ge1$, failure of the preceding threshold
would put more than $a_{j-1}L_{j-1}k$ vertices in disjoint interiors
outside $S_0$. With the $(u+h_i-e)k$ visits to $S_0$ this exceeds $k$,
since the level $i+j+1$ is absent.
Choose a largest class, losing a factor at most $R$. Apply
\eqref{eq:excursions} to that class. With conditional probability
at least $x=2^{-b_0 k}/2$, a fraction at least $x$ of it satisfies
$M_{L_j}(P)\le fk$.

If $j>0$, any such path has more than $(a_{j-1}-a_j)k$
excursions of lengths in $(L_{j-1},L_j]$. All but at most $fk$
are captured. Thus the gain on $T$ is at least
\[
    \bigl(L_{j-1}(a_{j-1}-17a_j/16)-e\bigr)k
             \ \ge\ (h_{i+j+1}-h_i)k
\]
by \eqref{eq:jump}. Continue at level $i+j+1$. If $j=0$ and the gain is at least
$1.6 h_i k$, continue at level $i+1$, which must exist in this
case. At a new node one may again use the entire original family.
Only the overlap of its center with the new region is needed.
Thus with probability at least $x^R$ we reach a successful $j=0$
prediction of smaller gain. The analysis of this branch has not
used any thinning coins.

\paragraph{Paying for thinning.}
For a path satisfying the prediction in this last class, let $vk$
be the number of additions it visits and $yk$ the number of those
in fully captured excursions. We have $v<1.6h_i+e$, and the old
visits together with $yk$ show that the algorithm tries this $y$.
Ask to keep just these $yk$ additions among the visited ones.
The probability for one thinning is
\[
    3^{-yk}(2/3)^{(v-y)k}
         =2^{-(y+v\log(3/2))k}\ge2^{-(y+0.938h_i)k}.
\]
Here $v\le1.601h_i$ and $\log(3/2)<0.585$ since
$3^{200}<2^{317}$. Thus with probability at least $1/2$ some
stored thinning works for this path. All crossings of the thinned region on the closed
path occur at the two ends of uncaptured excursions, meeting $S_0$
or $*$. On the original path we have
\begin{equation}\label{eq:thinning}
                 c_1(P)\le2(a_0+f)k\le d_i k,\qquad c_2(P)=0 .
\end{equation}
The visit bound also holds, since at most $ek$ old visits were
lost relative to the center.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.94cm,y=0.84cm,
 old/.style={draw=inklink,fill=inklink,rectangle,minimum size=7.6pt,inner sep=0pt},
 keep/.style={draw=deepteal,fill=deepteal!25,circle,line width=.9pt,minimum size=7.6pt,inner sep=0pt},
 outsidedot/.style={draw=black!60,fill=white,circle,minimum size=7.6pt,inner sep=0pt},
 link/.style={line width=.7pt,black!55,-{Latex[length=3pt,width=3pt]}}]
\foreach \row in {0,1}{
 \foreach \i in {0,3,7,10}{\node[old] (n\row\i) at (\i,\row) {};}
 \foreach \i in {1,2,8,9}{\node[keep] (n\row\i) at (\i,\row) {};}
 \node[outsidedot] (n\row5) at (5,\row) {};
}
\foreach \i in {4,6}{
 \node[keep] (n1\i) at (\i,1) {};
 \node[outsidedot] (n0\i) at (\i,0) {};
}
\foreach \row in {0,1}{
 \foreach \i [evaluate=\i as \j using int(\i+1)] in {0,...,9}
   \draw[link] (n\row\i) -- (n\row\j);
}
\draw[link,rust,line width=1.35pt] (n03) -- (n04);
\draw[link,rust,line width=1.35pt] (n06) -- (n07);
\node[left=6pt,font=\small] at (n10) {Before};
\node[left=6pt,font=\small] at (n00) {After};
\node[font=\scriptsize,above=2pt] at (1.5,1) {captured};
\node[font=\scriptsize,above=2pt] at (5,1) {incomplete};
\node[font=\scriptsize,above=2pt] at (8.5,1) {captured};
\end{tikzpicture}
\caption{A favorable thinning on three excursions. Squares are old
vertices, shaded circles additions, and open circles vertices outside
the region. The two remaining crossings, in bold, meet old vertices.}
\label{fig:thin}
\end{figure}

\paragraph{Repetition and cost.}
Averaging over paths, a whole tree trial thus covers an expected
fraction at least $x^{R+1}/(2R)$ by preliminary tests. Different
paths may use different $y$ and thinnings. This fraction is at
least $2^{-bk}$ for large $k$ with $b=4Rb_0$. Apply the contraction
of missed mass from the proof of Lemma~\ref{lem:internalprediction}
to the uncovered family, stopping the analysis below the threshold
$2^{-\nu_* k}N$. Use $\ceil{2^{3bk}}\poly(n)$ trials. With high
probability every qualifying ball has at most this much uncovered
mass. Next apply Lemma~\ref{lem:soft} to all stored tests with
internal budget $z\le g/1000$ per test. Make an actual test for
each graph, including its exception bound. A slight decrease in
the mass exponent absorbs both losses.

The predictions alone cost exponent at most $3b+b_0$. For fixed
$i,y$ the rate of actual tests is at most $3b+y+0.94h_i+z$,
including generation. This also validates the coarse list cap in
Lemma~\ref{lem:soft} with the input cutoff of
Section~\ref{ssec:ledger}. By Lemma~\ref{lem:region} the total
exponent for these tests is at most
\[
 3b+y+0.94h_i+z+1-u-0.99h_i-y+z+h_i/24
                     \le1-u-g/256 .
\]
There are polynomially many pairs $i,y$, so the lemma follows.
\end{proof}

\subsection{The union of tests from many lists}\label{ssec:union}

Different candidate sets can have very different costs per sample.
We use a variant of the coverage algorithm of Karp, Luby and Madras
\cite[Sections~3 and~5]{klm} in which selecting a uniformly random
containing set also gives an acceptance rule for sampling the union.

\begin{proposition}[Early handling]\label{prop:early}
Given a list of rate $u<\theta$ of sets of size at most $Bk$,
we can cover all but $2^{-\nu k}N$ paths in each ball whose center
meets some listed set in at least $\theta k$ vertices, with high
probability. This works simultaneously for any fixed finite number
of such classes with different $u,\theta,B$. The union $\U$ of
the resulting actual tests admits relative counting, sampling and
membership at fixed exponents below one. More precisely, for each
class its time exponent, including membership, is at most
$1-g/256$ with $g=\theta-u$. Given also a separately constructed family $\V$,
we can estimate $|\U\setminus\V|$ to error $\epsilon|\U|/5$ with small
constant failure probability, using only $O(\epsilon^{-2})$ additional
membership queries to $\V$.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:grow} separately to each starting set.
Summing costs adds $u$ to the exponent. Membership in an individual
test takes polynomial time. For a ball, use the
coverage from any one qualifying starting set, with polynomial
amplification for simultaneous discovery over all starting sets.

Index all tests from all classes together by $1,\ldots,M$, with
path families $A_i$, sizes $w_i$ and sum $W=\sum_i w_i$.
Put $U=|\U|$. If $W=0$ return zero. First suppose the counts and
samplers are exact. Perform independent attempts as follows.
\begin{enumerate}
\item Choose $i$ with probability $w_i/W$ and draw a uniform path
$P$ of $A_i$.
\item Probe independent uniformly chosen indices until finding a
$j$ with $P\in A_j$. Accept $P$ exactly if $j=i$.
\end{enumerate}
For a path of multiplicity $l(P)$ the first successful probe is
uniform on its $l(P)$ indices, so
$\Pr[P,\text{accept}]=1/W$ per attempt. We accept with probability
$U/W$, uniformly on~$\U$. The expected
number of probes per attempt is
\[
           \sum_{P\in\U}\frac{l(P)}{W}\frac M{l(P)}=\frac{MU}{W}.
\]
Thus per acceptance there are $M$ expected probes and
$w_i/U\le1$ expected samples from test $i$. To obtain these
expectations sum each attempt's expected cost times the probability
of reaching it. Select a test using cumulative size sums and binary
search. There is no further exponential factor multiplying the
sum of the individual sampling costs.

Run to $R=\ceil{C'/\epsilon^2}$ acceptances for a large constant $C'$.
The number of attempts $T'$ has mean $RW/U$ and relative variance
at most $1/R$, by summing $R$ independent geometric waiting times
of success probability $U/W$. Their mean and variance follow by
differentiating the geometric series. Use $RW/T'$ to estimate $U$.
Multiply by the fraction of these $R$ accepted paths outside $\V$
to estimate $|\U\setminus\V|$. By Chebyshev and the bounded
variable estimate, with arbitrarily small fixed failure probability
$T'$ is within relative error $\epsilon/40$ of its mean and the fraction
within $\epsilon/40$ of its expectation for large enough $C'$. Thus the
reciprocal and product have room for the following accuracy losses.

With size estimates fixed and pointwise samples, both of accuracy
$\epsilon/10^4$, attempt probabilities of pairs $(i,P)$ differ by factors
$1\pm \epsilon/1000$. This carries over to accepted masses, success
probability and expected costs before conditioning. The conditional
path law differs by at most $1\pm \epsilon/100$. Use the estimated $W$
and independent fresh calls after the size estimates are fixed.
The same concentration argument around the resulting means gives
the stated accuracy. Cap the total probes and the number of sample
attempts from each class at a sufficiently large constant times
$RM$ and $RM_{\rm class}$ respectively, where $M_{\rm class}$ is
its number of tests. The per-index bounds and Markov's inequality
make overflow probability arbitrarily small. Here split each input
class further by $i,y$ so each subclass uses its own cost bound.
Increase the cap multiplier by the polynomial number of subclasses. This gives the worst-case time bounds for estimation.

\paragraph{A separate pointwise sample.}
For sampling alone, output the first accepted path. We give more
detail about caps because a constant abort probability could be
large compared with the probability of one path. For desired
relative error $\sigma\in(0,1)$ take internal tolerances
$\sigma/10^4$. Work first with accurate replacements as in
Section~\ref{ssec:sampling} and fix the size estimates. Before
capping, the accepted law is within factors $1\pm\sigma/100$
of uniform. Conditional on the identity of this accepted path,
the preceding rejected attempts have their original law. Indeed,
for any sequence of failures the next attempt is independent and
its path distribution conditional on success is always the same.
Their expected costs are thus at most $2M$ probes and at most
$2M_{\rm class}$ draws in each class. In the successful attempt,
even given the path and its selected index, the waiting time for
a successful probe is geometric of mean $M/l(P)$, independent
of which containing index is found. There is only one final draw.

Consequently caps of $C M/\sigma$ probes and
$C M_{\rm class}/\sigma$ draws per nonempty class make the
conditional probability of overflow at most $\sigma/10$ for
\emph{each} accepted path, by Markov's inequality with $C$ a large
constant times the number of subclasses. Return a failure symbol on
overflow. Taking the probability of a failed estimate or rational
draw below $\sigma/(100n^k)$ via Section~\ref{ssec:sampling} retains
pointwise error below $\sigma$ since $U\le n^k$. For weighted copies
use the larger bound on the number of paths in
Appendix~\ref{sec:extensions}. These changes cost only polynomial
factors in the input size and $1/\sigma$.
\end{proof}

\section{Finding the first regions}\label{sec:seeds}

The preceding procedures start with a supplied set of vertices.
We now generate candidates for this set. Sample a short path in
a random induced graph. To learn additional vertices of its
complement, estimate how much admitting a vertex increases the
number of competing short paths. We will pay close to one bit
of list size for each recovered vertex.

\subsection{The list guarantee}\label{ssec:mask}

The asymmetry in the color probability below makes long lists
of additional vertices particularly useful. We use $b,r,p$ here
as parameters local to the construction.

Fix a sufficiently small dyadic $\lambda>0$ and set
\[
 b=\lambda^4,\qquad r=\lambda^6,\qquad p=1/2-\lambda,\qquad
                  \lambda^2/2\le\alpha\le\lambda/2 .
\]
Consider a consecutive segment of $h=\alpha k+O(1)$ original
positions. For a fixed center let $A$ be its vertex set in that
segment and $T$ its entire support. Call it a qualifying center
if at least $2^{-bk}N$ paths have at most $ek$ vertices off $T$
and at most $ek$ vertices of the segment outside $A$. Here $e$
denotes a small positive parameter.

\begin{lemma}[Random vertex sets]\label{lem:mask}
For $0\le j\le k-h$ one can produce lists of sets of size at most
$Bk$ with $B=10/r^4$, of respective rates
\begin{equation}\label{eq:maskrate}
           u_j=(h/k)\log(1/p)+(j/k)\log(1/(1-p))+6b .
\end{equation}
With high probability, simultaneously for all qualifying centers,
some member $S$ on some list $j$ satisfies
\begin{equation}\label{eq:maskhit}
             |S\cap T|\ge h+j-ek,\qquad |A\setminus S|\le ek .
\end{equation}
The time is bounded by
$\sum_j 2^{u_j k+h+3bk}\poly(n)$, of exponent at most $1-2\lambda$.
\end{lemma}

\subsection{The experiment}\label{ssec:masklaw}

We keep a hidden probability for each vertex when drawing the
induced graph. Redrawing with the same probabilities gives us a
statistic for detecting vertices whose initial absence was helpful.

Enumerate the two endpoints of the segment and powers of two $M$
from one through the first exceeding $n^h$. Let $G(R)$ count
simple $h$-vertex paths on the red set $R$ with these endpoints.
Choose independent probabilities $l_v$ for the vertices, with
\[
        \Pr[l_v=r]=\frac{1-p}{1-r},\qquad \Pr[l_v=1]=\frac{p-r}{1-r}.
\]
Conditionally on these probabilities, make vertices red independently
with probabilities $l_v$. Thus the original red indicators are
independent with mean $p$, but we retain their $l_v$'s. If
$G(R)=0$ return failure for this trial. Otherwise draw a uniform
red segment $X$ for now. We identify $X$ with its vertex set
where taking set operations.

With $X$ fixed, force all its vertices red and independently redraw
the other red bits using the same $l_v$. Under this fresh law put
\[
 f(R)=\min(1,M/G(R)),\qquad F=\E_l f(R),\qquad
 t_v=\frac{\E_l[f(R)\ind_{\{v\in R\}}]}{F}\quad(v\notin X).
\]
Here $G(R)\ge1$ because $X$ is red. When $F\ge2^{-bk}$ report
$X$ together with all $v\notin X$ with $l_v=r$ and
$t_v\le r-r^2$. Allow additional vertices with $l_v=r$ only up
to $t_v\le r-r^2/2$. Small $F$ can result in failure.

The law of the red bits off $X$ tilted by density $f/F$ relative
to the independent law has divergence at most $\log(1/F)$
because $f\le1$. It dominates the sum of the marginal divergences
as in Section~\ref{ssec:entropy}. A bit with $l_v=r$ and
$t_v\le r-r^2/2$ contributes at least $r^4/2$ by
\eqref{eq:pinsker}. Thus even $F\ge2^{-bk}/4$ gives at most
$2(bk+2)/r^4$ additions, within our cap for large $k$.

\subsection{Probability of finding the target}\label{ssec:latent}

The probability that the algorithm actually samples a particular
segment is important. We analyze the latent probabilities conditional
only on the segment being red and charge the sampling step explicitly.

Group the full paths by the complementary positions and the two
segment endpoints. In some group the fraction meeting the qualifying
center conditions is at least $2^{-bk}$. Fix that group. Write $Y$
for the set in the complementary positions. All segments with the
fixed endpoints avoiding $Y$ are compatible, because the joining
arcs are fixed. Let their number be $M_Y$ and fix a tried scale
$M_Y\le M\le 2M_Y$. These choices are only for analysis.

For any target segment $X$ in this group the chance that it is red
is $p^h$. Given this event the latent probabilities off $X$ are still
independent with their original law. Fix all $l_v$ off $X\cup Y$
arbitrarily. Analyze the probabilities on $Y$ by deferred decisions
as follows.
\begin{enumerate}
\item Tentatively set all of them to $r$. Then $F\ge(1-r)^k$,
since with no red vertex of $Y$ there are at most $M_Y$ competitors
including $X$, and $f=1$.
\item While some undecided vertex could be changed from $r$ to one
with $F$ still at least $(1-r)$ times the current value, choose
one by a fixed rule. Reveal its latent probability from its original
law, fixing that draw even when it is $r$. Reconsider all remaining
vertices after each reveal.
\item When none qualifies, let $j$ be the number undecided. Ask for
all of these to draw $r$, at conditional probability
$((1-p)/(1-r))^j$.
\end{enumerate}
Revealed draws are unconstrained. Each step costs a factor at most
$1/(1-r)$ in the lower bound on $F$, and there are at most $k$
steps. On the final event $F\ge(1-r)^{2k}\ge2^{-bk}$ for small
$\lambda$ since $r=\lambda^6$. At each last undecided vertex $v$,
setting $l_v=1$ computes precisely the conditional expectation of
$f$ given $v$ red. By the stopping rule this is less than
$(1-r)F$, so $t_v<r(1-r)$ and all $j$ such vertices are reported.

For each realized vector of probabilities off $X$, conditional on
$X$ red, the probability of sampling $X$ in the first red graph is
\[
                        \E_l[1/G(R)]\ge F/M .
\]
Indeed that conditional red graph has exactly the redraw law for
$X$. Average over a uniform target segment of the group and the
deferred histories before the final low outcomes. Some $j$ has
probability at least $1/(k+1)$. Since different sampled $X$ give
disjoint events and there are at least $2^{-bk}M_Y$ target segments,
the actual chance for a trial on this endpoint pair and scale to
report a suitable set for this $j$ is at least
\begin{equation}\label{eq:latent}
                p^h(1-p)^j\,\frac{2^{-2bk}}{2(k+1)} .
\end{equation}
The segment and the $j$ unrevealed vertices all lie on the
corresponding full target path. At most $ek$ of them are outside
$T$, and the segment misses at most $ek$ vertices of $A$.
This proves \eqref{eq:maskhit} for a successful trial.

\subsection{Finite accuracy and list costs}\label{ssec:masktime}

Only estimates of the redraw averages are needed. We give explicit
thresholds to ensure that the vertices used in the probability
bound are reported even with these estimates.

Put $z=2^{-\ceil{bk}}$. Use
$O(z^{-2}r^{-4}\log(2n/\delta_0))$ independent redraws with
a sufficiently large absolute constant. By the bounded variable
estimate the empirical means of $f$ and $f\ind_{\{v\in R\}}$ are
simultaneously accurate to additive error $zr^2/1000$ except with
probability $\delta_0$. Compute the individual $f$ values
to relative accuracy $r^2/1000$ using Section~\ref{sec:sketch}.
Use $r^2/4000$ for the count, clip the ratio at one and round
to a common dyadic grid before summation. A step size below
$r^2/(4000n^h)$ suffices since $f\ge1/n^h$. This avoids a
product of the denominators of the individual observations.

Accept when the resulting estimate of $F$ is at least $3z/4$.
Every accepted case has $F\ge z/2$ and all $F\ge2^{-bk}$ are
accepted under the accuracy bounds. On acceptance both the numerator
and denominator estimates for $t_v$ have additive error below
$r^2 F/200$, since the numerator is at most $F$. Thus the estimated
ratios have error below $r^2/8$. Use the threshold $r-3r^2/4$.
Enforce the stated size cap even on failed estimates. Pointwise
distortion by at most $1/10$ in the initial sampler costs only a
constant factor in \eqref{eq:latent}.

The experiment needs neither $Y$ nor the value of $j$ from the
analysis. For each list index $j$ run $\ceil{2^{u_j k}}\poly(n)$
trials per endpoint pair and scale and put their outputs on that
list. By \eqref{eq:latent} and the slack in \eqref{eq:maskrate}
this suffices for a union bound over all centers. Take all failure
probabilities small enough for a union bound over the capped
computation. Each trial costs at most $2^{h+3bk}\poly(n)$.

For small $\lambda$, by differentiation at zero,
$\log(1/p)\le1+3.1\lambda$ and
$\log(1/(1-p))\le1-2.7\lambda$. In particular the maximum at
$j=k-h$ of $u_j+h/k+3b$ is at most
$1-2.7\lambda+(1+5.8\lambda)h/k+9b\le1-2\lambda$
for large $k$. We record two consequences for the next section,
using $b=o(\lambda\alpha)$ as $\lambda\to0$.
\begin{equation}\label{eq:maskbounds}
 \begin{aligned}
 u_j&\le (h+j)/k-\lambda\alpha/2 &&(j\ge2\alpha k),\\
 u_j&\le (h+j)/k+5\lambda\alpha   &&(j<2\alpha k).
 \end{aligned}
\end{equation}
These estimates complete the proof of Lemma~\ref{lem:mask}.

\section{Three private lists and their common part}\label{sec:lists}

A set recovered at a cost of one bit per vertex may leave no
margin for Proposition~\ref{prop:early}. To obtain a strict saving
we assemble the sets in three groups. We will enumerate pairs
of partially matching descriptions, then leave the three private
choices separate for a matrix product.

\subsection{The output and the parameters}\label{ssec:listgoal}

A list system has a common list of sets $C$ of size $d_0 k$.
For each $C$ there are three lists of sets $D_i$ disjoint from
$C$ of sizes $d_i k$, $i=1,2,3$. Within each list in its context
each vertex set occurs just once. A tuple consists of $C$ and
one choice from each private list, all pairwise disjoint.
Put $\tau=2^{-19}$ and $\smin=0.028$.

\begin{proposition}[List construction]\label{prop:lists}
An algorithm with time exponent strictly below one generates lists for
early handling and polynomially many list systems satisfying
\begin{equation}\label{eq:tuplesizes}
          d_i\ge\smin,\qquad 1-\tau\le d_0+\sum_i d_i\le1 .
\end{equation}
The common list has rate at most $d_0+\tau$, and each conditional
private list rate at most $d_i+\tau$. Call a tuple eligible for a
path if all four sets are contained in the path and each has at
most $\tau k$ original crossings.

With high probability, for every heavy ordered ball either its
center qualifies for early handling or all but $2^{-\nu k}N$ paths
in the ball have an eligible tuple, for some $\nu>0$. The tuple
may depend on the path. Generating the lists does not require
enumerating all tuples.
\end{proposition}

Here are the first parameter choices for the proof. Fix
$\beta=\tau/16$ and take $\lambda$ a sufficiently small negative
power of four. Use $t_1=2/\lambda$ consecutive short intervals
and $\alpha=1/t_1=\lambda/2$. The final number $t$ of intervals
in \eqref{eq:dist} will be a sufficiently large multiple of $t_1$.
Each short interval groups consecutive fine intervals. Excluding
padding, its length is $h_i=\alpha k+O(1)$. Write
\[
        d=32\lambda\alpha,\qquad \zeta=\lambda\alpha,\qquad
                  0<e\le\lambda^6,\qquad \rho K\le ek.
\]
We use $o_\lambda(1)$ for bounds tending to zero as
$\lambda\downarrow0$, uniformly for smaller $e$ and radii, with
rounding errors absorbed by taking $k$ sufficiently large after
fixing the parameters. A bound $o_\lambda(\alpha)$ divided by
$\alpha$ tends to zero in this sense.

\paragraph{How to send a list for early handling.}
Whenever a list of rate $u$ could give overlap with a center at
least $(u+\zeta/4)k$, send the list to Proposition~\ref{prop:early}.
No overlap is evaluated. Round rates up on a fixed mesh of width
less than $\zeta/16$ and use the rounded rate plus $\zeta/8$
as the overlap threshold. Combine polynomially many lists in the
same class. Omit thresholds above one. There are finitely many
classes and in each the gap is at least $\zeta/8$. The estimates
below check the required margin for the cases we send. A center
meeting any of the thresholds is called handled early. It suffices
to analyze centers not handled early, including by lists produced
later in the construction.

\subsection{Representatives of short intervals}\label{ssec:representatives}

Apply Lemma~\ref{lem:mask} for every short interval. Every heavy
center qualifies for $2\mu<b=\lambda^4$ and large $k$, by
\eqref{eq:dist} and the choice of $e$. In the analysis fix the
center's unpadded support $T$. By \eqref{eq:maskhit} and
\eqref{eq:maskbounds}, lists with $j\ge2\alpha k$ provide early
handling on a successful hit since the gap is at least
$\zeta/2-e$. Send the other lists as well, to handle any hit with
overlap at least $h_i+j+10\zeta k$, for which the gap is at least
$5\zeta$. Thus for a remaining center we can select from the
initial lists a set $S_i$ at each interval with
\begin{equation}\label{eq:seed}
 h_i+j-ek\le|S_i\cap T|\le h_i+j+10\zeta k,\qquad j<2\alpha k,
\end{equation}
capturing all but $ek$ of that center interval. The index $j$
may depend on $i$.

Run Corollary~\ref{cor:many} on every small-list entry at crossing
threshold $dk$ with exponent allowance $\zeta$. Send these enlarged
lists for early handling. Their rates are at most
$(h_i+j)/k+6\zeta$. If the corollary applies to a selected $S_i$,
the resulting gap is at least $d/4-6\zeta-e>\zeta/4$ since $d=32\zeta$. Take $e$ small enough
for the corollary. Hence, for a remaining center, at most
$2^{-\nu_2 k}N$ paths of the ball violate any one given crossing
bound, for a fixed $\nu_2>0$. Define $\F$ to be the family in
the ball satisfying \emph{all} $t_1$ bounds for the chosen regions.
For $\mu$ small, $|\F|\ge 2^{-\mu K}N/2$. All order samples below
can hit this family simultaneously for every choice of center and
regions, since there are at most $n^{O(k)}2^{t_1 n}$ such choices.
One can fix the choices from the initial lists and use fresh draws.
No sampler receives the family.

On every small-list entry use Corollary~\ref{cor:orders} at
$z=\zeta$ with crossing limit $d$. Take the vertex set of each
returned inside order and try all deletions of at most $ek$
elements. Above the cost \eqref{eq:maskrate} the rate needed is
\begin{equation}\label{eq:firstexcess}
     2\zeta+O(d\log(2B/d))+H(e)=o_\lambda(\alpha),
                    \qquad B=10/\lambda^{24}.
\end{equation}
For $S_i$ one order comes from some $Q_i\in\F$ by decreasing
$\mu$ after Corollary~\ref{cor:orders} is fixed. Deleting its
vertices off $T$ gives an output
\[
             R_i\subseteq S_i\cap T,\qquad
             |(S_i\cap T)\setminus R_i|\le ek .
\]
It captures all but $2ek$ of the center interval. On any $P\in\F$
it differs from $S_i$ on at most $2ek$ path vertices, counting
also $P$'s vertices off $T$. Each changed membership affects at
most two arcs, so $R_i$ has at most $(d+4e)k$ crossings there.
Keep size classes $ak$ between $h_i+j-2ek$ and $h_i+j+10\zeta k$.
Each list of such representatives has rate at most
$a+o_\lambda(\alpha)$ by \eqref{eq:maskbounds} and
\eqref{eq:firstexcess}. Each representative has size at most
$(3+o_\lambda(1))\alpha k$. Here $a$ denotes just the normalized
size of a representative.

\subsection{Charging only for the new vertices}\label{ssec:insert}

A direct product of representative lists would pay again for vertices
already covered. We control this cost for each possible prefix by
sampling from the list to be appended.

Suppose a list of sets $R$ of size $ak$ has cardinality at most
$P(n)2^{(a+E)k}$. For a current union $U$ group appendages by
$xk=|U\cap R|$. If $x\ge\zeta$, discard the group when its size
exceeds
\begin{equation}\label{eq:insert}
                     P(n)2^{(a+E-x+\zeta)k}.
\end{equation}
For each such $x$ send independent uniform samples of the original
appendage list, of rate $x-\zeta/2$, for early handling at
guaranteed overlap $x$. These samples are shared by all prefixes.
A discarded group has fraction greater than $2^{(-x+\zeta)k}$,
so with polynomial amplification all discarded groups are hit for
every one of the at most $2^n$ possible prefixes $U$ by a union
bound. If $U\subseteq T$, a sampled member of this group meets $T$
in at least $xk$ vertices. Thus a needed insertion is retained for
any remaining center. For $x<\zeta$ keep the whole group, which
already fits \eqref{eq:insert}.

A retained group increases the rate by at most $a-x+E+\zeta$,
the newly added size fraction plus the excess $E+\zeta$.
Implement the grouping by scanning the appendage list per prefix
and size class. It is crucial here that the early samples use
the same original appendage list for all prefixes.

\subsection{Dividing the representatives into three groups}\label{ssec:private}

We need a linear number of vertices unique to each group so that
the matrix multiplication can save a fixed exponent on all three
sides. A random partition proves the existence of a suitable
grouping, and there are only constantly many to try.

For an unhandled center the needed representatives $R_i\subseteq T$
have total size at most $(3+o_\lambda(1))k$ and cover all but
$2t_1 ek$ vertices of $T$. On every $P\in\F$ their crossing counts
sum to at most $d' k$, where $d'=t_1(d+4e)=o_\lambda(1)$.
Assign indices independently and uniformly to three groups.
A covered vertex of multiplicity $l$ is private to a specified
group with probability $3^{-l}$. The mean multiplicity among
covered vertices is at most $3+o_\lambda(1)$, so by convexity
the expected private size per group exceeds $0.03k$ for small
$\lambda$.

Changing one index affects at most $4\alpha k$ vertices. Reveal
the assignments one at a time and take successive differences of
the conditional expectation of the private size. Each difference
is conditionally centered with conditional range length at most
$4\alpha k$, by coupling all unrevealed assignments identically.
The sum of squared lengths is at most $16\alpha k^2$. Thus the
probability of falling below $0.029k$ is at most
$\exp(-2(0.001)^2/(16\alpha))$ per group by
Section~\ref{ssec:entropy}. The sum is below one for small $\lambda$.
Try every one of the $3^{t_1}$ assignments.

Form unions within each group by \eqref{eq:insert}. Enumerate size
and overlap counts at each step, a polynomial number of profiles
because $t_1$ is fixed. Deduplicate unions by set. Limit all prefixes
to size $0.97k$, since each desired union $U_i$, $i=1,2,3$, misses
the other two private portions and has size at most $0.96k$.
Each resulting list has rate at most its normalized set size plus
$t_1(o_\lambda(\alpha)+\zeta)=o_\lambda(1)$ in excess. A scan adds
at most $4\alpha+o_\lambda(\alpha)$ to the prefix exponent. These
costs fit below $0.98$ for small $\lambda$.

\subsection{Rows describing the overlaps}\label{ssec:rows}

We know an inside order on each of the three unions, possibly
from three different paths. We explain how to make the three
descriptions agree for \emph{each} path of $\F$ by allowing a
small number of deletions.

For a desired $P\in\F$ restrict the three unions to $V(P)$.
Write $A$ for the triple intersection, $X_{ij}=X_{ji}$ for
membership in exactly groups $i,j$, and $D_i$ for membership in
$i$ alone. The common set is $C=A\cup X_{12}\cup X_{13}\cup X_{23}$.
Let $v,x_{ij},d_0,d_i$ denote the sizes of $A,X_{ij},C,D_i$ divided
by $k$. Restrict to \eqref{eq:tuplesizes}. These sizes are legitimate
since $d_i\ge0.029-e$ and at most $(1+2t_1)ek$ vertices of $P$
are missed. Each of the four final sets has at most $d' k$ crossings
on $P$, since an arc on which any Boolean function of memberships
changes must change at least one of them. Take $\lambda$ small
enough for $d'<\tau$ and $(1+2t_1)e<\tau$.

For each group $i$, with $j,h$ the other two, generate rows
$(A,X_{ij},X_{ih},D_i)$. A row is a quadruple of disjoint sets.
The shared fields have the following incidence pattern.
\[
\begin{array}{c@{\qquad}cccc@{\qquad}c}
   &\multicolumn{4}{c}{\text{shared fields}}&\text{private field}\\
 \text{side }1&A&X_{12}&X_{13}&        &D_1\\
 \text{side }2&A&X_{12}&      &X_{23}  &D_2\\
 \text{side }3&A&      &X_{13}&X_{23}  &D_3
\end{array}
\]

On each union in the list of side $i$ run
Corollary~\ref{cor:orders} with $z=\lambda$, $B=1$ and crossing
limit $d'$. On each inside order enumerate two membership masks,
one per other group, with at most $d' k$ changes each within the
strands, as after \eqref{eq:orders}. Discard orders omitting more
than $ek$ of the input union. On missing vertices complete the
two bits arbitrarily. This labels the union by its four fields.
Finally try deleting any at most $ek$ vertices and deduplicate by
the four fields.

For a needed $U_i$ there is an order from some $Q_i\in\F$ by
decreasing $\mu$ after the order parameters are fixed. Each other
union has at most $d' k$ crossings there. Hence the enumeration
recovers its membership on $U_i\cap V(Q_i)$ and can complete
all the missing memberships because $U_i\subseteq T$. For every
$P\in\F$ delete precisely $U_i\setminus V(P)$. This produces the
desired rows on all three sides, agreeing exactly even when the
orders came from different $Q_i$.

Stratify by the seven sizes. Each row on side $i$ has total size
$a_i k$ where $a_i=v+x_{ij}+x_{ih}+d_i$. Above the previous
excess, the rate cost relative to this size is at most
\[
  2\lambda+O(d'\log(2/d'))+2(d'+H(d'))+2e+H(e)+e=o_\lambda(1).
\]
Here $2e$ pays for completing the labels and the last $e$ for
size lost to deletion. Thus the row rate is at most $a_i+\beta$
and generation fits below exponent $0.98$ for small $\lambda$.

\subsection{From matching pairs to conditional lists}\label{ssec:pairs}

Two matching rows specify all four shared fields. This is the reason
for using three groups. We bound the number of matching pairs
before forming the lists of private choices. All frequency caps
can include the polynomial factor of the corresponding list bound.
If the rate bound for a discarded list would be negative, the cap
can then never be exceeded.

For each $i,j$ the fields shared by their rows are $A,X_{ij}$ of
total size $rk=(v+x_{ij})k$. If a value of these fields occurs
in more than $2^{(a_i-r+2\beta)k}$ rows on side $i$, up to the
indicated polynomial, send its union for early handling and discard
those rows. The list of such unions has rate at most $r-\beta$
by division. Apply this test on each side for every pair.
A discarded desired row would give early handling, since its
pieces are all in $T$.

Join rows $i,j$ on equality of their two shared fields, allowing
other overlaps for now. Sorting and scanning takes polynomial work
per input and output row. The rate of pairs is at most
\[
       a_i+a_j-r+3\beta=d_0+d_i+d_j+3\beta\le1-\smin+3\beta .
\]
Each pair determines the entire shared key
$K'=(A,X_{12},X_{13},X_{23})$. Keep keys with disjoint shared
pieces and at least one matching row on every side. Write $n_i(K')$
for the number of remaining rows agreeing with its three fields
on side $i$, available by lookup. A row is counted even if its
private piece meets the fourth field. Each pair of matching rows
determines just one key. Thus for every $i\ne j$,
\begin{equation}\label{eq:pairs}
          \sum_{K'} n_i(K')n_j(K')
              \le 2^{(d_0+d_i+d_j+3\beta)k}\poly(n).
\end{equation}

\paragraph{Few matches on some side.}
If $n_i(K')<2^{(d_i-4\beta)k}$ on any side, enumerate all triples
at this key. By \eqref{eq:pairs} on the other two sides the total
rate of such triples is at most $d_0+\sum_i d_i-\beta$. Send the
unions with all seven pieces disjoint to early handling.
Their size is $(d_0+\sum_i d_i)k$.

\paragraph{Many matches on every side.}
For all other keys, divide \eqref{eq:pairs} by the two lower
bounds. The number of these keys has rate at most $d_0+11\beta$.
Dividing by just the lower bound on $n_j(K')$ shows that the sum
of their $n_i(K')$ has rate at most $d_0+d_i+7\beta$. Hence we can
retrieve the matching private sets separately for each side in
time exponent at most $1-2\smin+7\beta$.

Group these keys by the \emph{union} $C$ of their fields. Combine
the private lists per side within each context $C$, discard private
sets meeting $C$ and deduplicate. If a resulting list on side $i$
exceeds $2^{(d_i+8\beta)k}$ entries, with the same polynomial
convention, send $C$ for early handling and discard the context.
The preceding sum bound gives rate at most $d_0-\beta$ for these
discarded sets. All frequency and small-match cases thus give a
gap at least $\beta>\zeta/4$. The common and conditional lists
remaining have excesses at most $11\beta,8\beta<\tau$ respectively.
They are unique by vertex set within context. Using the three
lists independently can introduce new triples. In the next section
we test disjointness and count the resulting union.

Every required description therefore either gives an early overlap
or is retained. The paths lost in forming $\F$ have total at most
$t_1 2^{-\nu_2 k}N$ for each remaining center. This proves
Proposition~\ref{prop:lists}.

\section{Counting the tuples by matrix multiplication}\label{sec:triangle}

The lists of Proposition~\ref{prop:lists} may describe the same
path many times. We will count occurrences with all their multiplicities
and then correct the multiplicity on a sampled path. Within a
single count we reduce interactions between the three private
choices to pairwise tables. We give explicit rates for this part
to distinguish its saving from the one for the full algorithm.

\subsection{The union and its coverage}\label{ssec:tuplecoverage}

Write $V_0=C$, $V_i=D_i$ for $1\le i\le3$ and put $V_4=\{*\}$.
The number of unlisted vertices of a path is
$e=k-\sum_{i=0}^3 |V_i|\in[0,\tau k]$, now an integer. In the
closed graph the root has both arcs to each original vertex.
For a disjoint tuple require containment of all listed sets and
at most $8\tau k$ crossings of each of the four regions on the
\emph{closed} cycle. Use Lemma~\ref{lem:internalprediction} for
each individual region with generation, list and signed calculation
budgets at most $\tau$ and a sufficiently small internal exception
threshold. A tuple and one graph per listed region constitute
a test, imposing the relaxed conditions and the four exception
bounds. Let $\V$ be the union of all tests in all systems.

\begin{proposition}\label{prop:triangle}
With high probability the number of paths admitting an eligible
tuple but missed by $\V$ is at most $2^{-\nu k}N$ in every ordered
ball for some fixed $\nu>0$. Membership in $\V$ has exponent at
most $4H(8\tau)+4\tau$. We can estimate $|\V|$ to error $\epsilon N/5$
with small constant failure probability at time exponent below
$0.9998$.
\end{proposition}

For coverage the same sharing of weight as in Lemma~\ref{lem:soft}
works over the implicit set of tuples. By the cutoff there are
at most $2^{4k}$ disjoint tuples. For each such tuple $J$ with
original crossing counts $c_i(P)$ put
\[
 z_J(P)=\ind_{\{\bigcup_{i=0}^3V_i\subseteq V(P)\}}
          2^{-A\sum_{i=0}^3 c_i(P)},\qquad
 w_J(P)=z_J(P)\bigg/\sum_{J'}z_{J'}(P),
\]
with zero weights at zero denominators. Take $A\tau>6$. With an
eligible tuple the denominator is at least $2^{-4A\tau k}$.
Any tuple failing a relaxed crossing bound has at least
$8\tau k-2\ge7\tau k$ original crossings at one region, so all
such tuples together carry less than half the normalized mass.

For each of the four regions of $J$, replacing $r$ internal arcs
of that region fixes the numerator by disjointness. Each denominator
summand changes by a factor at most $2^{4Ar}$ in either direction.
Use Lemma~\ref{lem:internalprediction} with constant $4A$ on every
individual region, simultaneously for all incident tuple weights.
This requires only polynomial amplification and no enumeration of
tuples. Summing missed weights over the four regions and all tuples
gives at most $4\cdot2^{-\nu_0 k}N$ per ball for a common $\nu_0>0$,
since $\sum_{P,J}w_J(P)\le N$. Every missed path having an eligible
tuple contributes at least half. This proves the coverage assertion.
Graph generation fits within exponent $1-2\smin+3\tau$, since the
common list together with any one private list has rate at most
$1-2\smin+2\tau$.

\subsection{Removing the unlisted positions}\label{ssec:outsidecolors}

An occurrence is a passing path together with its test. We first
fix a system and size setting, keeping all multiplicities. To make
the few positions outside the listed regions inexpensive, give them
distinct colors and use inclusion-exclusion. This is a use of
color-coding \cite{ayz} only on the unlisted vertices of a path.

For $e>0$ independently select each host vertex with probability
$p_e=e/k$ and give selected vertices independent uniform colors from
$[e]$. Require listed vertices unselected and all other path vertices
selected with distinct colors. A given occurrence survives with
probability
\begin{equation}\label{eq:outerprob}
 u_e=(1-p_e)^{k-e}p_e^e e!/e^e,\qquad
                  u_e^{-1}\le2^{[H(\tau)+2\tau]k}.
\end{equation}
Indeed the selection part has inverse $2^{kH(e/k)}$ and
$\ln(e!)\ge\int_1^e\ln x\,dx\ge e\ln e-e$.
For $e=0$ select nothing and put $u_e=1$.

We compute the exact number $W$ of surviving occurrences in the
setting. Sum over $A'\subseteq[e]$ with sign $(-1)^{e-|A'|}$.
For unselected vertices or root endpoints $x,y$ let $L_{xy}(z)$
count walks from $x$ to $y$ with a positive number of interior
visits, all to vertices of allowed colors in $A'$, weighting by
$z$ per visit and truncating beyond degree $e$. Ordinary walk
propagation by length gives these polynomials in polynomial time
independently of list entries. The compressed cycle spans the listed
vertices and root. Keep direct internal arcs of each listed region
in its internal graph calculation. All other compressed arcs are
called port arcs. From $x\in V_i$ to $y\in V_j$ they have weights
\begin{equation}\label{eq:portweights}
             M^{ij}_{xy}=\ind_{\{i\ne j\}}\ind_{\{x\to y\}}
                                           +L_{xy}(z).
\end{equation}
Indirect returns to the same region are port arcs, even when a
direct internal arc is available. The sum of incoming and outgoing
port incidences of a region equals its closed crossing count.
Internal exceptions use only direct internal arcs.

Take the coefficient of $z^e$ in the single-cycle count and sum
with the indicated signs. For a fixed expansion of the walks the
sum over all supersets of its used colors is zero unless every
color is used, by the binomial theorem. Surviving expansions have
$e$ interior visits using all colors. Hence the interior vertices
are distinct even across port arcs, and are disjoint from all
listed vertices. Compression and expansion are inverse on these
paths. An indirect loop cannot belong to a spanning single cycle
of order above one. The argument permits arbitrary original arc
deletions, including root restrictions, with original tests held
fixed.

\subsection{Unary and pairwise factors}\label{ssec:pairfactors}

We use the cancellation of Section~\ref{ssec:cancel} on the compressed
cycle over the truncated polynomial ring. The algebraic arc marks
are separate from the random vertex colors. The issue here is that
the sign of a global permutation must be included without introducing
a dependence on all three private choices at once.

Fix a profile specifying the number of port arcs and their
algebraically marked number for every \emph{ordered} region pair
among $0,\ldots,4$, including self-pairs. There are polynomially
many profiles. Check balance, crossing limits and root conditions.
Use the following factors.
\begin{itemize}
\item For each listed region choose its list entry, its proposed
graph, the subsets of incoming and outgoing port incidences, and
the partner region and algebraic mark for each such incidence.
Check the profile and require all its vertices unselected by the
coloring. Use Lemma~\ref{lem:internal} for the signed internal sum
with the remaining degrees, required marks and exception limit.
All listed vertices must be used. At vertices with ports the
residual internal odd symbols are prescribed by the incidences.
Keep these symbols in vertex order with incoming before outgoing.
Completed internal marked pairs at one vertex are adjacent and
even. The root has a fixed-size choice and cannot carry an
algebraic mark.
\item For each ordered pair with specified tail and head sets
$U,V$ for these port arcs and marked subsets $I,J$ of equal
size, use
\[
        \det M^{ij}[I,J]\ \per M^{ij}[U\setminus I,V\setminus J]
\]
times the sign for sorting the marked pairs of the order-preserving
assignment into the table's symbol order. Use the used-column
recurrence in Lemma~\ref{lem:internal}. A self-pair gives a unary
factor.
\item Impose disjointness by pairwise tests. There is no need to
specify a global interleaving of walks.
\end{itemize}

Fix an order of the internal and port tables. Each emits its odd
symbols in region order, then vertex and incidence order.
Transpose the table-region cells as in \eqref{eq:transpose}.
Their parities are determined by the profile. For a port table
they follow from the marked arc counts. For an internal table
the residual parity is that of its region's marked port incidences,
since completed vertices have even total parity. This gives
a global sign. Within one region its own incidence data determine
all remaining symbols and their table order, so the sign putting
them in final vertex order is unary. A completed internal block
without ports is even and already sorted. These are exactly the
cancellation signs. A single profile need not cancel extra cycles
by itself. The sum over profiles includes both markings under
the same tests and does cancel them.

Fix the common choice with its incidence data and the root data.
Absorb all factors involving only one private region into unary
factors. Multiply opposite directed port tables for each private
pair and impose disjointness. Up to a global scalar, the remaining
sum is
\begin{equation}\label{eq:triangle}
                 \sum_{i,j,l} a_i b_j c_l\, L_{ij} R_{jl} S_{li}.
\end{equation}
The three indices range over the three independent private choices
including their incidence data. Absorb unary factors into rows,
multiply the first two matrices and pair the result with the
transpose of the third. This computes the sum.

\subsection{Multiplicity and estimation}\label{ssec:multiplicity}

A surviving occurrence may have been sampled from just one of many
description systems. The correction must count all its descriptions
in the original union before random coloring.

Given a path $P$, compute its total multiplicity $m(P)$ in $\V$
over all systems, sizes, tuples and graph choices. Enumerate the
binary strings on its positions of at most $8\tau k$ changes for
each region. Every listed region of a passing test is exactly the
set of vertices in the one positions of one such string, by
containment. Look up the common set, then the private sets in
its context, and try their graphs. Check all requirements including
closed crossings. Use the fixed order of the four regions. Since
list entries are unique by vertex set within context, each test
is counted once, retaining graph indices even if graphs repeat.
There are only polynomially many settings. By \eqref{eq:binom}
the maximum multiplicity and membership time both have exponent
at most
\begin{equation}\label{eq:multiplicity}
                           4H(8\tau)+4\tau .
\end{equation}

For $W>0$ sample a uniform surviving occurrence projected to its
path by successively forcing successors from the root, using exact
counts under deletion of other outgoing arcs. Each next choice
partitions the remaining occurrences. After polynomially many
count calls we know the path, without ever needing to identify
the particular test. Return zero if $W=0$. Otherwise return
\begin{equation}\label{eq:tupleestimate}
                              \frac{W}{u_e m(P)} .
\end{equation}
For a fixed coloring the conditional mean is the sum of
$1/(u_e m(P))$ over its surviving occurrences in the setting.
Each occurrence survives with its own $u_e$, and the $1/m(P)$
contributions of each path sum to one over all settings.
Thus the means sum to $|\V|$.

Each sample is at most $N$ times the maximum multiplicity times
$1/u_e$. By bounding the second moment by the square of this
quantity and applying Chebyshev, for error $\epsilon N/5$ and small
constant failure probability we may take trial exponent
\begin{equation}\label{eq:trianglereps}
                     8H(8\tau)+2H(\tau)+12\tau .
\end{equation}
Polynomial factors suffice for $\epsilon^{-2}$ and for sharing the error
and failure budgets over polynomially many settings. The estimate
does not require $N$.

\subsection{The cost of the product}\label{ssec:strassen}

We include the matrix multiplication identity and the numerical
margins so that the improvement can be checked without assuming
any particular published value of the matrix multiplication
exponent.

Strassen's identity \cite{strassen} multiplies two square matrices
of order $2^h$ in $O(7^h)$ ring operations. For blocks
$\left(\begin{smallmatrix}a&b\\ c&d\end{smallmatrix}\right)$ and
$\left(\begin{smallmatrix}e&f\\ g&h'\end{smallmatrix}\right)$
compute
\begin{align*}
 P_1&=(a+d)(e+h'),& P_2&=(c+d)e,& P_3&=a(f-h'),\\
 P_4&=d(g-e),&P_5&=(a+b)h',&P_6&=(c-a)(e+f),\\
 P_7&=(b-d)(g+h').
\end{align*}
Direct expansion gives the product
\[
 \begin{pmatrix}
  P_1+P_4-P_5+P_7&P_3+P_5\\
  P_2+P_4&P_1-P_2+P_3+P_6
 \end{pmatrix}.
\]
Recursion uses seven half-size products and $O(4^h)$ additions
per instance. This proves the bound, also for the ring here.

In a listed region, choosing the two subsets of at most $8\tau k$
port incidences per direction and their labels from at most ten
possibilities costs at most $2H(8\tau)+54\tau$ in the exponent,
since $16\log 10<54$. Include the graph and list excesses by
putting $f=2H(8\tau)+56\tau$. Each private dimension in
\eqref{eq:triangle} is at most $2^{(d_i+f)k}\poly(n)$.
Let $d_{\min}=\min_i d_i$ and partition the indices into blocks
of side $2^{d_{\min}k}$, padding final blocks with zeros. Apply
the seven-product identity to each triple of blocks. The exponent
is at most
\[
           \sum_{i=1}^3 d_i-(3-\log 7)d_{\min}+3f .
\]
The largest pair of dimensions omits at least $d_{\min}$ from
the sum of sizes, so materializing the unary and pair tables fits
as well, allowing the separate local costs below.

Add $d_0+f$ for the common choice and at most $\tau$ for the color
subsets. Allow another $9\tau$ for the signed calculation and the
port recurrence, whose respective exponents are at most $\tau$
and $8\tau$ since each ordered pair matches at most $8\tau k$
incidences for large $k$. The membership calculation is additive
and fits by \eqref{eq:multiplicity}. Including
\eqref{eq:trianglereps} and using \eqref{eq:tuplesizes} gives
\begin{equation}\label{eq:lastcost}
       1-(3-\log 7)\smin
                   +16H(8\tau)+2H(\tau)+246\tau
                         <0.9998 .
\end{equation}
Indeed $7^{100}<2^{281}$, and for $\tau=2^{-19}$ the positive
overhead is at most $(16\cdot8\cdot18+2\cdot21+246)/2^{19}<
0.005$ by $H(x)\le x(\log(1/x)+2)$.

The ring arithmetic may again be modular with signed reconstruction.
Expansion into choices of walks, profiles, signs and lists bounds
the bit lengths of the final counts under all restrictions by a
polynomial. The identity above uses only addition, subtraction and
multiplication. This proves Proposition~\ref{prop:triangle}.

\section{Assembly of the classical algorithm}\label{sec:assembly}

We now specify the order in which the procedures are run, the
dependencies of their constants and the accuracy budgets. In
particular, we use fresh randomness for the three estimates after
the discovery of the lists.

\subsection{Three disjoint contributions}\label{ssec:algorithm}

Generate the lists of Proposition~\ref{prop:lists}, retaining
all the classes sent for early handling. Construct the actual
tests of Proposition~\ref{prop:early} on these classes, giving
$\U$. With fresh internal predictions on the list systems construct
the implicit union $\V$ of Proposition~\ref{prop:triangle}. Fix
all the resulting lists. Use three estimates as follows.
\begin{enumerate}
\item Estimate $|\V|$ by \eqref{eq:tupleestimate} to additive
error $\epsilon N/5$.
\item Estimate $|\U\setminus\V|$ to additive error $\epsilon|\U|/5$ by
Proposition~\ref{prop:early}, testing the accepted paths for
membership in $\V$.
\item Estimate $|\Res|$ outside both unions to additive error
$\epsilon N/5$ by \eqref{eq:residual} with fresh random cuts and colors.
\end{enumerate}
Return their sum. The estimates use the same fixed definitions
of the unions, including all restrictions used to form their tests.

To justify the last step consider a heavy ball. If its center
qualifies for early handling, Proposition~\ref{prop:early} bounds
the missed mass in the ball. Otherwise Proposition~\ref{prop:lists}
bounds the mass without eligible tuples, and
Proposition~\ref{prop:triangle} bounds the missed mass among the
eligible paths. This proves \eqref{eq:cover} with a common
$\nu>0$, decreasing it to absorb the finite sum of exponentially
small losses and the change from $k$ to $K=k+O(1)$. No heavy ball
or center is identified by the algorithm.

\subsection{Fixing constants and exponents}\label{ssec:ledger}

We give the order of choices to address the interaction between
the number of intervals, the sizes of enlarged regions and the
probabilities required of the predictions. A single fixed choice
suffices for all inputs.

\paragraph{List rates.}
Set $\tau=2^{-19}$ and $\beta=\tau/16$, and fix $\lambda$ small
enough for Section~\ref{sec:lists}, including $\zeta=\lambda^2/2<\beta$.
In particular, dividing the excess in \eqref{eq:firstexcess} by
$\alpha$ gives
\[
  O\left(\lambda+\lambda\log(1/\lambda)
                   +H(\lambda^6)/\alpha\right)=o_\lambda(1).
\]
Thus merging $t_1=1/\alpha$ lists has vanishing excess as well.
The second use of \eqref{eq:orders} has $B=1$ and
$d'\le32\lambda+8\lambda^5$, so the full excess on the rows
can be made less than $\beta$. These bounds hold for all smaller
$e\le\lambda^6$ used in Section~\ref{sec:lists}. Fix the mesh of
early classes now. The margins before rounding are at least
$\zeta/2-e$ for the large $j$ lists, $5\zeta$ for excess initial
overlap, $d/4-6\zeta-e$ for enlargements, $\zeta/2$ for the
insertion rule and $\beta$ for the matching and frequency tests.
All exceed $\zeta/4$.

\paragraph{Region sizes and port costs.}
Include the preliminary enlargement of Corollary~\ref{cor:many}
in the initial size bounds. In each early class the gap is
$g=\zeta/8$. Use the levels of Lemma~\ref{lem:grow}. At each
level first fix $d_i$ from the current size bound. Then choose
$L_j$ and the miss limits, using Lemma~\ref{lem:excursions} to
bound the new sizes. Only now set $d_i'$ for the added vertices.
Equation~\eqref{eq:thinning} requires no relationship between the
number of missed excursions and $d_i'$. The gap alone bounds the number
of levels.

\paragraph{Internal graphs and intervals.}
For these sizes fix internal exception limits from
\eqref{eq:exceptions} within each required budget. This fixes the
target miss fractions for the internal predictions. The weight
exponents in Lemma~\ref{lem:soft} and Proposition~\ref{prop:triangle}
are fixed as well. Choose $\ell_{\min}$ and then $\Lambda$ as in
Section~\ref{ssec:repeat}. This fixes $\omega$ in \eqref{eq:omega}
and a total set size at most $2ak/\omega$ independently of $t$.
Hence the wire bound of Lemma~\ref{lem:internal} is a fixed multiple
of $k$ and the maximum incident count is $O(k/t+1)$. The search
exponent $O(\log(2Bt)/t)$ tends to zero as well. Take a common
sufficiently large even multiple $t$ of $t_1$.

Choose $e,\rho$ sufficiently small for all radius and support
requirements, including $\rho K\le ek$. Then choose $\mu$ small
enough for every mass requirement, including both rounds of
\eqref{eq:orders}. For example the common family in
Section~\ref{ssec:representatives} loses at most
$t_1 2^{-\nu_2 k}N$ from a ball of size at least $2^{-\mu K}N$.
Taking $\mu$ below half of $\nu_2$ and half of the two order
threshold exponents suffices for these uses at large $k$. Fix
the common positive missed-mass exponent $\nu$ for \eqref{eq:cover}.

\paragraph{Final saving.}
For clarity the principal exponents outside the residual calculation
are collected in Table~\ref{tab:cost}. The early costs include the
growth and the use of the union sampler. The calls to the membership
test of $\V$ are additive. The scan for an early class has exponent
at most $1-g/256$.
\begin{table}[htbp]
\centering
\caption{Classical time exponents before the residual estimate.}\label{tab:cost}
\small
\begin{tabular}{@{}ll@{}}
 \toprule
 Procedure & Upper bound\\
 \midrule
 Initial lists, including redraws & $1-2\lambda$\\
 Enlargements and first inside orders & $(3+o_\lambda(1))\alpha$\\
 Merging prefixes and producing rows & $0.97+4\alpha+o_\lambda(1)$\\
 Matching pairs & $1-\smin+3\beta$\\
 Triples with few matches & $1-\beta$\\
 Common and conditional lists & $1-2\smin+7\beta$\\
 Processing one early class & $1-g/256$\\
 Counting the tuple union, including trials & $0.9998$\\
 \bottomrule
\end{tabular}
\end{table}

Set $r=\rho/16$, $\gamma=r/32$, $m=\ceil{32\ln(8t)}$ and
$\xi=\min(\mu,\nu)/(4m)$ as in Section~\ref{ssec:residual}.
Take any positive dyadic
\[
 p<\min\{\gamma/(64\log(4/\gamma)),\ \zeta/4096,\ \xi/(16\gamma),\
                       (1-H(r))/4,\ 10^{-3}\}.
\]
Both membership bounds fit exponent $1-p$. In particular
$g/256=\zeta/2048>\zeta/4096$. Proposition~\ref{prop:residual} and
Table~\ref{tab:cost} now allow the common exponent $1-\kappa$
with
\begin{equation}\label{eq:kappa}
           \kappa=pr/16,\qquad 0<c\le2-2^{1-\kappa}.
\end{equation}
The value $0.9998$ in \eqref{eq:lastcost} pertains to one part
of the algorithm. It does not give the overall saving.

Finally choose the cutoff $c_0$ in Section~\ref{ssec:balls}.
Where a rate $w<2$ bounds a list by $C n^D 2^{wk}$, it suffices
to have $c_0D<1$ for large $k$ to ensure the coarse $2^{4k}$
bound. Take the minimum over the finitely many requirements.
The larger-$n$ fallback is polynomial with fixed degree.
Choose the large-$k$ cutoff last. All strict inequalities allow
rational constants with slack. Exponential trial counts can be
rounded up, for example using $p^{-h}(1-p)^{-j}$ for the two
nontrivial factors of \eqref{eq:maskrate} with its local $p$.
Fixed entropy and logarithm bounds can be rounded outward as
in Appendix~\ref{sec:schedule}.

\subsection{Randomness, accuracy and bit cost}\label{ssec:errors}

We finish by accounting for adaptive calls and numerical errors.
These details matter because candidate sets can be much more
numerous than the samples used to estimate a final contribution.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:classical}]
Each discovery uses fresh randomness given earlier lists.
Simultaneous assertions are over prescribed collections or are
conditional on earlier lists already made. A current family in
a repeated-trial argument can be chosen in the analysis after
earlier trials and before fresh draws. In particular no adaptive
target family or required order is supplied to a sampler.
Polynomial amplification and union bounds make total discovery
failure below $1/20$. Every list has a worst-case cap. For the
other random subroutines the logarithm of the number of capped
calls is polynomial in the input and precision parameters, so
the coupling in Section~\ref{ssec:sampling} can charge all failed
count estimates and rational draws at most $1/20$ total probability.
This requires only polynomial extra factors.

Conditional on the fixed lists use fresh trials in each of the
three estimates, reserving failure probability at most $1/20$
for each, including the caps in Proposition~\ref{prop:early}.
The prescribed count and sampling accuracies leave slack for
arithmetic. All observations using approximate counts in the
final estimates are nonnegative. Round each nonzero observation
to further relative error at most $\epsilon/1000$ before adding it.
Cumulative tables of exponentially many sizes can likewise be
made by rounding the individual estimates to a common dyadic
grid before summation. Where the required input tolerance is
$\epsilon/10^4$, use $\epsilon/10^5$ each for the counter and for relative
rounding error, keeping zeros exact. The count, weight and probability bounds
give a polynomial range of binary exponents for these observations.
Indeed the unrestricted counts are at most $n^k$, all lists have
at most $2^{\poly(n)}$ entries, and all nonzero counts used in
ratios are integers or accurate estimates of positive integers.
The sketch averages have polynomial bit lengths by expansion and
can initially be kept with common integer denominators per branch.
The exact Gram calculations have the separate bit costs given in
Sections~\ref{sec:signs}--\ref{sec:regions}. For the discovery
thresholds use the internal precision stipulated there, independently
of $\epsilon$.

With probability at least $2/3$ the three errors and all precision
losses therefore total less than $\epsilon N$. When $N=0$ every full-path
sketch vanishes identically and all exact passing counts are zero.
Use zero output on an abort. Repeat the whole algorithm independently
and take a median of $O(\log(2/\delta))$ answers to obtain failure
probability at most $\delta$. Together with \eqref{eq:kappa} this
proves the theorem.
\end{proof}

\clearpage
\section{A larger classical saving}\label{sec:rate}

We now sharpen the classical algorithm of Sections~\ref{sec:separation}--\ref{sec:assembly}.
The qualitative construction there and its choice of constants
in Appendix~\ref{sec:saving} remain useful as a point of comparison.
The following theorem concerns the original unweighted path problem.

\begin{theorem}\label{thm:sharper}
For simple directed or undirected graphs the relative approximation
of Theorem~\ref{thm:classical} can be obtained in randomized classical
bit time
\[
  (2-2^{-72})^k\poly(n,1/\epsilon,\log(2/\delta)),
\]
with exact zero for $N=0$.
\end{theorem}

Three changes account for the saving. First, both color pools now
extend over the whole path. The squared distance between two bias
vectors controls simultaneous survival. Second, we separate the
coarse information needed to find a region from the fine information
needed to predict its internal arcs. A region can now be counted
directly by including the outside vectors in a formula for the
compressed walks. Third, when we build a representative in stages,
a large final set forces a decrease in the number of boundary
crossings we still need to handle. At the join we use this tradeoff
and keep the entire shared part of the three descriptions.

We use the conventions of Sections~\ref{ssec:entropy},
\ref{ssec:sampling} and \ref{ssec:balls}. All constants in
Sections~\ref{sec:rate}--\ref{sec:rate-check} are local to this sharper
analysis. Rates are binary logarithms per $k$, with polynomial
factors suppressed. Discovery lists are independent of the requested
accuracy and confidence. We may assume $\log n\le c_0 k$ for any
sufficiently small fixed $0<c_0\le1$ and $k$ sufficiently large after
fixing all constants, using the unrestricted counter otherwise.
Thus a factor polynomial in $k,\log n$ costs $o(1)$ in rate.
We carry polynomial factors in $n$ explicitly in the rate convention,
choosing $c_0$ last when absorbing any such factor in a strict
inequality. We use $H_2$ for the binary entropy of
Section~\ref{ssec:entropy} to distinguish it from an overlap gap $H$.

\subsection{Two scales of cuts}\label{ssec:rate-groups}

Grouping by all the cuts used in prediction would produce too many
groups. We use a short list of coarse cuts for this purpose and a
separate list of fine cuts for transmitting information in the proof
of prediction. Fix the following parameters, taking decimal constants
as exact rationals.
\begin{equation}\label{eq:rate-constants}
\begin{aligned}
 n_0&=396,&m&=18,&\alpha&=1/n_0,& a&=\alpha/m,\\
 M&=n_0m\,2^{96},&t&=M\,2^{2^{400}},&
 g&=11\cdot2^{-27},&\Delta&=g/256,\\
 r&=34\cdot2^{-39},&\xi&=96\cdot2^{-78},&
 e&=8r,& e_s&=2.1r,\\
 \mu=\nu&=g/2^{16},&\nu_g&=g/2048,&
 \nu_{\rm pre}&=g/512,&\nu_o&=g/4,\\
 \nu_E&=163g/512,&\eta_o&=2^{-28},&z_o&=2^{-17}.
\end{aligned}
\end{equation}
Use the padding of Section~\ref{ssec:balls} to $k\le K<k+t$,
a multiple of $t$. Group the $t$ equal consecutive fine intervals into
$M$ equal consecutive intervals called atoms. In
Section~\ref{sec:rate-growth} we try all permutations of the atoms.
A permutation divides them into $n_0$ groups called macros, each with
$m$ successive parts called micros. A micro contains $aM$ atoms,
hence $ak+O(t)$ real positions, possibly spread over the path.
The corresponding size for a macro is $\alpha k+O(t)$.

Use $2^{28}$ balanced cuts of the atoms and
$\ceil{2^{21}\ln(8t)}$ balanced cuts of the fine intervals, with
each pair of distinct parts of the respective partition separated
in at least a $0.499$ fraction of its cuts. A uniform balanced cut
separates with probability at least $1/2$. For a list of length $l$
the failure probability for a given pair is at most
$\exp(-2\cdot0.001^2 l)$ by the bounded-variable inequality.
A union bound works at each scale. Exhaustive search costs a constant.
Both lists can be evaluated by the interval endpoint guesses of
Section~\ref{ssec:cut}.

For each cut $C$ use its two-set distance $d_C$ and radius-$rK$
neighborhood count $q_C(P)$. Assume $N>0$ for the analysis.
Let $\mathcal Q$ consist of paths with $q_C(P)\ge2^{-\xi K}N$ for
every cut in both lists. For each cut separately there exists a
list of $2^{\xi K}\poly(k)$ paths such that each $P\in\mathcal Q$
is within $rK$ of a list member $P_C$. Indeed, take
$\ceil{2^{\xi K}(2+k\ln n)}$ uniform paths independently and use a
union bound over at most $n^k$ possible $P$. Fix the lists and one
assignment $P\mapsto P_C$ for each cut in the analysis alone.

Group $\mathcal Q$ by its tuple of assigned paths for the coarse
cuts. There are at most $2^{2^{28}\xi K}\poly(k)$ groups, where
$2^{28}\xi<\mu/2$. Choose a member of each group as center and
write $T$ for its unpadded vertex set. Two members differ at distance
at most $2rK$ at each coarse cut. Their supports differ by fewer
than $e_s k$ vertices in each direction. The total number of vertices
absent or displaced among atoms in either direction is at most
$2rK/0.499<ek$, by summing distances over the coarse cuts.
This also bounds discrepancies across any regrouping of atoms.

Call a group heavy if it has size at least $2^{-\mu K}N$.
As in Section~\ref{ssec:algorithm}, let $\U$ denote the early union,
$\V$ the union counted using triples, and $\Res$ their residual
complement. The new objective is
\begin{equation}\label{eq:rate-cover}
   |\mathcal G\cap\Res|\le 2^{-\nu K}N
       \qquad\text{for every heavy group }\mathcal G .
\end{equation}
This implies
\begin{equation}\label{eq:rate-near}
 \sum_{P\in\Res}\min_C q_C(P)\le 2^{1-\xi K}N^2 .
\end{equation}
Outside $\mathcal Q$ use the cut witnessing a small neighborhood.
Inside, bound each term by $N$ and use the number of groups with
$\mu=\nu$ and $\mu-2^{28}\xi>\xi$.

We say an early list of rate $u$ with gap $H$ qualifies for a
center if it has a set meeting $T$ in at least $(u_0+H)k$ vertices,
where $u_0=\Delta\ceil{u/\Delta}$. Use $H=g$ unless specified.
Round just once, when sending the list for early counting.
Omit thresholds above one. The mesh gives constantly many overlap
thresholds for each gap. All list operations run without knowing
the group, center, or qualification. In particular we may analyze
an unhandled center by assuming no early list anywhere in the
construction qualifies for it.

\subsection{Residual estimation with two biased halves}\label{ssec:rate-bias}

The outer intervals now favor opposite colors. In the middle the
two colors occur equally often, so the difference accumulated in the
first interval persists. Put
\[
\begin{gathered}
 s^2=0.27r,\quad s>0,\quad\gamma=0.136r,\\
 D(x)=1-H_2((1+x)/2),\quad A=D((1-\gamma)s),\quad B_0=(1-\gamma)D(s).
\end{gathered}
\]
In particular $2\gamma>s^2/(1-s^2)$. We will separate the gain $A$
in width from the loss $B_0$ in survival probability.

Use a uniform cut from the combined list and read the sides in order.
Color all symbols including padding by independent fair signs $Z_v$.
Use two pools of dimension $K/2$ each. Put
$h=\floor{(1-\gamma)K/2}$ and $b=\floor{(1+s)h/2}$.
Require $b$ pluses in the first $h$ positions, $h-b$ in the last
$h$, and half pluses in the middle. In every prefix of each of these
three intervals require the number of pluses to differ by at most
$K^{2/3}$ from linear interpolation within the interval. Integer
comparisons after squaring or cubing implement these tests, and
degree counters compute the exact passing probability $u$.

\begin{lemma}\label{lem:rate-bias}
One coloring permits a relative count and a pointwise sample of
passing paths at exponent $1-A+o(1)$. We have
$u^{-1}\le\poly(K)2^{B_0K}$. For $d_C(P,Q)>rK$ we have
\[
 \Pr[Q\text{ passes}\mid P\text{ passes}, C]\le
 \poly(K)2^{-G K},\qquad G=\frac{s^2(r-\gamma)}{4\ln 2}.
\]
\end{lemma}
\begin{proof}
Given the three totals, the strings in the intervals are independently
uniform with these totals. Equivalently, start with independent bits
at the respective empirical means and condition on their modal totals,
each having probability at least $1/(K+1)$. Before conditioning the
failure probability at any prefix is at most $2\exp(-2K^{1/3})$.
A union bound gives
\[
 u\ge \tfrac12\,2^{-K}\binom hb^2\binom{K-2h}{K/2-h}.
\]
This proves the survival bound by \eqref{eq:binom} since
$\widehat s=2b/h-1=s+O(1/K)$.

For a prefix of length $j$ in the first interval put $y=1-2j/K$,
$z=s(1-y)$. Up to $O(K^{-1/3})$ the two pool fractions occupied
are $(1-y\pm z)/2$. In the middle put $z=s(1-\gamma)$ and use
the same $y$. The last interval has the complementary profile in
reverse order. By \eqref{eq:width}, \eqref{eq:binom} and continuity
of entropy, the width saving per position is at least
\[
 \frac{D(y+z)+D(y-z)}{2}-o(1)
 \ \ge\ D(z)+\frac{y^2}{2\ln2}-o(1).
\]
The second inequality follows by convexity of the even function
$D(x)-x^2/(2\ln2)$, seen by differentiation. In the middle $D(z)=A$.
In the first interval $y\ge\gamma$ and
$D'(s)\le s/((1-s^2)\ln2)$ give
\[
 D(z)\ge A-\frac{s^2(y-\gamma)}{(1-s^2)\ln2}.
\]
Now $y^2\ge4\gamma(y-\gamma)$ suffices. Apply
Section~\ref{sec:sketch} with these degree counters and prefix
restrictions for sampling.

For the conditional bound let $v_P$ equal $+1$ on the first $h$
symbols of $P$, $-1$ on its last $h$, and zero elsewhere.
Tilt the independent signs to means $\widehat s\,v_P$.
On passage of $P$ the likelihood ratio is constant. Passage has
inverse polynomial probability under the tilted law by the modal
total argument. Thus any conditional probability given passage of
$P$ is at most a polynomial times the corresponding tilted probability.
For $w=v_P-v_Q$, under the tilted law
\[
 \E\langle w,Z\rangle=\widehat s\,\|w\|_2^2/2,
\]
as the two vectors have equal norms. Joint passage forces
$\langle w,Z\rangle=0$. The summands have range lengths $2|w_i|$,
giving tilted probability at most $\exp(-\widehat s^2\|w\|_2^2/8)$.
Each path has at least $d_C(P,Q)-(K-2h)$ absent or displaced symbols
in its outer portions. A symbol counted once contributes at least one
to the squared norm and one counted twice contributes four.
Thus $\|w\|_2^2\ge2(r-\gamma)K-O(1)$ for a far pair, as required.
\end{proof}

Use the estimator \eqref{eq:residual} with the new cut distribution,
its full list length replacing the number of cuts there. The same
second-moment expansion with \eqref{eq:rate-near} gives relative
to $N^2$ the bound
\[
   \poly(K)\,u^{-1}\bigl(2^{-\xi K}+2^{-G K}\bigr).
\]
Consequently any saving strictly below
$\min\{A,\min(\xi,G)-(B_0-A)\}$ in the exponent suffices for the
residual, provided membership and local counts fit exponent $1-A$.
This includes the cost of rounding the trial count up to one.
The pointwise tolerances and coupling of Proposition~\ref{prop:residual}
apply unchanged.

For an explicit margin, integrating the power series for $D'$ gives
$D(x)\ln2=\sum_{j\ge1}x^{2j}/(2j(2j-1))$.
In $B_0-A$ each term at $s$ has multiplier
$(1-\gamma)(1-(1-\gamma)^{2j-1})\le(2j-1)\gamma$. Hence
\begin{equation}\label{eq:rate-cut-check}
\begin{gathered}
 0\le B_0-A\le\frac{\gamma s^2}{2(1-s^2)\ln2}
             <\min\{\xi,G\}-2^{-72},\\
 2^{-72}<\frac{(1-\gamma)^2s^2}{2\ln2}\le A
  \le\frac{s^2}{2(1-s^2)\ln2}
  <\min\{(1-H_2(r))/2,g/1024,0.001\}.
\end{gathered}
\end{equation}
The strict comparisons are verified in Section~\ref{sec:rate-check}.
Lemma~\ref{lem:local} therefore fits, and it remains to achieve
\eqref{eq:rate-cover} with the stated time margins.

\section{Predicting excursions and counting through a set}\label{sec:rate-prediction}

We compare a sequence of prediction rounds to samples from one
fixed path. In this way we pay once for restricting the path to
a small target family and once for a message about the fine cuts.
For early handling we compress excursions of different lengths
together and use a single exterior algebra for their interiors.

\subsection{The three applications}

Write $|S|\le Bk$ with $B\ge1$ and let $X\ge\log(2B)$ be an integer.
Call the vertices in $S$ old. Close paths through $*$ as in
Section~\ref{ssec:remove}. Between two successive visits to
$S^+=S\cup\{*\}$, the length of an excursion will mean its number
of interior vertices. A direct arc has length zero.

The preliminary cutoffs start at $L=1$. After $L<2^{31}$ take
$\min(2^{31},L+\max(1,\floor{L/4}))$, stopping at $2^{31}$.
There are 96 cutoffs. Define
\begin{equation}\label{eq:rate-early-class}
 X_L=752+128L,\qquad
 H_L=g\left(0.65+0.35\max\left\{1,
 \frac{\ceil{1024\sqrt{(X_L+80)/460}}}{1024}\right\}\right).
\end{equation}
The allowed early classes $(X,H)$ are $(86,g)$ and $(X_L,H_L)$.
We distinguish the two port costs by writing, locally,
\begin{equation}\label{eq:rate-ports}
 J(B,x)=x(\log(8B/x)+1),\qquad
 J_{\rm time}(B,x)=x(\log(8B/x)+1000).
\end{equation}
The second is the bound in \eqref{eq:portbudget}. Both have value
zero at $x=0$.

\begin{proposition}\label{prop:rate-prediction}
In the setting of Section~\ref{sec:rate} the following procedures
have simultaneous discovery guarantees with high probability.
\begin{enumerate}
\item For $X=86$ and each preliminary cutoff $L$, a list of
enlargements $S'\supseteq S$ has time and list rate at most $g/16$
and satisfies $|S'|\le 2^{X_L-1}k$. In each group all but at most
$2^{-\nu_{\rm pre} k}N$ paths have some $S'$ containing the interiors
of all but at most $gk/128$ of their excursions of lengths $1$ to $L$,
including those incident to $*$.
\item For $X=1$ or $86$, a list of internal graphs on $S$ has time
and list rate at most $g/2$. All but at most $2^{-\nu_o k}N$ paths
of $\mathcal Q$ have at most $\eta_o k$ exceptional internal arcs
for some listed graph. At each listed graph the signed calculation
of Lemma~\ref{lem:internal} costs exponent at most $z_o$ for the
path tests with at most $k+1$ used vertices including the root and
at most $\eta_o k$ exceptional arcs.
For $0\le x\le 1/10$ we can produce a list of inside orders
as in Lemma~\ref{lem:region} at list rate $2g+J(B,x)$ and time
exponent $2z_o+J_{\rm time}(B,x)$. It hits every prescribed
nonempty subfamily of $\mathcal Q$ of size at least $2^{-\nu_g k}N$ whose
paths have at most $xk$ original crossings at $S$.
\item For polynomially many early lists in the allowed classes, let $\U$ be the
union of the tests constructed below. Each group with a qualifying
center loses at most $2^{-\nu_g k}N$ paths outside $\U$.
Starting from the lists, construction, relative counting, pointwise
sampling and membership for $\U$ have exponent at most $1-g/1024$.
The difference estimate of Proposition~\ref{prop:early} applies.
\end{enumerate}
The prescribed families and sets may be fixed by previous calls,
using fresh draws for each new guarantee. We allow collections of
size at most $2^{\poly(n)}$ fixed before the respective draws.
\end{proposition}

We prove the proposition in stages. All families in the proof
are unweighted. The algorithm receives the sets and parameters,
with no information about the groups or target families.

\subsection{One sample at each round}

Use the following base pieces. For preliminary enlargement take the
positive lengths specified in the proposition. For ordinary prediction
take all internal arcs in $S$ and put $L=0$. In the early call
$S$ will be a thinning of the supplied set. Put
\begin{equation}\label{eq:rate-eta}
 W=H-0.65g,\qquad
 \eta=\frac{0.49W}{2(X+80)},\qquad
 L=\ceil{\frac{100}{99\eta}}.
\end{equation}
Use all lengths from zero through this $L$, excluding root incidents.
Thus $L$ in the early call can differ from the preliminary cutoff
defining its class. Put $W=g$ in the first two calls.

A preliminary prediction adds vertices to the enlargement, starting
from $S$. It covers a piece when the entire interior has been added.
The other two predictions collect subsets of $S$. A piece is covered
if both ends lie in one collected set. In all three calls preserve
the original decomposition at $S$ throughout the rounds. The
\emph{available} pieces are the uncovered base pieces whose tails
have never been sampled. Availability of a particular piece can
only decrease. Use the parameters
\[
\begin{array}{lcccccc}
 \toprule
 &P_0& f&\sigma&\nu_0&\Lambda&s\\
 \midrule
 \text{Preliminary}&g/32&g/128&3/4&\nu_{\rm pre}&2X+176+64L&2\\
 \text{Ordinary}&g/8&\eta_o&3/4&\nu_o&2X+336&64\\
 \text{Early}&0.47W&\eta/100&1/2&\nu_E&2X+336+56L&1024\\
 \bottomrule
\end{array}
\]
and write
\begin{equation}\label{eq:rate-samples}
\begin{gathered}
 F_0=\ceil{\log(1/f)},\qquad R=1024(F_0+5),\qquad q=P_0/R,\\
 r_0=\floor{qk/\Lambda},\qquad
 \ell=\ceil{\log(\Lambda/q)},\qquad \omega=2^{-s\Lambda}.
\end{gathered}
\end{equation}
Here $R$ counts rounds, $r_0$ is the sample size, and $fk$ is
the final miss limit. We will verify the inequalities
\begin{align}
 &\Lambda\ge300,\qquad Lq/\Lambda<1/2,\qquad
 q/\Lambda<f/1000,\qquad P_0/\Lambda\le(1-\sigma)f,
 \label{eq:rate-sample-caps}\\
 &\Lambda\ge 2(X+\ell+4)+24+L(\ell-\log L+4),
 \label{eq:rate-guess}
\end{align}
with the last term zero at $L=0$.

\paragraph{Partial colorings.}
For each $d\le Lr_0$ prepare a list of maps from the host vertices
to $\{0,\ldots,d\}$. For every disjoint pair $D,Y$ with $|D|=d$
and $|Y|\le k-d$, some map should send $D$ bijectively to $[d]$
and $Y$ entirely to zero. At $d=0$ use the zero map. Otherwise give
each nonzero color probability $1/k$ and zero the remaining
probability, independently at every vertex. The success probability
for one pair is at least
\[
 \frac{d!}{k^d}(1-d/k)^{k-d}
 \ \ge\ \left(\frac{d}{\exp(2)k}\right)^d
 \ >\ \left(\frac{d}{8k}\right)^d.
\]
Use $d!\ge(d/\exp(1))^d$ and
$(k-d)\ln(k/(k-d))\le d$. Thus $\ceil{(8k/d)^d}$ times a
polynomial in $k$ independent maps suffice for all pairs with high
probability, since $\log n\le k$. The lists can be shared over all
sets and trials, generating only the sizes needed for a call.
We charge failure of this simultaneous property once and fix good
lists in the comparisons below.

\paragraph{The algorithmic law $Q$.}
In each round stop with probability $1/2$. On continuation choose
two independent uniform $r_0$-subsets as tails and heads in the
relevant region, allowing $*$ for the preliminary call. If the
region is too small, declare a failed guess. Otherwise choose
$d$ uniformly from $0,\ldots,Lr_0$ and choose a uniform map from
its list. A filling is a bijection of tails to heads together with
one available piece for each matched pair. Require the interiors
together to use each color $1,\ldots,d$ exactly once, forbidding
zero. This enforces disjointness and simplicity of the interiors.

Draw a filling by Lemma~\ref{lem:projection} with all minors of its
bijection matrix as features, including the empty minor. Order its
pieces uniformly. An impossible guess gives an all-null sample.
Independently choose $I$ uniformly from $0,\ldots,r_0-1$. The
prediction uses the law of the next piece given the previous
history, continuation and the ordered prefix of length $I$. It
averages over \emph{all} the guesses, including the map, with
their probabilities conditional on this prefix. In particular
the empty prefix allows a failed guess. A prefix containing a null
piece needs no prediction. Retain the entire sample and exclude
all its tails from subsequent sampling. Stop after a failed sample,
and pad stopped histories by inactive symbols. On stopping or
reaching the end, output the prediction accumulated so far.
Write $H_i$ for the
activity flag and, on continuation, the ordered sample and $I$,
and put $G_i=(H_1,\ldots,H_{i-1})$. All prediction choices are
deterministic given the previous history and the current index
and prefix, with fixed rules for breaking ties.

For clarity, let $\lambda_j$ be the prior probability of guess
$j$ on continuation, and $\pi_j$ its law on unordered fillings.
For a nonempty ordered prefix $u$ of $h$ distinct genuine pieces
its probability is
\[
 D(u)=
 \frac{\sum_j\lambda_j\pi_j(\text{filling contains }u)}
      {r_0(r_0-1)\cdots(r_0-h+1)}.
\]
Failed guesses give zero in the numerator. Use $D(\varnothing)=1$
and $D(uv)/D(u)$ for the next genuine piece $v$ on a possible
prefix. Use zero scores for impossible prefixes. As in
Lemma~\ref{lem:proposal}, restricted Gram sums with the original
inverse compute the numerator. Track the set of used heads and
the subset of the $d$ nonzero colors used across all rows. One
can restrict a row to given endpoints or interior positions.
The availability filter checks that the tail was never sampled.
It then tests for an interior vertex still outside the enlargement
or, in the endpoint predictions, for a pair still uncovered.
This gives probabilities for every pair of endpoints and for
each vertex to occur in the next interior. Summing over possible
positions of a vertex counts it at most once.

\paragraph{Two laws for the analysis.}
Let $\F$ have size at least $2^{-\nu_0 k}N$. Use the law
$\mathsf T$ starting with a uniform path $P$ of $\F$ or the law
$\mathsf T_0$ starting with a uniform path among all $N$. In
each round count the available pieces on this same path. Stop
when their count $m_i$ is at most $\sigma fk$. Otherwise draw
$r_0$ distinct available pieces uniformly in order, possible by
\eqref{eq:rate-sample-caps}, and take the independent index $I$
as above. Use exactly the algorithmic prediction and update.
Neither law draws any colors. The samples only change availability,
leaving the path intact.

\subsection{Comparing histories while retaining the unsampled pieces}

Let $C_i$ be the record of Section~\ref{ssec:remove} after deleting
just the sample of round $i$, including the activity flag. It gives
the uncut material, the two sets of missing ends, the old visits
including isolated ones, and the total missing interior length $d$.
For ordinary arcs the entire vertex set and the path endpoints are
retained. In an inactive round retain the whole path. For any true
outcome we claim the pointwise bound
\begin{equation}\label{eq:rate-one-step}
 \mathsf T_0(H_i\mid G_i,C_i)\le 2^{qk}Q(H_i\mid G_i).
\end{equation}

Indeed, on activity all ordered compatible fillings using available
pieces and preserving $d$ have equal conditional probability under
$\mathsf T_0$. Compatibility means restoring a simple closed path
through $*$. Every earlier sample remains present since its tails
were excluded. Each replacement piece would have been available in
every earlier round, by monotonicity of the filters. Therefore all
earlier counts, stopping decisions and probabilities of the observed
ordered samples are unchanged. The same holds for the current count
and sampling probability. The current index is independent.

Let $M_i$ count compatible unordered fillings under this conditioning.
Guess the actual endpoint sets and $d$. For $D$ the deleted interior
vertices and $Y$ the retained outside vertices, some map on the list
makes $D$ colorful and $Y$ zero. With this additional guess all
proposed fillings avoid $Y$. The uncut strands induce a permutation
from missing heads to missing tails, and compatibility is precisely
the single-cycle test \eqref{eq:minors}. Its indicator lies in the
feature space of dimension at most $4^{r_0}$, and the number of
compatible fillings with this map is between one and $M_i$.
By Lemma~\ref{lem:projection} the probability of the specified
ordered filling given these guesses is at least
$1/(4^{r_0} M_i r_0!)$. Its true conditional probability is
$1/(M_i r_0!)$. The independent index has the same cost on both
sides.

For large $k$, $k/r_0\le2^{\ell+1}$. The log number of maps for
$d>0$, up to $O(\log k)$, is at most
\[
 d\log(8k/d)\le Lr_0\log(8k/(Lr_0))
 \le Lr_0(\ell-\log L+4).
\]
The two endpoint guesses cost at most $2r_0(X+\ell+4)$ bits by
\eqref{eq:binom}. The projection factor costs $2r_0$ and the
length and continuation choices cost $O(\log k)$ bits. Thus
\eqref{eq:rate-guess} bounds the log ratio by $\Lambda r_0\le qk$.
An inactive round costs at most one bit. This proves
\eqref{eq:rate-one-step}. Averaging out $C_i$ and multiplying,
then conditioning once on $P\in\F$, gives
\begin{equation}\label{eq:rate-history}
 \mathsf T(G_{R+1})\le 2^{(\nu_0+P_0)k}Q(G_{R+1}).
\end{equation}

\paragraph{The record kept through all rounds.}
Let $C^i$ be the unordered set of all base pieces of $P$ except
the samples in rounds $1,\ldots,i$. Each piece retains its own
orientation and interior order. Keep even pieces covered by predictions.
Given $G_i$, the record $C^i$ is a function of $C_i$, by removing
the earlier samples. Consequently \eqref{eq:rate-one-step} still
holds conditional on $G_i,C^i$.

Define laws $\Pi_i$ on such records for comparison, starting with
the law of $C^0$ under $\mathsf T_0$. To pass to $\Pi_i$, take a
record of law $\Pi_{i-1}$ and delete a uniformly chosen subset of
at most $r_0$ pieces, allowing the empty subset. The number of
choices is at most
\[
 \sum_{j\le r_0}\binom{k+1}{j}\le 2^{(\ell+4)r_0}
\]
by \eqref{eq:binom} and $k/r_0\le 2^{\ell+1}$. With
$c=q(1+(\ell+4)/\Lambda)$ we get
\begin{equation}\label{eq:rate-joint}
 \mathsf T_0(G_{i+1},C^i)\le
      2^{ick} Q(G_{i+1})\Pi_i(C^i).
\end{equation}
This holds with equality at $i=0$. Given the preceding bound, sum
over all predecessor records that can yield $C^i$. Each actual
conditional deletion probability is at most one, and from each
such predecessor the comparison assigns probability at least
$2^{-(\ell+4)r_0}$ to the required deletion. This bounds the
joint law of $G_i,C^i$ with an extra factor $2^{(\ell+4)r_0}$.
Appending $H_i$ now costs at most $2^{qk}$, as claimed.

\subsection{The cost of information and transfer to the algorithm}

Allow an auxiliary random variable $Z$ independent of the true
experiment and a message $A=A(P,Z)$ of conditional entropy at most
$b_A k+o(k)$ given $Z$. Neither affects the algorithm or the true
history. We will specify a test for importance using only the
message, $Z$, the visible history and the piece. A null piece
is never important. Say a piece is missed if the predictions
through the current update leave it uncovered. We require the
following bounds conditional on activity in each round with
positive probability under $\mathsf T$.
\begin{itemize}
\item Keep the true law of $Z,A,G_i,I$ and the prefix of length
$I$, but draw the next piece from the proposal conditional only on
$G_i$, continuation and this prefix. The probability of an important
miss is at most $2\omega$.
\item With the true next piece the probability of being unimportant
is at most $u$.
\end{itemize}
Both requirements are on averages. In particular we may first
fix the true path and prefix and then average over $Z$.

\begin{lemma}\label{lem:rate-transfer}
Under these requirements suppose
\begin{equation}\label{eq:rate-mean}
 U_*=\frac{(\nu_0+P_0+b_A)/P_0+1/300}{s-1/300}+u<0.85 .
\end{equation}
For an algorithmic trial independent of the target family, the
expected fraction of $\F$ with at most $fk$ missed base pieces is
at least
\[
 \frac1{400}\,2^{-\chi k},\qquad
 \chi=\nu_0+P_0\left(1+\frac{\ell+4}{\Lambda}\right).
\]
\end{lemma}
\begin{proof}
From \eqref{eq:rate-history} we obtain
\begin{equation}\label{eq:rate-information}
 \E_{\mathsf T}\KL\bigl(\mathsf T(G_{R+1}\mid Z,A)
                     \Vert Q(G_{R+1})\bigr)
 \le(\nu_0+P_0+b_A)k+o(k).
\end{equation}
Indeed, conditioning on $Z$ makes no change. Further conditioning
on $A$ increases the average divergence by the conditional mutual
information with the entire history, bounded by the conditional
entropy of $A$ given $Z$. This follows also by factoring the joint
probabilities in the log ratio.

Let $p_i$ be the true probability of activity at round $i$, and
$x_i$ the true probability of an important miss conditional on
activity. Use zero for the product if $p_i=0$. Apply the chain
rule of Section~\ref{ssec:entropy} to \eqref{eq:rate-information},
dropping the nonnegative contributions of the activity flags.
The independent index in a round can be put after the sample.
The contribution of the ordered sample conditional on activity is
$r_0$ times the expected divergence for the next piece at a uniform
prefix length. Equivalently compare the two laws with the same
true marginal on the message, its randomness, the past, index
and prefix as in the first requirement. Project this comparison
to the event of an important miss. By \eqref{eq:pinsker} the left
side of \eqref{eq:rate-information} is at least
\[
 \sum_{i=1}^R p_i r_0\bigl((s\Lambda-1)x_i-1\bigr).
\]
As $R r_0\Lambda=P_0 k+O(1)$ and $\Lambda\ge300$, the expected
number of active rounds with a missed next piece, counting even
all unimportant pieces as misses, is at most $(U_*+o(1))R$.

Write $m'_i$ for the count still available after updating and
excluding the sampled tails. Given the path, past, index and
prefix in an active round, the true next piece is uniform among
$m_i-I$ remaining candidates. Every piece counted by $m'_i$ is
among the missed ones in this pool. The pool and its missed
subset are fixed before revealing the remaining sample. Hence
the expected sum of $m'_i/m_i$ over active rounds is less than
$0.85R$ for large $k$.

Call an active round successful if $m'_i\le0.95m_i$. The expected
number of unsuccessful active rounds is at most $(0.85/0.95)R$.
From at most $k+1$ initial pieces, $14(F_0+5)$ successes suffice
to reach $\sigma fk$, since $0.95^{14}<1/2$. Counts never increase.
If more than $\sigma fk$ pieces remain available at the end,
at least $(1-14/1024)R$ active rounds were unsuccessful. By
Markov's inequality this has probability below $19/20$.
Consequently the event $E$ that at most $\sigma fk$ pieces of
$C^R$ are uncovered has $\mathsf T(E)>1/20$.

For a record $C$ write $E_C$ for the corresponding event on
histories and $w_C=\mathsf T(C^R=C)$. Conditioning
\eqref{eq:rate-joint} on membership of the path in $\F$ costs
at most $2^{\nu_0 k}$. Therefore
\[
 \sum_C w_C Q(E_C)
 \ \ge\ 2^{-\chi k}
 \sum_C\frac{w_C^2\,\mathsf T(E\mid C^R=C)}{\Pi_R(C)}
 \ \ge\ 2^{-\chi k}\mathsf T(E)^2 .
\]
Omit zero-mass records. For the last step decrease each conditional
probability to its square and apply Cauchy--Schwarz. On the left
we can draw the entire true experiment and then a fresh algorithmic
history. If $E_C$ holds for that history, restoring all samples
to the true path adds at most $Rr_0\le (1-\sigma)fk$ misses.
The true path was uniform on $\F$, proving the lemma.
\end{proof}

\subsection{Importance tests and predictions}

\paragraph{Enlargement.}
Use any family in one group. There is no message, so $b_A=0$.
An excursion is important if all its interior vertices belong
to the center support $T$. Add to the enlargement every outside
vertex whose probability of occurring in the next interior is
at least $\omega/k$. Their number is at most $Lk/\omega$. The
proposal probability of an important miss is at most $\omega$,
by summing over $T$. At most $2rK$ true pieces are unimportant,
since their interiors are disjoint. After the prefix there are
more than $(\sigma f-q/\Lambda)k$ candidates, so we may take
\[
 u=\frac{2.1r}{3f/4-q/\Lambda}.
\]

\paragraph{Predicting endpoint pairs.}
For both remaining applications use families in $\mathcal Q$.
Project the next-piece law onto ordered endpoint pairs in $S$.
Repeatedly choose a subset of $S$ of size at most $K/t$ inducing
remaining probability greater than $\omega/t$, and remove that
mass. There are at most $t/\omega$ choices per round. Each true
fine interval of any fixed path contains at most $K/t$ vertices
of $S$. At termination, missed pairs lying in common true fine
intervals thus have total probability at most $\omega$. Keep
every chosen set, so that the total size throughout the trial is
at most $D_0 k$ with
\begin{equation}\label{eq:rate-D0}
 D_0=2R/\omega,\qquad
 \log D_0=s\Lambda+\log(2R).
\end{equation}

For a genuine vertex of $P$ its reported symbol at a fine cut $C$
is its side in the assigned $P_C$, with a third symbol for absence.
Call a vertex reliable if this symbol disagrees with its true side
on at most a fraction $\beta_0$ of the fine list. There are at
most $rK/\beta_0$ unreliable vertices, by counting disagreements.
For the early call require that all genuine vertices visited in $S$
be reliable on the family in question. Take the following parameters.
\[
 \begin{array}{lcccc}
 \toprule
  &\beta_0&\text{Similarity limit }\theta&\text{Draws }b_1& b_A\\
 \midrule
 \text{Ordinary}&0.10&0.22&8192\Lambda&8192\Lambda\xi+2H_2(11r)\\
 \text{Early}&0.08&0.161&9216\Lambda&9216\Lambda\xi+2H_2(r)\\
 \bottomrule
 \end{array}
\]

Let $Z$ give $b_1$ independent uniform choices from the fine list
with replacement, shared by all rounds. Send the indices of the
assigned paths $P_C$ for these choices. Conditional on $Z$ this
costs at most $b_1(\xi K+O(\log k))$ bits. Let $U$ consist of
the genuine vertices present in at least half the reported paths.
Then $|U|\le 2K$ and $|U\setminus V(P)|\le 2rK$, since each
reported path has at most $rK$ vertices outside $P$.
Send as a correction the subset of $U$ absent from $P$,
including also all its unreliable members on $P$ in the ordinary
call. Its size in that call is at most $12rK$. The subset bound
\eqref{eq:binom} in a universe of size $2K$ gives the displayed
entropy rates, with $o(k)$ extra bits as $K=k+O(t)$.
A piece is important if both endpoints survive the correction
in $U$ and their reported strings have Hamming distance at most
$\theta b_1$. This test is readable from the message and $Z$.

For the proposal comparison, fix the path, past, index and prefix.
The scores and chosen sets are then independent of $Z$. A pair
with an absent or unreliable endpoint cannot be important. Fix
any pair of reliable endpoints in different true intervals. Their
disagreement probability on one draw is at least $0.499-2\beta_0$.
In the ordinary case
the probability of passing the similarity test is at most
$\exp(-2\cdot0.079^2 b_1)\le2^{-64\Lambda}$.
In the early case use the binary divergence bound
\[
 2^{-b_1\KL(0.161\Vert0.339)}\le 2^{-1024\Lambda},\qquad
 \left((161/339)^{161}(839/661)^{839}\right)^9>2^{1000}.
\]
Indeed, for disagreement probability $\theta<p<1$ apply Markov's
inequality to $z$ raised to the number of disagreements, with
$z=\theta(1-p)/(p(1-\theta))$. The resulting exponent
$b_1\KL(\theta\Vert p)$ increases with $p$, and at $p=1$ the
similarity test always fails. The displayed integer
comparison gives the required bound at $p=0.339$. Adding the
same-interval missed mass proves the $2\omega$ requirement.

Conversely, for two reliable vertices in the same interval the
mean disagreement is at most $2\beta_0$, and each appears in a
reported path with probability at least $1-\beta_0$. The chance
of failing importance is at most
\[
 \exp(-2(\theta-2\beta_0)^2 b_1)
       +2\exp(-2(1/2-\beta_0)^2 b_1)<2^{-12}
\]
by Section~\ref{ssec:entropy}, using $\Lambda>2^{20}$ in the
early case. On a genuine path at most $t$ base pieces cross fine
interval boundaries, since they are arc-disjoint and exclude
root incidents. In the ordinary case at most $20rK$ further
pieces touch unreliable vertices. By uniformity after the prefix,
valid bounds for the second requirement are respectively
\[
 u=2^{-12}+\frac{21r}{3f/4-q/\Lambda},
 \qquad u=2^{-11}.
\]
The term $t$ is absorbed for large $k$ in both bounds.

\subsection{Trial counts, bit costs and thinnings}

Use independent trials with the following rates $p_0$. The column
$w_0$ includes computation of all trials at one supplied set, per
thinning in the early case. We give the numerical checks alongside.
Write $G_*$ for $\Lambda$ minus the right side of
\eqref{eq:rate-guess} with $\log L$ rounded down for $L>0$.
\[
 \begin{array}{lcccccc}
 \toprule
  &p_0&w_0&R\le&\ell\le&G_*\ge& U_*<\\
 \midrule
 \text{Preliminary}&3g/64&g/16&36864&81&45&0.805\\
 \text{Ordinary}&29g/64&g/2&33792&51&202&0.581\\
 \text{Early}&\nu_E+0.48W&\nu_E+0.49W&64512&84&10^{10}&0.788\\
 \bottomrule
 \end{array}
\]
For reproducibility, the following are sufficient rational checks.
Loop over $L$ from the preliminary recurrence, taking the preliminary
row at $X=86$ and the early row at $(X_L,H_L)$, recomputing $L$
by \eqref{eq:rate-eta} for the latter. Include the early row at
$(86,g)$ and both ordinary rows, giving $96+97+2$ settings.
For \eqref{eq:rate-early-class} use the least positive integer whose square
is at least $1024^2(X_L+80)/460$. In \eqref{eq:rate-samples} take
each ceiling log of $v$ as the least integer $j$ with $2^j\ge v$.
In $b_A$ use $H_2(y)\le y(\ceil{\log(1/y)}+2)$. Substitution in
\eqref{eq:rate-mean} gives the last column. Over the same settings
the following bounds use only the indicated integer comparisons
and rational arithmetic.
\begin{equation}\label{eq:rate-trials}
\begin{gathered}
 \Lambda\ge338,\quad
 \frac{Lq}{\Lambda}<10^{-9},\quad
 \frac{q}{\Lambda f}<10^{-6},\quad
 \frac{P_0}{\Lambda(1-\sigma) f}<0.04,\\
 1000(1+L)<20\Lambda,\qquad
 p_0-\chi>0.009W,\qquad w_0-p_0-220q>0.007W .
\end{gathered}
\end{equation}
The early settings also give $\Lambda>2^{20}$.
This verifies \eqref{eq:rate-sample-caps}--\eqref{eq:rate-guess}
and the hypothesis of Lemma~\ref{lem:rate-transfer}.

Fix a target family as specified for the importance test. Call a
path covered by a trial when it has at most $fk$ missed base pieces.
Set the remaining mass to zero once it drops below $2^{-\nu_0 k}N$.
As long as this mass is positive, apply Lemma~\ref{lem:rate-transfer}
to the remaining family conditional on previous trials. The expected
mass contracts by a factor at most $1-2^{-\chi k}/400$. With
$\ceil{2^{p_0 k}}$ trials, the probability of still reaching
threshold is at most
\[
  2^{\nu_0 k}\exp\bigl(-2^{(p_0-\chi)k}/400\bigr).
\]
A family starting below threshold already satisfies the conclusion.
This proves the missed-mass bounds simultaneously by a union bound,
taking $c_0$ of Section~\ref{sec:rate} sufficiently small for the
prescribed polynomial in the collection size. Equivalently, one can
multiply the trial count by a polynomial in $n$ for amplification,
absorbing it in the strict comparisons. The same convention applies
below. No trial needs to recognize the family.

\paragraph{Time for a trial.}
The guesses in one round number at most $2^{qk}$ by the proof of
\eqref{eq:rate-one-step}, including enumeration of the maps. Per
guess, Gram dimension at most $4^{r_0}$ and masks of at most
$(1+L)r_0$ bits give a bit cost at most
$2^{1000(1+L)r_0}\poly(n)$, by the elimination estimate of
Appendix~\ref{sec:saving}. Restrictions for sampling, scores and
prefixes use polynomially many calls. In particular $L$ is fixed.
Thus the combined enumeration and bit bound is at most
$2^{21qk}\poly(n)$. To add the fractions one may multiply their
denominators, with bit lengths adding, and then use the common
denominator for all scores at that prefix. Even the tenth power
of the combined bound for products, divisions, additions and
comparisons fits exponent $220q$. This also covers preparing the
map lists. Rational draws use the failure convention of
Section~\ref{ssec:sampling}.

There are constantly many rounds and greedy choices in $k$. By
\eqref{eq:binom} the additional search for all subsets of size at
most $K/t$ has exponent at most $2\log(4Bt)/t$, below $2^{-100}$
since $X<2^{39}$. This fits the final slack in
\eqref{eq:rate-trials}. For the preliminary output,
$|S'|\le (B+RL/\omega)k$, and
\[
 \log(2(B+RL/\omega))
 \le 1+\max\{86,\log(2RL)+2(348+64L)\}<X_L
\]
using $R\le36864$ and $L\le2^{31}$. This proves the first assertion
of Proposition~\ref{prop:rate-prediction}. The ordinary predictions
give the graph list in the second assertion by including all
internal arcs with both ends in a common chosen set.

\paragraph{Ensuring reliability for early handling.}
For each supplied early set $S_0$, draw thinnings $S$ by deleting
each vertex with probability $\tau=12.55r$, independently across
vertices and thinnings. A path $P\in\mathcal Q$ has at most
$12.5rK<\tau k$ unreliable vertices for $\beta_0=0.08$. Call a
thinning good for $P$ if among its visits to $S_0$ precisely the
reliable ones remain. There is no condition on unvisited vertices.
The probability is at least
\[
 \tau^{\tau k}(1-\tau)^{(1-\tau)k}=2^{-H_2(\tau)k}.
\]
Indeed the probability is smallest under these bounds when all
$k$ visits are constrained and the maximum number are deleted.
Use $\ceil{2^{p_{\rm th}k}}$ thinnings at
$p_{\rm th}=161g/512>H_2(\tau)$, where
$\tau(\ceil{\log(1/\tau)}+2)$ already fits. A union bound gives
a good thinning for every path of interest with high probability.

For a list of rounded rate $u_0$ and gap $H$, impose at the thinned
set the visit requirement
\begin{equation}\label{eq:rate-visits}
        |V(P)\cap S|\ge (u_0+H-e_s-\tau)k .
\end{equation}
After fixing the thinnings, use fresh predictions at each $S$,
targeting the paths of $\mathcal Q$ for which this thinning is good
and \eqref{eq:rate-visits} holds. Every path of a group qualifying
at $S_0$ satisfies this inequality at each good thinning, by the
support bound of Section~\ref{sec:rate}. The exceptions in a test
are those compressed arcs incident to $*$, longer than $L$, or
whose ends are in no common predicted set. When prediction covers
a path there are at most
\[
 2+\frac{k}{L+1}+\frac{\eta k}{100}\le\eta k
\]
exceptions for large $k$, since $1/(L+1)<0.99\eta$. The test
itself only imposes \eqref{eq:rate-visits} and this exception
limit. It uses no reliability data.

For each qualifying group choose just one such $S_0$ in the
analysis. Summing the missed mass over its thinnings gives at most
\[
 \poly(k)2^{-(\nu_E-p_{\rm th})k}N\le 2^{-\nu_g k}N,
 \qquad \nu_E-p_{\rm th}=g/256>\nu_g .
\]
This proves the early coverage assertion, independently of the
number of original early sets.

\subsection{Expanding the grid into a formula}

The early computation must preserve the order of exterior vectors.
We give a version of Lemma~\ref{lem:grid} that also bounds a formula
for the output. A branching program here is an acyclic directed
graph with a source and sink. Its value sums the ordered products
of labels over paths between them. The labels are scalars in a
commutative ring or individual vectors in an exterior algebra
over that ring.

\begin{lemma}\label{lem:rate-formula}
Take a fixed bound on the number of tables, at most $Dk$ Boolean
wires, and $0<z<D$. Put $D_i=0.71^i D$ and stop at the least $l$
with $D_l\le z/4$. Take integer grid sides $g_0,\ldots,g_{l-1}$
by \eqref{eq:gridstep} backwards, starting with
$g_{l-1}\ge\max(2048,256D/z)$. Require at most $Dk/(10^7g_0^{12})$
incident bits per input table.

Fix the order in which the tables are multiplied. Suppose all entries
of each table are homogeneous of one exterior degree, possibly
different from table to table. If a program for any specified input
entry can be constructed with size and cost at most
$2^{z_0 k}\poly(n)$, the network value has a program of size and
construction cost at most $2^{(z_0+z)k}\poly(n)$, counting scalar
operations as in Lemma~\ref{lem:grid}.
\end{lemma}
\begin{proof}
Use the placements and grouped rectangle expansions of
Sections~\ref{ssec:gridplace} and \ref{ssec:rebalance}. The factors
encoding the rectangle identities are scalars. In each summand put
the old tables in the order for the chosen row or column merges,
with fixed orders within cells. Interchanging homogeneous factors
of degrees $d,e'$ costs $(-1)^{de'}$, so the correction sign is
constant throughout this summand. Apply it once. Each merged table
has degree the sum of those of its constituents, independent of
the incident bits. This justifies repeating the argument.

Branch over all choices of grouped indices at all rounds. This takes
polynomially many branches since the grid sides and number of
rounds are fixed. In one branch, enumerate the final wire assignments
at cost at most $2^{D_l k}$. Expand each required entry recursively
into a formula, counting each occurrence anew. In round $i$, put
$m_i^*=\ceil{2.002 D_i k/g_i^4}$. For a single merged entry,
enumerate the local bits of its $g_i$ cells, including wires
internal to a cell. Each cell has at most $g_i^2m_i^*$ such bits.
Rectangle scalar entries cost at most $2^{8m_i^*}\poly(k)$ each by
Section~\ref{ssec:rectangle}. Thus $2^{8g_i^3m_i^*}\poly(k)$ bounds
the overhead factor multiplying the preceding worst entry size,
including all local preparations. Each term uses only constantly
many earlier entries. In particular these bounds apply without
sharing any computed subexpression. The extra log size is at most
\[
 D_l k+\sum_{i<l}8g_i^3 m_i^*+O(\log n)
 \le \left(\frac z4+17D\sum_{i<l}\frac1{g_i}\right)k+O(\log n)
 \le zk+O(\log n),
\]
since $\sum_i 1/g_i\le 2/g_{l-1}$. Insert an input program at
every leaf. Sums use parallel branches and ordered products use
concatenation, with sizes adding in both cases.
\end{proof}

In exterior dimension $p$ evaluate the program on the $2^p$
subset coordinates of Section~\ref{ssec:sketch}. Each transition
needs only a scalar or single-vector update, at cost
$2^p\poly(n)$.

\subsection{Counting a test at a thinned set}

Fix an early test and the number $h$ of old visits satisfying
\eqref{eq:rate-visits}. In particular $h\ge1$ for large $k$.
Compress each excursion to an arc of $S^+$. Assign it to the
first predicted set containing both ends if its length is at
most $L$ and neither end is $*$. Every other arc belongs to one
exception table. This includes both root incidents even if they
are direct. Require at most $\eta k$ exceptions. We now derive
a relative counter and a pointwise sampler of exponent
\begin{equation}\label{eq:rate-early-count}
 1-h/k+z+z_0+\eta\bigl(2\log(8B/\eta)+4\bigr)
\end{equation}
for $z=W/128$ and $z_0=2\eta$.

\paragraph{The word and its coefficient.}
Apply the degree and one-sheet marking rules of
Section~\ref{ssec:cancel} to compressed arcs on $h+1$ used old
vertices including the compulsory ordinary root. In each table
match selected tails to selected heads, expanding each matched
arc to an allowed walk with no interior visit to $S^+$. Test
ownership on this expansion. Require $k-h$ interior occurrences
in all. At this stage allow outside repetitions. Use fixed table
order with the exception table last and increasing selected-tail
order within each table. For each arc write a marker giving its
two endpoints and then write its interior vertices in walk
order. Markers have a separate alphabet and carry no marking
bits. There are exactly $s'=k+1$ letters, including the $h+1$
markers.

Use the independent projection matrices of \eqref{eq:sketch}
at every position and letter, with dimension $2s'$ and a column
at the first position. Use independent sign vectors of dimension
$k-h$ for outside vertices, reusing a vertex's vector on each
occurrence. Only interior letters supply exterior factors. The
word determines all expanded arcs and their owners. Its projection
and exterior factors are independent of the choices of marks.
Thus every extra compressed cycle cancels for this very word,
even with walks of different lengths in the same table. The
determinant kills all repeated outside vertices. The old degree
tests ensure simplicity on $S^+$ for a single cycle. Conversely
a simple path passing the test has one surviving representation,
as the root fixes the start and the ownership and order are forced.

Sum all terms of the column with the same random vectors and
matrices before squaring its norm. Divide the squared norm by
$(2s')^{s'}(k-h)!$. Its mean is the passing count and its relative
second moment is at most $3(k-h+1)(k-h+2)/2$. Indeed the conditional
projection calculation of Lemma~\ref{lem:sketch} applies to any
array of word coefficients, allowing the marker positions. The
remaining moment calculation uses just the one determinant of
order $k-h$, interpreted as one at $h=k$.

\paragraph{Building the input programs.}
Guess the numbers of arcs and interior occurrences per table,
fixing both the projection positions and the homogeneous exterior
degree of each table. Guess projection indices between tables
in the original word order and fix the final coordinate. All
these choices together have polynomially many settings, since
the number of tables is bounded independently of $k$. Within a
table process the projection indices in forward order. The
resulting matrix entries are scalars, so the grid need only
account for reordering homogeneous exterior factors.

For prescribed endpoint subsets and marks use the used-column
recurrence of Section~\ref{ssec:tables}. Choosing a head pays
the inversion sign and the marker entry. Follow the walk to
this head, tracking the current vertex, interior length, total
table length and projection index. Insert one exterior vector
per interior letter. The restrictions on the original arcs
include the root rules, and the final length and endpoints
determine ownership. This uses polynomially many states per
column mask even when an exception has length up to $k$. Pay
the reference sign of the table as in that recurrence. For a
predicted table the mask has at most $2k/t$ bits.

For $j\le\eta k$ exceptions enumerate two $j$-subsets of $S^+$
with marks. By \eqref{eq:binom} the log number of choices is at most
\[
   \eta k\bigl(2\log(8B/\eta)+4\bigr)+O(\log n).
\]
The exception program has at most $\eta k$ mask bits. Use its
coefficient as a separate homogeneous factor at the end, with
no wires. Its incidence word is fixed by the guess and can be
split into small bins. Thus the mask size of this factor poses
no width constraint on the grid. As in Section~\ref{ssec:tables},
pay all signs sorting the odd symbols at the sources, across
cells by \eqref{eq:transpose}, and within destination bins. The
destinations enforce the old degree and marking tests. These
are scalar operations independent of the exterior permutation
signs in Lemma~\ref{lem:rate-formula}.

\paragraph{Wire and bit bounds.}
Use the subset ranks of Section~\ref{ssec:tables}, guessing
counts per cell before constructing the network. The number of
variable incidence records is at most $2D_0k$. Enforce at most
$2(k+1)$ present in all cells together. For $j$ present the log
cost of the ranks is bounded by
$\log\binom{\floor{2D_0k}}{j}+O(1)$, since fixing the cell counts
restricts the subsets. With one mark per present record this is
at most $2k(\log D_0+4)+O(1)$ bits including the marks, by the
binomial bound. The fixed exception word needs at most $4k+O(1)$
bits. Rounding over cells and states between neighboring destination
bins cost $O(1)$ since the number of bins is fixed. In particular
\eqref{eq:rate-D0} permits total wire bound $Dk$ for
\begin{equation}\label{eq:rate-early-wires}
 D=2(1024\Lambda+18+8)+64.
\end{equation}
Locally a rank uses at most the number of records in its cell.
Each predicted table has at most $4k/t$ records, and each other
source or destination bin at most $\ceil{k/t}$. The incident
bound $2^{20}(k/t+1)$ of \eqref{eq:sparse} suffices.

All input programs fit exponent $2\eta$, including the masks,
since $2/t<\eta$. With the grid sizes verified below,
Lemma~\ref{lem:rate-formula} and the exterior evaluation give
\eqref{eq:rate-early-count}. Use a power of two large enough for
signed recovery of the column entries as in
Section~\ref{ssec:tables}. Expansion into words, markings,
determinants and projection indices bounds the absolute values
by $2^{\poly(n)}$, so scalar bit costs are polynomial. The sum
over $h$ and the usual prefix restrictions for sampling are
allowed. Force the root successor and each indicated successor
of a prefix on the original arcs, keeping the test as defined.
Section~\ref{ssec:sampling} now gives the relative and pointwise
guarantees with exact zero counts.

\paragraph{Cost over all early tests.}
Here $X+80<2^{39}$ and $W\ge0.35g>2^{-26}$, so $\eta>2^{-68}$.
Using $\log(8B)\le X+2$ in \eqref{eq:rate-early-count}, the
exception term is less than $0.49W$. Summing costs over an early
list, its thinnings and its predictions, and using
\eqref{eq:rate-visits}, gives exponent at most
\[
 1-H+e_s+\tau+p_{\rm th}+\nu_E+0.49W
       +2\eta+0.49W+W/128 < 1-g/1024 .
\]
Indeed $2\eta\le0.49W/166$ and
$e_s+\tau+p_{\rm th}+\nu_E<0.644g$. This bound includes generation
of the tests since $u_0+H\le1$. Membership in an individual test
scans a path in polynomial time. Apply the union procedure of
Section~\ref{ssec:union} to all tests, grouping costs by early
class and threshold. The expected number of draws from each
test per acceptance is at most one in the exact model and the
expected number of membership probes is the number of tests.
The caps and pointwise analysis there therefore give the same
time exponent for the union and the stated difference estimate.
A membership query to the union itself can scan all tests within
this bound.

\subsection{Ordinary signed sums, the common grid and inside orders}

For ordinary internal graphs take $D=2^{17}$ and $z=z_o/4$.
The cap of $k+1$ used vertices permits discarding profiles with
more than $2(k+1)$ present variable incidences before contraction.
Use the same rank bound with at most three marks per incidence
and the fixed words of Section~\ref{ssec:tables}. Even $512k$
extra bits cover all fixed words, states and rounding for large
$k$. Since $\Lambda\le508$,
\[
 2(64\Lambda+18+10)+512<2^{17}.
\]
The same local width bound applies. The exception enumeration and
used-column masks fit the remaining budget because
\[
  \eta_o\bigl(2\log(8\cdot 2^{85}/\eta_o)+1000\bigr)
     <3z_o/4.
\]
Here the extra factor per exception covers its marking bits on
the sheets and one column bit, as in Appendix~\ref{sec:saving}.
Local preparation of predicted tables costs exponent at most
$2^{24}/t$, absorbed by the strict inequality. Thus the
calculation of Lemma~\ref{lem:internal} takes exponent at most
$z_o$, including counters and fixed boundaries.

\paragraph{One choice of grid sizes.}
Both uses have $D/z\le2^{132}$. For the early case,
$\eta>2^{-68}$ gives $L<2^{69}$, $\Lambda<2^{75}$ and
$D<2^{87}$ by \eqref{eq:rate-early-wires}, while $z>2^{-33}$.
In Lemma~\ref{lem:rate-formula} we need at most 300 rounds since
$0.71^{300}2^{134}<1$. Use final side $2^{140}$.
The log side $v_j$ after $j$ backwards steps satisfies
\[
 v_0=140,\qquad v_{j+1}=2v_j+40+\log\ceil{v_j},
 \qquad v_j\le2^{j+8}.
\]
Indeed divide by $2^{j+1}$ and telescope using the preceding
bounds and $140+\sum_{j\ge0}(48+j)2^{-j-1}<256$.
For at most 299 steps this gives
$2^{21}10^7g_0^{12}/D<t$, so $2^{20}(k/t+1)$ incident bits
per table fit for large $k$. The scalar calculation uses the
same lemma in degree zero.

\paragraph{The length of the list of orders.}
For a prescribed family in the second assertion of
Proposition~\ref{prop:rate-prediction}, remove the paths missed
by every graph and assign each remaining path to its first
successful graph. Some graph has assigned mass at least
$2^{-gk}N$ for large $k$, since $\nu_g<\nu_o$ and
$\nu_g+g/2<g$. Use the inside sampling proof of
Lemma~\ref{lem:region} at every graph with fresh draws and
parameter $v=g$. Conditional on the graphs the assigned families
are fixed. As in Section~\ref{ssec:insides}, some branch and
some outside choice have at least this fraction $2^{-gk}$ of
desired forests among their compatible ones, since the total
number of passing paths is at most $N$. The projection law hits
that part with probability at least $2^{-gk}/4^{q'}$ per draw,
where $q'$ is the number of ports per direction. No outside
choice has to be found. This includes $q'=0$ using uniform
rooted cycle sampling.

The entering and leaving subsets together have size $2q'\le xk+2$
in a universe of size at most $2Bk+2$. Thus the number of branches,
including lengths and path endpoints, is at most
$2^{xk\log(8B/x)}\poly(n)$ by \eqref{eq:binom}, polynomial for
$x=0$. Draw $\ceil{4^{q'}2^{gk}}\poly(n)$ orders per branch,
allowing simultaneous amplification. After suppressing the root
this gives at most $xk+2$ strands per sample. The graph rate,
branch count and draws give list rate at most
\[
  g/2+x\log(8B/x)+g+x\le 2g+J(B,x).
\]
The Gram and restricted sum operations increase only the time.
Using the bit bound in Appendix~\ref{sec:saving}, the port
dimension, elimination and number of draws apart from $2^{gk}$
fit $2^{1000(q'+1)}\poly(n)$. The time exponent is at most
$g/2+g+z_o+J_{\rm time}(B,x)\le 2z_o+J_{\rm time}(B,x)$.
This completes the proof of Proposition~\ref{prop:rate-prediction}.

\section{Growing a region one micro at a time}\label{sec:rate-growth}

When we process the next micro, some of its vertices may already lie in
the current set $S$. We will sample only the runs outside $S$. Their
number depends on the crossings of $S$, so we will also need to choose
the order of the atoms. The reward for learning extra vertices at one
step is a lower list rate per vertex. At the end of the macro this
will give a smaller crossing bound for a larger hit.

Throughout this section put
\[
\begin{aligned}
 b&=\frac{g}{192m}, & r_s&=b/4, & \beta&=\frac{g}{512m},\\
 B_{\rm inc}&=\frac{16b}{r_s^3}, & B&=m B_{\rm inc}=\frac{1024m}{b^2},
 & X_0&=\ceil{\log(2B)}=86 .
\end{aligned}
\]
Write $T(P)$ for the unpadded support of a path $P$ and $P(I)$ for
its set of vertices in original positions $I$. Crossings count original
arcs with just one end in the given set.

\subsection{A mask for fresh runs}

Fix a set $S$ of size at most $Bk$ and a set $I$ of positions consisting
of at most $aM$ intervals. A \emph{fresh run} is a maximal nonempty
interval in $I$ on which the path stays outside $S$. In this subsection
$qk$ denotes the number of such runs. We adapt the experiment of
Section~\ref{ssec:masklaw} to a collection of runs whose pairing at the
ends is unknown.

\begin{lemma}[Fresh runs]\label{lem:rate-fresh}
Fix a rational $p$ with $r_s<p<1$ and fractions $u,h,q$ with
$0\le u$, $0\le q\le\min(h,1/2)$ and $u+h\le1$.
Suppose a nonempty family $\cA$ of at least $2^{-\beta k}N$ paths
has at least $uk$ visits to $S$ per path and exactly $hk$ fresh
vertices in $qk$ runs per path in $I$. Without knowing $\cA$ we
can generate lists indexed by $j$ with $0\le jk\le(1-u-h)k$ integral.
Each output $S'$ contains $S$ and adds at most $B_{\rm inc}k$ vertices.
With high probability some list $j$ contains an $S'$ such that for
one and the same $P\in\cA$,
\begin{equation}\label{eq:rate-fresh-hit}
 P(I)\subseteq S',\qquad
 |(S'\setminus S)\cap T(P)|\ge(h+j)k .
\end{equation}
The rate of list $j$ is at most
\begin{equation}\label{eq:rate-fresh-cost}
 w_j=h\log(1/p)+j\log(1/(1-p))+\beta
       +2B H_2(q/B)+H_2(q)+2q+2b .
\end{equation}
Its construction has time exponent at most $w_j+h+32q+3b$.
Polynomial amplification permits simultaneous hits for prescribed
families as in Lemma~\ref{lem:region}.
\end{lemma}

\begin{proof}
For $h=q=0$ output $S$ at $j=0$. Otherwise we may assume $qk\ge1$.

\paragraph{Cutting out the runs.}
Close the path through the root $*$ as in Section~\ref{ssec:forests}.
Merge adjacent intervals of $I$ and mark the gap immediately before
and after each resulting interval. For each marked gap guess the two
ends of its arc, allowing the root, and check the arc. Replace the
arc by a path through a new symbol specific to this gap. Require the
symbol to be used, with its only permitted predecessor and successor
the two guessed ends. These guesses cost a polynomial factor since
the number of gaps is fixed. In completions we can forget the
positions of the symbols. Contracting them on a single cycle through
the root still gives a genuine path.

Call the root, the symbols and the vertices of $S$ old. Each fresh
run now has an old vertex on each side. Remove the runs including
their incident arcs, retaining all old vertices even when isolated.
Let $U,V$ be the sets of old tails and heads of the removed portions.
Both have size $qk$ and they can intersect. Try them as unordered
sets, at cost at most
\[
 \binom{\floor{Bk}+O(1)}{qk}^{\!2}
       \le 2^{2B H_2(q/B)k}\poly(k)
\]
by \eqref{eq:binom}. Use fixed orders on the two sets.

For the analysis retain a record $y$ of the remaining vertices and
arcs, the symbol guesses and $U,V$, omitting the pairing of the
removed portions. The retained strands give a bijection from $V$ to
$U$, with a trivial strand at each isolated endpoint. Write $Y$ for
the retained genuine vertices outside $S$, so $|Y|\le(1-u-h)k$.
A filling $X$ pairs $U$ bijectively to $V$ by directed runs with
nonempty interiors. They use in total $hk$ distinct genuine interior
vertices outside $S$ and respect the allowed arcs at the symbols.
Such a filling is compatible with $y$ exactly when its interior
$D_X$ avoids $Y$ and the two bijections compose to one cycle.
Indeed the record fixes the remaining length and contains all old
visits. This also covers a vertex in both $U$ and $V$.

Use the records realized by cutting the paths of $\cA$. Denote by
$M_y$ the number of compatible fillings and by $A_y$ the number
arising from the original cuts of paths of $\cA$ at this record.
Then
\[
 \sum_y A_y=|\cA|,\qquad
 \sum_y M_y\le N\binom{k}{qk}\poly(k).
\]
For the second inequality fix the contracted path and place the
distinguished symbols in its gaps in polynomially many ways.
Each removed run
is a whole positive-length excursion between successive old visits.
There are at most $k$ such excursions and choosing which $qk$ to
remove recovers the record and filling, including both endpoint sets.
Fix a record with
\begin{equation}\label{eq:rate-favorable}
 \frac{A_y}{M_y}\ge\frac{2^{-\beta k}}{\binom{k}{qk}\poly(k)} .
\end{equation}
Call its $A_y$ fillings favorable. For the guessed symbols and
endpoints try powers of two $M_*$ including a scale with
$M_y\le M_*\le2M_y$. The trivial bound $M_y\le n^{O(k)}$ suffices.
Neither the record nor $Y$ is supplied.

\paragraph{Sampling a filling.}
For a red set $R$ of genuine vertices outside $S$ consider all
fillings with $D_X\subseteq R$. Let $x_X$ be the vector of all square
minors of the permutation matrix of the filling, including the empty
minor. Its dimension is at most $D=4^{qk}$. Put
\[
 G_R=\sum_{X:\,D_X\subseteq R}x_Xx_X^\top,\qquad
 L_X(R)=\sup_{v^\top G_R v>0}
                 \frac{(v^\top x_X)^2}{v^\top G_R v}
                 \quad(D_X\subseteq R).
\]
On independent coordinates $L_X(R)=x_X^\top G_R^{-1}x_X$ by
Cauchy--Schwarz. This is the diagonal of the projection of
Lemma~\ref{lem:projection}, so it is in $[0,1]$ and the sum over
fillings is $\rank G_R$. When $R\cap Y=\varnothing$, compatibility
with $y$ is a linear function of the minors by \eqref{eq:minors}.
Using this function in the supremum gives
\begin{equation}\label{eq:rate-leverage}
       L_X(R)\ge 1/M_y\qquad
       \text{for every favorable filling present in }R .
\end{equation}
In the initial red graph draw a filling so that each present $X$
has probability at least $L_X(R)/(2D)$, allowing failure at rank
zero. We justify this guarantee and the precision costs below, using
the convention of Section~\ref{ssec:sampling} for repaired estimates.

\paragraph{Detecting extra vertices.}
Choose independent latent probabilities $l_v$ for vertices outside
$S$, equal to $r_s$ with probability $(1-p)/(1-r_s)$ and one
otherwise. Draw the initial red bits independently at these
probabilities, giving independent marginals $p$. After drawing $X$,
force $D_X$ red and redraw the other bits at the same latent
probabilities. Write $\E_l$ for expectation in this redraw law and set
\[
 f(R)=\min(1,M_* L_X(R)),\qquad
 \Phi=\E_l f(R),\qquad
 t_v=\frac{\E_l[f(R)\ind_{\{v\in R\}}]}{\Phi}
              \quad(v\notin S\cup D_X).
\]
Accept for $\Phi\ge 2^{-bk}$ and reject for $\Phi<2^{-bk}/4$,
allowing either decision in between. On acceptance output $S$
enlarged by $D_X$ and all vertices with $l_v=r_s$ and
$t_v\le r_s-r_s^2$. Further vertices with $l_v=r_s$ are allowed
up to $t_v\le r_s-r_s^2/2$.

The redraw law tilted by density $f/\Phi$ has divergence at most
$\log(1/\Phi)\le bk+2$ on acceptance. By
Section~\ref{ssec:entropy} this dominates the sum of the marginal
divergences. Each reported vertex outside $D_X\cup S$ contributes
at least $r_s^3/(8\ln 2)$, since the second derivative of Bernoulli
divergence in its first argument on $(0,r_s]$ is at least
$1/(r_s\ln 2)$. Thus $hk+8(\ln 2)(bk+2)/r_s^3\le B_{\rm inc}k$
for large $k$. Enforce the size cap even on failed estimates.

\paragraph{A simultaneous hit on one path.}
Fix a favorable $X$ and condition first just on $D_X$ being red,
an event of probability $p^{hk}$. Off $D_X$ the latent variables
still have their original law. Fix them arbitrarily outside $Y$.
As in Section~\ref{ssec:latent}, provisionally give the undecided
vertices of $Y$ probability $r_s$. Initially $\Phi\ge(1-r_s)^k$
by the event of avoiding $Y$ and \eqref{eq:rate-leverage}.
While some undecided vertex could be changed to one with $\Phi$
remaining at least $(1-r_s)$ times its current value, choose one
by a fixed rule and reveal its actual latent probability. Keep
the draw even if it is low.

When this stops, let $jk$ be the number still undecided. Require
them all to draw $r_s$, with conditional probability at least
$(1-p)^{jk}$. This leaves
\[
 \Phi\ge(1-r_s)^{2k}\ge2^{-bk},
 \qquad -2\ln(1-r_s)\le 2r_s/(1-r_s)<b\ln 2 .
\]
For each last undecided vertex, changing its probability to one
computes the expectation of $f$ conditional on its being red.
The stopping condition gives $t_v<r_s(1-r_s)$, so all $jk$ are
reported. They belong to the same path as $D_X$ and are outside
$S\cup D_X$. Also $jk\le |Y|$, which gives the required index cap.

For fixed latent probabilities conditional only on $D_X$ being
red, the remaining initial red bits have precisely the redraw law.
The conditional probability of actually sampling $X$ is at least
\[
                 \E_l[L_X(R)/(2D)]\ge\Phi/(2DM_*).
\]
Average over a uniform favorable filling and its deferred histories
before the final low outcomes. Some $j$ has probability at least
$1/(k+1)$. Since sampling distinct fillings gives disjoint events,
the one-trial probability of \eqref{eq:rate-fresh-hit} for this $j$
is at least
\[
 \frac{A_y\,p^{hk}(1-p)^{jk}2^{-bk}}{2DM_*(k+1)} .
\]
For each $j$, symbol guess, endpoint choice and scale, take
\[
 \ceil{p^{-hk}(1-p)^{-jk}D\binom{k}{qk}2^{\ceil{(\beta+2b)k}}}
             \poly(n)
\]
independent trials. Place their outputs on the corresponding list.
The algorithm never needs to infer $j$ from the observation.
By \eqref{eq:rate-favorable} the extra $b$ in the exponent gives
slack for amplification. Including the two endpoint sets gives
\eqref{eq:rate-fresh-cost}.

\paragraph{Estimating all directions of the Gram matrix.}
Use the word encoding of Section~\ref{ssec:outsides} in tail order.
Each letter specifies one red interior vertex and either continuation
or a final arc to a specified head. Check the arcs and maintain the
subset of used heads, requiring all at the end of the $hk$ letters.
Each run must be nonempty. Use one exterior pool for the interiors.
This gives a unique simple word per filling, including when a head
is also a tail. For the minor on row and column sets $A,C$ of
equal size require the head to lie in $C$ exactly when the tail
lies in $A$. For such a tail pay the sign from previously used
larger heads in $C$. The resulting coefficient is the minor.
We may restrict to any prefix of this encoding.

Write $G$ for the Gram sum, unrestricted or with a given prefix.
Run \eqref{eq:sketch} with the same signs and letter matrices for
all minors. Arrange the output as a matrix $Z$ with a row per minor
and let $W=ZZ^\top/C_0$ with $C_0$ the normalization of that sketch.
For any fixed vector $v$, applying Lemma~\ref{lem:sketch} to scalar
coefficients $v^\top x_X$ gives
\[
 \E[v^\top W v]=v^\top Gv,\qquad
 \E[(v^\top Wv)^2]\le \poly(k)(v^\top Gv)^2 .
\]
A sample costs $2^{hk}D^2\poly(n)$ bit operations, allowing the
$2^{qk}$ head states per minor and all outer products. The entries
have polynomial bit length.

Every $W$ annihilates the kernel of $G$ almost surely by positivity
and the mean on a basis of that kernel. On the range of $G$ conjugate
$W$ by the inverse square root of $G$ for the analysis. The resulting
matrix has identity mean and diagonal second moments bounded by
$\poly(k)$. By positive semidefiniteness and Cauchy--Schwarz the
same bound holds for every entry. For $0<\epsilon_0<1/10$, averaging
$D^2\epsilon_0^{-2}\poly(k)$ independent samples therefore makes the
expected squared Frobenius error at most $\epsilon_0^2/10^4$. With
probability at least $0.9$ the operator error is at most
$\epsilon_0/20$ by Markov's inequality. In the original coordinates
this gives relative error $\epsilon_0/20$ in positive semidefinite
order.

Take $O(\log(2/\delta_0))$ independent means. Return one within
factors $1\pm\epsilon_0/4$ of more than half of the means in this
order, requiring the comparison in both directions. Report failure
if none exists. Except with probability $\delta_0$ a strict majority
are good, hence pass against each other, and any returned mean
passes against some good one. This yields
\[
     (1-\epsilon_0)G\preceq\widehat G\preceq(1+\epsilon_0)G .
\]
In particular the kernel is exact. On independent coordinates,
inverse quadratic forms are accurate within the reciprocal factors.

\paragraph{Using the estimates.}
For the initial draw take $\epsilon_0=1/(1000k)$ and use the inverse
$A$ of the unrestricted estimate on independent coordinates. At each
prefix sample the next letter proportionally to
$\tr(A\widehat G_{\rm child})$ for the child prefixes on the same
coordinates. The exact trace with this $A$ sums the approximate
inverse quadratic weights over the fillings with the given prefix,
and each estimated trace has relative error at most $\epsilon_0$
since $A$ is positive definite. Compared with sampling with weights
$L_X(R)$, each filling has probability ratio at least
\[
 \left(\frac{1-\epsilon_0}{1+\epsilon_0}\right)^{k+1}>\frac12 .
\]
One factor accounts for replacing the inverse in the weights of
the entire distribution, and at most $k$ factors account for the
successive conditional draws. This proves the claimed lower bound
since the sum of the weights is at most $D$.

For redraws use $\epsilon_0=r_s^2/10^5$, $z=2^{-\ceil{bk}}$ and
a dyadic grid of mesh at most $zr_s^2/10^5$ for rounding the clipped
inverse quadratic value $f$. As in Section~\ref{ssec:masktime},
take $O(z^{-2}r_s^{-4}\log(2n/\delta_0))$ independent redraws.
Except with probability $\delta_0$ the empirical denominator and
all numerators computed with exact $f$ are within $zr_s^2/1000$
of their expectations by the bounded-variable estimate. Replacing
$f$ by its estimate adds at most $2\epsilon_0$ times the exact
empirical denominator plus the mesh to each error. Accept at
estimated denominator at least $3z/4$ and report low vertices at
estimated ratio at most $r_s-3r_s^2/4$. These bounds ensure
acceptance for $\Phi\ge 2^{-bk}$, give $\Phi\ge z/2$ on acceptance
and bound the ratio errors then by $r_s^2/8$. Thus all decisions
meet the required tolerances.

Use the repair and rejection caps of Section~\ref{ssec:sampling}
and charge failures over the full capped computation. Logarithms
of reciprocal failure budgets are polynomially bounded. Each mean
has a common denominator of polynomial bit length. For comparisons
use exact symmetric elimination, rejecting a negative pivot or a
zero diagonal with a nonzero remaining row and dropping zero rows.
After clearing common denominators, the Schur complements and
inverse entries are ratios of minors with $O(D\poly(n))$ bits,
as in Section~\ref{ssec:projection}. Inverse entries can use a
common determinant denominator, and there are only polynomially
many child weights per step. Thus exact comparisons, inversions
and traces with reduced fractions fit $D^{10}\poly(n)$ bit time
by elementary arithmetic. The samples and means at either precision
fit together with these operations in $2^{hk}D^{16}\poly(n)$ per
Gram estimate. Including redraws costs at most
$2^{(h+32q+3b)k}\poly(n)$ per trial. This proves the lemma.
\end{proof}

\subsection{The list for a prefix of a macro}

Process the $m$ micros of a macro in order, trying all choices from
permutations of the atoms in Section~\ref{sec:rate}. For each ordered
prefix of micros do the computation once and share its lists across
all continuations. The number of orders is a constant. This sharing
will let us analyze one macro at a time even though the next set
depends on all earlier draws in that macro.

Set
\[
\begin{aligned}
 \lambda&=10^{-4}, & C&=1.55, & \rho&=2^{-55},\\
 A&=2X_0+3\ceil{\log(1/(0.4ag))}+6=292,
 &\Theta&=1+1.02aA, &\lambda_i&=\lambda\Theta^{i-m}.
\end{aligned}
\]
Start with the empty set and $L_0=U_0=E_0=0$.
At depth $i$ we keep a profile of all the choices of fractions so
far. Its list rate is at most $U_i=L_i+E_i$. For a fixed center with
support $T$, we call an entry $S$ a hit at this depth if
$|S\cap T|\ge L_i k$. The numbers $L_i,E_i$ come from the profile
alone. Send every nonempty prefix list for early handling at rate
$U_i$ with gap $g$. After sending, retain it for further processing
only if
\begin{equation}\label{eq:rate-retain}
                 E_i\ge -g-\Delta,\qquad L_i\le0.01 .
\end{equation}
For a retained prefix, including the empty one, put
\[
                   d_i=2(E_i+Cg).
\]
We will use $d_i k$ as a crossing limit at intermediate steps.

For step $i$ apply Lemma~\ref{lem:rate-fresh} at each parent entry
with $I$ the unpadded positions of the next micro and
\[
 p_i=1/2-\lambda_i,\qquad u=\max(0,L_{i-1}-e_s),\qquad
 Q_i=0.51a d_{i-1}.
\]
Try all feasible integral counts having fresh fraction $h_i$, run
count divided by $k$ equal to $q_i$, and additional fraction $j_i$
with
\[
 0\le h_i\le a+\rho,\qquad 0\le q_i\le Q_i,\qquad
 0\le j_i\le 1-u-h_i .
\]
For $h_i=q_i=0$ keep the same set at $j_i=0$. Each micro has at most
$aM$ intervals and at most $ak+O(t)\le(a+\rho)k$ positions for
large $k$. The size of an entry at depth $i$ is at most
$iB_{\rm inc}k\le Bk$. Pool the outputs over all parent entries of
the same profile and keep the extended profiles separate. There are
only polynomially many profiles because $m$ is fixed.

Use the recurrences
\begin{equation}\label{eq:rate-rec}
\begin{aligned}
 L_i&=L_{i-1}+h_i+j_i-e_s,\\
 E_i&=\Theta E_{i-1}+Cg(\Theta-1)
     +\lambda_i(2.9h_i-2.88j_i)+\beta+2b+e_s .
\end{aligned}
\end{equation}
For a parent hit every group member has at least $uk$ old visits
by the support discrepancy from $T$. When the mask succeeds on a
subfamily of this group, at most $e_s k$ of the new visits in
\eqref{eq:rate-fresh-hit} can be off $T$. This proves the hit
condition for the child. Also the child misses at most $ek$ of
the center's vertices in the new micro by the discrepancy on atoms.
It retains all earlier hits since it contains the parent set.

\paragraph{Excess and list rate.}
Write $F_i=\sum_{\ell\le i}h_\ell$, $J_i=\sum_{\ell\le i}j_\ell$
and $F=m(a+\rho)$. The bias in step $i$ is chosen so that
$\Theta\lambda_{i-1}=\lambda_i$. Consequently \eqref{eq:rate-rec}
gives exactly
\begin{equation}\label{eq:rate-excess}
 E_i=\lambda_i(2.9F_i-2.88J_i)
     +\left(Cg+\frac{\beta+2b+e_s}{\Theta-1}\right)(\Theta^i-1).
\end{equation}
In particular
\[
\begin{aligned}
 E_i&\le E_{\max}-2.88\lambda_i J_i,\\
 E_{\max}&=2.9\lambda F+
     \left(Cg+\frac{\beta+2b+e_s}{\Theta-1}\right)(\Theta^m-1)
       <10.684g .
\end{aligned}
\]
Thus $g\le d_i\le d=28g$ for a retained prefix by
\eqref{eq:rate-retain}. At each step $i$ starting at such a parent,
$0.4ag<Q_i\le 0.51ad<1/2$.

To verify the rate bound, use monotonicity of entropy up to $1/2$
and $H_2(x)\le x(\log(1/x)+2)$ to obtain
\[
\begin{aligned}
 2B H_2(q_i/B)+H_2(q_i)+2q_i
 &\le Q_i\left(2\log B+3\ceil{\log(1/(0.4ag))}+8\right)\\
 &\le A Q_i=(\Theta-1)(E_{i-1}+Cg).
\end{aligned}
\]
Also $\log(1/p_i)\le 1+2.9\lambda_i$ and
$\log(1/(1-p_i))\le 1-2.88\lambda_i$ by integrating $1/x$,
using $2/(1-2\lambda)<2.9\ln2$ and $2/(1+2\lambda)>2.88\ln2$.
It follows from \eqref{eq:rate-rec} that $U_i-U_{i-1}$ dominates
\eqref{eq:rate-fresh-cost}, even for a null extension. This proves
the list bound by induction.

\paragraph{Pruning and time.}
If the center is unhandled, any hit $S$ on a nonempty prefix satisfies
\[
 L_i\le |S\cap T|/k<U_i+g+\Delta .
\]
Indeed the early threshold after rounding is at most this upper
bound, and a threshold above one gives the inequality automatically.
Thus $E_i\ge-g-\Delta$ and \eqref{eq:rate-excess} implies
\[
 J_i\le \frac{E_{\max}+g+\Delta}{2.88\lambda_i}.
\]
Substitute this into
$U_i\le F+(1-2.88\lambda_i)J_i+E_{\max}$ to get
\begin{equation}\label{eq:rate-hitcap}
 U_i+g+\Delta\le F+\frac{E_{\max}+g+\Delta}{2.88\lambda_i}
   <\begin{cases}
     0.01 & (1\le i<m),\\
     2.32\alpha & (i=m).
    \end{cases}
\end{equation}
Here the first bound holds even with $\lambda_i=\lambda\Theta^{-m}$.
In particular \eqref{eq:rate-retain} preserves the hit.

The construction time includes the largest children even if sent
immediately to early handling. Add the parent rate to the time
exponent of Lemma~\ref{lem:rate-fresh}. In the affine upper bound
just proved substitute $j_i=1-u-h_i$, since its coefficient is
positive. As $L_{i-1}-u\le e_s$ and $u\le0.01$, this gives at most
\[
\begin{aligned}
 1+E_{\max}+e_s
 &-2.88\lambda\Theta^{1-m}\cdot0.99+(1+5.78\lambda)(a+\rho)\\
 &\quad +(A+32)\,0.51 a d+\beta+5b <1-g .
\end{aligned}
\]
In particular the bound on $j_i$ from old visits is used inside
the time estimate. All preliminary calls below together have
exponent at most $0.01+E_{\max}+g/16<0.02$ since their prefix
lists passed \eqref{eq:rate-retain}. The early tests themselves
are charged in Section~\ref{sec:rate-prediction}.

\subsection{How preliminary enlargement limits crossings}

At each retained nonempty prefix, including the terminal level, apply
the preliminary procedure of Section~\ref{sec:rate-prediction} to
each set $S$ at all $96$ cutoffs. For cutoff $L$ send the enlarged
list at rate $U_i+g/16$, gap $H_L$ and $X=752+128L$. Indeed at most
$RLk\,2^{2\Lambda}$ vertices are added, where $R$ counts rounds
and $\Lambda=348+64L$, giving
\[
 1+\max\{86,\log(2RL)+2(348+64L)\}<752+128L .
\]
Keep the original $S$ for the next micro and for extracting inside
orders.

Fix one entry $S$, write $z=|S\cap T|/k$, and take any
$E'\ge U_i-z$. We claim that for an unhandled center fewer than
$2^{-\nu_g k}N$ group members have more than $2(E'+Cg)k$ crossings
at $S$. To prove it, close the path with the root placed inside.
The number of nonempty excursions is at least half the number of
original crossings. Let $Y_L k$ count their interior vertices for
lengths from $1$ to $L$, including excursions incident with the root.
Put
\[
      Z_L=g/16+\Delta+e_s+g/512+L g/128+H_L .
\]
Write $L'\prec L$ for consecutive cutoffs. The number of nonempty
excursions divided by $k$ is at most
\[
 Y_1+\sum_{L'\prec L}\frac{Y_L-Y_{L'}}{L'+1}
                  +\frac{1}{2^{31}+1}.
\]
This follows by charging at least $L'+1$ vertices to each excursion
of length in $(L',L]$, and treating lengths above $2^{31}$ with
the last term. The coefficients of the cumulative $Y_L$ are
nonnegative and sum to one. Summing the corresponding differences
of $Z_L$ gives
\begin{equation}\label{eq:rate-ladder}
 Z_1+\sum_{L'\prec L}\frac{Z_L-Z_{L'}}{L'+1}
                  +\frac{1}{2^{31}+1}<1.535g<Cg .
\end{equation}
Hence any path violating the claimed crossing limit satisfies
$Y_L\ge E'+Z_L$ for some cutoff. Otherwise substituting $E'+Z_L$
in the upper bound would give fewer than $(E'+Cg)k$ excursions.

If at least $2^{-\nu_g k}N$ paths in the group violate the limit,
one cutoff has this gain on more than $2^{-\nu_{\rm pre} k}N$
paths for large $k$, since $\nu_g<\nu_{\rm pre}$. On one such path
some preliminary output covers all but at most $gk/128$ of the
excursions through at most $L$ vertices. Their interiors are disjoint
and outside $S$, with at most $e_s k$ vertices off $T$ in total.
The enlarged hit with $T$, divided by $k$, is at least
\[
 z+Y_L-Lg/128-e_s
 \ \ge\ U_i+g/16+\Delta+H_L+g/512 .
\]
This suffices after rounding for early handling, proving the claim.
For any hit we may take $E'=E_i$, which gives $d_i k$ as asserted.
The empty set has no original crossings.

\subsection{A schedule for all macros}

Use fresh trials for each new list application once its inputs are
fixed. Require the preliminary missed-mass bounds simultaneously for
all groups and entries. For each mask call require simultaneous hits
for the subfamilies of group members meeting the parent crossing and
visit bounds and having prescribed fresh and run counts in the new
micro, whenever their size meets Lemma~\ref{lem:rate-fresh}.
These families are fixed before the new draws. The logarithm of the
number of events is polynomial in the input, even over all prefix
outputs and ordered choices of atoms. Thus the usual conditional
union bound with polynomial amplification applies. Fix outcomes
with these guarantees and a heavy group whose center is unhandled.

For the proof draw a uniform permutation of the $M$ atoms and
examine a single macro in isolation. Expose its micros in order.
At each successful step choose a hit deterministically from the
shared lists, using only this macro's exposed prefix and the fixed
group. For example take the first successful profile and output
in a fixed order in the argument below. Since the choices use
the same lists for every continuation, the next micro conditional
on the prefix is still a uniform $aM$-subset of the remaining
atoms. We expose no other macro here, so there are at least
$(1-\alpha)M$ atoms left.

Suppose the choices have succeeded through step $i-1$, starting
with the empty set. The current $S$ is fixed conditional on this
prefix. Write $d'=d_{i-1}\ge g$. Except for fewer than
$2^{-\nu_g k}N$ members, all paths in the group have at most
$d'k$ crossings at $S$. Fix such a path and give each atom weight
equal to the number of these crossing arcs internal to the atom
divided by $k$. The weights are in $[0,2/M]$ for large $k$ and
sum to at most $d'$. The sum $W$ in the next micro has conditional
expectation at most
\[
                  ad'/(1-\alpha)<1.004ad'.
\]
Reveal the $aM$ atoms one at a time without replacement. Exchanging
two candidates in the remaining permutation couples the continuations
and changes the selected sum by at most $2/M$. Thus the differences
of the successive conditional expectations have absolute value at
most $2/M$. Section~\ref{ssec:entropy} gives, conditionally on the
prefix,
\[
 \Pr[W>1.01ad']\le
 \exp\bigl(-0.006^2 a(d')^2M/8\bigr)<1/(8n_0m).
\]

Averaging over the paths satisfying the crossing limit and applying
Markov's inequality, except with probability below $1/(4n_0m)$
at least half of them satisfy $W\le1.01ad'$. Each selected atom
has at most one more run of outside vertices than half its internal
crossing count. Joining adjacent atoms can only decrease this number.
It follows for all these paths that
\[
            q_i\le W/2+aM/k\le 0.51ad'=Q_i
\]
for large $k$. They number at least $2^{-\mu K}N/4$ since the group
is heavy and $\mu<\nu_g$. They also meet the old visit bound. Some
pair $(h_i k,q_i k)$ accounts for at least $2^{-\beta k}N$ paths
since $\mu<\beta$ and there are at most $(k+1)^2$ pairs.
Lemma~\ref{lem:rate-fresh} now supplies a child hit on some list
$j_i$, preserving the previous sets and missing at most $ek$ of the
center's vertices in the new micro. The pruning tests preserve it
by \eqref{eq:rate-hitcap}. This choice uses only the newly exposed
prefix.

The conditional failure bound at each step gives failure probability
below $1/(4n_0)$ for this macro. All macros have the same marginal
exposure law. A union bound over the $n_0$ macros therefore gives a
single permutation successful for every macro of the fixed group.
We have tried every permutation, and different groups may use
different ones. Each selected terminal set misses at most $me k$
vertices of its own center macro.

\subsection{Terminal size and crossing profiles}

At a selected terminal set $S$ write $z=|S\cap T|/k$. Its macro
contributes at least $(\alpha-me)k-O(t)$ to this hit. Since
$1-n_0(me+e_s)>0.999$, we obtain using \eqref{eq:rate-hitcap}
\[
                      0.999\alpha\le z\le 2.32\alpha .
\]
Put $\kappa_0=2.88\lambda$. We have two upper bounds on $L_m$,
namely $z$ and $F+J_m$. Since $0<\kappa_0<1$, their convex
combination and \eqref{eq:rate-excess} give
\[
\begin{aligned}
 U_m-z
 &\le(1-\kappa_0)z+\kappa_0(F+J_m)+E_{\max}-\kappa_0 J_m-z\\
 &=E_{\max}-\kappa_0(z-F).
\end{aligned}
\]
Taking this last expression as $E'$ in the preliminary argument
gives crossing limit $d(x)k$, where
\begin{equation}\label{eq:rate-crossing}
 d(x)=2\bigl(E_{\max}+Cg-\kappa_0(\alpha x-F)\bigr),
                  \qquad x=z/\alpha .
\end{equation}
This affine function decreases with $x$, with $d(2.32)>0$ and
$d(0.999)<28g$. Thus a larger terminal hit reduces the number of
crossings we need to allow.

Try every possible integer $zk$ in the stated range and use the
terminal lists with $L_m\le z$ and $U_m\le z+E_{\max}$. These
tests use just the profiles. From now on index the macros by $i$,
write $z_i$ for their guesses and put $x_i=z_i/\alpha$. For an
unhandled center we have proved existence of a profile and entries
$S_i$ with the exact hits $z_i k$. Define $\F$ to be the members
of its group satisfying the crossing limits $d(x_i)k$ at all $S_i$.
The number of excluded members is at most
$n_0 2^{-\nu_g k}N$, so
\[
                    |\F|\ge 2^{-\mu K}N/2
\]
for large $k$. The profile and $\F$ used here are for analysis only.

\subsection{Representatives and insertion costs}

For each terminal entry of macro $i$ obtain inside orders with limit
$d(x_i)k$ by Section~\ref{sec:rate-prediction}. On the vertex set
of each returned order try all deletions of at most $e_s k$ vertices,
keeping normalized sizes in $[z_i-e_s,z_i]$ and deduplicating within
each profile and size. As in Section~\ref{ssec:representatives},
require simultaneous hits on all families $\F$ just described.
Their mass exceeds $2^{-\nu_g k}N$ for large $k$, and the terminal
lists can be fixed before the new draws. Even all choices of $n_0$
sets and a center give only $2^{\poly(n)}$ events.

For the desired entry $S_i$ take an order from some path in $\F$.
Deleting its vertices off $T$ gives a representative
\[
       R_i\subseteq S_i\cap T,\qquad
       |(S_i\cap T)\setminus R_i|\le e_s k
\]
by the support discrepancy in both directions. It misses at most
$(me+e_s)k$ vertices of its macro. On any $P\in\F$, the memberships
in $S_i$ and $R_i$ differ on at most $2e_s k$ path vertices, counting
also those of $P$ off $T$. Since each change affects at most two arcs,
$R_i$ has at most $(d(x_i)+4e_s)k$ crossings there. In particular
the same $R_i$ works for every path in $\F$.

The original list rate is at most $z_i+E_{\max}$, and there are at
most $2^{H_2(e_s)k}$ deletions per order by \eqref{eq:binom}.
For a representative of size $wk$ the resulting list rate is at
most
\[
          w+E_{\max}+2e_s+2g+J(B,d(x_i))+H_2(e_s),
\]
where one $e_s$ of slack is allowed. The time exponent to construct
all representative lists is at most
\[
 2.32\alpha+E_{\max}+2z_o+J_{\rm time}(B,d(0.999))+H_2(e_s)<0.01 .
\]

Use the insertion rule of Section~\ref{ssec:insert} with threshold
$4g$. For each original representative list $\cL$ of size class $wk$
and current union $U$, group the entries by overlap $yk=|U\cap R|$.
For $y\ge4g$ discard the group when it contains more than
$|\cL|\,2^{-yk+\ceil{4gk}}$ entries. Before doing so, for each
such overlap value send uniform samples from the whole nonempty
list $\cL$ at rate $y-2g$ for early handling. Share these samples
over all $U$. A discarded group has fraction greater than
$2^{(-y+4g)k}$ in $\cL$, so polynomial amplification and a union
bound over at most $2^n$ possible unions suffice to hit every
discarded group simultaneously. If $U\subseteq T$, such a sample
has hit at least $yk$ with $T$, sufficient since
$y-2g+\Delta+g<y$. Thus no needed insertion for an unhandled
center is lost. For $y<4g$ the whole list fits the same bound.

Consequently, when a retained representative adds $(w-y)k$ vertices,
its rate contribution above $w-y$ is at most
\begin{equation}\label{eq:rate-insertion}
             E_{\max}+2e_s+2g+J(B,d(x_i))+H_2(e_s)+4g .
\end{equation}
One can scan the original list once per prefix union, keeping size
and overlap counts as profile indices and deduplicating unions
within each profile. There are polynomially many profiles since
$n_0$ is fixed.

\section{Balancing and joining the three lists}\label{sec:rate-join}

\subsection{Private vertices under a balanced partition}

Take the representatives of Section~\ref{sec:rate-growth} for a
group still requiring coverage. Put $c_*=0.999$, $b_*=2.32$ and
$m_0=n_0/3$. Locate $Z=\sum_i z_i=\sum_i x_i/n_0$ in a bin
$[x,y]=[j/1000,(j+1)/1000]$, $999\le j<2320$. At an endpoint
either applicable bin suffices. The representatives cover at least
$c_*k$ vertices since $n_0(me+e_s)<1-c_*$. Their total size is at
most $yk$, and each has size at most $b_*\alpha k$.

Partition the indices uniformly into three groups of size $m_0$.
Let $Y$ be the number of vertices private to a specified group,
divided by $k$. A vertex covered $j\ge1$ times is private to this
group with probability $p_j=(m_0)_j/(n_0)_j$, with falling factorials
and value zero for $j>m_0$. Put $p_0=1$. The successive decreases
$p_j-p_{j+1}=p_j(n_0-m_0)/(n_0-j)$ for $j<n_0$ are nonincreasing.
Thus both lines interpolating successive values at $1,2$ and $2,3$
are lower bounds at all positive integers. Summing gives
\begin{equation}\label{eq:rate-pmin}
 p=\E Y\ge p_*=\max\{c_*(2p_1-p_2)-y(p_1-p_2),\
                   c_*(3p_2-2p_3)-y(p_2-p_3)\}.
\end{equation}

The negative covariance for disjoint incidence sets gives a useful
improvement here. Write $j_v$ for the multiplicity of a covered vertex.
Set
\[
 F_*=c_*(6p_2-6p_3)-y(2p_2-3p_3).
\]
\begin{lemma}\label{lem:rate-var}
For every bin,
\[
 \Var(Y)\le V(p)=
 b_*\alpha p(1-p)-\frac{2}{n_0+18}
 \left(F_*^2-\frac{b_*^2}{9n_0}\right).
\]
\end{lemma}
\begin{proof}
Suppose two vertices of multiplicities $a,b$ share $c$ indices.
Conditional on the first being private, the second is private with
probability at most $p_{b-c}$ by sampling without replacement.
Convexity between $0$ and $b$ bounds their covariance by
$p_a(1-p_b)c/b$, valid also when $p_a=0$. Summing this bound over
ordered pairs and dividing by $k^2$ gives
\[
 k^{-2}\sum_i\left(\sum_{v\in R_i}p_{j_v}\right)
       \left(\sum_{w\in R_i}\frac{1-p_{j_w}}{j_w}\right)
 \le b_*\alpha k^{-1}\sum_{v\ \mathrm{covered}}p_{j_v}(1-p_{j_v})
 \le b_*\alpha p(1-p).
\]
Indeed $p_j$ and $(1-p_j)/j$ both decrease by convexity. On each
$R_i$ their mean product is at least the product of their means,
as follows by summing products of pairwise differences. Use the
bound on $|R_i|$, sum by incidences and apply concavity with
probability zero on the uncovered vertices.

For $c=0$ the joint probability is $p_{a+b}\le p_ap_b\exp(-2ab/n_0)$,
taking $p_j=0$ beyond the range. If $a+b\le m_0$, the ratio of
corresponding factors of $p_{a+b}/p_a$ and $p_b$ at $0\le i<b$ is
\[
 1-\frac{a(n_0-m_0)}{(n_0-a-i)(m_0-i)}\le1-2a/n_0 .
\]
Otherwise the joint probability vanishes. Put $f_j=\min(j,3)p_j$.
Using $1-e^{-u}\ge u/(1+u)$ at $u=2\min(a,3)\min(b,3)/n_0$
bounds the covariance above by $-2f_af_b/(n_0+18)$.

The line through the values of $f$ at 2 and 3 is a lower bound at
the positive integers. At 1 use $p_1\ge4p_2-3p_3$, and from 4 on the
line is nonpositive. Hence $k^{-1}\sum_{v\ \mathrm{covered}}f_{j_v}
\ge F_*>0$. Since $f_j\le1/3$, the contribution from pairs sharing
an index to the normalized sum of products is at most
$\sum_i(|R_i|/(3k))^2\le b_*^2/(9n_0)$. Subtract the correction for
the remaining pairs to obtain the lemma.
\end{proof}

For the rest of the join, $s$ denotes the following private fraction
and is unrelated to the bias in Section~\ref{ssec:rate-bias}.
\begin{equation}\label{eq:rate-private}
 s=10^{-6}\left(\floor{10^6 p_*}-
       \floor{\sqrt{\ceil{2\cdot10^{12} V(p_*)}}}-2\right).
\end{equation}
Section~\ref{sec:rate-check} verifies $s>0$,
$p_*-s-e_s>b_*\alpha$ and $2V(p_*)<(p_*-s-e_s)^2$.
The last inequality persists for $p\ge p_*$ by comparison of
derivatives. Writing $h=p-s-e_s>0$, Markov's inequality for
$(Y-p-\Var(Y)/h)^2$ gives
$\Pr[Y<s+e_s]\le\Var(Y)/(\Var(Y)+h^2)<1/3$.
A union bound gives a partition with all three private fractions
at least $s+e_s$. Try all balanced partitions. After restriction
to a path in $\F$ the desired private fractions are at least $s$.

\subsection{Three different bounds on row counts}

For groups $G_j$, $1\le j\le3$, use crossing limits
\begin{equation}\label{eq:rate-sizes}
 D_j=\sum_{i\in G_j}(d(x_i)+4e_s+2^{-50}),\qquad
 \sum_j D_j\le D_*=n_0(d(x)+4e_s+2^{-50}).
\end{equation}
This uses the affine decreasing function of
\eqref{eq:rate-crossing}. Each desired group union has fewer than
$D_j k$ crossings on every path of $\F$, with slack for closing the
path through the root. All prefix unions have size at most
$b_*k/3<0.78k$.

Use the row construction of Section~\ref{sec:lists}. For each group
union take inside orders with limit $D_j$ and set size bound $k$.
Record the two other memberships along each strand. A mask for group
$l\ne j$ has rate at most $D_j+H_2(D_l)$, since it uses at most
$D_j k+O(1)$ starting bits and at most $D_l k$ changes along the
strands. Complete the memberships on at most $e_s k$ missing vertices
and try deletions of at most $e_s k$ vertices. An order from a path
in $\F$ suffices for completing the exact masks on each chosen
union in $T$. Then deleting the vertices absent on any $P\in\F$
gives its required rows, all restrictions of the same three unions.
Deduplicate within side and size profile by all fields.

For a row size $a_j k$ let $E'_j\ge0$ bound the excess of the
list rate over $a_j$. Put $D'=D_*/3$ and
\begin{equation}\label{eq:rate-rows}
\begin{aligned}
 P(x)&=m_0(E_{\max}+2e_s+2g+J(B,d(x))+H_2(e_s)+4g),\\
 Q(x)&=2g+J(1,D')+2(D'+H_2(D'))+3e_s+H_2(e_s),\\
 E_\Sigma(x)&=3(P(x)+Q(x))+3\cdot10^{-6}.
\end{aligned}
\end{equation}
Then $\sum_j E'_j\le E_\Sigma(x)$. Indeed summing
\eqref{eq:rate-insertion} and using concavity and monotonicity of
$J(B,\cdot)$ gives $3P(x)$. The orders and masks give $3Q(x)$ by
the same argument for $J(1,\cdot)$ and $H_2$. Here $3e_s$ covers
two completion bits per missing vertex and the size lost to deletion.
The final term rounds each bound up to a multiple of $10^{-6}$.
One may take the least nonnegative multiple bounding the observed
list length at that size, allowing the same fixed polynomial factor
as in the upper bounds.

For generation time also bin the average of $x_i$ over a single
group. In its bin a prefix union has size at most $yk/3$, rate at
most $y/3+P(x)$ and crossing limit at most $D'$. Write
$d_{\max}=d(0.999)$ and $D_{\max}=m_0(d_{\max}+4e_s+2^{-50})$.
The initial representative construction has time exponent at most
\[
 b_*\alpha+E_{\max}+2z_o+J_{\rm time}(B,d_{\max})+H_2(e_s)<0.01.
\]
To the prefix rate add, respectively, for scanning an appendage
list or for taking an order and producing its labels,
\[
\begin{gathered}
 b_*\alpha+E_{\max}+2g+J(B,d_{\max})+H_2(e_s)+2e_s,\\
 2z_o+J_{\rm time}(1,D')+2(D_{\max}+H_2(D_{\max}))+3e_s+H_2(e_s).
\end{gathered}
\]
Both totals are below $0.98$. Return to the bin of $Z$ for the join.

\subsection{Keeping the entire shared key}

Write $A$ for the triple intersection, $X_{ij}$ for each exact pair
intersection and $D_i'$ for each private set. Let $C=A\cup X_{12}
\cup X_{13}\cup X_{23}$, and write $d_0,d_1,d_2,d_3$ for the sizes
of $C,D_1',D_2',D_3'$ divided by $k$. Require
\[
 d_i\ge s\quad(1\le i\le3),\qquad
 1-v\le\sum_{i=0}^3d_i\le1,\qquad v=2^{-18}.
\]
The intended rows meet these bounds by privacy and
$n_0(me+e_s)+e_s<v$.

Fix a size profile and put $b_f=2g$. For sides $i,j$ whose common
fields $(A,X_{ij})$ have total size $r'k$ cap each value's frequency
on side $i$ at rate $a_i-r'+E_i'+b_f$, including the polynomial
prefactor of the row count. Delete all rows with overfull values.
By division, the unions of the fields of the deleted values have
list rate at most $r'-b_f$. No deletion is possible when $r'<b_f$.
Send these sets to early handling. For a required row all their
vertices lie in $T$, giving the necessary gap $g$ even after
rounding. Join each pair of sides on equality of their common fields.
Since $a_i+a_j-r'=d_0+d_i+d_j$, the matched pairs have rate at most
\begin{equation}\label{eq:rate-pairs}
 d_0+d_i+d_j+E'_i+E'_j+b_f\le 1-s+E_\Sigma(x)+b_f .
\end{equation}

Each pair determines a full key $K'=(A,X_{12},X_{13},X_{23})$.
Keep keys with disjoint common pieces occurring in all three pair
tables. For each such key obtain all rows on each side by lookup of
that side's fields. Drop private sets intersecting $C$, deduplicate
within a side, and omit keys with an empty list. Retrieval before
filtering fits the pair bounds since the other sides are nonempty
and each pair belongs to just one key. If $n_i(K')$ is the resulting
list length on side $i$, then $\sum_{K'} n_i(K')n_j(K')$ is bounded
by the corresponding pair count, even before testing private
disjointness.

Bucket keys by the three dyadic ranges $N_i\le n_i(K')<2N_i$.
If there are at most $2^{(d_0-b_f)k}$ keys in a bucket, send their
sets $C$ to early handling and discard the bucket. Again any required
key gives a hit for the original center. Otherwise write
$2^{(d_0+y_0)k}$ for the bucket size and $N_i=2^{(d_i+u_i)k}$.
By \eqref{eq:rate-pairs}, suppressing polynomial factors after
exponentiation,
\[
 y_0\ge-b_f,\qquad y_0+u_i+u_j\le E'_i+E'_j+b_f .
\]
Set $v_i=u_i-E'_i$ and $v_*=\min_i v_i$. Use the constraint omitting
a minimizer, then the sum of all three constraints, to obtain
\begin{equation}\label{eq:rate-key}
 y_0+\sum_i v_i\le\min\{b_f+v_*,2b_f\},\qquad
 \min_i(d_i+u_i)\ge s+v_* .
\end{equation}

\subsection{An estimator within one key}

For a fixed key use its $C$ and three private lists. Choose one set
per private list and one ordinary predicted graph on each of the
four listed regions. Require disjointness and containment in the
path. Use the exception limit $\eta_o k$ on internal arcs in each
region. Require the sum of the four crossing counts on the path
closed through $*$ to be at most $2D_*k$. These tests are invariant
under the cycle markings of Section~\ref{ssec:pairfactors}.
For a desired tuple every change of listed or unlisted class on the
path changes at least one underlying group membership, and counts
at most twice in the sum of crossings. Thus \eqref{eq:rate-sizes}
suffices, including its slack for the root.

Let $N_{K'}$ count paths accepted by some test at this key, and
$m_{K'}(P)$ count the accepting choices for $P$ before coloring.
There are $e'=k(1-\sum_{i=0}^3 d_i)\le vk$ unlisted positions.
Use the coloring of Section~\ref{ssec:outsidecolors}, selecting
vertices independently with probability $e'/k$. Use
\eqref{eq:outerprob} for the survival probability $u_{e'}$, with
$u_0=1$, so $\log(1/u_{e'})\le (H_2(v)+2v)k$. Count surviving
occurrences exactly. In detail, for each color subset in the
inclusion--exclusion sum use the walk polynomials
\eqref{eq:portweights} truncated at the required degree. Sum the
factorization \eqref{eq:triangle} over admissible profiles and
choices for $C$ and the root. Keep the transpose sign, unary
self-pairs and direct-arc exception test of
Section~\ref{ssec:pairfactors}. As there, a transition through
unlisted vertices counts at both listed ends even if it returns
to the same region.

Write $W$ for this surviving count. If $W=0$ return zero.
Otherwise sample the projection of a uniform occurrence to a path
$P$ by the same exact counts with successive edges prescribed.
Return
\[
                        \frac{W}{u_{e'}m_{K'}(P)}.
\]
The expectation is $N_{K'}$ as in \eqref{eq:tupleestimate}.
Indeed each occurrence contributes $1/m_{K'}(P)$ after averaging
over colorings. To compute the multiplicity, enumerate the sequence
of the four listed labels and the unlisted label including $*$ on
the given path. There are at most $D_\ell k$ changes, where
$D_\ell=D_*+2v$, since the unlisted class adds at most $2vk+2$
crossings and each change counts twice. Choose the change positions
and one of at most four new labels per change. Look up the resulting
sets and test all graph choices. Proposition~\ref{prop:rate-prediction}
gives graph lists of rate below $g$. Deduplication of the private
sets therefore bounds both the multiplicity and membership time
per key by rate
\begin{equation}\label{eq:rate-mult}
                     M_0=H_2(D_\ell)+2D_\ell+4g .
\end{equation}
Since $W\le N_{K'}2^{M_0 k}\poly(n)$, nonnegativity and the first
moment bound the relative second moment by $2^{M_0k}\poly(n)/u_{e'}$.
Hence rate $M_0+H_2(v)+2v$ suffices for repetitions. This reasoning
also holds with prefix restrictions, including exact zero. Use
Section~\ref{ssec:sampling} for pointwise sampling.

\subsection{Cost over all keys}

We use square matrix multiplication with arithmetic exponent $2.38$
over $\mathbb Q$. For example, the Coppersmith--Winograd construction
as analyzed by Le Gall~\cite[Sections 2 and 6.2, Table 2]{legall} gives $\omega<2.3754770$.
For the bit bound fix a finite bilinear identity of order
$b\ge2$ and rank less than $b^{2.38}$. To see why this suffices and
exists, extract the component of degree one in each input from a
sufficiently large division-free algorithm of smaller exponent.
Each multiplication creates at most two new products of linear
components. Terms involving constants propagate earlier components.
Even a straight-line algorithm with divisions suffices. Translate
the two inputs to $X_0+uX,Y_0+vY$ at a rational point where all
denominators are nonzero, possible over the infinite field $\mathbb Q$.
Work modulo $(u^2,v^2)$. Inverting a series $c(1+z)$ with $z$ of
zero constant term uses $c^{-1}(1-z+z^2)$ as $z^3=0$. The coefficient
of $uv$ in the output is $XY$, with only constant overhead per gate.
A fixed identity may also be found by enumeration and rational equality
testing. Take $b$ large enough to pad the rank above $b^2$ with zero
products if necessary. Padding dimensions to powers of $b$ and
recursing then includes the linear combinations in the same bound.
The identity works over the truncated polynomial ring here. The
local integer sums have polynomial bit length as in
Section~\ref{ssec:strassen}. Along the $O(k+\log n)$ recursion levels,
fixed rational linear combinations cost a constant number of extra
bits per level with a common denominator a power of a fixed integer.
There are only polynomially many coefficients.

For a fixed incidence profile concatenate the signed port slots of
the four regions. There are at most $2k$ slots and at most $2D_*k$
incidences. The product of their individual binomial counts is
bounded by the joint binomial count. At most ten labels per incidence
give total rate $2H_2(D_*)+7D_*$. The four graph choices add at most
$4g$. Use upper dimension bounds from the list lengths times these
choice counts. Split each private dimension into blocks of side
$\min_i N_i$, padding the last ones. Each upper dimension is at
least the block size. The block products therefore save a factor
$(\min_i N_i)^{3-2.38}$ against enumerating triples in the padded
bounds. Forming unary and pair tables fits as well since omitting a
dimension saves at least $\min_i N_i$. By \eqref{eq:rate-key}, the
exponent for the bucket before the additional costs is bounded by
\begin{align*}
 1+y_0+\sum_i u_i-0.62\min_i(d_i+u_i)
 &\le1+E_\Sigma(x)-0.62s+\min\{b_f+v_*,2b_f\}-0.62v_*\\
 &\le1+E_\Sigma(x)-0.62s+1.38b_f .
\end{align*}
The maximum is at $v_*=b_f$, and the bound holds even if $s+v_*<0$.

The added rate, including repetitions, incidences, graphs, color
subsets, signed internal sums and port tables, is at most
\[
 A_0=M_0+H_2(v)+2v+2H_2(D_*)+7D_*+4g+v+z_o+2D_* .
\]
Here the last term bounds the used-column recurrences by the
incidence budget, allowing the two root incidences as constant
overhead. Graph generation over all rows under the retained keys fits
\eqref{eq:rate-pairs} plus $g$ by Proposition~\ref{prop:rate-prediction}
and nonempty lists. Section~\ref{sec:rate-check} verifies
\begin{equation}\label{eq:rate-final}
\begin{aligned}
 1+E_\Sigma(x)-0.62s+1.38b_f+A_0&<0.999,\\
 1-s+E_\Sigma(x)+b_f+M_0&<0.98,\qquad
 M_0+H_2(v)+2v<0.013 .
\end{aligned}
\end{equation}
The second line pays even for a membership scan within each key
per repetition, since the number of keys is bounded by the pairs.

Take the union $\V$ over all these keys, retaining separate indices
across profiles. Use the first successful probe procedure of
Section~\ref{ssec:union} with keys as tests. For exact counts the
expected number of samples from each index per acceptance is at
most one and the expected total probes equal the number of indices.
Each probe uses a uniform index, hence the expected probe cost per
acceptance is the sum of membership bounds. The same constant-factor
cost control, pointwise accuracy, caps and amplification apply with
approximate counts and samplers. Sum the displayed bounds over the
polynomially many profiles and buckets, capping sample attempts
separately in each and increasing the cap multiplier by their number
as in Section~\ref{ssec:union}. Even charging each probe
at the maximum cost across all bins fits. The total probe cap has
rate below $0.98$ and each probe has rate below $0.013$.

Before averaging observations with different denominators, round
down on a common dyadic mesh of spacing below $\theta/1000$ for
relative tolerance $\theta$, reserving that much absolute error.
A positive count, also with a prescribed prefix, is at least one.
Round size estimates on such a common mesh again before forming
cumulative weights, reserving a second $\theta/1000$. This preserves
zeros. Individual numerators and denominators have polynomial bit
length, and the number of terms has polynomial logarithm. The same
convention applies to the early union.

\subsection{Coverage and assembly}

Generate all discovery lists with the simultaneous guarantees of
Proposition~\ref{prop:rate-prediction} and Section~\ref{sec:rate-growth}.
Condition on earlier lists and use fresh randomness for later
guarantees. For each heavy group with a qualifying early set take
just one such set, including its thinnings. Otherwise fix its
successful permutation, representatives and partition. Each desired
tuple on $\F$ is obtained from one tuple on $T$ by deleting at most
$e_s k$ vertices. Fix one retained copy per such tuple before
drawing the final graphs. Their number is at most
$2^{H_2(e_s)k}\poly(k)$ per group. For each tuple the ordinary graph
lists lose at most $4\cdot 2^{-\nu_o k}N$ paths in $\mathcal Q$.
Together with the $n_0$ crossing losses this gives
\eqref{eq:rate-cover}, since
\[
          \nu_E-161g/512>\nu_g>\nu,\qquad
          \nu_o-H_2(e_s)>\nu_g,\qquad K=k+O(t).
\]
These simultaneous events require only polynomial amplification,
including over all relevant choices of a preceding list entry.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:sharper}]
By \eqref{eq:rate-near} and Section~\ref{ssec:rate-bias} the
residual has time exponent at most $1-2^{-72}$. The membership
bounds for $\U$ and $\V$ fit the residual calls. Combine the
estimates of $|\V|$, $|\U\setminus\V|$ and $|\Res|$ as in
Section~\ref{sec:assembly}, using its tolerance and confidence
budgets and exact-zero convention. Finally
$2-2^{1-\kappa}\ge\kappa$ for $0\le\kappa\le1$ by concavity.
Taking $\kappa=2^{-72}$ proves the stated base.
\end{proof}

\section{Verifying the classical exponent}\label{sec:rate-check}

We give details for reproducing the remaining numerical bounds. All
decimal numbers in these checks are rational. Write $L(u)$ for the
least integer $j$ such that $2^j\ge u$, determined by comparing
integers after clearing denominators. Use
\[
 \widehat H(u)=u(L(1/u)+2),\quad
 \widehat J(B,u)=u(L(8B/u)+1),\quad
 \widehat J_{\rm time}(B,u)=u(L(8B/u)+1000).
\]
Use zero at $u=0$. These upper bounds follow from
$-(1-u)\ln(1-u)\le u$ and \eqref{eq:rate-ports}. Use them only
after applying concavity to the original functions. For $\ln 2$
use the lower and upper bounds
\[
 l=2\sum_{j=0}^7\frac{3^{-2j-1}}{2j+1},\qquad
 h=l+\frac{2\cdot3^{-17}}{17(1-1/9)}
\]
from the series for twice the inverse hyperbolic tangent at $1/3$.

\paragraph{Cuts and growth.}
In \eqref{eq:rate-cut-check} let $s^2=0.27r$ and $\gamma=0.136r$.
Direct substitution gives $2\gamma>s^2/(1-s^2)$ and
\[
\begin{gathered}
 2^{72}\left(\min\left\{\xi,\frac{s^2(r-\gamma)}{4h}\right\}
             -\frac{\gamma s^2}{2(1-s^2)l}\right)>1.0215,\\
 2^{-72}<\frac{s^2(1-\gamma)^2}{2h},\qquad
 \frac{s^2}{2(1-s^2)l}<0.000147 g
 <\min\{(1-\widehat H(r))/2,g/1024,0.001\}.
\end{gathered}
\]
The checks in Section~\ref{sec:rate-prediction} use 96 preliminary
cutoffs, two ordinary cases and 97 early cases. For the growth
calculation use $A=292$, $\Theta=1+1.02aA$, $F=m(a+2^{-55})$ and
compute $E_{\max}$ directly from \eqref{eq:rate-excess} and the
display following it. This gives
\[
 E_{\max}/g<10.683177,\qquad
 \frac{F+(E_{\max}+g+\Delta)/(2.88\lambda)}{\alpha}<2.317018 .
\]
Replacing $\lambda$ by $\lambda\Theta^{-m}$ in this numerator
gives less than $0.009474$ before division by $\alpha$. Subtracting
the displayed construction time bound in Section~\ref{sec:rate-growth}
from one gives more than $866\cdot10^{-9}$. Also
$\widehat H(e_s)<\nu_o-\nu_g$ and $n_0(me+e_s)+e_s<v$.

\paragraph{Loop for the join.}
The following instructions specify all rounding in the bin
calculation. Thus the verification has just 1321 iterations, each
with rational operations and integer comparisons.
\begin{enumerate}
\item For $j=999,\ldots,2319$ take $x=j/1000$, $y=x+1/1000$.
Compute $p_*$ by \eqref{eq:rate-pmin} and $V(p_*)$ by
Lemma~\ref{lem:rate-var}. Check $p_*,F_*,V(p_*)>0$. Compute $s$
by \eqref{eq:rate-private}, using the greatest integer whose square
is at most $\ceil{2\cdot10^{12}V(p_*)}$. Check
$p_*-s-e_s>b_*\alpha$ and $(p_*-s-e_s)^2>2V(p_*)$.
\item Evaluate \eqref{eq:rate-crossing} at $x$ and at $0.999$,
then \eqref{eq:rate-sizes} and \eqref{eq:rate-rows} with hats on
all costs. Use these same hatted costs for the two additions to
$y/3+P(x)$ below \eqref{eq:rate-rows}. No rounding of $d(x)$,
$D_*$ or $D'$ is needed.
\item Set $D_\ell=D_*+2v$, compute \eqref{eq:rate-mult} and $A_0$
with hats, and take the three left sides in \eqref{eq:rate-final}.
Maintain the minimum of $s$ and maxima of the other quantities.
\end{enumerate}
Here are bounds on the extrema, rounded outwards in millionths.
\[
 \begin{array}{lr@{\qquad}lr}
 \toprule
 \text{Quantity}&10^6\text{ times bound}&
 \text{Quantity}&10^6\text{ times bound}\\
 \midrule
 \min s&61868 &\max D_* &795\\
 \max E_\Sigma&122929 &\max A_0&39952\\
 \text{Appendage scan}&780883&\text{Order and rows}&794504\\
 \text{Product with all costs}&996721&\text{Membership}&955947\\
 \text{Repetition rate}&12122&&\\
 \bottomrule
 \end{array}
\]
The largest product bound occurs at $j=1969$. The entries for
membership and repetition sum to less than $980000$ in these
units. The bounds establish \eqref{eq:rate-final} with slack.

\clearpage
\section{The base-two threshold for bounded-width patterns}\label{sec:width-intro}

A path with one leaf attached to each vertex still has pathwidth one.
Yet a partial embedding now carries a second set of used vertices.
Two embeddings that agree on the spine can differ on every leaf.
This is the first difficulty in extending the classical path algorithm
of Theorem~\ref{thm:classical} to bounded pathwidth. If we allow arbitrarily many
leaves at each spine vertex, even \emph{existence} captures the entire
question of a faster relative count at bounded treewidth.

In Sections~\ref{sec:width-intro}--\ref{sec:width-discussion}
we use the following conventions. Write $\emb(F,G)$ for the number of injective maps of the vertices of
a pattern $F$ to a host $G$ taking edges to edges. Graphs are finite,
simple and undirected unless otherwise specified. Copies are
non-induced. Put $k=|V(F)|$ and let $n$ bound the input length.
We charge for bit operations, including the bits of random-access
addresses. All algorithms are classical and randomized. A \emph{strict saving} at
parameter $k$ means a running time
\begin{equation}\label{eq:saving}
 2^{(1-c)k}\poly(n,1/\eps,\log(2/\delta))
\end{equation}
for some constant $c>0$. A count must be within a factor $1\pm\eps$
of the answer with probability at least $1-\delta$, and must always be
zero on empty instances. We take $0<\eps,\delta<1$. For decision omit
the accuracy parameters and require success probability at least $2/3$.
We write $\cost$ to suppress these polynomial factors. All fixed
structural parameters may affect both $c$ and the polynomial.
For packing take $h,b\ge1$. For embeddings take $k\ge1$, the empty
pattern having exactly one embedding.

\begin{theorem}[Five equivalent savings]\label{th:main}
The following statements are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item There is a strict saving for deciding whether a given connected
$k$-vertex caterpillar embeds in a bipartite graph.
\item There is a strict saving for deciding whether a family of
distinct $h$-element sets contains $b$ pairwise disjoint sets, at parameter
$k=bh$. The saving and polynomial must be uniform in $h,b$.
\item For every fixed $w$ there is a strict saving for estimating
$\emb(F,G)$ when $F$ has pathwidth at most $w$.
\item The same holds for treewidth at most $w$.
\item There is a strict saving for estimating the number of unordered
$b$-packings in \textup{(ii)}, with the same uniformity requirement.
\end{enumerate}
\end{theorem}

A caterpillar is a tree consisting of a path and leaves attached to it.
Thus a width-one decision algorithm would yield relative counting at
every fixed width. The reductions allow the saving to decrease.
Either decision statement also implies \textup{(iv)} with lists of
allowed images and a separate binary relation on each pattern edge.
Thus directed constraints are covered by measuring the width of the
underlying undirected pattern.

For ordinary copies modulo automorphisms, divide by $\emb(F,F)$.
Two estimates with tolerance $\eps/4$ and failure bound $\delta/2$
suffice, returning zero if the estimated denominator vanishes.
In the host result below use the fixed degeneracy bound
$\max\{d,w\}$ for this division, since a width-$w$ graph has
degeneracy at most $w$.

\subsection{Unconditional results}

We give two ways to obtain a strict saving without the decision
hypothesis. One uses structure in the host. The other uses a restriction
on how the pattern vertices can share images.

\begin{theorem}[Hosts]\label{th:host}
For fixed $w,d$ there is a strict saving for estimating $\emb(F,G)$
for patterns of treewidth at most $w$ on blow-ups of $d$-degenerate
graphs, given the class partition and quotient. Each class may be a
clique or an independent set. This includes all $d$-degenerate hosts.
\end{theorem}

A graph is $d$-degenerate if its vertices admit an order with at most
$d$ later neighbors per vertex. A blow-up replaces adjacent vertices by
completely joined classes. Theorem~\ref{th:extended} allows a dense
relation to filter the joins, another to add edges, and a linear number
of deletions on each $k$-set. For example, one can require disjoint
attribute sets at the ends of each edge if each host vertex has a
bounded number of attributes.

For the second result, select $m$ distinct \emph{parents}, each with
one distinguished pendant vertex. Call the graph remaining after removing these $m$ leaves the
\emph{core}. The possible parent images form a domain disjoint from all
other roles, including the leaves. Given its parent's image $u$, a leaf
may use any vertex of $A_u$, with the same rule for all parents.
The sets $A_u$ may overlap one another and the domains of ordinary core
vertices. We allow lists and binary constraints on the core.

\begin{theorem}[Leaves]\label{th:leaf}
In this model the full embedding count has a relative approximation in
time $\cost(2^{k-m/2})$ for a core of fixed pathwidth with a supplied
path decomposition of fixed width. For a core of fixed treewidth the time is
$\cost(2^{k-m/2+\tau k})$ for every fixed $\tau>0$.
\end{theorem}

For example, take a path of $s$ parents in one part of a host and
choose their leaves in another part, with arbitrary edges within the
first part and across the parts. The time is $\cost(2^{3s/2})$ for
$2s$ pattern vertices. Guessing the parts of an unrestricted
embedding could cost the entire saving. Theorem~\ref{th:excess}
permits overlap when a given subset of the host contains linearly more
parent images than other images in the embeddings being counted.

\begin{theorem}[Projections]\label{th:visible}
Give each pattern position a map from host vertices to output symbols.
Count the distinct output words realized by embeddings, counting each
word just once. At fixed treewidth, with lists and binary constraints,
a relative approximation takes $\cost(2^{(1+\tau)k})$ time for any
fixed $\tau>0$. In the model of Theorem~\ref{th:leaf}, if the
distinguished leaves are hidden, the time is
$\cost(2^{(1+\tau)(k-m)})$.
\end{theorem}

A hidden vertex emits a constant. For the path of parents the last
bound counts spines admitting a system of distinct representatives for
their leaf lists, even if a single spine has exponentially many such
systems. For example, fix two parent images with the same three
available leaves. They admit six ordered choices of distinct leaves.
Theorem~\ref{th:leaf} counts all six, while the projection onto the
parents counts this pair once. The two uses of a tensor sketch require
different moment bounds.

\subsection{Proof ideas}

The proofs share a decomposition into short pieces. After fixing the
images of a constant number of separator vertices, pieces interact
only through injectivity. The following three ways of enforcing this
condition account for the differences between the theorems.

\paragraph{Sets of colors.}
A random coloring into a palette of size $Bk$ reduces the host alphabet
at an exponential cost tending to one in the base as $B$ grows.
For a constant number of groups of pieces, compute the multiplicity
of every local color set. A disjoint tuple contributes the product of
these multiplicities. We show that distinguishing zero from one such
tuple suffices under an explicit rate condition. In the reverse direction
large pendant stars force disjointness by exhausting a neighborhood.

\paragraph{Sets on two sides of a cut.}
Reserve a few exterior coordinates for each end of an ordering of the
pieces. This decreases the largest table but loses embeddings. If
many images from one host class occur together, correlating their
colors reduces that loss. In the other case many pairs of images can
be interchanged across a cut. Independent interchanges spread the
embeddings over many different sets of images on each side, which
controls the second moment. The proof only needs the \emph{existence}
of enough interchanges. An algorithm can test pairs on a sampled
embedding.

\paragraph{Hidden choices.}
Replace the two columns for a parent and its leaf by one random linear
combination of leaf columns depending on the parent. Repeating a parent
then repeats a column. For full counts a mixed determinant moment pays
for alternating paths in pairs of leaf matchings. For projections the
target becomes the support size of an integer tensor. We construct a
proposal distribution from heavy-tailed integer matrix products and
compute the sampling probability of each proposed word exactly.

\subsection{Relation to earlier work}

\paragraph{Counting paths and trees.}
Color-coding \cite{ayz} underlies the approximation algorithm of
Arvind and Raman \cite{arvind-raman} for bounded treewidth. For
paths, the projection methods of Koana \cite[Theorems 1 and 2]{koana}
and Panolan, Saurabh, Zehavi and Xue \cite[Theorem 1.1]{pszx}
are discussed in Section~\ref{sec:sketch}. The latter authors also obtained
base $2+\eta$ for forests for every fixed $\eta>0$
\cite[Theorem 1.2]{pszx}. They also note that the construction
applies to supplied path and tree decompositions
\cite[Section 9]{pszx}. Their matrix products are related to
tensor-train projections of Rakhshan and Rabusseau \cite{rr,rrsign}.
Section~\ref{sec:estimates} uses a sign version of the squared-norm
estimate and small pieces for treewidth.

Appendix~\ref{sec:patterns} gives a classical saving, for example,
when linearly many vertices lie in bounded components after deleting
constantly many vertices. Section~\ref{sec:separation} controls the
second moment outside families with similar image sets. We use that
cut calculation with a new source of separation, namely exchanges
certified by the host. For degenerate hosts, Bressan and Roth
\cite[Theorem 12]{bressan} give an approximation with host exponent
controlled by DAG treewidth and a parameter factor $f(k,d)$.
Awofeso, Greaves, Lachish and Reidl \cite[Theorem 3.16]{awofeso} give exact counts
for locatable patterns. Our host bound concerns the exponential
dependence on the pattern order for every fixed ordinary treewidth.

\paragraph{Packing and covering.}
The narrow sieve \cite[Section 1.3]{narrow} gives a packing algorithm
whose bound depends on set size.
See also Zamir~\cite[Section 2]{zamir} for disjoint representatives
and Kundu et al.~\cite[Theorems 1.1 and 1.2]{kpsz} for fixed-size
sparsification and an algorithm conditional on their quantitative
satisfiability assumption. Koana \cite[Theorem 5]{koana}
obtains a relative approximation in $\cost(2^{bh})$ time.
Theorem~\ref{th:main} concerns a uniform reduction in this exponential
rate. The grouping construction for Set Cover and tree patterns
\cite{kt} was adapted to caterpillars in
Proposition~\ref{prop:coverimplication}. By that proposition any of our
equivalent savings would also imply a strict saving for unrestricted
Set Cover parameterized by universe size. The size restrictions in
the Set Cover algorithms of Koana, Kumabe and Nederlof
\cite[Theorem 1.1]{kkn} and Chen, Mao and Zhang
\cite[Theorem 1.3]{cmz} leave that implication useful.
The counting direction here uses the colorful decision theorem of
Dell, Lapinskas and Meeks \cite{dlm}.

\paragraph{Distinct outputs.}
Arenas, Croquevielle, Jayaram and Riveros \cite[Theorem 6.2]{nfa}
approximately count distinct words of a given length accepted by a
nondeterministic finite automaton. Our scalar queries can have signed
coefficients that cancel. Focke, Goldberg, Roth and \v{Z}ivn\'y
\cite[Theorem 5]{focke} give a fixed-parameter approximation for
counting answers to bounded-arity, bounded-treewidth conjunctive
queries with disequalities and negations. Our projections can be
encoded by pairwise disequalities and one functional output relation
at each position. The new output variables are pendant in the graph
used for width, which ignores disequalities. We bound the rate in the number of pattern vertices.
Taking a small power of a heavy-tailed projection is related to
sketches based on stable laws \cite{indyk}. Here we prove the
estimates for an explicit discrete distribution.

\section{Detection, packing and counting}\label{sec:packing}

We prove Theorem~\ref{th:main} along the cycle
\[
  \mathrm{(i)}\ \Longrightarrow\ \mathrm{(ii)}\
  \Longrightarrow\ \mathrm{(iv)}\ \Longrightarrow\
  \mathrm{(iii)}\ \Longrightarrow\ \mathrm{(i)}.
\]
The last two arrows follow by restriction and by testing positivity
with failure bound $1/3$.
A width-one decomposition of a caterpillar uses consecutive spine edges
as bags, inserting the leaf edges at their common spine vertex.
We prove the first two arrows, then deduce the fifth statement by
counting grouped packings. Its converse follows by testing positivity.

\subsection{Forcing disjoint unions with a caterpillar}

We adapt the caterpillar construction of Proposition~\ref{prop:coverimplication},
which uses the grouping and degree arguments of Krauthgamer and
Trabelsi \cite[Section 3 of the full version]{kt}. The key
here is to count the available neighbors on one side of the host.

Suppose detection has saving $c$. Fix an integer $g\ge4$ with
$(1+4/g)(1-c)<1$. Take positive $h,b$, dropping duplicate sets and
rejecting if there are fewer than $b$. For $b<g^2$ brute force is
polynomial. Otherwise write $b=gt+r$ with $0\le r<g$, so $t\ge g$.
Try every choice of $r$ disjoint sets and delete all sets meeting them.
In each branch list all distinct unions of $g$ disjoint remaining sets.
Each has size $H=gh$. A completion exists exactly when $t$ of the unions
are disjoint, since their decompositions can then be chosen independently.

On the left of the host place one choice vertex for each union. On the
right place the ground elements and $t-1$ connectors. Each choice sees
its own elements and every connector. Give the first connector
$L=H+t$ new private neighbors on the left. The pattern has spine
$a_1,q_1,a_2,\ldots,q_{t-1},a_t$. Attach $H$ leaves to each $a_i$
and $L$ leaves to $q_1$ as in Figure~\ref{fig:spine}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.35cm,y=.88cm,thick,font=\small]
\draw[inklink] (0,0)--(8,0);
\foreach \x/\i in {0/1,2/2,4/3,6/4,8/5}{
  \foreach \z in {-.38,0,.38} {
    \draw[deepteal] (\x,0)--(\x+\z,-.83);
    \fill[deepteal] (\x+\z,-.83) circle(1.7pt);}
  \fill[deepteal] (\x,0) circle(3pt) node[above=3pt] {$a_{\i}$};}
\foreach \z in {-.45,-.15,.15,.45}{
 \draw[rust] (1,0)--(1+\z,1.05);
 \fill[rust] (1+\z,1.05) circle(1.7pt);}
\foreach \x/\i in {1/1,3/2,5/3,7/4}{
 \draw[fill=white,rust] (\x-.075,-.115) rectangle (\x+.075,.115);
 \node[below=2pt,rust] at (\x,0) {$q_{\i}$};}
\draw[rust,thin] (1.66,1.05)--(2.1,1.05)
 node[right] {$L$ leaves force the side of $q_1$};
\node[deepteal] at (4,-1.34) {$H$ leaves per choice};
\end{tikzpicture}
\caption{The pattern for five unions, with leaf bundles drawn
schematically. The $a_i$ together need $5H+4$ distinct neighbors.
Only four can come from outside the chosen unions.}
\label{fig:spine}
\end{figure}

Disjoint unions give an embedding by using their elements as leaves and
the connectors as the $q_i$. Conversely, $q_1$ has degree $L+2$,
exceeding the left maximum $H+t-1$. Thus it maps right and each $a_i$
maps left to a choice by its degree. Their $tH+t-1$ distinct neighbors
must fit in the selected unions together with the $t-1$ connectors.
This forces the unions to be disjoint even if some $q_i$ map to ground
elements. The pattern has
\[
 tH+2t-1+L=tH+3t-1+H\le (1+4/g)bh
\]
vertices. All constructions and the number of branches are polynomial
for fixed $g$. Standard repetition controls error over these branches,
proving the first implication.

\subsection{A small decision interface}

We isolate the precise requirement on a packing algorithm. Write
$\HH(x)=-x\log_2 x-(1-x)\log_2(1-x)$, extended continuously to the
endpoints. We use the bound
$\sum_{j\le xN}\binom Nj\le2^{\HH(x)N}$ for $0\le x\le1/2$.

\begin{proposition}[Promise test]\label{prop:test}
Fix integers $B,t\ge2$ and let $K=th$. Given $t$ lists of distinct
$h$-subsets of $[BK]$, decide whether one can take one set per list
with the selected sets pairwise disjoint. Suppose a test takes
$2^{(\lambda+o(1))K}$ time including input access, and is correct with
probability at least $2/3$ whenever there are zero or one such tuples.
Write
\[
 \sigma=B\HH(1/(Bt)),\qquad \chi=\log_2(B/(B-1)).
\]
If $\max\{\lambda,\sigma\}+\chi<1$, then statement \textup{(iv)} of
Theorem~\ref{th:main} holds, including its list and relation extension.
\end{proposition}

To see why this suffices for the reduction, suppose uniform packing has
saving $c$. Add one
fresh element per list to all its entries. A packing of $t$ augmented
sets now uses every list. The parameter increases to $K+t$.
Each list has size at most $2^{\sigma K}$. For a polynomial input
cost of degree $D$ the rate is at most $1-c+D\sigma+o(1)$.
Choose $B$ with $\chi<c/4$, then $t$ so large that
$(D+1)\sigma<c/4$, weakening $c$ to at most $1/2$ if necessary.
This use of a fixed $D$ is why uniformity matters.

\begin{lemma}\label{lem:weighted}
Under the test hypothesis one can relatively estimate the sum over
disjoint tuples of the products of positive integer entry weights in
time $\cost(2^{(\max\{\lambda,\sigma\}+o(1))K})$. Here the suppressed factors are polynomial in $K$, the weight bit
length, $1/\eps$ and $\log(2/\delta)$.
\end{lemma}
\begin{proof}
Let $M$ be the total number of entries and $J=\lceil\log_2(2+M)\rceil$.
First remove the promise. Independently for each list choose
$j$ uniformly in $\{0,\ldots,J\}$ and retain entries independently
with probability $2^{-j}$. Expose lists in order. Given a uniquely
retained extendible prefix, let $d\ge1$ be the number of choices in the
next list extending it to a solution using the untouched later lists.
For $j=\lceil\log_2 d\rceil$ the conditional probability of exactly
one surviving choice is $d2^{-j}(1-2^{-j})^{d-1}\ge1/8$,
interpreting the expression as one for $d=1$. An unextendible prefix
stays unextendible. Thus an affirmative instance becomes unique with
probability at least $(8(J+1))^{-t}$.

Repeat and take the disjunction, amplifying each promised call.
On a negative instance every call is promised. On a positive instance
one correct isolated affirmative answer suffices, whatever happens
off the promise. The overhead is polynomial in $K$ and the logarithm
of the inverse error bound, apart from scanning the lists. Calls can
always be stopped at the stated time cap. To rule out false positives
when testing emptiness, locate a tuple by repeatedly bisecting one list
and testing the restricted instance. Check the final tuple explicitly.
This costs $O(t\log(2+M))$ amplified decisions.

For unweighted counting form a $t$-uniform hypergraph on the entries
with list indices attached, with the disjoint tuples as edges. A
colorful independence query specifies $t$ disjoint vertex classes
and asks whether no edge meets them all. Try the $t!$ bijections of
classes to lists, run the decision algorithm on the intersections
and negate the disjunction.
By Dell, Lapinskas and Meeks \cite[Theorem 1.1]{dlm}, a relative
estimate takes $O(T)$ queries and $O(MT)$ additional word operations for
\[
 T=\log(2/\delta)\eps^{-2}t^{6t}\log^{4t+7}(2+M).
\]
Charge errors on adaptive calls by a union bound using fresh randomness
and the worst-case query cap. First perform the verified emptiness test,
returning zero unless a witness was found. A cap on the whole
calculation handles inconsistent oracle answers.

Finally select a bit position in each list and restrict to the entries
carrying a one at the selected bit. Multiply the resulting count by
two raised to the sum of the bit positions, numbered from zero.
Summing gives the weighted answer by distributivity. There are only
polynomially many terms for fixed $t$. All are nonnegative, so
simultaneous relative estimates suffice. The logarithmic words of the oracle theorem have bit length polynomial
in $K$ and the bit lengths of the accuracy parameters. All scans have
rate at most $\sigma$. Clamp each unweighted answer to $[0,M^t]$,
which preserves the accuracy event, and round down to a dyadic mesh of step at most
$\eps/4$, using half the tolerance internally. A positive true count
is at least one, and the empty case is exact. Use binary search and
cross multiplication by short dyadics, costing time linear in the
answer length times a polynomial in $K$ and the precision lengths.
\end{proof}

\subsection{From color sets to embeddings}\label{sec:pieces}

We describe a decomposition also used for the unconditional algorithms.
A tree decomposition has bags covering the vertices and edges, with
each vertex occurring on a connected subtree. Its width is the largest
bag size minus one. Treewidth minimizes this width, and pathwidth
restricts the tree to a path. A decomposition at fixed treewidth is
available in polynomial time \cite{bodlaender}.

\begin{lemma}[Pieces]\label{lem:split}
For fixed $0<\alpha<1$ and fixed $w$, pinning $O_{\alpha,w}(1)$
vertices of a width-$w$ pattern leaves connected components of at most
$\alpha k$ vertices. For any fixed $t$ the components can be grouped
and padded to $t$ blocks each of length $h=\lceil k/t+\alpha k\rceil$.
The resulting length $K$ satisfies $k\le K\le(1+t\alpha)k+t$.
\end{lemma}
\begin{proof}
Assign vertices to bags containing them. A weighted centroid bag
separates components of size at most half the total by connectedness
of occurrences. Remove such a bag in each oversized component, using
the restricted decomposition. There are at most $1/\alpha$ such
components in each of $O(1+\log(1/\alpha))$ rounds. Add the surviving
components successively to a least loaded block. Just before its last
addition a block had load at most $k/t$. Pad with distinct fresh symbols
forced at individual positions and unavailable anywhere else.
\end{proof}

Enumerate distinct images of the pins, testing their mutual constraints.
Forbid these images elsewhere and translate edges to pins into lists.
The branches are disjoint. Once a branch is fixed, all binary tests
lie inside individual components. A local count allowing repeated
images is polynomial by a bag table indexed by bag images. For each
index multiply the sums over compatible child indices and check the
local constraints. Connectedness of each occurrence subtree gives
one consistent table expansion per assignment.

\begin{proof}[Proof of Proposition~\ref{prop:test}]
Choose $\alpha$ with
$(1+t\alpha)(\max\{\lambda,\sigma\}+\chi)<1$ and apply
Lemma~\ref{lem:split}. In one branch give every available host symbol,
including padding, an independent uniform color in $[BK]$.
Count assignments using distinct colors on all $K$ positions.
An embedding passes with probability
\[
 \pi=\prod_{j=0}^{K-1}(1-j/(BK))\ge (1-1/B)^K=2^{-\chi K}.
\]

In each block count assignments using only colors in $D$ for all
$D\subseteq[BK]$ of size at most $h$. Invert this subset sum by
successively subtracting the entry without a color from each entry
containing it, one color at a time. This gives exact support counts.
A support of size $h$ uses every one of its colors once. The entire
calculation costs $\cost(2^{\sigma K})$ with polynomial bit lengths.
Use the positive entries of size $h$ and their counts as a weighted
list. Disjoint supports preclude collisions, so Lemma~\ref{lem:weighted}
estimates exactly the desired colored quantity.

For a branch of size $N$, its exact colored count $Y$ satisfies
$0\le Y\le N$ and $\E Y=\pi N$. Hence $\E Y^2\le\pi N^2$.
Average $O(1/(\pi\eps^2))$ independent copies of $Y/\pi$ for relative
error $\eps/4$ with success at least $3/4$ and amplify by independent medians.
Simultaneous relative $\eps/4$ errors in the colored estimates suffice.
The logarithm of the number of calls is polynomial, so a union bound
preserves the rate, including for uniform integer draws by capped
rejection. Here and below a detected failure can return zero.
Add the branch estimates, splitting the failure budget among branches.
The rate per padded position is at most
$\max\{\lambda,\sigma\}+\chi+o(1)$, as required.
\end{proof}

\subsection{Counting the packings themselves}

This last reduction returns to the packing problem counted by Koana
\cite[Theorem 5]{koana}. It uses a separate choice vertex for every
group of sets, even when two groups have the same union.

If the binary budget $b$ exceeds the number of input sets, return
zero before expanding the instance. Assume any of the first four statements. We have proved that we then
have a saving $c$ for counting with lists at width one. Choose a
constant $g\ge 2$ with $(1+2/g)(1-c)<1$. Use $b=gt+r$ as before,
handling $b<g^2$ by enumeration. Form a bipartite graph with one
choice vertex per unordered group of $g$ disjoint input sets and
one per group of $r$ disjoint sets if $r>0$. Connect it to all members
of its union in the ground part. Take $t$ disjoint stars with $gh$
leaves each, plus one with $rh$ leaves if $r>0$. Their centers have
lists of choices of the appropriate group size, and their leaves have
the ground part as list. Each center forces its entire neighborhood
to be used. Thus a packing contributes exactly
\[
  \frac{b!}{(g!)^t r!}\,((gh)!)^t (rh)!
\]
embeddings, by assigning the groups to the distinct stars and
permuting their leaves. Every embedding arises this way. The star
forest has pathwidth one and at most $bh+t+1\le(1+2/g)bh$ vertices.
The graph is polynomial in the input for fixed $g$. Divide by the
displayed integer to obtain \textup{(v)}. This proves
Theorem~\ref{th:main}.

\subsection{A sufficient parity calculation}

The palette in Proposition~\ref{prop:test} is larger than the pattern. With the uniqueness
promise we can compress it algebraically to exactly $K$ coordinates.

\begin{corollary}\label{cor:parity}
Fix an integer $r\ge3$. Suppose that for some $c>0$ we can evaluate
\[
 \sum_{\substack{S_1\sqcup\cdots\sqcup S_r=[K]\\ |S_i|=K/r}}
       \prod_{i=1}^r f_i(S_i)\pmod 2
\]
on arbitrary binary tables for $r\mid K$ with success probability
at least $2/3$ in a total of $2^{(1-c)K}\poly(K)$ bit operations,
including input access. Then all five savings in
Theorem~\ref{th:main} hold.
\end{corollary}
\begin{proof}
Take $t$ a large multiple of $r$. Independently assign each palette
letter $v$ a uniform binary vector $x_v\in\F_2^K$. Use the
characteristic-two sieve \cite{koutis,williams} in the commutative
algebra with $z_i^2=0$. Set
\[
 L_v=\sum_{i=1}^K x_{v,i}z_i,\qquad
 F_j=\sum_{A\in\sets_j}\prod_{v\in A}L_v .
\]
As $L_v^2=0$, a negative instance has zero top coefficient in
$\prod_j F_j$. For one disjoint tuple this coefficient is its
determinant, equal to its permanent over $\F_2$. It is one with
probability $\prod_{i=1}^K(1-2^{-i})\ge1/4$ by exposing columns.
Repetition and amplification of any randomized evaluations suffice.

Compute $F_j$ by all $\binom Kh$ minors per entry at rate
$\sigma+\HH(1/t)$. Bundle the factors into $r$ equal groups.
Each intermediate product within a group uses subsets up to size $K/r$.
For homogeneous degrees $d,e$, take subset sums of the two tables,
multiply pointwise, invert, and keep only size $d+e$. This forces
disjointness, as in fast subset convolution \cite{subset}.
The rate is $\HH(1/r)<1$. The last step is the displayed form.
For its saving $c$, choose $B$ with
$\chi<\min\{c,1-\HH(1/r)\}/4$, then $t$ large enough to apply
Proposition~\ref{prop:test} with
$\lambda=\max\{1-c,\HH(1/r),\sigma+\HH(1/t)\}$.
\end{proof}

The input already has $r\binom{K}{K/r}$ bits. This is why the
corollary specifies total time. At $r=3$ this is the balanced
tripartitioning polynomial over $\Ffield_2$. Pratt
\cite[Problem 1.3 and Theorem 1.9]{pratt} relates tripartitioning to
bounded-size Set Cover. Bj\"orklund et al.~\cite[Theorem 4.2]{bkkn}
give uniform circuits in terms of its rank exponent. For every fixed
$r\ge3$, Liu~\cite[equation (1) and Theorem 3.2]{liu} gives the
asymptotic rank lower bound
$2^K/\binom{K/r+r-1}{r-1}^r$ over every field for the corresponding
balanced partition tensor. This excludes a fixed saving by a
low-rank decomposition of that tensor. The corollary allows general
randomized bit algorithms, which are outside the scope of this
rank bound.

\section{Exterior estimates on short pieces}\label{sec:estimates}

This section gives the computational tools for the unconditional
results. We give details because we will change the word being
sketched, the columns of the determinant, and the order in which the
pattern is read. We use the exterior sieve of \cite{extensor-coding} and the word
projections of Koana \cite[Lemmas 3 and 4]{koana} and Panolan et al.\
\cite[Section 6]{pszx}, in the form of Section~\ref{sec:sketch}.

\subsection{Projecting an ordered word}\label{sec:sign}

Think of a tensor as a table $(A_u)$ indexed by words of length $s$.
Our algorithms can evaluate ordered matrix products weighted by this
table without listing the words. A short random product estimates its
squared norm.

\begin{lemma}[Word projection]\label{lem:sign}
For $s\ge1$ put $D=2s$. For every position $i$ and letter $v$ take
independent random sign matrices $G_{i,v}$, of dimensions $1\times D$
at the first position and $D\times D$ thereafter. For real or complex
$A_u$ let
\[
 R=D^{-s}\left\|\sum_u A_u G_{1,u_1}\cdots G_{s,u_s}\right\|_2^2,
 \qquad L=\sum_u |A_u|^2 .
\]
Then $\E R=L$ and $\E R^2\le \mathrm e L^2$.
\end{lemma}
\begin{proof}
After each multiplication keep the remaining suffix as a free index.
Condition on the preceding multiplications. One new output coordinate,
viewed across all suffixes, is a signed sum of vectors indexed by the
old coordinate and the next letter. Regard complex vectors as pairs
of real vectors. For their Gram matrix $M$ and a vector $\xi$ of
independent uniform signs the new squared length is $\xi^\top M\xi$.
Its mean is $\operatorname{tr} M$, the previous squared norm. Its
variance is $4\sum_{i<j} M_{ij}^2\le2\operatorname{tr}(M^2)
\le2(\operatorname{tr} M)^2$ by expanding and pairing equal indices.
Averaging $D$ independent coordinates gives a conditional second
moment factor at most $1+2/D$. Iterate and use $(1+2/D)^s\le\mathrm e$.
\end{proof}

Independently assign a uniform sign vector $x_v$ of dimension $j$ to
each host symbol of a given pool. For $j$ distinct symbols let $D_j$
be the determinant of their columns. Then
\begin{equation}\label{eq:heights}
 \E D_j^2=j!,\qquad \E D_j^4\le (j+2)^2(j!)^2.
\end{equation}
Indeed, expose columns successively. With $i$ dimensions remaining,
the squared orthogonal height has mean $i$ and second moment at most
$i^2+2i$, by the same variance calculation for a projector of rank $i$.
After dependence the volume stays zero. Multiply over $i=1,\ldots,j$.
We use determinant one in dimension zero.

\subsection{Evaluating the products}

A decomposition supplies an order for the letters and gives a direct
way to compute the matrix sum. The cost depends on the number of
exterior coefficients carried across the boundaries of pieces.

In the exterior algebra on $j$ coordinates use basis elements $e_S$
for $S\subseteq[j]$. Their product vanishes for intersecting sets.
Otherwise it is $e_{S\cup T}$ times the sign of the permutation sorting
the concatenated increasing lists of $S,T$. A vector is supported on
singletons. The coefficient on the full set in an ordered product of
$j$ vectors is the determinant. With several pools of prescribed
sizes use disjoint coordinate sets, summing to the number of positions.
Each symbol has its vector supported in its own pool. A nonzero
determinant requires exact pool sizes and distinct images. For a valid
word its square is the product of the squared determinants of the pools.

Root the decomposition of each piece and order the children. Emit each
vertex at its highest bag, with a fixed order inside a bag and before
the children. A position contributes its exterior vector times its
letter matrix. The matrices act on separate indices and commute with
the exterior factors. At each bag and choice of images, take the
product of local emissions and then, in child order, multiply by the
sum of the child tables consistent on the intersection. Check each
constraint at a bag containing its variables. This computes the sum
of the ordered products by distributivity, even for noncommuting
factors. In particular it never reorders the letters. If vertices
are pinned, emit any required factors for them at the start, in fixed
order. We may sum over all pin placements with this same order.

If the total coordinate dimension is $K$ and pieces have at most
$\alpha K$ emissions each, with $\alpha<1/2$, every intermediate
table inside one piece has at most $2^{\HH(\alpha)K}$ exterior
indices per bag assignment. Naive multiplication costs at most
$\cost(2^{2\HH(\alpha)K})$. Append a completed piece to a prefix
of width at most $W$ at cost $\cost(W2^{\HH(\alpha)K})$.
A supplied path decomposition also allows emission one vertex at a
time by scanning the bags and remembering active images. In that case
one vector multiplication at a time takes $\cost(2^K)$ overall.
All uses below have integer or Gaussian integer entries with
polynomial bit lengths. Each coefficient is a sum of at most $2^{\poly(n)}$ products of
polynomially many polynomial-bit entries. Rational normalizations can be applied at the end.
For the scalar queries of Section~\ref{sec:support} these polynomial
bounds include the supplied matrix dimensions and entry bit lengths.

\subsection{Saving coordinates near a cut}\label{sec:pools}

Consider a fixed branch of Lemma~\ref{lem:split}, with padding and
without the pins. Read its $K$ positions in block order. The first
and last $(1-\gamma)K/2$ positions are the left and right outer
intervals. Assume their endpoints are block boundaries. Every symbol
has one of three colors, shared, left or right. A private color
(left or right) is allowed only in its own outer interval. A word
passes if it meets these tests and the specified private totals.

\begin{lemma}[Restricted count]\label{lem:private}
Fix $0<\gamma<1$ and $\rho>0$. For sufficiently small $\alpha$ in
Lemma~\ref{lem:split}, the count $X_b$ of passing embeddings with $b$
private symbols has a relative approximation in
$\cost(2^{K-b+\rho K})$ time whenever $b\le\gamma^2K/32$.
The two private totals can be specified separately.
For $X_b>0$ the same rate allows sampling with point probabilities
within $1\pm\eps$ of uniform, subject to the failure convention below.
\end{lemma}
\begin{proof}
Fix a split of $b$. Use a pool for each private color and one of
dimension $j=K-b$ for shared symbols. In the middle interval all left
coordinates must be present and all right coordinates absent. Thus
there are at most $2^j$ indices. In the first interval the number is
at most
\[
  2^b\sum_{i\le (1-\gamma)K/2}\binom ji
  \le 2^{b+j\HH(1/2-\gamma/4)}\le 2^j.
\]
Indeed $(1-\gamma)K/(2j)\le1/2-\gamma/4$ and
$1-\HH(1/2-x)\ge2x^2$ by differentiation. Use complementary indices
in the last interval. At piece boundaries discard degrees that cannot
be completed given the remaining intervals. The bounds above apply
there, so the preceding calculation gives the claimed cost when
$2\HH(\alpha)<\rho$.

The letters record every actual symbol. Sorting the exterior product
into pool order contributes just one sign for each word, which
disappears on squaring its coefficient. Apply Lemma~\ref{lem:sign}
to the determinant coefficients and divide $R$ by the product of the
three pool factorials. Formula~\eqref{eq:heights} gives the correct
expectation. By Cauchy--Schwarz, for any two passing words the expected
product of their squared determinants is at most $(K+2)^6$ times the
squared normalization. Lemma~\ref{lem:sign} thus gives a polynomial
relative second moment. Average and take independent medians. Sum over
the at most $b+1$ splits if necessary. Empty families give zero in
every trial. In particular with $b=0$, Lemma~\ref{lem:split}
and arbitrarily small $\alpha,\rho$ give a general bound of
$\cost(2^{(1+\tau)k})$ for each fixed $\tau>0$.

For sampling, successively restrict the next position to each possible
symbol and estimate the resulting counts, as in counting-based random
generation \cite{jvv}. Choose proportionally to these estimates. If all
calls have relative error at most $\eps/(10K)$, each transition
probability on a feasible path differs by a factor between
$(1-\eps/(10K))/(1+\eps/(10K))$ and its reciprocal. Multiplying gives
the stated pointwise guarantee in the idealized process below.
\end{proof}

\paragraph{Failure convention.}
For analysis replace each out-of-tolerance primitive answer by its
exact value. This defines an ideal process, including on prefixes
reached adaptively. Every conditional transition then satisfies the
pointwise bound, also after averaging over previous estimates. Couple
the implementation to this process up to its first failure. All
algorithms have a prescribed bound on the number of calls, with
polynomial logarithm. Give each fresh call a sufficiently small share
of the failure budget and use a union bound. Uniform integer draws use
rejection from the next power of two, with a logarithmic cap on the
number of attempts. This also implements rational choices. The ideal
process avoids conditioning the sampling law on eventual success.
Undefined draws can return zero and sampled witnesses can be checked.
All exponential sample averages can be formed on a common dyadic mesh
by rounding individual observations, as detailed below.

\section{Counting on structured hosts}\label{sec:hosts}

We prove the host result in a form that also allows dense relations
and missing edges. The proof splits into a structural argument and two
estimators. The estimators see only the actual graph and a constant
number of partitions of its vertices.

\subsection{The host model}

A fractional biclique cover \cite{biclique} of a zero-one relation
puts nonnegative weights on all-one rectangles, covering each one-entry
with total weight at least one. Rows and columns are separate copies.
Weight at most $f$ is equivalent to a distribution on all-one
rectangles hitting any given one-entry with probability at least $1/f$.
Divide by $f$ and put unused probability on the empty rectangle.

\begin{theorem}\label{th:extended}
Fix $w,d,C,f$ with $C\ge0$ and $f\ge1$. Suppose a partition of the
host and a symmetric class relation $B$ are given. Ignoring loops, the
quotient has degeneracy at most $d$. For distinct vertices write $B(x,y)$
for the test on their classes. Start with the graph
\begin{equation}\label{eq:graph}
  R_0(x,y)\ \lor\ \bigl(B(x,y)\land R_1(x,y)\bigr)
\end{equation}
on distinct pairs, where $R_0,R_1$ are symmetric relations admitting
fractional biclique covers of weight at most $f$. Delete edges so
that each $k$-vertex set contains at most $Ck$ deleted pairs.
On the resulting hosts there is a strict saving for estimating
$\emb(F,G)$ for every pattern of treewidth at most $w$.
Only the final graph, the partition and $B$ are required.
\end{theorem}

Theorem~\ref{th:host} follows by taking $R_0$ empty and $R_1$ full
with no deletions. Taking $B$ empty allows a host relation of
bounded fractional cover weight alone. For disjointness of attribute
sets of size at most $b$, color each attribute independently red or
blue. Use the all-red sets as rows and the all-blue sets as columns.
A disjoint pair is covered with probability at least $2^{-2b}$.
The diagonal can be assigned according to the same test. Deleting any
bounded-degeneracy graph meets the deletion condition.

We work in one branch of Lemma~\ref{lem:split}. Call the $a$ fixed
vertices pins. The remaining embeddings, padded and with pins omitted,
are called words. Their number is $N$. The number $t$ of equal blocks
will be a sufficiently large even constant. We choose $\alpha$ last,
so $k-a\ge0.9K$ for large $k$. All structural statements below hold
for every such division into blocks. We may handle bounded $k$ by
enumeration. We assume the host has at least $k$ vertices.

\subsection{A dichotomy for individual words}\label{sec:marks}

We seek groups of images that can be colored together or exchanged.
We first construct a fixed list of partitions of the host. A word can
use a different partition from its neighbor in the space of embeddings.

Orient quotient edges towards later vertices in a degeneracy order,
assigning the outgoing edges of each class distinct slots in $[d]$.
For any one slot the edges form a forest directed towards roots.
Indeed the earliest vertex of an undirected cycle would have two
outgoing edges. Separate the edges by the parity of the depth of the
child to obtain two star forests. Use the following partitions.
\begin{itemize}[leftmargin=1.5em]
\item Use the classes themselves and, for each of the $2d$ star
forests, merge the classes of each star. Include isolated classes.
\item For every $I\subseteq[d]$, group vertices by the sorted list
of forward neighbor classes in the slots $I$ of their class, with a
blank for each undefined slot.
\end{itemize}
Add each padding symbol as its own group in every partition. For one
partition let $l_j$ denote the number of occurrences in group $j$ and
$v_j$ their maximum number in one block. Call a word \emph{concentrated}
if some listed partition satisfies
\begin{equation}\label{eq:conc}
 \sum_j g_j\ge\beta K,\qquad g_j=\max(0,v_j-1).
\end{equation}
Properly color $F$ with $w+1$ colors, possible by eliminating vertices
unique to a leaf bag and dropping redundant bags. Use this pattern
coloring only to choose independent positions. It is unrelated to the
three colors of Lemma~\ref{lem:private}.

\begin{lemma}[Interchangeable positions]\label{lem:marks}
There are constants $\mu>0$ and $0<\beta\le\mu/8$, independent of $t$
and $\alpha$, with the following property for all sufficiently large $k$.
Every word outside \eqref{eq:conc} admits $m\ge\mu K$ marked real,
unpinned positions of a single pattern color and a listed partition
such that the marks occupy at most $m/8$ groups. Any two marks in the
same group can exchange images while preserving the embedding.
\end{lemma}

\begin{proof}
Fix the word and let $T$ be its $k$ actual images including pins.
For any fixed $\eta>0$ at most $\eta k$ rows in $T$ have more than
$q=\max(1,\lceil2C/\eta\rceil)$ deleted neighbors in $T$. For each
of $R_0,R_1$ draw a covering rectangle, restrict to $T$, and
independently color members of $T$ blue with probability $1/(q+1)$.
Intersect the columns with blue and retain rows with no blue deleted
neighbor. Off the diagonal the resulting rectangle gives true edges
for type zero, and true edges whenever $B$ holds for type one.
For any surviving edge from a row outside the exceptional set, some
applicable type covers the ordered pair with probability at least
\[
  p(\eta)=1/(3f(q+1)),
\]
since the column must be blue and at most $q$ other specified vertices
must avoid blue.

For candidate positions of degree at most $D$, order their neighbors,
record a valid type for each incidence and pad to $D$ with blanks.
Restrict to a common record, losing a factor at most $3^D$.
Use an independent rectangle for each nonblank slot, common to all
those positions. In expectation at least a $p(\eta)^D$ fraction
pass all their incidences. Among passing positions of one pattern
color an exchange preserves the rectangle conditions against the
original neighbors. It remains to guarantee the class tests of type
one. We do this in two cases.

\paragraph{Choice of constants.}
Put $D_\ell=64(w+1)$ and
\[
 \mu_\ell=\frac{1}{4(w+1)2^d}
                \left(\frac{p(1/100)}3\right)^{D_\ell}.
\]
Choose $\theta>0$ so small that
$(d+1)\theta\le1/100$ and
$2^{D_\ell}(w+2^w)\theta\le\mu_\ell/16$.
Set $D_h=\lceil128(w+1)/\theta\rceil$ and
\[
 \mu_h=\frac{\theta}{2(w+1)}
             \left(\frac{p(\theta/100)}3\right)^{D_h},\qquad
 \mu=\min\{\mu_h,\mu_\ell\}.
\]
Fix an integer $L\ge32/\mu_h$ and
$0<\beta\le\min\{\mu/8,1/(8L(2d+1))\}$. Lower bounds on probabilities
and savings can always be rounded down to fixed positive rationals.

Call a class heavy if it contains a pin image or at least $L$ unpinned
real occurrences. Let $h$ be the number of real unpinned positions in
heavy classes. There are at most $h/L+a$ heavy classes.

\paragraph{Many positions in heavy classes.}
If $h\ge\theta K$, discard positions of degree above $D_h$ and bad
rows for $\eta=\theta/100$. At least $\theta K/2$ remain since the
degree sum is at most $2wk$. Choose the largest pattern color and
apply the rectangle argument to retain at least $\mu_h K$ marks.
Use the class partition. All class tests survive exchanges within
one class and $h/L+a\le\mu_h K/8$ for large $k$.

\paragraph{Few positions in heavy classes.}
Suppose $h<\theta K$. Fewer than $K/4$ light positions have a light
neighbor for which $B$ holds. Otherwise select one such edge per
position. Assign the position to the class partition for an internal
edge or to the star partition containing the quotient edge. One
partition receives at least $K/(4(2d+1))$ positions. In each group
these assignments meet at most $L$ blocks, because every selected
edge uses the light center class or lies in one light class, and
its ends are in the same block. Each used block has at least two
occurrences of this group. Thus $b_j$ assigned positions in group $j$
give $g_j\ge b_j/(2L)$, which would make the word concentrated.

Discard these positions. Also discard light positions in classes
that are forward neighbors of any heavy class. This costs at most
$dL(h/L+a)$. Remove degrees above $D_\ell$ and bad rows for
$\eta=1/100$. At least $K/4$ light positions remain, since we started
with at least $0.9K$ real positions, discarded at most $2wk/D_\ell$
for degree and at most $k/100$ for bad rows, and $a,L$ are constants.

Every type-one requirement now goes to a heavy neighbor through a
forward slot. Choose a common pattern color and a common subset $I$
of slots actually used for these requirements, then apply the rectangle
argument. This retains at least $\mu_\ell K$ marks. Within a group for
$I$, all required heavy class names agree as a set, which preserves
every class test upon exchange.

To bound the number of occupied groups, let $R$ be the $h+a$ pattern
vertices with heavy images. The neighborhoods $N_F(i)\cap R$ over
$i\notin R$ have at most $1+(w+2^w)|R|$ distinct values. Indeed,
complete each bag to a clique and eliminate leaf-bag vertices as above.
Each vertex has at most $w$ later neighbors forming a clique. At most
$w|R|$ vertices have an earlier neighbor in $R$. For all others the
nonempty set of actual neighbors in $R$ is a clique in the completion,
specified by its first member and a subset of its at most $w$ later
neighbors. For each neighborhood of a mark there are at most
$2^{D_\ell}$ subsets giving the neighbors used for type one. Their
images determine the sorted class list. Hence the number of occupied
groups is at most
\[
 2^{D_\ell}\bigl(1+(w+2^w)(h+a)\bigr)\le\mu_\ell K/8
\]
for large $k$. This proves the lemma.
\end{proof}

\subsection{Spreading images across a cut}\label{sec:spread}

The marks depend on rectangles unknown to the algorithm. We now
replace them by a computable statistic. A balanced cut $C$ assigns
half of the $t$ blocks to each side. Let $d_C(P,Q)$ count the pairs
(side, symbol) present in word $P$ and absent in word $Q$, including
padding. For fixed $C$, pattern color and partition, pair the real
unpinned positions of that color uniformly within each group, leaving
one uniform singleton for odd size. A pair is good if it crosses $C$
and exchanging its images is legal. The expected number of good pairs
is computable by checking all pairs, since each pair in a group of
size $l$ occurs with probability $1/(l-1)$ for even $l$ and $1/l$
for odd $l$.

\begin{lemma}\label{lem:distance}
Assign each nonconcentrated word to a cut maximizing this expectation
over cut, color and partition, breaking ties deterministically. Let
$\mathcal A_C$ be the words assigned to $C$. With
$\xi=\mu^2/32$ and $r=\xi/16$, for every comparison word $Q$ we have
\[
 |\{P\in\mathcal A_C:d_C(P,Q)\le rK\}|
       \le O(1)\,2^{-\xi K/6} N .
\]
\end{lemma}
\begin{proof}
For the marks of Lemma~\ref{lem:marks} let $m_j$ count marks in
group $j$ and $u_j$ be the largest number in one block.
Then $\sum_j u_j\le m/8+\beta K\le m/4$. Groups with
$0<u_j\le m_j/2$ contain at least $m/2$ marks together.
Each has at least $m_j^2/4$ marked pairs in different blocks, each
separated with probability at least $1/2$ by a uniform balanced cut.
Writing $l'_j$ for the number of eligible positions of that color
in the group, the best expectation is at least
\[
 \sum_{j:\,0<u_j\le m_j/2}\frac{m_j^2}{8l'_j}
       \ge\frac{m^2}{32K}\ge\xi K
\]
by Cauchy--Schwarz.

Fix $C$, a color and a partition. Any word with expectation at least
$\xi K$ has at least $\xi K/2$ good pairs with probability at least
$\xi/2$, since the count is at most $K$. Draw a uniform word from
\emph{all} $N$ words, assuming $N>0$. Condition on images outside the
color and the group of each eligible position. The pairing distribution
is now fixed. After drawing the pairing, condition on unordered image
pairs and singleton images. Positions of the color have no edges to one
another. Thus legal orientations of the pairs are independently uniform,
and goodness is invariant under legal orientations. For each good pair
at least one of its two orientations contributes a disagreement with
$Q$. Distinct pairs concern disjoint images. With $b'\ge\xi K/2$
good pairs the conditional probability of at most $rK\le b'/8$
disagreements is at most
$2^{-(1-\HH(1/8))b'}\le2^{-\xi K/6}$.
Average, divide by $\xi/2$, and sum over the constant number of colors
and partitions. This use of all words allows an exchange to change even
the classification of the word.
\end{proof}

\subsection{Estimating the words assigned to cuts}

We first use the cut estimator of Section~\ref{ssec:cut} with the distance
bound just proved. The target is an additive error of order $\eps N$
for this part. Individual parts may be arbitrarily small.

Choose an even integer $T$ so that $\gamma=2/T\le r/32$ and require
$t$ divisible by $T$. Fix a dyadic $0<p<\gamma^2/64$. Choose one
of the $M=\binom{t}{t/2}$ balanced cuts uniformly. Read the left
blocks, then the right blocks, using fixed internal orders on the two
sides. Use outer intervals of length $s=(1-\gamma)K/2$.
Independently give each symbol the left or right private color with
probability $p/2$ each, and shared color otherwise. Require exactly
$q=\lfloor pK/2\rfloor$ of each private color in its own outer interval,
so $b=2q$. For any word the probability $u$ of passing satisfies
\begin{equation}\label{eq:pass}
 u=\binom{s}{q}^2(p/2)^{2q}(1-p)^{K-2q},\qquad
 u^{-1}\le\poly(K)2^b\exp(4p\gamma K).
\end{equation}
Indeed, the probability of exactly $b$ private symbols is inverse
polynomial by the binomial mode formula, since $b$ is within two of
$pK$. Conditional on this, the probability of avoiding the middle is
at least $(1-2\gamma)^b$ by sequential choice. Given avoidance,
the balanced outer split is a mode of the symmetric hypergeometric
law, hence has probability at least $1/(b+1)$. The private labels
must then be correct, at cost $2^{-b}$.

If $d_C(P,Q)>rK$, then
\begin{equation}\label{eq:far}
 \Pr[Q\text{ passes}\mid P\text{ passes},C]\le\exp(-3prK/8)
\end{equation}
for large $K$. Write $x$ for the number of symbols of $Q$ absent in
$P$, and $y$ for the common symbols in outer positions of $P$ that
change sides. Thus $x+y\ge(r-\gamma)K$. Each new symbol must avoid
at least one private color. In each outer interval of $P$ the $q$
private positions are a uniform subset and must avoid all the indicated
side changes. These two subsets are independent given passage of $P$.
Consequently the probability is at most
$\exp(-px/2-qy/s)$ and $q/s\ge p/2$ for large $K$.

For now use exact counts and samples. If $X$ words pass, sample one
uniformly and return
\[
  Y=M X\,\one_{\{P\in\mathcal A_C\}}/u,
\]
returning zero for $X=0$. Its mean is the entire nonconcentrated
count. For $N>0$, expanding the other factor $X$ in its square gives
\[
 \frac{\E Y^2}{N^2}
 =\frac{M}{uN^2}\sum_C\sum_{P\in\mathcal A_C}\sum_Q
     \Pr[Q\text{ passes}\mid P\text{ passes},C].
\]
For near pairs fix $Q$ and apply Lemma~\ref{lem:distance}. For far
pairs use \eqref{eq:far} and $\sum_C|\mathcal A_C|\le N$.
By \eqref{eq:pass} this is at most
\[
 \poly(K)2^b\exp(prK/8)
    \left(2^{-\xi K/6}+\exp(-3prK/8)\right)
 \le \poly(K)2^{b-prK/8}.
\]
That many trials times $O(\eps^{-2})$ suffice by Chebyshev's
inequality. Lemma~\ref{lem:private} gives total cost
$\cost(2^{(1-pr/8+\rho)K})$.

\subsection{Estimating concentrated words}\label{sec:scores}

When images from one group cluster inside a block, correlating their
colors can increase passage probability. The useful quantity is the
expected score $2^b$ on passage, because carrying $b$ private
coordinates decreases the cost per trial by just this factor.
We need a lower bound for each concentrated word and a way to evaluate
its precise normalization after sampling.

\begin{lemma}[Two coloring distributions]\label{lem:two}
For constant $\beta>0$ there are two modes $i=0,1$ with middle
fractions $\gamma_i$ and caps $A_i=\gamma_i^2/32$, and a constant
$\zeta>0$. For $t$ a sufficiently divisible constant the following
experiment works. Choose a mode, a listed partition and an ordering of
the blocks independently and uniformly. Color symbols according to
the mode. Let $b(P)$ count the private symbols of a word. Passage
requires only that private symbols lie in their own outer intervals.
For every concentrated $P$ and large $K$,
\begin{equation}\label{eq:Z}
 Z(P)=\E\!\left[2^{b(P)}\one_{\{P\text{ passes}\}}
          \one_{\{\zeta K\le b(P)\le A_i K\}}\right]\ge2^{\zeta K}.
\end{equation}
Given $P$, the rational $Z(P)$ is computable in polynomial time.
\end{lemma}

\begin{proof}
Fix a witnessing partition for \eqref{eq:conc}. Choose an even
$T_0\ge100/\beta$, $\gamma_0=2/T_0$ and a positive dyadic
$p_0\le\min\{A_0/16,\beta/100\}$. Put
$L_0=\lceil64/(\beta p_0)\rceil$. Require $t$ divisible by $T_0$.
We analyze the score before truncation, using natural logarithms.
For a fixed order, independence between groups makes the expected
score a product. We lower bound the average over orders of the
logarithm of that product.

\paragraph{Large groups.}
In mode zero each group independently chooses a fair preferred side.
Independently within the group each symbol takes that private color
with probability $p=p_0$, staying shared otherwise. Suppose
$\sum_{j:l_j>L_0}g_j\ge\beta K/2$. For a fixed ordering, a group
with $a$ left outer, $b'$ right outer and $m$ middle positions
contributes the factor
\[
 f_j=\tfrac12\big((1+p)^a(1-p)^{b'+m}
                     +(1+p)^{b'}(1-p)^{a+m}\big)
\]
to the expected score. With $u=\tfrac12\ln((1+p)/(1-p))\ge p$,
\[
 \ln f_j=\tfrac12(a+b')\ln(1-p^2)+m\ln(1-p)
                    +\ln\cosh(u(a-b')).
\]
The first two terms sum to at least $-p^2 l_j-2pm$. Use zero for
the last term in small groups and $p|a-b'|-\ln2$ in large ones.

Under a uniform order, $\E m=\gamma_0 l_j$. If $z_s$ counts occurrences
in block $s$ and $\sigma_s$ is its side in $\{1,-1,0\}$, then
$a-b'=\sum_s z_s\sigma_s$. Take a block $h$ with $z_h=v_j$.
By exchangeability and $\sum_s\sigma_s=0$,
\[
 \E|a-b'|\ge \E[\sigma_h(a-b')]
  =(1-\gamma_0)\left(v_j-\frac{l_j-v_j}{t-1}\right)
  \ge g_j-4l_j/T_0 .
\]
There are at most $K/L_0$ large groups. Thus
\[
 \E\sum_j\ln f_j
 \ge K(p\beta/2-8p/T_0-p^2-(\ln2)/L_0)\ge p\beta K/4 .
\]
Fix a good ordering. Reweight its coloring distribution proportionally
to the score. Conditional on the preferred sides under this law, each
eligible occurrence is private independently with probability
$2p/(1+p)$ and the rest are shared. Hence $\E b(P)\le2pK\le A_0K/8$
under the reweighted law. The upper cap retains at least half the score.

\paragraph{Small groups.}
In the complementary case at least $a_*K$ groups have $l_j\le L_0$
and $g_j>0$, where $a_*=\beta/(2L_0)$. Take
\[
 L_1=\lceil100/a_*\rceil,\quad e=a_*/100,\quad
 T_1\ge100(L_1+2)^2/e,\quad \gamma_1=2/T_1 ,
\]
where $T_1$ is even and divides $t$. Choose a positive dyadic
$p=p_1\le 2^{-L_1-3}\min\{e,A_1\}$. In mode one give each group
a single common color, independently with probabilities $1-p,p/2,p/2$
for shared, left and right.

For the lower bound require every group larger than $L_1$ to be shared,
at factor $1-p$ each. For $1\le l_j\le L_1$ the factor is
\[
 f_j=1-p+p\,2^{l_j-1}
       \one_{\{\text{all occurrences in one outer interval}\}} .
\]
If $m$ distinct blocks are occupied, the event in the indicator has
probability
\[
 r_m=2^{1-m}\prod_{i=0}^{m-1}
       \left(1-\frac{\gamma_1 t+i}{t-i}\right)
       \ge(1-e)2^{1-m}.
\]
Indeed each subtracted fraction is at most $(2+i)/(T_1-i)$ and
their sum is at most $(L_1+2)^2/T_1$. Since $\ln(1-p)\ge-p(1+e)$
and $p2^{l_j-1}/(1-p)\le e$, using
$\ln(1+x)\ge(1-e)x$ for $0\le x\le e$ gives
\[
 \E\ln f_j\ge p\big((1-e)^2 2^{l_j-m}-1-e\big).
\]
This is at least $-3ep$ for every occupied small group and at least
$p/2$ when $g_j>0$, since then $m\le l_j-1$.
Including the at most $K/L_1$ forced groups gives an expected logarithm of the product at least
$pK(a_*/2-3e-2/L_1)\ge pa_*K/3$.
For a good order, under score reweighting with the extra requirement,
each small group is private with probability at most
$p2^{L_1-1}/(1-p)\le A_1/8$. Thus the upper cap again retains at
least half. Removing the extra requirement can only increase the
truncated expectation.

\paragraph{Normalization.}
Take a positive dyadic $\zeta\le\min\{p_0\beta,p_1a_*\}/32$.
For a good mode, partition and ordering, the upper cap retains at
least $\exp(8\zeta K)/2$. The lower cutoff loses at most $2^{\zeta K}$.
The number of modes, partitions and orders is constant, giving
\eqref{eq:Z}. To compute $Z(P)$ enumerate these choices. Mark each
private occurrence by a formal variable $z$. In mode zero replace
$1+p$ by $1-p+2pz$ in both products. In mode one multiply the private
term by $z^{l_j}$ for every occupied group, including those larger than
$L_1$. Multiply the polynomials, sum coefficients in range and average.
All denominators divide a common integer of polynomial bit length.
\end{proof}

Independently for each integer $\zeta K\le b\le\max_i A_i K$ draw
a fresh experiment of Lemma~\ref{lem:two}. Return zero if $b>A_iK$.
Otherwise count all passing words with exactly $b$ private symbols and
sample one uniformly, returning zero if there is none. For a sampled
concentrated word return
\[
 Y_b=X_b\,2^b/Z(P)
\]
and return zero on other words. With exact primitives the sum of
the expectations is the concentrated count, by cancellation of $X_b$
and then \eqref{eq:Z} for each word. Also
$0\le Y_b\le 2^{b-\zeta K}N$. Use
$\lceil C' 2^{b-\zeta K}/\eps^2\rceil$ independent trials at each $b$.
The sum of variances of the averages is at most
$\eps^2 N\sum_b\E Y_b/C'\le\eps^2N^2/C'$. This estimate avoids any
need for a relative guarantee on rare values of $b$. The total time
by Lemma~\ref{lem:private} is $\cost(2^{(1-\zeta+\rho)K})$.

\subsection{Combining the estimates}

We now account for the parameter choices and for replacing exact
primitives by the algorithms of Section~\ref{sec:estimates}. These
choices complete the proof of Theorem~\ref{th:extended}.

Choose $\mu,\beta$ first, then the cut and coloring constants, then
$t$ a common multiple of $T,T_0,T_1$. Put
$\kappa=\min\{\zeta,pr/8\}$ with $p$ from the cut estimate.
Take $\rho=\kappa/8$, and finally $\alpha$ with
$2\HH(\alpha)<\rho$ and $t\alpha<\kappa/8$. Both estimates cost at most
\[
 \cost(2^{(1-\kappa+\rho)K})\le\cost(2^{(1-\kappa/2)k}).
\]
The number of pins is constant for these choices. All estimates that
absorb this number into a lower bound on $k$ therefore apply.

Use relative tolerance $\eps/1000$ in counts and point probabilities
in the ideal process of Lemma~\ref{lem:private}. Conditional on each
coloring, the first moments of the nonnegative observations change by
factors between $(1-\eps/1000)^2$ and $(1+\eps/1000)^2$, and the second
moments by at most $(1+\eps/1000)^3$. Thus the combined bias is at
most $\eps N/100$. Observations have polynomial bit length before
summation. Round to a common dyadic mesh of step at most
$\eps/(100(K+2))$ for each observation before averaging. This changes
the sum of averages by at most $\eps N/100$ for $N\ge1$. Empty branches
always give zero. Increase the trial constants so that the two estimates
together deviate from their means by at most $\eps N/2$ with probability
at least $9/10$. Budget at most $1/10$ for any primitive failure.
Independent medians and a union bound over pin placements give the
claimed relative approximation after adding branches.

\section{Counting all choices of leaves}\label{sec:leaf}

We turn to hosts with arbitrary adjacency. The separate domain of the
parents lets us remove one exterior coordinate per parent. The main
issue is to preserve the multiplicities of the leaf assignments without
recording them in the word projection.

\subsection{One column per parent}

Recall the model of Theorem~\ref{th:leaf}. Write $\ell=k-m$ for
the core size. Use independent sign columns $x_v$ of dimension $\ell$
for all nonparent images. Independently assign each allowed pair
$(u,v)$ an independent uniform fourth root of unity $\sigma_{uv}$.
At a parent with image $u$ emit the single column
\begin{equation}\label{eq:leafcol}
  y_u=\sum_{v\in A_u}\sigma_{uv}x_v.
\end{equation}
At an ordinary core position emit $x_v$ for its image $v$. The
word projection records the entire core assignment $P$. Denote the
coefficient of this word by $F_P$, the determinant of its $\ell$
emitted columns for an admissible assignment, and zero otherwise.

If the same parent image occurs twice, the columns $y_u$ coincide.
This uses the common rule $A_u$ and the same phases at every occurrence
of $u$. Two ordinary occurrences of one image also give equal columns.
The separated domain precludes any further collision with a parent.
For an injective core, expand the parent columns. Terms with repeated
nonparent images vanish. The remaining terms correspond precisely to
valid choices of the leaves.

Write $\mathcal M_P$ for the leaf assignments completing $P$ and
$M_P=|\mathcal M_P|$. The phase monomials of different assignments are
orthogonal because the parents have distinct images. Each surviving
term uses $\ell$ distinct sign columns. By \eqref{eq:heights},
\begin{equation}\label{eq:phase2}
 \E |F_P|^2=\ell! M_P .
\end{equation}
The fourth moment must account for two pairs of assignments with
the same product of phase monomials. We first analyze the determinants
alone.

\subsection{Four determinants sharing columns}

When two assignments trade some of their private labels, the determinant
product has a smaller expectation. The binomial factor in the next
lemma exactly pays for choosing which alternating paths to exchange.

\begin{lemma}\label{lem:mixed}
Let $U,V$ be two sets of $\ell$ labels with $\ell-r$ in common.
Pair the $r$ labels of $U\setminus V$ bijectively with those of
$V\setminus U$. Exchange $j$ pairs to get $U',V'$. Write $D(W)$
for the determinant of the sign columns indexed by $W$ in any fixed
order. Then
\[
  \left|\E D(U)D(V)D(U')D(V')\right|
       \le (\ell+2)^2(\ell!)^2\binom rj^{-1}.
\]
\end{lemma}
\begin{proof}
Condition on the common columns. Dependence makes the product zero.
Otherwise move the common columns to the front, ignoring an overall
sign, and project the other columns onto their orthogonal complement.
In orthonormal coordinates there, the projected columns are independent
across distinct labels with second moment matrix $I_r$. The common
factor in the four determinants is the square of the Gram determinant
of the common columns. By the height argument of \eqref{eq:heights}
its expectation is at most
\[
 \prod_{i=r+1}^{\ell}i(i+2)\le(\ell+2)^2(\ell!/r!)^2.
\]

Each remaining column occurs exactly twice. In the permutation
expansion of the four smaller determinants it must use the same
coordinate twice for nonzero expectation. There are $r!$ choices in
the first determinant. The second determinant must use on the exchanged
labels precisely the subset of coordinates vacated by the first
determinant's exchanged labels. This permits $j!(r-j)!$ choices.
Both other permutations are then forced. Each compatible expectation
has absolute value one. Multiplying the bounds proves the claim,
including $r=0$.
\end{proof}

\subsection{The cost of alternating cycles}

The two matchings formed by a pair of leaf assignments decompose
into paths and cycles. Only the cycles incur an exponential factor
after applying Lemma~\ref{lem:mixed}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.05cm,y=1cm, every node/.style={font=\small},
  xedge/.style={deepteal,very thick}, yedge/.style={rust,very thick,dashed}]
\foreach \x in {0,2} {
  \draw[xedge] (\x,0)--(\x+1,1);
  \draw[yedge] (\x+1,1)--(\x+2,0);}
\draw[xedge] (6,0)--(6,1) (8,0)--(8,1);
\draw[yedge] (6,1)--(8,0) (8,1)--(6,0);
\foreach \x/\i in {1/1,3/2,6/3,8/4}{
 \fill[inklink] (\x,1) circle(3pt) node[above=2pt] {$u_{\i}$};}
\foreach \x/\i in {0/1,2/2,4/3,6/4,8/5}{
 \draw[fill=white,inklink,thick] (\x,0) circle(3pt) node[below=2pt] {$v_{\i}$};}
\draw[xedge] (9.6,.76)--(10.3,.76) node[right] {$X$};
\draw[yedge] (9.6,.23)--(10.3,.23) node[right] {$Y$};
\end{tikzpicture}
\caption{Two assignments to the same parents. Exchanging the path
trades $v_1$ for $v_3$ in the first determinant. Exchanging the cycle
only permutes $v_4,v_5$.}
\label{fig:matchings}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{th:leaf}]
Fix an injective core $P$. Expand $|F_P|^4$ using assignments
$X,Y\in\mathcal M_P$ in the two unconjugated factors and $X',Y'$
in the conjugates. For every $(u,v)$ the exponent difference is
between $-2$ and $2$. Averaging over fourth roots forces difference
zero. Thus at each parent the two conjugate choices coincide as a
multiset with the two original ones.

Draw $X,Y$ as matchings between parents and leaf images and remove
their common edges. Remaining parents have degree two, and used
leaf images have degree one or two. If a leaf image occurs at two
different parents, the parents must both exchange choices or both
stay, by injectivity of $X'$ and $Y'$. Hence the exchanges are
unions of alternating paths and cycles. Each cycle uses at least two
parents, so at most $2^{m/2}$ cycle subsets occur.

Figure~\ref{fig:matchings} illustrates the distinction.
Each of the $r$ paths has one endpoint label unique to $X$ and one
unique to $Y$. The two determinant label sets have exactly $\ell-r$
common labels, including the ordinary core images. Exchanging $j$
paths exchanges just $j$ pairs of unique labels. The $\binom rj$
choices cancel the reciprocal factor in Lemma~\ref{lem:mixed}.
Summing over $j$, the cycle choices and $X,Y$ gives
\[
  \E|F_P|^4
   \le(\ell+2)^2(\ell!)^2(m+1)2^{m/2}M_P^2 .
\]
By Cauchy--Schwarz between cores this bounds the second moment of
$\sum_P|F_P|^2$ by the same expression with $M_P$ replaced by
$\sum_P M_P$. Lemma~\ref{lem:sign}, conditional on all columns and
phases, adds a factor at most $\mathrm e$. Divide the observation
by $\ell!$ and use \eqref{eq:phase2}. The relative second moment
is $\poly(k)2^{m/2}$, so this many trials times $O(\eps^{-2})$ and
independent medians suffice.

The computation in Section~\ref{sec:estimates} uses one emission per
core position, with \eqref{eq:leafcol} computed explicitly.
In the treewidth case pin a constant number of core vertices, emit
their columns first and sum the projected vectors over all pin
placements before taking the squared norm. Pieces of size at most
$\alpha\ell$ with $2\HH(\alpha)<\tau$ give per-trial cost
$\cost(2^{\ell+\tau\ell})$. A path decomposition gives
$\cost(2^\ell)$. Multiplying by the trial count proves both bounds.
An empty family gives zero identically by repeated columns. Empty
patterns can be counted directly.
\end{proof}

\subsection{Overlapping domains with an excess of parents}\label{sec:excess}

The separated-domain argument can tolerate some overlap. It suffices
to identify a set where parents outnumber all other roles together
by a linear amount. This version counts the embeddings meeting that
condition. It uses no information about their individual images.

\begin{theorem}\label{th:excess}
In the model of Theorem~\ref{th:leaf}, drop the separate-domain
requirement. Fix a rational $0<\beta\le1$ and give a subset $R$ of the host.
For an embedding let $a$ be the number of designated parent images in
$R$ and $b$ the number of all other images in $R$, including leaves.
The number of embeddings with $a-b\ge\beta k$ has a relative
approximation in $\cost(2^{(1-\beta^2/128)k})$ time at fixed treewidth.
\end{theorem}

\begin{proof}
Assume $0<\beta\le1$ and large $k$. Handle each possible pair $(a,b)$
separately. Set $d=\lfloor\beta k/16\rfloor$, $p=d/(a+b)$ and
$\ell=k-d$. Tag each symbol of $R$ independently with probability $p$.
Require exactly $d$ tagged parent occurrences and forbid tags everywhere
else. Every target embedding passes with probability
\[
  \pi=\binom ad p^d(1-p)^{a+b-d}.
\]
Use dimension $\ell$ and hide only the leaves of tagged parents.
An untagged parent emits its own column and the column of its chosen
leaf. A tagged parent with image $u$ emits just
\[
  y_u(z)=\sum_{v\in A_u\text{ untagged}}
                     \sigma_{uv}z^{\one_{\{v\in R\}}} x_v .
\]
Mark each ordinary core image and each explicitly chosen leaf by
the same power of $z$ for its image. Extract coefficient $z^b$ after multiplication, counting
$a$ and $d$ with ordinary counters. The projected word records the
core and all unhidden leaf choices, inserting a fixed placeholder for
each hidden leaf. Its length is $k$. Identical tagged parents give
identical polynomial columns before coefficient extraction. Tagged
images cannot occur in other roles. Every further collision gives
equal ordinary columns in the expansion, including a collision of
an untagged parent with a leaf.

Fix an injective core $P$. Let $M_P$ count its target completions
before tagging, and $S_P$ be the sum of squared coefficient magnitudes
over projected words for this core. Phase orthogonality gives
$\E S_P=\pi\ell!M_P$. We claim
\begin{equation}\label{eq:excess}
 \E S_P^2\le(\ell+2)^2(\ell!)^2(k+1)M_P^2\,\pi\,2^{d^2/a}.
\end{equation}
Fix the two unconjugated assignments $X,Y$. For both to pass we
must select $d$ of the same $a$ parent images and avoid every other
image in either assignment. The probability is at most $\pi$.
Conditional on passage the selected set is a uniform $d$-subset of
the $a$ candidates. The two conjugates must agree with their respective
assignments on every untagged leaf since that choice is recorded.
Thus only components with all parents tagged may be exchanged.

If there are $r$ alternating paths, removing the same $d$ parent
columns still leaves exactly $r$ unique labels on each side.
Lemma~\ref{lem:mixed} therefore pays for all path choices at cost at
most $r+1$. If $c$ cycles have all parents tagged, their factor is
$2^c$. For a specified collection of cycles using $j$ parents in total,
the chance they are all tagged is at most $(d/a)^j$, including when
some are ineligible. Summing over cycle subsets and using disjointness
of their parent sets gives
\[
  \E[2^c\mid X,Y\text{ pass}]
  \le \prod_{\text{cycles }C\text{ on eligible parents}}
           (1+(d/a)^{\#\text{ parents in }C})
  \le \exp(d^2/(2a))\le2^{d^2/a}.
\]
There are at most $a/2$ eligible cycles. This proves \eqref{eq:excess}
after summing over $X,Y$.

By Cauchy--Schwarz and Lemma~\ref{lem:sign}, the estimator divided
by $\pi\ell!$ has relative second moment at most
$\poly(k)2^{d^2/a}/\pi$. Set $h=\beta k/(a+b)\in[\beta,1]$.
Using the binomial mode at $d$ and $2d\le\beta k/2$ gives
\[
 \pi\ge\frac{1}{k+1}\frac{\binom ad}{\binom{a+b}d}
 \ge\frac{1}{k+1}\left(\frac{a-d}{a+b}\right)^d
 \ge\frac{2^{-d}}{k+1}(1+h/2)^d .
\]
Since $d^2/a\le hd/8$ and $\log_2(1+h/2)\ge h/2$,
the trial count times $2^{k-d}$ is at most
$\cost(2^{k-3hd/8})$. For treewidth, each core position emits at
most two columns. Choose the pieces small enough to spend at most
$\beta^2 k/256$ extra bits in the exponent using
Section~\ref{sec:estimates}. In each piece keep all degrees up to
twice its order. Counters, the variable $z$ and the placeholder
matrices cost only polynomial factors. Since
$3hd/8\ge 3\beta^2 k/128-O(1)$, the claimed bound follows.
Use simultaneous estimates and sum over the disjoint pairs $(a,b)$.
\end{proof}

For a path of $m$ parents with $m$ leaves, $a-b$ changes sign on
replacing $R$ by its complement. Thus two disjoint estimates also
handle the absolute discrepancy $|a-b|\ge\beta k$. An arbitrary host
need not come with a set witnessing such a discrepancy for every
embedding.

\section{Counting distinct projections}\label{sec:support}

A squared norm weights a word by the square of its coefficient.
When only the existence of a completion matters, we need a statistic
insensitive to the magnitude of any nonzero coefficient. We prove a
general lemma for integer tensors. The query model allows cancellation
and requires only scalar outputs.

\begin{theorem}[Support by tensor-train queries]\label{th:tt}
Let $A_u$ be integers of absolute value below $2^h$ indexed by
$u\in[n]^s$, $s\ge1$. Suppose one algorithm, uniform in
$r,H\ge1$, evaluates the scalar
\begin{equation}\label{eq:tt}
   \sum_u A_u G_{1,u_1}\cdots G_{s,u_s}
\end{equation}
exactly for compatible integer matrices with scalar
end dimensions, dimensions at most $r$ and entries of at most $H$ bits,
in bit time $S\poly(n,s,h,r,H)$ with $S\ge1$ independent of
$r,H$. Then for every fixed
$\tau>0$ the support size $N=|\{u:A_u\ne0\}|$ has a relative
approximation in time
\[
 2^{\tau s}S\poly_\tau(n,s,h,1/\eps,\log(2/\delta)).
\]
\end{theorem}

We construct random matrices once per batch. For each prefix, the
magnitudes of certain suffix contractions determine probabilities for
the next letter. With high probability every supported word has
proposal probability at least $1/(DN)$ with $D=O(2^{\tau s})$.
Reciprocal probability weighting then estimates $N$. The asymmetry in
the proof matters. We need a lower bound at every prefix, and only
one upper bound at the root.

\subsection{A heavy-tailed integer row}

We choose the distribution so that taking a small power of the
contracted value almost removes its dependence on the input
magnitudes. The next estimates also handle mixed signs.

Take a fixed dyadic $0<a<1/100$ with $32a<\tau$.
Set $\lambda=\ln(2n)$, $\theta=a/\lambda$, $\gamma=1-\theta$,
and take $r$ the next power of two at least
$(16ns)^{\lceil a^{-4}\rceil}$. Choose positive integers $B,H_0$ with
\[
 B\ge 4(h+\ln(2nr)+1)/a,\qquad 2^{H_0}\ge 2nr^2/a^2 .
\]
Use polynomially bounded choices, using binary lengths as upper
bounds for natural logarithms. A matrix entry has the distribution
\[
 X=\left\lfloor(2^{H_0}/J)^B\right\rfloor,\qquad
 J\text{ uniform on }\{1,\ldots,2^{H_0}\}.
\]
It uses $H_0$ random bits and has at most $BH_0+1$ bits.

Fix a nonzero real vector $z$ of length $L\le nr$, and write
\[
  b=\sum_j|z_j|^{1/B},\quad u_j=|z_j|^{1/B}/b,\quad
  Z=\frac{|\sum_j z_j X_j|^{1/B}}{b}
\]
for independent entries $X_j$. Couple the integers $J_j$ to
independent continuous uniforms $U_j$ on $(0,1)$ by rounding
$2^{H_0}U_j$ up. Then $Z\le L^{1/B}\max_j u_j/U_j$, whence
\begin{equation}\label{eq:up}
 \Pr[Z>y]\le\min\{1,(1+a)/y\}\qquad(y>0).
\end{equation}
For $4/a\le y\le r^{1-a}$ consider one $u_j/U_j>y$ with all others
at most $y/4$. The disjoint events over $j$ have total probability
at least
\[
 \sum_j\frac{u_j}{y}\left(1-\sum_{i\ne j}\frac{4u_i}y\right)
 \ge(1-a)/y .
\]
The chance of some $U_j<2^{-H_0}/a$ is at most
$nr\,2^{-H_0}/a\le a/y$. Otherwise rounding the uniforms up to
$J_j/2^{H_0}$ increases them by a factor at most $1+a$.
Taking the floor in $X_j$ loses at most a factor two. Thus the
leading magnitude is at least $(yb/(1+a))^B/2$. All other magnitudes
sum to at most $L(yb/4)^B\le(yb/(1+a))^B/4$.
Since $4^{-1/B}/(1+a)\ge1-2a$, cancellation still leaves
\begin{equation}\label{eq:low}
 \Pr[Z\ge(1-2a)y]\ge (1-2a)/y\qquad(4/a\le y\le r^{1-a}).
\end{equation}

\begin{lemma}\label{lem:rows}
For $r$ independent rows on the same vector let
$\eta=(\sum_i Z_i)/(r\ln r)$. Uniformly in $z$,
\[
 \Pr[\eta<1-8a]\le\exp(-a^2r^a\ln r),
 \qquad \E\eta^\gamma\le1+4a .
\]
\end{lemma}
\begin{proof}
Integrate \eqref{eq:low}. Each row truncated at $r^{1-a}$ has mean
at least
\[
 (1-2a)^2((1-a)\ln r-\ln(4/a))\ge(1-6a)\ln r .
\]
After scaling by $r^{1-a}$, apply the multiplicative Chernoff bound
for independent variables in $[0,1]$ to a relative drop at least
$2a$ from a sum of mean at least $(1-6a)r^a\ln r$.

For the other direction, integration of \eqref{eq:up} gives
\[
 \E\min(Z_i,r)\le(1+a)(1+\ln r),\qquad
 \E[Z_i^\gamma\one_{\{Z_i>r\}}]\le (1+a)r^{-\theta}/\theta .
\]
Use concavity for the sum of truncated rows and subadditivity of the
$\gamma$ power for the upper tail. This gives
\[
 \E\eta^\gamma\le
 \big((1+a)(1+1/\ln r)\big)^\gamma
     +\frac{1+a}{\theta(\ln r)^\gamma}\le1+4a .
\]
For the last inequality, $\ln r\ge a^{-4}\lambda$ and
$(a^{-4}\lambda)^\theta\le2$ since
$\theta\ln(a^{-4}\lambda)\le4a\ln(1/a)/\ln2+a/\mathrm e<\ln2$.
Thus the second term is at most $2(1+a)a^3$.
\end{proof}

\subsection{From suffix contractions to probabilities}

A single set of matrices is shared by all prefixes. We use conditional
row bounds to handle this dependence. Draw independent entries as above
at every position and letter, with all dimensions $r$ except the
terminal dimension one. Put $V_u=A_u$ for full words. For a shorter
prefix $p$ set
\[
 V_p=\sum_b G_{|p|+1,b}V_{pb},\qquad
 Q_p=\frac{\sum_i|V_p[i]|^{1/B}}{(r\ln r)^{s-|p|}} .
\]
Use the same formula with one coordinate for full words. One scalar
query \eqref{eq:tt} recovers each coordinate, by fixing the prefix
with scalar indicators and selecting the corresponding row of the
first free matrix. The algorithm evaluates only the children of
visited prefixes. Every contraction has polynomial bit length by
expansion of the matrix products.

Condition on all matrices deeper than a given prefix. The concatenated
child vectors form the input to independent rows at this level. Thus
\[
 Q_p=\eta_p\sum_b Q_{pb}
\]
where $\eta_p$ satisfies Lemma~\ref{lem:rows} conditionally.
Take $\eta_p=1$ for zero input. By the choice of $r$ a union bound
over at most $s n^s$ proper prefixes gives all $\eta_p\ge1-8a$
with probability at least $0.99$. Indeed
$a^2 r^a\ln r\ge\ln(100s)+s\ln n$.
For the root iterate the fractional moment bound using
$(\sum_b Q_{pb})^\gamma\le\sum_b Q_{pb}^\gamma$. At a supported leaf
$1\le Q_u\le1+a$ by the choice of $B$. Therefore
\[
 \E Q_\varnothing^\gamma
 \le(1+4a)^s(1+a)^\gamma N
 \le \exp(6as)N^\gamma ,
\]
where $N^\theta\le n^{s\theta}\le\exp(as)$ for $N>0$.
Markov's inequality and $\gamma>0.98$ give
$Q_\varnothing\le256\exp(7as)N$ with probability at least $0.99$.
Call the simultaneous event good.

Suppose $N>0$ and the matrices are good. If each next letter is
chosen proportionally to $Q_{pb}$, every supported word $u$ has
probability
\[
  \frac{Q_u}{Q_\varnothing}\prod_{p\text{ proper prefix of }u}\eta_p
       \ge\frac{\exp(-16as)}{256N}
\]
by telescoping. For an exact rational implementation the common level
denominator cancels. Replace each $|v|^{1/B}$ by
$\lfloor M|v|^{1/B}\rfloor/M$ with integer $M=\lceil1/a\rceil$.
The numerator is the integer $B$th root rounded down of $M^B|v|$.
Every nonzero term retains a factor at least $1-a$ because $v$ is
integral. The actual probability $P(u)$, computed as the product of
the rational transition probabilities, consequently satisfies
\begin{equation}\label{eq:proposal}
 P(u)\ge 1/(DN),\qquad D=256\,2^{\lceil32as\rceil}.
\end{equation}
No zero leaf is chosen.

\begin{proof}[Proof of Theorem~\ref{th:tt}]
With good matrices the observation $1/P(u)$ for a proposed word has
mean $N$ and second moment at most $DN^2$ by \eqref{eq:proposal}.
Average $O(D/\eps^2)$ independent proposals using the same matrices.
Chebyshev's inequality gives relative error $\eps/2$ with probability
at least $0.95$ conditionally. Round observations to a common dyadic
mesh of step at most $\eps/4$ before summing. The error is absorbed
since $N\ge1$. Return zero for a zero root vector or an undefined
draw, so empty support always gives zero. Independent batches of
matrices and proposals followed by a median achieve failure at most
$\delta/2$, reserving the other half for capped integer sampling.
Each proposal takes polynomially many queries, since $r$ is polynomial
for fixed $a$. The exponent follows from $32a<\tau$.
\end{proof}

\subsection{Preserving support in a graph computation}

We finish by constructing the integer tensor. The order of positions
will be fixed independently of the images of pinned vertices. This is
important because words agreeing across different pin choices must be
counted once.

\begin{proof}[Proof of Theorem~\ref{th:visible}]
First use $s=k$. Give each possible image $v$ a column $x_v$ of $s$
indeterminates, shared across positions. Multiply the emission at
position $i$ with image $v$ by a separate scalar variable $z_{i,v}$.
Use the prescribed output symbol as the letter. For each word take
the sum of the signed determinants with these scalar factors over
the locally admissible assignments giving this word.

A repeated image makes its determinant identically zero. Each
injective assignment has a nonzero determinant polynomial and a
distinct monomial in the $z_{i,v}$. Thus the word coefficient is a
nonzero polynomial exactly for a realizable output word. For the
second assertion take $s=k-m$ and use the core with the columns
\eqref{eq:leafcol}, replacing phases by formal variables shared by
all appearances of the same pair $(u,v)$. Retain the position markers
on the core. Repeated parent images again give identical columns
before the scalar factors. For a fixed injective core the pair variables
distinguish its leaf assignments. The same support conclusion follows.

Each coefficient has total degree at most $3k$. Evaluate all the
variables independently and uniformly in $\{1,\ldots,L\}$ for the least power
of two $L\ge12k n^k/\delta$, enlarging $n$ if needed
to bound the output alphabet. For a nonzero polynomial of total degree $D$ the probability of a zero
is at most $D$ divided by the interval size \cite{schwartz,zippel}.
Indeed, induct on the number of variables. For degree $d$ in the last
variable, the leading coefficient has total degree at most $D-d$,
and when it survives there are at most $d$ bad last values.
A union bound over at most $n^k$ words therefore preserves the entire
support with probability at least $1-\delta/4$.
Empty support is preserved with certainty. The resulting integer
coefficients have polynomial bit length by the determinant expansion.

For any requested matrices use Section~\ref{sec:estimates} with
the letter matrices at the emissions. Use the same pins, piece order
and within-piece order across all branches, and sum the scalar
answers over the branches. This implements \eqref{eq:tt} in time
$2^{(1+\tau/2)s}$ times a polynomial by making the pieces sufficiently
small. Apply Theorem~\ref{th:tt} with overhead parameter $\tau/2$
and failure bound $\delta/2$. The trivial case $s=0$ is immediate.
\end{proof}

\section{Open questions for bounded width}\label{sec:width-discussion}

Theorem~\ref{th:main} leaves open whether a strict saving holds even
for detecting caterpillars in bipartite graphs. The caterpillar used in
the reduction has arbitrarily large degrees. Even a result for every
fixed degree bound would leave this obstruction in place. A concrete sufficient
target is the three-table parity problem in Corollary~\ref{cor:parity}.
Each input has $\binom{K}{K/3}$ entries. The sufficient saving must
survive reading these tables, but it need only hold over the binary
field.

The separate-domain hypothesis in Theorem~\ref{th:leaf} suggests a
smaller test case. Take a path with one leaf at each vertex and allow
the same host vertex in both roles. If $u$ occurs once as a parent image and
once as a leaf image, the two columns $y_u$ and $x_u$ need not
coincide. A method of enforcing this last collision without giving
back the saved coordinates could extend the leaf bound.

Finally, can the overhead in Theorem~\ref{th:tt} be polynomial?
Its proof fixes the tail parameter before choosing the polynomial
matrix dimension. Letting that parameter decrease with word length
invalidates the polynomial bound. Even a polynomial overhead would
still count a visible word once. Recovering a prescribed multiplicity
for just some of its hidden choices is a separate question.

\clearpage
\appendix
\section{A rational certificate for the two-color schedule}\label{sec:schedule}

This appendix verifies \eqref{eq:qcert} with a finite calculation.
Table~\ref{tab:schedule} specifies the first half of $p$ in
\eqref{eq:profile}. Divide each entry other than the row number by
$10^7$. With $t_0=0$, take rate $p_i$ on $[t_{i-1},t_i)$.
Reflect and complement for the second half. The numbers $s_i$
are absolute times used only in the verification.

\begin{table}[!ht]
\centering
\caption{Breakpoints, red fractions and times of tangency. Read down
the left half first.}\label{tab:schedule}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rrrr@{\qquad}crrrr@{}}
\toprule
$i$&$10^7t_i$&$10^7p_i$&$10^7s_i$&&
$i$&$10^7t_i$&$10^7p_i$&$10^7s_i$\\
\cmidrule(r){1-4}\cmidrule(l){6-9}
  1 & 2573360 & 9936733 & 2561794 && 28 & 3677103 & 8089748 & 3653228 \\
  2 & 2599210 & 9904970 & 2584938 && 29 & 3724908 & 7990776 & 3700884 \\
  3 & 2629123 & 9865877 & 2613486 && 30 & 3773008 & 7890006 & 3748840 \\
  4 & 2661347 & 9823035 & 2644745 && 31 & 3821396 & 7787488 & 3797088 \\
  5 & 2695276 & 9777365 & 2677913 && 32 & 3870064 & 7683271 & 3845620 \\
  6 & 2730577 & 9729230 & 2712581 && 33 & 3919004 & 7577403 & 3894428 \\
  7 & 2767033 & 9678772 & 2748492 && 34 & 3968211 & 7469935 & 3943505 \\
  8 & 2804494 & 9626033 & 2785474 && 35 & 4017676 & 7360917 & 3992845 \\
  9 & 2842845 & 9571011 & 2823398 && 36 & 4067395 & 7250400 & 4042440 \\
 10 & 2882000 & 9513681 & 2862165 && 37 & 4117360 & 7138433 & 4092285 \\
 11 & 2921886 & 9454017 & 2901698 && 38 & 4167567 & 7025068 & 4142375 \\
 12 & 2962447 & 9391998 & 2941932 && 39 & 4218011 & 6910356 & 4192703 \\
 13 & 3003632 & 9327607 & 2982814 && 40 & 4268685 & 6794349 & 4243265 \\
 14 & 3045401 & 9260840 & 3024300 && 41 & 4319585 & 6677099 & 4294055 \\
 15 & 3087717 & 9191702 & 3066352 && 42 & 4370707 & 6558659 & 4345069 \\
 16 & 3130550 & 9120203 & 3108935 && 43 & 4422047 & 6439082 & 4396303 \\
 17 & 3173872 & 9046366 & 3152020 && 44 & 4473599 & 6318420 & 4447751 \\
 18 & 3217658 & 8970214 & 3195582 && 45 & 4525360 & 6196729 & 4499411 \\
 19 & 3261887 & 8891780 & 3239596 && 46 & 4577327 & 6074063 & 4551277 \\
 20 & 3306538 & 8811098 & 3284043 && 47 & 4629494 & 5950478 & 4603347 \\
 21 & 3351594 & 8728207 & 3328903 && 48 & 4681860 & 5826028 & 4655616 \\
 22 & 3397039 & 8643148 & 3374159 && 49 & 4734420 & 5700770 & 4708082 \\
 23 & 3442857 & 8555963 & 3419797 && 50 & 4787171 & 5574762 & 4760739 \\
 24 & 3489034 & 8466697 & 3465800 && 51 & 4840109 & 5448060 & 4813587 \\
 25 & 3535559 & 8375396 & 3512156 && 52 & 4893233 & 5320725 & 4866620 \\
 26 & 3582420 & 8282106 & 3558854 && 53 & 4946538 & 5192814 & 4919837 \\
 27 & 3629604 & 8186874 & 3605881 && 54 & 5000000 & 5064387 & 4973235 \\
\bottomrule
\end{tabular}
\end{table}

The entropy at $x$ is bounded above by its tangent at any $v\in(0,1)$,
\[
               T(x,v)=-x\log v-(1-x)\log(1-v).
\]
On each interval use the two tangents with $v=A(s_i),B(s_i)$,
respectively. Their sum is affine in $t$, so it suffices to check
both endpoints of that interval. Reflection gives
$A(1-t)=1-B(t)$ and $B(1-t)=1-A(t)$. Thus 108 tests suffice for
the entire maximum. We give rational bounds and the exact loop
below to make the numerical margin reproducible.

\paragraph{Rounding logarithms.}
For a positive rational $x$ write $x=2^j y$ with $1\le y<2$.
Put $z=(y-1)/(y+1)$ and
\[
  L(y)=2\sum_{h=0}^{11}\frac{z^{2h+1}}{2h+1},\qquad
  U(y)=L(y)+\frac{2}{25\cdot3^{25}}\frac98 .
\]
Then $L(y)\le\ln y\le U(y)$, also for $y=2$. This follows by
integrating $2/(1-z^2)$ and bounding the remaining geometric series
at $z=1/3$. For $\log x$ use the lower and upper values
\[
  \ell(x)=j+10^{-12}\floor{10^{12}L(y)/U(2)},\qquad
  h(x)=j+10^{-12}\ceil{10^{12}U(y)/L(2)} .
\]
In $T$ replace both logarithms by $\ell$ to obtain $T^+$. In
$H$ replace them by $h$ to obtain $H^-$. All remaining arithmetic
in the following instructions is exact.

\paragraph{Accumulation.}
Initialize $(a,b,t,w,v)=(0,0,0,0,1)$. For $i=1,\ldots,54$
set $F(x)=a+2p_i(x-t)$ and $G(x)=b+2(1-p_i)(x-t)$.
Perform the following updates in order.
\begin{align*}
 v&\gets v-2(t_i-t)H^-(p_i),\\
 w&\gets\max\left\{w,\ \max_{x\in\{t,t_i\}}
 \frac{T^+(F(x),F(s_i))+T^+(G(x),G(s_i))}{2}\right\},\\
 (a,b,t)&\gets(F(t_i),G(t_i),t_i).
\end{align*}
The final $a+b$ is one. The largest upper test for $w$ is at
$x=0$ in row one. For clarity the resulting comparisons are
\[
 \begin{array}{rlrl}
 W\le w&<0.515616902,& I\le v&<0.638664140,\\
 w+v/2&<0.834950,& \ell(8919/5000)&>0.83495386 .
 \end{array}
\]
Since $8919/5000=1.7838$, these prove \eqref{eq:qcert}.

\clearpage
\section{Contraction of bounded tables over a commutative ring}\label{sec:grid}

We give the special case of Gaspers \cite[Theorem~1]{gaspers}
used here. It follows the grid of \cite[pp.~7--13]{claude} and
the grouping of tables in \cite[Lemmas~24--26]{gaspers}. We need
the stronger rectangle constant from \cite[Appendix~B]{claude},
whose construction includes a factorial multiplier. Gaspers
\cite[Lemmas~15 and~22]{gaspers} obtains the integral identity
without a multiplier, with efficient construction for growing
blocks. We derive the needed fixed-block version by expanding a
product of cross ratios. This also supplies a quantitative choice
of the width threshold.

A network consists of tables joined by Boolean wires. Each wire
has two distinct end tables and no other occurrences. Parallel wires
are allowed. A table assigns an element of a commutative ring to
each bit string on its incident wires. The value of the network is
the sum, over all wire assignments, of the product of the entries.
We count ring operations and ordinary operations on indices of
polynomial bit length.

\begin{lemma}[Special case of the ring contraction bound]\label{lem:grid}
For any $D,z>0$ there is $b>0$ with the following property.
A network with at most $Dk$ wires, at most $bk$ per table, and
any fixed bound on the number of tables can be evaluated in
$2^{zk}\poly(k)$ operations. The constant in the running time
can depend on the bound on the number of tables. The choice of $b$
is independent of that bound.
\end{lemma}

It suffices to treat $D\ge z/2$. In each round reduce the
coefficient to $0.71D$ at cost at most $2^{zk/2}\poly(k)$ per
instance, with polynomial branching. Stop below $z/2$ and
enumerate assignments. The number of rounds is constant.

\subsection{Two cuts of a rectangle}\label{ssec:rectangle}

Write $x,y,u,v$ for the corners in reading order. We want to
express $[x=v][y=u]$ as a sum of pieces, each with a short
factorization for \emph{both} cuts. A factorization of length $r$
across $xy\mid uv$ means a sum of $r$ products of an integer
function of $x,y$ and an integer function of $u,v$. Across
$xu\mid yv$ the two functions use those two pairs instead.

Let $p(h)$ be the number of partitions of $h$, $p(0)=1$, and
$P(n)=\sum_{j=0}^n p(j)$. First take $x,y,u,v$ to be partitions of
the same $h\ge1$. We give $4h+1$ pieces, numbered $0$ to $4h$.
Piece $n$ has factorizations of lengths at most
\begin{equation}\label{eq:crossing}
 (h+1)P(n)\ \text{across }xy\mid uv,\qquad
 (h+1)P(4h-n)\ \text{across }xu\mid yv .
\end{equation}

\paragraph{The four sites.}
Give the four corners coordinates $t,0,\infty,1$ respectively.
Attach to them lists $a,b,c,d$ of $h$ variables each. At finite
sites call each variable a displacement for now. For each pair
of variables $A,B$ in different sites $z,w$ take one factor
\[
 K(z,w;A,B)=
 \frac{(z-w)(z+A-w-B)}{(z+A-w)(z-w-B)},\qquad
 K(z,\infty;A,B)=\frac{1-(z+A)B}{1-zB}.
\]
The finite formula is symmetric under interchanging the sites
with their variables. Expand in the variables. In the product of
all factors make the substitutions
\[
 a_i\longmapsto (t-1)a_i/(1-a_i),\qquad
 d_j\longmapsto (1-t)d_j/(1-d_j).
\]
Let $\Phi_{xyuv}(t)$ be $t^{2h}$ times the coefficient of
$a^x b^y c^u d^v$ in this product, padding partitions with zeros.

The $xv$ factors become $1-a_i d_j$ and the $yu$ factors
are $1-b_i c_j$. Of the remaining factors only the $xy$ ones
can introduce poles in $t$, and only at zero. Before substitution
a term of total displacement degree $j$ in these factors has a
multiplier $t^{-j}$, by homogeneity. At most $2h$ such degrees are
possible in the desired coefficient. Thus $\Phi$ is an integer
polynomial. Scaling all finite coordinates and displacements
by $1/t$ and all infinity variables by $t$ preserves the factors.
Exchanging $x,v$ gives the same product at $1/t$ with variable
lists $d,b/t,tc,a$. Since $b,c$ have equal total degrees,
\[
 \Phi_{xyuv}(t)=t^{4h}\Phi_{vyux}(1/t).
\]
In particular its degree is at most $4h$.

At $t=1$ all factors other than $xv,yu$ are one. Thus
$\Phi_{xyuv}(1)=M_{xv}M_{yu}$, where $M_{\lambda\mu}$ counts
zero-one matrices of row sums $\lambda$ and column sums $\mu$.
Both signs $(-1)^h$ cancel. As in \cite[Lemma~16(c)]{gaspers},
$M$ has integer inverse. Indeed the first $j$ column sums total
at most $\sum_i\min(\lambda_i,j)$, the first $j$ parts of the
conjugate partition added together. Equality for all $j$ forces
the unique left-justified filling. Indexing the rows by conjugate
partitions and sorting both axes in decreasing lexicographic
order makes the matrix unitriangular. Thus after factoring the
coefficients of $\Phi$ we may apply $M^{-1}$ in each of $x,y$.
This preserves both length bounds, acts by integers and makes
the sum of the pieces the required crossing test.

\paragraph{Separating one coefficient.}
Take $x,y$ as the inner sites, $v,u$ as the outer sites.
For a raw inner displacement $A$ at $z$, all its interactions
with outer variables multiply to $R(z+A)/R(z)$, where before
substitution
\[
 R(Z)=\prod_j\frac{1-Z/(1+d_j)}{1-Z}\prod_i(1-c_i Z)
      =1+\sum_{j\ge1}r_j Z^j .
\]
This follows by direct division. First treat $r_j$ as formal
variables of weight $j$. For any partition $\lambda$ the multiplier
of $r_\lambda=\prod_{j\in\lambda}r_j$ in the product of these
ratios over all inner variables is a homogeneous integer polynomial
of degree $|\lambda|$ in the inner coordinates and displacements.
Indeed a term of weight $i$ in the reciprocal series comes with
degree $i$ in its argument. The interactions within either side
multiply its own factor separately.

Fix raw displacement degrees $l,m$ at $x,v$ before substitution,
with $0\le l,m\le h$. The degrees at $y,u$ are $h,h$.
Scale both lists of inner displacements by $t$. The $xy$ factors
now depend only on the rescaled variables at sites $1,0$.
The inner polynomial picks up $t^{|\lambda|}$. Undoing the
scaling on coefficients costs $t^{-l-h}$. Thus including the
front factor and the substitutions the contribution for this
label is
\[
 t^{|\lambda|+h-l}(t-1)^l(1-t)^m
             A_{\lambda,l}(x,y)\,B_{\lambda,m}(u,v)
\]
for integer functions $A,B$. The series is formal at zero, with
only $|\lambda|\le n$ contributing to the coefficient at $n$.
For given $\lambda,l$, sum over $m$ and absorb the scalar
coefficient into the second factor. This proves the first bound
of \eqref{eq:crossing}. Reciprocity gives the second by exchanging
$x,v$ and replacing $n$ by $4h-n$. All the required terms at fixed
$h$ are computable by finite polynomial truncations.

\paragraph{Choosing a fixed block.}
Put $q=\floor{\log p(h)}$, $a_n=\ceil{\log((h+1)P(n))}$,
$c_0=\ceil{\log(4h+1)}$ and $H_0=\max_n(a_n+a_{4h-n})$.
Choose a fixed $h$ with
\[
                         H_0+2c_0<2.831q .
\]
Such an $h$ can be found by testing integers in increasing order.
Indeed $C=\limsup_{j\to\infty}\log p(j)/\sqrt j$ is positive,
by taking subsets of $2,\ldots,\floor{\sqrt j}$ and padding by
ones. It is finite since at $s=j^{-1/2}$ the generating function
for partitions gives
\[
 \ln p(j)\le sj+\ln\prod_{i\ge1}(1-e^{-is})^{-1}
     =sj+\sum_{l\ge1}\frac{1}{l(e^{ls}-1)}
     \le sj+2/s .
\]
For each $\eta>0$ we have $\log P(n)\le(C+\eta)\sqrt n+O_\eta(1)$,
using monotonicity of $p$ and absorbing $\log(n+1)$. Choose $h$
along a sequence approaching the limsup. Since
$\sqrt n+\sqrt{4h-n}\le2\sqrt{2h}$, the upper limit of
$(H_0+2c_0)/q$ along that sequence is at most $2\sqrt2<2.831$.

For strings of $m$ bits take $s=\ceil{m/q}$ blocks, padding the
last with zeros. Map each block injectively to partitions of $h$.
Expand the product of the $s$ sums and group the terms with
piece indices $n_1,\ldots,n_s$ by $j=\sum_i a_{n_i}$.
There are at most $sH_0+1$ groups. Each group admits two
factorizations with label widths
\[
                    j+sc_0,\qquad sH_0-j+sc_0 .
\]
Indeed send the piece indices in $sc_0$ bits and concatenate
the corresponding labels, padding and using zero entries for
invalid codes. Their combined width is below $2.831(m+q)$,
at most $2.832m$ for large $m$. Cap either individual width
at $2m$ by listing all arguments on one side.

Basic integer constants use only a fixed number of ring operations.
For a group, enumerating all arguments, labels and piece indices,
including the direct listing if used, costs at most $2^{8m}$
times polynomial and fixed factors. There are $4m$ argument bits,
at most $2m$ label bits and $sc_0\le m$ extra bits for large $m$,
since $H_0\ge2q$. For direct listing one may precompute each
single-block piece and sum its products over the indicated index
sequences. No division in the ring is used.

\subsection{Placing and merging tables}\label{ssec:gridplace}

Use current coefficient $D_i=0.71^iD$ and an integer grid side
$g\ge2048$ with $20D/g<z/2$. Require at most
\[
                         m=\ceil{2.002 D_i k/g^4}
\]
wires per unordered cell pair, allowing equality. At the first
round take $b\le D/(10^7g^{12})$. Place the tables independently
and uniformly in the $g$ by $g$ grid. Each count has expectation
at most $2Dk/g^4$. Only wires sharing an end table can have
correlated indicators, so the variance is at most the sum of
squared table degrees, at most $2bDk^2$. Chebyshev's inequality
and a union bound give failure probability at most
\[
                    \frac{2bDk^2g^4}{(0.002Dk/g^4)^2}\le1/20 .
\]
Find a good placement by testing all placements.

Merge tables in a cell by multiplying and summing over the internal
wires, of which there are at most $m$. Pad each pair of distinct
cells to $m$ wires by forcing new bits to zero. An empty cell has
the corresponding all-zero indicator. Cell preparation costs at most
$2^{g^2m}$ times polynomial and constant factors.

Leave aligned wires, those in one row or column, unchanged.
Every other wire belongs to exactly one rectangle. Give each corner
a local copy of its diagonal string and impose the two required
equalities using the grouped pieces. Expand the choice of a
group at each rectangle. There are at most
$(sH_0+1)^{\binom g2^2}$ summands, polynomial for fixed $g$.

In each summand choose the orientation with smaller total label
width over all rectangles.
For rows, merge all cells of each row. Use a wire bundle for the
label joining the upper and lower factors of each rectangle.
Sum out the local diagonal strings and the aligned wires within
each row. For columns use the left and right factorizations.
Pad label domains to powers of two by zero entries.

The mean bundle width is at most
$1.416m$ by the combined width bound. All widths are at most $2m$.
There are $\binom g2^2$ rectangles and $g\binom g2$ aligned bundles
between the merged tables. The new total is at most
\[
 \frac{g^4}{4}(1.416m)+\frac{g^3}{2}m
 \le (0.708708+1.001/g)D_i k+O_g(1)<0.71D_i k
\]
for large $k$. Each pair of the $g$ new tables shares at most
$gm+2m\binom g2=g^2m\le3D_{i+1}k/g^2$ wires. Each new table has
at most $g^3m$ bits. The input cells of one row have at most
$g^3m$ incidences in all. Enumerating their bits and the output
labels, enforcing equalities and multiplying the factors constructs
the row table within $2^{2g^3m}$ times polynomial and constant
factors. The same holds for columns. Even $2^{8g^3m}$, allowing for
all local preparations, is below $2^{zk/2}$ for large $k$.

\subsection{Reusing the pair bound}\label{ssec:rebalance}

For each subsequent placement let $h$ be the preceding grid side,
so we have $h$ tables with pair weights at most $3D_i k/h^2$.
Choose grid sides backwards so that
\begin{equation}\label{eq:gridstep}
             h=g^2 w,\qquad w=2^{40}\ceil{\log g}.
\end{equation}
Place exactly $w$ tables per cell by a uniform permutation.
The expected count at any cell pair is at most
$2D_i k w^2/(h(h-1))\le2.0001D_i k/g^4$.

For a fixed pair expose the $w$ or $2w$ tables in those cells
one at a time. Two possible next choices can be coupled by a
transposition of the two tables in a random completion. Only
pairs incident with those two can change their contribution.
In each completion at most $2w$ counted pairs touch them, so
the successive conditional expectations have conditional range
length at most $12w D_i k/h^2$. By Section~\ref{ssec:entropy}
the probability of exceeding the mean by $0.001D_i k/g^4$ is
at most
\[
 \exp\left(-\frac{2(0.001D_i k/g^4)^2}
                        {2w(12wD_i k/h^2)^2}\right)
              \le \exp(-w/2^{30}) .
\]
The bound includes pairs of equal cells. A union bound over
$g^4$ pairs permits a good permutation, again found by exhaustive
search. Start with any sufficiently large final side and use
\eqref{eq:gridstep} to obtain the first side and hence $b$.
The number of rounds is fixed, so the table costs add over only
polynomially many instances. This proves Lemma~\ref{lem:grid}.

\section{Endpoints, weights, sampling and cycles}\label{sec:extensions}

We record extensions that preserve the exponential bases. The
nonnegative weight case requires some care with bit lengths since
materializing all copies of an arc can cost more than the entire
algorithm.

\begin{corollary}\label{cor:extensions}
Both Theorems~\ref{thm:classical} and \ref{thm:quantum} allow
prescribing either or both endpoints and replacing the count by
a sum of products of nonnegative rational arc weights. The
polynomial factor then includes the binary input length. The
same bases suffice to estimate the weight of simple cycles on
$k$ vertices and to sample paths. For positive total path weight
the unconditional probability of each path is within a factor
$1\pm \epsilon$ of its share of the weight. The sampler may return a
failure symbol, with probability at most $\epsilon$ in this case.
\end{corollary}

\subsection{Prescribed endpoints and integer copies}

For $k=1$ count the vertices satisfying all endpoint restrictions,
each with weight one. In particular distinct prescribed endpoints
give zero. For $k\ge2$ impose the required vertices at the
corresponding positions of the exterior calculations. On closed
paths restrict the arcs out of and into the auxiliary root accordingly.
Keep these restrictions in every computation including the walk
propagation for the excursion proposal and \eqref{eq:portweights}.
For internal arc replacements the endpoints remain fixed.
For excursion replacements an endpoint may be in a removed piece,
but the root arcs in a filling impose precisely the same restriction.
Thus compatible fillings in \eqref{eq:records} still lie in the
universe being counted. In Section~\ref{sec:seeds} the segment
endpoints and all complementary positions are fixed in the
comparison group, preserving any endpoint requirements.

Remove zero-weight arcs. Multiply all remaining weights by a common
denominator $D$, for example the product of their denominators.
Divide the final answer by $D^{k-1}$. These integers have polynomial
bit lengths. The two auxiliary root arcs and any padding transitions
have weight one. Write $b_f$ for the resulting positive integer on
arc $f$, $M_*=\max(\{1\}\cup\{b_f:f\text{ an arc}\})$ and
$b(P)=\prod_{f\in P} b_f$.

For analysis regard a path as having $b(P)$ distinct copies, one
per choice of a parallel copy of every arc. All tests are identical
on copies. Distances are pseudometrics and can vanish between copies,
just as between different orders within the same intervals.
All cardinalities now count copies, in particular $N=\sum_P b(P)$.

\subsection{Exterior calculations with weights}

We first implement weighted samples with a polynomial alphabet.
For each set bit $j$ of $b_f$ include one option of amplitude
$2^{j/2}$ when $j$ is even and two distinct options of amplitude
$2^{(j-1)/2}$ when $j$ is odd. The amplitudes are integers and
their squares sum to $b_f$. There are at most twice the bit length
many options.

Add the option indices to the letters in Section~\ref{sec:sketch},
keeping the exterior vector dependent only on the visited vertex.
Use the product of the amplitudes in the word coefficient.
The sign matrices distinguish all options, including ones of equal
amplitude. Use the incoming arc in the original order at a vertex,
also between reordered intervals with fixed endpoints. For an
outside strand use the incoming arc at every vertex and the exit
arc as well at the final vertex. Each choice is represented once
and only once. The sum of squared amplitudes over all choices
along a path is $b(P)$. Thus Lemma~\ref{lem:sketch} counts copies
with the same second-moment factors.

In the quantum algorithm, the colored count $X$ is now a weighted
sum. The inequalities $0\le X\le N$ and $\E X=uN$ still prove
\eqref{eq:qmean}. Polynomially many extra possibilities per
transition suffice and expanding the products adds only
$O(k\log(2M_*))$ bits to the integer bounds. The reversible circuit
and the rest of the quantum argument apply unchanged. For classical
prefix sampling the projected vertex sequence is drawn proportionally
to weight. Drawing a particular copy additionally needs a uniform
integer per arc.

\subsection{Multiplicities in the classical procedures}

We next check where a weight must enter linearly, in particular
when several sign sheets or minors refer to one choice.

In signed sums, including the compressed walks and the inside Gram
matrix, multiply by $b_f$ once per selected arc, independently of
the algebraic marks. An arc used on several marking sheets has only
one choice of parallel copy. Each additional cycle still has two
canceling markings. In \eqref{eq:forest} the Gram matrix and count
become
\[
           G=\sum_X b(X)A_XA_X^\top,\qquad
                   \sum_Y b(Y)B_Y^\top G B_Y .
\]
Here $X$ contains inside arcs and $Y$ contains outside and crossing
arcs. The option amplitudes in the outside sketch pay only for $Y$.

In Lemma~\ref{lem:projection} repeat the feature row for an object
$X$ with multiplicity $b(X)$. The Gram matrix is exactly
$\sum_X b(X)x_Xx_X^\top$ and every restricted Gram matrix is computed
the same way. On the retained independent coordinates the projected
probability of $X$ is $b(X)x_X^\top G^{-1}x_X/\rank G$.
An indicator of compatible rows remains in the column space after
identical repetitions. If $M_0$ counts compatible copies and the
feature dimension is at most $D_0$, the probability of a compatible
object is at least $b(X)/(D_0 M_0)$. Sample successive arcs or
vertices by these weighted Gram sums. When using copies in
\eqref{eq:divergence}, assign the parallel indices of sampled
pieces uniformly. This gives probability at least $1/(D_0 M_0)$
per compatible copy.

A true record retains the copy indices of its uncut arcs. Each
compatible copy has weight $w$ in the prediction lemma within the
factor $2^{Ar}$ of the largest such weight on that record. The
arc multiplicities already enter through the number of copies.
Thus \eqref{eq:records} incurs no extra penalty involving
$\log M_*$. The proposal's hidden copy indices can be marginalized
when computing the next-piece law. Given the pieces in a prefix
they are independent uniform choices with the same conditional
law for every completion. The filters in
Section~\ref{ssec:repeat} depend only on underlying pieces, so
the same argument applies conditionally at every round.

In Section~\ref{sec:seeds} use the weighted $G(R)$ and take the
guessed scales through the first power of two above
$n^h M_*^{h-1}$. Also replace $n^h$ by this bound in the rounding
of the redraws. Grouping by complementary positions and segment
endpoints fixes all outside weights. Conditional on $X$ being
red, its projected probability of selection in a red graph is
$b(X)/G(R)$, giving the factor $b(X)F/M$ for the guessed scale
$M$ in the deferred decision argument. Sum over target segments
by their total weight as for copies. The first sampler can also
draw a uniform copy given $X$.

Sections~\ref{sec:early} and \ref{sec:triangle} count occurrences
with path weights. The test multiplicity $m(P)$ is unchanged by
the copy index. When a path survives coloring, the weight of all
its copies enters $W$ and sampling proportionally leaves the
intended $b(P)$ after the multiplicity correction. In
Section~\ref{sec:separation} use weighted ball masses and samples.
The second moment expands over pairs of copies, valid even with
identical vertex words.

All additional bit lengths are polynomial in the input size and
$k$, with the separate exponential bit budgets for Gram inversions
as before. In the cutoff of Section~\ref{ssec:balls} replace $n$
by the input size including integer weights, taken at least $n$.
Above the cutoff the weighted exterior primitive is polynomial
in this size. Below it the same absorption of polynomial factors
applies.

\subsection{Generating paths and counting cycles}

The usual reduction of generation to counting by successive
restrictions \cite{jvv} gives a pointwise guarantee here.
Assume positive total weight. Sample a start by the counts with
each prescribed start, and fix that start. To force a next vertex,
delete all other successors at the current vertex and keep every
previous deletion. A path with the specified start must use the
forced prefix by induction. Estimate the counts under each next
restriction and draw proportionally. Only $O(kn)$ calls are needed.

Taking relative accuracy $\epsilon/(100k)$ per count gives pointwise
distortion below $\epsilon/10$ over the whole path on replacing every
failed estimate by its exact value as in Section~\ref{ssec:sampling}.
Take the total probability of any failed estimate or failed rational
draw below $\epsilon/(100 n^k M_*^{k-1})$. The exact target probability
of any positive-weight path is at least $1/(n^k M_*^{k-1})$.
Thus the coupling gives pointwise relative error below $\epsilon$ even
with a failure symbol on aborts. Summing the lower bounds gives
success probability at least $1-\epsilon$. The logarithm of the required
confidence factor is polynomial. Zero counts are always zero, and
the sampler returns a failure symbol on an empty family.

For $k\ge2$ write $N_{s,t}$ for the weighted path count on $k$
vertices with endpoints $s,t$ using the original weights $w_f$.
The total directed simple cycle weight, identifying cyclic shifts,
is
\[
                         \frac1k\sum_{t\to s}w_{t\to s}N_{s,t}.
\]
Each cycle contributes once per choice of its closing arc.
Use failure probability $\delta/n^2$ per call and the requested
relative accuracy, preserved by nonnegative summation. For
undirected simple cycles use $k\ge3$ and divide the two-orientation
count by two. Smaller undirected cycles and directed cycles of
order one have count zero in our simple graphs. This completes
the proof of Corollary~\ref{cor:extensions}.

\clearpage
\section{How small a saving is certified?}\label{sec:saving}

We give a single choice of constants for Theorem~\ref{thm:classical}
that permits
\[
                            c=2^{-4900}.
\]
It is useful to trace two quantities. Growing a region costs us a
factor in the logarithm of its size bound. Contracting the resulting
tables costs a factor in the logarithm of the number of intervals.
Keeping both under control suffices because the residual estimator
pays only for the number of cuts. All rates below allow polynomial
factors. We choose the cutoff on $k$ last.

\subsection{The initial lists}

For $0<d\le1/10$ the port term of \eqref{eq:orders} and the term
per part of \eqref{eq:port} are each bounded in exponent by
\begin{equation}\label{eq:portbudget}
              J(B,d)=d\log(8B/d)+1000d .
\end{equation}
The two subsets \emph{together} have size at most $dk+2$, chosen
from the entering and leaving copies of at most $Bk+1$ vertices.
The binomial bound gives at most $d\log(2\exp(1)B/d)$ bits per
position, up to polynomial factors. For the exceptions in
\eqref{eq:exceptions} with $\eta_0=d$ use the larger bound
$2d\log(8B/d)+1000d$, since each endpoint set can have size $dk$.
In the exception table each arc adds
at most six mark bits and one used-column bit. At $q$ ports per
direction the Gram dimension is at most $4^q$. Even charging
$2^{1000(q+1)}$ beyond the signed calculation and the exterior
width covers the dimension costs. Indeed constructing all entries
uses at most $16^q$ signed sums, each outside minor uses a $2^q$
mask, and sampling adds at most $4^q$ draws apart from the mass
factor and polynomials. For dimension $s$, elimination uses cubic
arithmetic work on ratios of minors of bit length at most $s$
times a polynomial by the permutation bound. Common denominators
for the inverse can be taken from its determinant. Even computing
each cofactor separately and using quadratic bit multiplication
and division with cubic cost for fraction reduction fits
$s^{12}\poly(n)$, also for the restricted trace sums. Here $q\le dk+O(1)$ or, for two
parts, $q\le(d_1+d_2)k+O(1)$, with the actual limits in the
test, including any relaxation.

Take
\[
 \lambda=2^{-40},\qquad \alpha=\lambda/2,\qquad
 \zeta=\lambda\alpha=2^{-81},\qquad d=32\zeta .
\]
Use mesh width $\zeta/32$, so all early calls can use
$g=\zeta/8=2^{-84}$. The initial list bound follows from
$2/(1-2\lambda)<3.1\ln2$ and $2/(1+2\lambda)>2.7\ln2$.
In particular $1-2.7\lambda+(1+5.8\lambda)\alpha+9\lambda^4
<1-2\lambda$. Also $-2\log(1-\lambda^6)<\lambda^4$.

For $B=10/\lambda^{24}$ we have $\log(8B/d)<1100$ and
$d/\alpha=2^{-35}$. Hence the first port cost divided by
$\alpha$ is at most $2100\cdot2^{-35}$. For $e\le\lambda^6$,
$H(e)\le242\lambda^6$, and the second crossing bound
$d'\le32\lambda+8\lambda^5<1.001\cdot2^{-35}$ gives
$J(1,d')<1100\cdot2^{-35}$. The two masks together cost
$2(d'+H(d'))<100\cdot2^{-35}$. Thus the total excess on a row
is below $\beta=2^{-23}$, since
\[
 \frac{10\zeta+J(B,d)+H(e)+2e}{\alpha}
        +2\lambda+1200\cdot2^{-35}+3e+H(e)<\beta .
\]
The numerator includes \eqref{eq:firstexcess}, the $5\zeta$
initial excess, the possible size loss and the insertion charge.
This also puts the prefix and scan costs below $0.98$.
The private-size argument can use coverage $0.99$ and mean
multiplicity at most $3.1$, since $0.99/3^{3.1}>0.03$ and
$3\exp(-0.001^2/(8\alpha))<1$. The margins listed in
Section~\ref{ssec:ledger} exceed $\zeta/4$.

\subsection{Repeated prediction}

Use $b_0=2^{-120}$ for the prediction trials and $z=2^{-100}$
for internal prediction and signed calculation wherever larger
budgets were allowed. The latter fits even $g/1000$ in
Lemma~\ref{lem:grow} and $\zeta/10$ in Corollary~\ref{cor:orders}.
In Lemma~\ref{lem:iterate} take $a=1+F/4$ and
$\ell_1=\ell_{\min}+F/2$. For internal predictions take
\[
 f=\eta_0=2^{-1792},\qquad \Lambda=2^{1705},\qquad
 \ell_{\min}=1860,\qquad \ell_1=2756.
\]
We check the region and penalty terms of \eqref{eq:divbudget}
below. For excursions write $L=2^l$. All calls will have
$80\le l\le1669$ and $\log(2B)\le L/512$. Take
\[
 F=4\ceil{(l+96)/4},\qquad f=2^{-F},\qquad
 \ell_{\min}=l+156,\qquad\Lambda=500L.
\]
In both cases $a\le449$, $\ell_1\le2756$ and \eqref{eq:exposure}
holds. Also $\Lambda\,2^{-\ell_1-2}\ge 2^{-1055}$.

For excursion round $i$, put $v=\max(0,l-4i)$, so
$U_i=L/2^v$. Using $\ell_i=l+156+F/2+2-2i$ and $F\le l+99$,
the last term in \eqref{eq:divbudget} is at most
\[
   U_i(2(\ell_i-l)+v+4)
    \le L\,2^{-v}(420+2v)\le420L .
\]
This leaves room for $4L$, both endpoint guesses and the
additive constants, with $A=0$.

For time, charge even a guess containing $Lr_i$ colors at the
full binomial cost. By the argument for \eqref{eq:ratio}, all
guesses together have log count at most $16\Lambda r_i$ for
large $k$. Indeed the color term is at most
$Lr_i(2\ell_1+4)$, below $12\Lambda r_i$. The masks use at most
$(1+L)r_i$ bits and the Gram dimension is at most $4^{r_i}$.
Enumerating walks of length at most $L+1$ per row is polynomial
for fixed $L$. By the elimination bound above,
$2^{1000(1+L)r_i}\poly(n)$ suffices per guess including restricted
sums. Denominator products have bit length bounded by the sum of
input lengths. Forming these products, accumulating numerators and
doing score arithmetic with full fractions fit even the tenth
power of the combined bound. Use a common denominator for scores
at a given history. Thus the time exponent and $16\Lambda r_a/k$
are both at most $2^{18}\Lambda\,2^{-\ell_{\min}}<b_0/3$.
The subsequent search for small sets is charged below.

\subsection{How large do the regions get?}

In Corollary~\ref{cor:many} use $L=16/d=2^{80}$, with
$\log(2B)<1000$. For every excursion prediction the new region
coefficient $B'=B+aL/\omega$ has
\[
 \log(2B')\le
  1+\max\{\log(2B),\,\log(2aL)+128000L\}\le 2^{17}L ,
\]
using $\log(1/\omega)=256\Lambda$. All initial regions thus
have $\log(2B')\le2^{100}$.

There are at most $61$ levels since $(13/5)^{61}>2^{84}$.
Consequently $b_0<g/(10^5 R)$ in Lemma~\ref{lem:grow}.
For $0\le i\le61$ put $X_i=2^{100+26i}$. At a node of
level $i$ we maintain $\log(2B_i)\le X_i$, valid initially.
Take
\[
 d_i=\frac{h_i}{32X_i},\qquad L_0=2^9 X_i,\qquad
 d_i'=\frac{h_i}{128 X_{i+1}} .
\]
Then $L_0=16h_i/d_i$. Both limits decrease with $i$ and
$d_{60}'\ge 2^{-1695}$ since $h_{60}>1/4$. Thus at relaxation
factor $33/32$ the cost $J(B_i,33d_i/32)$ is less than $h_i/30$,
since
\[
 \frac{33}{32^2}\left(1+\frac{1697+1000}{X_i}\right)<1/30 .
\]
The bound at $X_{i+1}$ using $d_i'$ is less than $h_i/120$ by
the same estimate divided by four.

In \eqref{eq:ladder}, $L_j=2^{9+5j}X_i\le2^{1669}$, since
$i\le60$ and $i+j+1\le60$ for $j>0$. This gives
$\log(2B_i)\le L_j/512$ as promised. We have $a_j L_j\ge7h_i$,
while $f L_j\le2^{-96}$, so $f\le a_j/16$. The new logarithmic
size bound is
\[
                     2^{17}L_j\le X_{i+j+1}.
\]
This proves the induction. In particular at $j=0$ the additional
ports are covered by the bound at $X_{i+1}$ even for a terminal
test.

Finally $X_{61}=2^{1686}$. The largest penalty parameter in
Lemma~\ref{lem:soft} is at most $256\cdot2^{1695}$.
The tuple application needs only $4\cdot7/\tau$. These bounds
give \eqref{eq:divbudget} with $\Lambda=2^{1705}$ for internal
predictions. The stated exception cost at $\eta_0=2^{-1792}$
is less than $2^{-100}/3$, even for $\log(2B)=X_{61}$.

\subsection{From tables to cuts}

In \eqref{eq:sets} take $D_{\rm sets}=2a/\omega$, where
$\log(1/\omega)=2^{1713}$. Since $a\le449$ and $\log(2B)\le X_{61}$,
the wire coefficient in \eqref{eq:sparse} satisfies
\[
  2^{20}\bigl(1+\log(2+B+D_{\rm sets})\bigr)
             \le D_{\rm wires}=2^{1736}.
\]
Apply Lemma~\ref{lem:grid} with $D_{\rm wires}$ and $z'=2^{-104}$.
The number of rounds is at most
\[
        \ceil{(81/40)\log(2D_{\rm wires}/z')}=3729 ,
\]
since $0.71^{81}<2^{-40}$. Start the backward construction with final
side $2^{1850}$, so $20D_{\rm wires}/g<z'/2$ for every grid side $g$.
Writing $q_l$ for the log side after $l$ backward steps, we have
\[
 q_0=1850,\qquad
 q_{l+1}=2q_l+40+\log\ceil{q_l},\qquad q_l\le 2^{l+16}.
\]
Indeed, assuming the bounds through $l$, divide the recurrence
by $2^{l+1}$ and telescope. The initial value plus
$\sum_{j\ge0}(56+j)/2^{j+1}$ is less than $2^{16}$.
For the first grid the sufficient width coefficient
$b=D_{\rm wires}/(10^7g^{12})$ therefore has $\log(1/b)<2^{3750}$.

Take
\[
                           t=2^{2^{3760}}.
\]
It is an even multiple of $t_1$. This covers the incident width
$2^{20}(k/t+1)$ for large $k$, and the table preparation cost
within the signed budget. Indeed enumerating the incident bits,
local patterns and a used-column subset costs exponent below
$2^{24}/t$. In Section~\ref{ssec:arcpredict} the enumeration
rate $2\log(4Bt)/t$ by the binomial bound is below $b_0$ too.

\subsection{Mass thresholds and the final probability}

Set $e=2^{-1810}$, $\rho=2^{-1820}$ and
$\mu=\nu=2^{-1080}$. Thus $t+2\rho K\le fk/1024$ for large $k$,
and all support tolerances hold. Every prediction permits mass
threshold exponent $2^{-1056}$ by the target loss bound above. Use it for
internal predictions and the preliminary enlargement, and use
$2^{-1064}$ for both order calls and the target threshold in
Lemma~\ref{lem:grow}. Polynomial losses or any fixed number of
sums in the coverage bounds still allow exponent $2^{-1072}$
for large $k$. This covers the common family in
Section~\ref{ssec:representatives} and leaves slack for passing
from $k$ to $K$ in \eqref{eq:cover}.

Finally $m=\ceil{32\ln(8t)}\le2^{3767}$ and
$\xi=\min(\mu,\nu)/(4m)\ge2^{-4849}$. Since $r=2^{-1824}$
and $\gamma=2^{-1829}$, we may take $p=2^{-3072}$. In
particular $p<\xi/(16\gamma)$ and $p<\gamma/(64\log(4/\gamma))$. The other
bounds in Section~\ref{ssec:ledger} are looser. Hence
\[
           \kappa=pr/16=2^{-4900},\qquad
                      2-2^{1-\kappa}\ge\kappa
\]
by concavity on $[0,1]$. This proves the claimed saving. No
optimization of the absolute constants is needed for the estimate.

\clearpage
\section{Patterns beyond paths}\label{sec:patterns}

Let $F$ have $k$ vertices. We count injections into an $n$-vertex
graph $G$ preserving each edge. Nonedges impose no conditions.
Edges may be directed, with all width bounds taken on the underlying
undirected graph. Write $N(F,G)$ for this number. For non-induced
copies divide by $N(F,F)$, the number of automorphisms. Indeed an
edge-preserving bijection of $F$ to itself maps the edge set onto
itself. Count numerator and denominator with relative error
$\epsilon/4$ and failure probability $\delta/2$, returning zero
on a zero denominator estimate. A correct pair of estimates gives
relative error at most $\epsilon$. Handle $k>n$ and $k=0$ directly.

We give three extensions on arbitrary hosts. The quantum bound
applies at every fixed treewidth. For the classical algorithm we give
two sufficient conditions, one based on repeated components and one
on finite labels in the path proof. At the end we explain a
consequence for Set Cover of removing the classical conditions.

\subsection{The quantum bound at bounded treewidth}\label{ssec:width}

\begin{theorem}\label{thm:width}
For patterns of treewidth at most $w$, a uniform quantum algorithm
estimates $N(F,G)$ to relative error $\epsilon$ and failure probability
at most $\delta$ using
\[
  1.7838^k\,n^{O(w+1)}\poly(1/\epsilon,\log(2/\delta))
\]
elementary gates, with the conventions of Theorem~\ref{thm:quantum}.
\end{theorem}

A tree decomposition has bags of vertices indexed by a tree. Each
edge has its ends together in a bag and the bags of each vertex form
a nonempty connected subtree. Width is the largest bag size minus
one, and treewidth is the minimum width. A path decomposition has
a path as the indexing tree, giving pathwidth by minimization.
In particular the theorem applies to bounded pathwidth.

Our construction uses small exterior tables as in the forest
algorithm of Panolan, Saurabh, Zehavi and Xue
\cite[Theorem~1.2 and Section~8]{pszx}. We need an order compatible
with the prefix tests of Section~\ref{sec:quantum}, and enough
room in the width bound for products of consecutive tables.

\paragraph{The order.}
Put $b=w+1$. Every induced subgraph has the same width bound by
restricting bags. For nonnegative vertex weights one can remove
at most $b$ vertices leaving at most half the total weight in each
component. Assign each weight to a bag containing its vertex.
Move in the tree to a side having more than half the weight until
no such side exists. Delete the final bag. Each remaining vertex
occurs on just one side, and adjacent vertices occur on the same
side. This proves the assertion. A suitable set can be found by
trying all sets of size at most $b$ and checking components.

Process a set $U$ of unassigned vertices with boundary $B$
consisting of all their previously assigned neighbors. Initially
$U=V(F)$ and $B=\varnothing$. In $F[U\cup B]$ take the union $Z_0$
of two such separators, one balancing the unit weights on $U$,
the other the unit weights on $B$. Visit $P=U\cap Z_0$ first,
then the components of $F[U\setminus P]$ in succession, using the
recursive rule within each. Fix tie choices independently of $G$
and all randomness.

Each child $U'$ has size at most $|U|/2$. Its boundary is in
$B\cup P$. The part outside $Z_0$ lies with $U'$ in one component
after deleting $Z_0$, hence has size at most $|B|/2$. At most $2b$
other vertices belong to $Z_0$. Thus $|B|\le4b$ throughout.
A disconnected set may give $P=\varnothing$, but its children
still obey the size bound. At each node we can test the edges
within $P$ and between $P$ and $B$ once those images are given.

\paragraph{Evaluating a sample.}
Use the two colors of Section~\ref{sec:quantum} in this order,
appending one forced fresh symbol for odd $k$. Each homomorphism
gives one word and any repeated host vertex gives zero by exterior
multiplication. For every injection the probability $u$ of passing
is unchanged, as the colors at distinct vertices are independent.
Consequently \eqref{eq:qmean} holds for $N=N(F,G)$. We must sum
all signed contributions over images before squaring.

Fix $0<\alpha<1/2$ and $L=\floor{\alpha K}$, treating $L=0$
directly. A node of size at most $L$ occupies one interval.
Tabulate its entire contribution for each boundary assignment.
Include the input and output states of the color test, the two
exterior subsets and the matrix of position projections. The
color test has polynomially many states since position and
cumulative red count suffice. Keep all possible input states,
even at a node beginning strictly inside a quota interval.

For each choice of images of $P$, test its edges and multiply its
contribution and the child tables in their order. Compose color
states. For each color separately require disjoint coordinate
subsets and use the sign of their ordered union. For consecutive
intervals with matrices $R$ then $R'$ the new matrix is $R'R$.
Sum equal indices and then sum over images of $P$. The initial
matrix has just one column at the first position as before.
Associativity and the deterministic color test give each
homomorphism once by induction. All partial products here have at
most
\[
  S=\sum_{i=0}^L\binom Ki\le 2^{H(\alpha)K}
\]
exterior indices. Indeed the pair of subsets is a subset of a
disjoint union of $K$ coordinates. Each join costs at most $S^2$
times polynomial factors, including $n^{O(b)}$ for assignments.

At larger nodes process the separator positions in order, retaining
the images at the open large ancestors. Recurse at larger children
and append each maximal small child by its table. Sum out a
separator assignment as soon as its subtree is complete. These
operations are linear in the incoming prefix vector, and the
retained images determine every boundary needed by a child.
At most $O(1+\log(1/\alpha))$ large nodes are open at once.
A prefix has at most $2^{WK}\poly(K)$ exterior indices by
Lemma~\ref{lem:schedule}. Each append operation tries at most $S$
choices per index. The total sample cost is bounded by
\begin{equation}\label{eq:widthsample}
 \left(2^{(W+H(\alpha))K}+2^{2H(\alpha)K}\right)
 n^{O(b(1+\log(1/\alpha)))}.
\end{equation}

The numbers have polynomial bit lengths by expansion over at most
$n^k$ words, exterior choices and projection indices. Classical
preprocessing of the pattern fixes the recursion before the
coherent sample. All loops on images, masks and automaton states
can be wired in advance. Even for a circuit fixed by input sizes,
one can scan polynomially many candidate descriptions of the
current node and boundary, controlling the corresponding fixed-index
additions by the preprocessed data. As in
Section~\ref{ssec:sample-circuit}, use gates for the local tests,
copy the output and uncompute.

\begin{proof}[Proof of Theorem~\ref{thm:width}]
Apply Section~\ref{ssec:phase} with second-moment bound
$3 B_{K/2}^2/u$, using $u^{-1/2}$ sample calls up to polynomial
factors. Since the normalized red coordinate passes through
$1/2$, we have $W\ge 1/2$. Take $\alpha=2^{-23}$.
By \eqref{eq:qcert} and Appendix~\ref{sec:schedule},
\[
 W+I/2+H(\alpha)<0.834950+25/2^{23}
                 <0.83495386<\log(1.7838).
\]
Here $H(x)\le x\log(\exp(1)/x)$. This pays for both terms
of \eqref{eq:widthsample}, including $K=k+1$ up to a constant
factor. As before, zero instances give zero with certainty.
\end{proof}

Classically a single pool without padding or quotas gives width
exponent one. Taking $H(\alpha)<\min(1/2,\log(1+\eta/2))$ in
\eqref{eq:widthsample} gives base $2+\eta$ for every fixed
$\eta>0$. For pathwidth at most $w$, one can instead order by
first bag and retain just earlier vertices with neighbors still
to come. Those and the new vertex occur together in the new
vertex's first bag. This gives base two with $n^{O(w+1)}$
overhead. One can recover such an order in $2^k\poly(k)$ time
by storing for each subset whether it has an order whose every
prefix, including the whole subset, has at most $w$ vertices
with neighbors beyond the prefix in $F$. Try each last vertex
and use the preceding subset's answer.

\subsection{Sorting interchangeable components}\label{ssec:interchangeable}

\begin{theorem}\label{thm:interchangeable}
Suppose deleting at most $a$ vertices of $F$ leaves at least
$\theta k$ vertices in connected components of order at most $s$.
For fixed $a,s$ and $0<\theta\le1$, and treewidth at most $w$,
there is a classical randomized relative approximation in time
\[
  2^{(1-\theta^2/(5s))k}\,
       n^{O_{a,s,\theta}(w+1)}\poly(1/\epsilon,\log(2/\delta)).
\]
\end{theorem}

For instance one may attach arbitrarily many bounded graphs to
a fixed core. One may also have an arbitrary bounded-treewidth
part on the remaining vertices. The algorithm obtains a bias
in the two-color order without paying an exponential loss in
passing probability.

\begin{proof}
Find the deletion set by enumeration. Fix its images by enumerating
the injections, check edges within it and remove those images.
Edges to the fixed vertices become unary restrictions. Sum the
answers over the polynomially many choices with simultaneous
accuracy. Return directly if no positions remain.

Group the small components by isomorphism type with their incidences
to the individually named deleted vertices. There are constantly
many types. In a type of order $j$ keep the largest multiple $m$
of $2^j$ copies available. Put all leftovers in a residual graph
with the remaining components. The total loss is $O_{a,s}(1)$
vertices. Give the residual graph the separator order, appending
one forced symbol there if necessary to make its order $l$ even.
The total length $K$ is $k+O_{a,s}(1)$.

Color independently fair red and blue. Require in each type that
exactly $m_i=m\binom ji/2^j$ kept components have $i$ red vertices
for each $0\le i\le j$. In the residual graph require $l/2$ reds
and at least as many reds as blues at every prefix of its own
order. For each fixed embedding the probability $u$ of all these
conditions is inverse polynomial or larger. Indeed $(m_i)_i$ is
an integral mean vector and a mode of its multinomial law.
Moving one unit from an above-mean to a below-mean count increases
the probability by the factorial formula. There are at most
$(m+1)^{j+1}$ vectors. For $l>0$ the residual condition costs
at most a factor $l(l+1)$ by the rotation argument of
Lemma~\ref{lem:schedule}. The tests are independent for a fixed
embedding and $u$ is exactly computable.

For computation fix just one allocation of the counts to the
named slots in each type. Process all the kept components in
decreasing order of $i/j$ across types, inserting the residual
graph at rate $1/2$. For a fixed coloring, if $X_0$ embeddings
satisfy this particular allocation and the residual condition,
the number satisfying the histogram and residual condition is
\[
  X=M X_0,\qquad M=\prod_{\text{types}}\frac{m!}{\prod_i m_i!}.
\]
Indeed permuting slots within a type gives a bijection between
the embeddings for any two allocations, and these events are
disjoint. In particular $0\le X\le N$ and $\E X=uN$ for the
count $N$ in this placement. Use the signed sample $Z$ of
Section~\ref{ssec:sample-circuit} with the fixed allocation.
The two capacities equal $d=K/2$ by symmetry. For
$C=(2K)^K(d!)^2$ the same moments give
\[
 \E\frac{MZ}{Cu}=N,\qquad
 \E\left(\frac{MZ}{Cu}\right)^2
 \le 3 B_d^2\,\frac{\E X^2}{u^2}\le (3B_d^2/u)N^2 .
\]
Thus polynomially many repetitions suffice despite the size of $M$.

Let $x$ be the fraction processed and let $f(x)$ be the red minus
blue count divided by $K$, interpolating linearly within each
component and the residual graph. This profile is concave,
symmetric about $1/2$ and zero at its ends. For independent fair
signs with sum $S_j$ over $j$ terms, its height is
\[
 h=f(1/2)=\frac{1}{2K}\sum_{\text{types}}m\,\E|S_j|
       \ \ge\ \frac{\theta}{2\sqrt{2s}}-O(1/K).
\]
Indeed $\E|S_{j+1}|=\E|S_j|+\Pr(S_j=0)$. For $j=2r,2r+1$
this gives $\E|S_j|=j\binom{2r}r/4^r$. For $r\ge1$ the binomial
probability is at least $1/(2\sqrt r)$ by induction using
$(2r+1)/(2r+2)\ge\sqrt{r/(r+1)}$. Thus $\E|S_j|\ge\sqrt{j/2}
\ge j/\sqrt{2s}$, also for $j=1$.

The two normalized degrees on the interpolation are $x\pm f(x)$.
Within a kept component the actual fractions differ by $O(s/K)$,
costing only polynomial factors in the width. During the residual
graph the prefix rule only increases the imbalance. Using
$f(x)\ge2h\min(x,1-x)$ gives
\[
\begin{aligned}
 \frac{H(x+f(x))+H(x-f(x))}{2}
 &\le 1-\frac{2}{\ln 2}\big((x-1/2)^2+f(x)^2\big)\\
 &\le 1-\frac{2h^2}{(1+4h^2)\ln 2}\\
 &\le 1-\frac{\theta^2}{(4s+2\theta^2)\ln 2}+O(1/K).
\end{aligned}
\]
The middle step minimizes $(x-1/2)^2+4h^2x^2$ on the first half.
For each kept component enumerate its $n^{O(s)}$ local placements.
For the residual graph use \eqref{eq:widthsample} at the new
prefix bound with $H(\alpha)<\theta^2/(32s)$. Since
$1/(6\ln 2)-1/32>1/5$, the claimed exponent follows.
\end{proof}

\subsection{Subdivisions and labeled words}\label{ssec:labeled}

\begin{proposition}\label{prop:labeled}
The classical path algorithm admits a fixed alphabet of labels
at each vertex and a fixed number of additive counters with
polynomial ranges. A letter consists of a vertex and its label.
Specify allowed letters, initial and final letters, and allowed
ordered pairs of consecutive letters. Charge nonnegative integer
increments on letters and pairs and prescribe the final totals.
The local rules are independent of position. Count labeled words
in which the underlying vertices are all distinct. For each fixed
alphabet size $q$ the running time has base $2-c_q$ for some
$c_q>0$, with polynomial factors as in
Theorem~\ref{thm:classical}.
\end{proposition}

For an application, enumerate images of a fixed number of deleted
vertices, testing internal edges and forbidding those images for
all other positions. Suppose the remaining graph is exactly a
disjoint union of a bounded number of undirected paths, with
incidences to the deleted vertices specified at the path ends.
Use labels for the path number and for start, interior, end or a
singleton. Traverse the paths in a fixed order, making no edge
test at a transition between paths. Check the prescribed incidences
at the corresponding letters. One counter per path fixes its length.
The rules give a unique labeling for each map of the named
positions. This covers subdivisions of a fixed graph, including
multiple edges subdivided to give a simple graph. It covers trees
with a bounded number of leaves since after suppressing vertices of
degree two, a tree with $j\ge2$ leaves has at most $2j-2$ vertices
by the degree sum. A fixed periodic sequence of edge orientations
or incidences to the deleted vertices can also be enforced using a
label for the phase.

\begin{proof}[Proof of Proposition~\ref{prop:labeled}]
We verify the changes to the path proof. Use one fixed label at
the closing root and charge each vertex increment at the head of
its incoming arc, including the first at the arc from the root.
Keep partial totals in tables or use a commutative polynomial ring
truncated above the targets. Each counter vector has polynomially
many possibilities.

\paragraph{Exterior samples and segments.}
Use the full letter for the position matrix but just the vertex
for colors, exterior vectors and supports. Two occurrences of
one vertex with different labels must still give zero. When
reordering intervals fix their full endpoint letters and include
increments for the original joining pairs once. All distances in
Section~\ref{sec:separation} use underlying vertices. The same
arguments apply to these pseudometrics with labeled multiplicities.

In Section~\ref{sec:seeds} guess the full endpoint letters and the
total of the segment's vertex increments and internal pair increments.
In the comparison group fix the complementary letters as well.
Substitution of any counted segment avoiding the complementary
vertices now gives a valid word, and conversely. Sample the full
labeled segment, but use the underlying set for the lists.
Distinct sampling outcomes in the lower bound may yield the same
reported set. Use $(qn)^h$ for the scale and rounding bound at
length $h$, and $(qn)^k$ as the full population bound.

\paragraph{Signed sums and forests.}
Add the label at its vertex to every present incidence in
Section~\ref{sec:signs}. At the destination require agreement
of incoming and outgoing labels and impose unary restrictions.
In each local source the labels at selected tails and heads are
given by its incidence pattern. Check the allowed pairs and add
increments in the used-head recurrence. All sheets use the same
labeled arc. Cancellation still holds at fixed labels and increments.
There are at most $q^{2j}$ extra choices for $j$ exceptions.
A small table takes $2^{O_q(|T_i|)}\poly(n)$ time. The constant
record sizes increase by $O(1+\log q)$, leaving total width a
fixed multiple of $k$ independently of $t$.

In Section~\ref{sec:regions} fix the labels at the ports and
endpoints, and split the increment totals into inside and outside
parts. Charge both crossing arcs of each outside strand to its
outside part. This leaves precisely the permutation compatibility
of \eqref{eq:forest}. Include labels on all three sheets of the
inside Gram calculation. Include the label as well as the
continuation or end choice in each projected outside letter.
The sampled inside orders can be read on underlying vertices.
The port cost at allowance $x$ and size bound $Bk$ becomes
$O(x\log(2Bq/x))$.

\paragraph{Replacement.}
In Section~\ref{sec:prediction} keep the labels of the endpoint
sets in the record, including those of isolated visited vertices.
Guess these labels and the total increments on removed arcs.
When a vertex is both tail and head, use one common label.
For an excursion track the current label in the walk computation.
Check all local restrictions, including those at the root. The
palette still forbids repeated underlying outside vertices.
At the correct guesses, compatible replacements preserve the
final totals and the local rules. Single-cycle compatibility is
therefore sufficient. The minors depend only on the matching,
so the same Gram recursion with the added checks computes the
proposal and prefix conditionals.

A labeled rooted cycle determines the word and a specified removal
determines its record, as required in \eqref{eq:records}. For $r$
removals the extra guessing cost in bits is at most
$2r\log q+O(\log n)$. The last term can be taken below $r$ in
all fixed rounds by the input-size cutoff in
Section~\ref{ssec:balls}, choosing $c_0$ last. Above the cutoff the
ordinary one-pool algorithm is polynomial in $n$. Add
$2\ceil{\log q}+2$ to $\Lambda$, which remains linear in the
exposure parameter for fixed $q$. Sum the prediction scores over
labels when testing membership in underlying sets. Importance,
crossings and soft weights use only the underlying sets and
consecutive vertices. Transfer, repeated prediction and region
growth apply with the new port costs.

\paragraph{The final join.}
In Section~\ref{sec:triangle} specify the labels at a region's
ports in its own list index. Track labels and increments in the
compressed walks. For fixed endpoint labels the ordered pair
factor still uses a determinant and permanent with the original
sorting sign. Take the prescribed total coefficient after
multiplication. Each indirect expansion retains a single choice
of internal labels. Color inclusion-exclusion and cancellation of
extra cycles apply to each such expansion. No three-way dependence
on private indices is introduced.

Each sampled word determines the port labels as well as the
positions, leaving the test multiplicity bound unchanged. Prefix
sampling restricts the root successor and each successive chosen
labeled transition, keeping the tests fixed. The same restriction
works in the forest count. In Section~\ref{ssec:ledger} first take
$\tau$ small enough that the extra $O(\tau\log q)$ port costs
fit in the matrix multiplication saving. Then take $\lambda$
small enough for the list bounds. In particular with the
parameters of Section~\ref{sec:lists}, $x\log(2Bq/x)=o(\alpha)$
at $x=32\lambda\alpha$. The early port and internal exception
limits can be decreased at fixed region size. After all prediction
constants are fixed, take $t$ sufficiently large for the enlarged
record widths. The subsequent radii and mass exponents can
still be positive. This proves a fixed saving, without asserting
the numerical bound of Appendix~\ref{sec:saving} for general $q$.
\end{proof}

\subsection{What a classical bound for all caterpillars would imply}
\label{ssec:caterpillar}

A caterpillar is a tree consisting of a path with additional
leaves attached at its vertices. It has pathwidth at most one.
Use one bag per spine edge in order and insert the pendant edge
bags at their incident spine vertex. Proposition~\ref{prop:labeled}
does not prescribe arbitrary lists of branch sizes along this spine.

\begin{proposition}\label{prop:coverimplication}
Suppose for some $c>0$ the classical bound of
Theorem~\ref{thm:classical} holds for non-induced copies of every
$k$-vertex caterpillar, even just in bipartite hosts. Then for
some $c'>0$ there is a randomized decision algorithm for Set Cover
on $m$ elements and $s$ arbitrary sets in
$(2-c')^m\poly(m+s)$ time.
\end{proposition}

This is an implication without a hardness assumption. We use the
grouping and partitions of Krauthgamer and Trabelsi
\cite[Section~3 of the full version]{kt}, changing the connection
of the groups to get a caterpillar. Recent algorithms of Koana,
Kumabe and Nederlof \cite[Theorem~1.1]{kkn} and Chen, Mao and
Zhang \cite[Theorem~1.3]{cmz} refute the bounded-size Set Cover
conjecture. For example, the latter obtain subexponential time for
sets of size $o(\log m)$ and a randomized fixed saving up to
$0.0169\log m$. The proposition imposes no bound on input set size.

\begin{proof}
Write $b$ for the budget. Handle empty universes, uncovered
elements and zero budgets directly and cap $b$ at $m$. We may
weaken the hypothesis so $1<2-c<2$. Fix $g\ge4$ large enough
that $(1+4/g)\log(2-c)<1$. Put $D=\floor{m/g^2}$.
For each set of size greater than $D$ check covers using it by
deleting its elements and reducing $b$ by one. A table over
reachable unions keeping the minimum number of sets for each union,
updated one input set at a time, costs at most
$2^{m-D}\poly(m+s)$ per check. If none succeeds, discard these
large sets.

Guess $r=b\bmod g$ further sets in at most $(s+1)^r$ ways and
remove their union. Repetitions and an extra empty set are
allowed for padding. Let $M$ be the remaining universe size and
$t=(b-r)/g$. If $M<2$ or $t<2$, decide this branch directly.
Otherwise $t\le m/g$ and every remaining set has size at most $D$.

On the right of a bipartite host put all $M$ elements and $t-1$
connectors. For each ordered $g$-tuple of available sets make
$t$ left vertices, called choices, each adjacent to every connector
and every element of the tuple union. Give the first connector
$L=gD+t$ private leaves on the left. Every left degree is at most
$L-1$. The host has polynomial size at fixed $g$.

Enumerate the partitions of $M$ into between two and $t$ positive
parts. Pad with zeros to $t$ parts $\ell_1,\ldots,\ell_t$ and
choose one order with positive ends. Make the pattern spine
\[
  a_1,q_1,a_2,q_2,\ldots,q_{t-1},a_t .
\]
Add $\ell_i$ leaves at each $a_i$ and $L$ leaves at $q_1$. Then
\[
 k=M+2t-1+L=M+3t-1+gD\le (1+4/g)m.
\]

Given a cover with at most $gt$ sets, group them into $t$ tuples
and assign each element to one tuple covering it. If just one
tuple receives all elements, replace a zero-load tuple by a copy
of it and split the assignment. This is possible since $M,t\ge2$.
The guessed loads permit the tuples to be ordered accordingly.
Use distinct choice vertices for them, the connectors for the
$q_j$, the assigned elements for the ordinary leaves and the
private leaves for the extra ones.

Conversely, $q_1$ must map to the right by its degree. By
connectedness all $a_i$ map to the left. Their degrees are at least
two, so all map to choices. The pattern uses $M+t-1$ distinct
right vertices, exhausting that side. Every right position has
an $a_i$ neighbor. Thus all elements belong to the selected tuple
unions, even if a connector position maps to an element.

There are $m^{O(\sqrt m)}$ partitions to try, by recording the
multiplicities of parts up to $\ceil{\sqrt m}$ and listing the
larger parts. Relative error $1/2$ suffices for positivity.
Use per-call failure probability at most $1/3$ divided by an upper
bound on the number of calls. Both rates $1-1/g^2$ and
$(1+4/g)\log(2-c)$ are below one, giving the result.
\end{proof}

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{linkedtitles}
\bibliography{references}
\end{document}